\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[tt=false]{libertine}
\usepackage[libertine,vvarbb]{newtxmath}

\usepackage{microtype}
\usepackage{booktabs,array,tabularx,longtable,ragged2e}
\usepackage{enumitem,multicol}
\usepackage[font=small,labelfont=bf,skip=6pt]{caption}
\usepackage[table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,cd}
\usepackage{xurl}
\definecolor{ink}{RGB}{20,60,120}\definecolor{rust}{RGB}{170,70,0}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\setlist{topsep=3pt,itemsep=1pt,parsep=1pt,beginpenalty=10000}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2em}
\setlist[itemize,1]{leftmargin=1.4em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{assumptionx}{Assumption}
\newtheorem{example}[theorem]{Example}
\newtheorem{convention}[theorem]{Convention}
\newtheorem{algorithm}[theorem]{Algorithm}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter
\newenvironment{assumption}[2]{\begin{assumptionx}[#2]\phantomsection\def\@currentlabel{(#2)}\label{#1}\ignorespaces}{\end{assumptionx}}
\makeatother
\newcommand{\hyptag}[1]{\textup{\ref{#1}}}
\newcommand{\GRH}{\hyptag{ass:grh}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}\newcommand{\PP}{\mathbb P}\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}\newcommand{\fP}{\mathfrak P}\newcommand{\fo}{\mathfrak o}
\newcommand{\cF}{\mathcal F}\newcommand{\cG}{\mathcal G}\newcommand{\cH}{\mathcal H}\newcommand{\cS}{\mathcal S}\newcommand{\cV}{\mathcal V}
\newcommand{\ket}[1]{\lvert #1\rangle}\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Fr}{\mathrm{Fr}}\newcommand{\Ver}{\mathrm{Ver}}\newcommand{\e}{\mathrm e}\newcommand{\eps}{\varepsilon}
\newcommand{\softO}{O^*}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\Aut}{Aut}\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\nrd}{nrd}\DeclareMathOperator{\trd}{trd}
\DeclareMathOperator{\GL}{GL}\DeclareMathOperator{\SL}{SL}\DeclareMathOperator{\poly}{poly}\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{Im}\DeclareMathOperator{\re}{Re}
\newcommand{\Lc}[1]{L_p[1/2,#1]}
\newcommand{\op}[1]{\mathsf{#1}}
\DeclareMathAlphabet{\mathsf}{OT1}{LinuxBiolinumT-TLF}{m}{n}\SetMathAlphabet{\mathsf}{bold}{OT1}{LinuxBiolinumT-TLF}{b}{n}
\newcommand{\dd}{\mathrm d}
\newcommand{\braket}[2]{\langle #1\,|\,#2\rangle}
\newcommand{\kket}[1]{\lvert #1\rangle\!\rangle}
\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\newcommand{\mat}[4]{\bigl(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\bigr)}
\newcommand{\HH}{\mathfrak H}
\newcommand{\cM}{\mathcal M}\newcommand{\cN}{\mathcal N}\newcommand{\cR}{\mathcal R}\newcommand{\cT}{\mathcal T}\newcommand{\cP}{\mathcal P}\newcommand{\cL}{\mathcal L}
\newcommand{\nearly}{\simeq}\newcommand{\cW}{\mathcal W}
\newcommand{\ii}{\mathrm i}
\newcommand{\qi}{\mathbf i}\newcommand{\qj}{\mathbf j}\newcommand{\qk}{\mathbf k}
\newcommand{\one}{\mathbf 1}
\newcommand{\leg}[2]{\genfrac(){}{}{#1}{#2}}
\DeclareMathOperator{\disc}{disc}\DeclareMathOperator{\vol}{vol}\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\cD}{\mathcal D}\newcommand{\cI}{\mathcal I}\newcommand{\cK}{\mathcal K}\newcommand{\cX}{\mathcal X}
\newcommand{\Fbar}{\overline{\mathbb F}_p}\newcommand{\xc}{\mathrm x}\newcommand{\yc}{\mathrm y}
\newcommand{\be}{\mathbf e}\newcommand{\bx}{\mathbf x}\newcommand{\by}{\mathbf y}\newcommand{\bs}{\mathbf s}\newcommand{\bv}{\mathbf v}
\newcommand{\Hz}{\mathrm H^0}\newcommand{\ru}{\mathrm u}\newcommand{\rs}{\mathrm s}
\DeclareMathOperator{\hgt}{ht}\DeclareMathOperator{\rep}{rep}\DeclareMathOperator{\lev}{lev}\DeclareMathOperator{\dv}{div}
\makeatletter
\newcommand{\shorttoc}{\begingroup\small\setlength{\columnsep}{2.5em}\setlength{\multicolsep}{4pt}%
\renewcommand*\l@section[2]{\@dottedtocline{1}{0em}{1.7em}{##1}{##2}}\renewcommand*\l@subsection[2]{}%
\begin{multicols}{2}[\noindent\textbf{Contents}]\@starttoc{toc}\end{multicols}\endgroup}
\makeatother
\hypersetup{pdftitle={A subexponential quantum algorithm for the supersingular endomorphism ring problem},bookmarksnumbered}
\hypersetup{pdfauthor={Anthropic}}
\pdfglyphtounicode{nequivalence}{2262}\pdfglyphtounicode{simequal}{2243}
\newcommand{\cA}{\mathcal A}\usepackage{needspace}
\newcommand{\cE}{\mathcal E}\newcommand{\cY}{\mathcal Y}\newcommand{\Res}{\op{Res}}\newcommand{\Mat}{\op{Mat}}\newcommand{\Add}{\op{Add}}
\DeclareMathOperator{\desc}{enc}\DeclareMathOperator{\cond}{cond}
\theoremstyle{plain}\newtheorem{mainestimate}[maintheorem]{Estimate}
\newtheorem{heuristic}{Heuristic}
\makeatletter
\newcommand{\keeptogether}{\interlinepenalty\@M\predisplaypenalty\@M\postdisplaypenalty\@M\interdisplaylinepenalty\@M\setlist{beginpenalty=10000,midpenalty=10000,endpenalty=10000,topsep=3pt,itemsep=1pt,parsep=1pt}}
\makeatother
\AddToHook{env/theorem/begin}{\keeptogether}
\AddToHook{env/proposition/begin}{\keeptogether}
\AddToHook{env/lemma/begin}{\keeptogether}
\AddToHook{env/corollary/begin}{\keeptogether}
\AddToHook{env/fact/begin}{\keeptogether}
\AddToHook{env/definition/begin}{\keeptogether}
\AddToHook{env/algorithm/begin}{\keeptogether}
\AddToHook{env/remark/begin}{\keeptogether}
\AddToHook{env/heuristic/begin}{\keeptogether}
\makeatletter
\let\old@begintheorem\@begintheorem
\def\@begintheorem#1#2[#3]{\old@begintheorem{#1}{#2}[{#3}]\leavevmode\hskip1sp\relax\ignorespaces}
\newif\ifkeeplead\newcommand{\keeplead}{\global\keepleadtrue}
\renewcommand{\keeptogether}{\ifkeeplead\@beginparpenalty\@M\global\keepleadfalse\fi\interlinepenalty\@M\predisplaypenalty\@M\postdisplaypenalty\@M\interdisplaylinepenalty\@M\setlist{beginpenalty=10000,midpenalty=3000,endpenalty=10000,topsep=3pt,itemsep=1pt,parsep=1pt}}
\makeatother
\makeatletter
\newcommand{\keepnext}{\@endparpenalty\@M}
\theoremstyle{plain}\newtheorem*{restatedheuristicx}{Heuristic \ref*{\heuristiclabel}}
\newenvironment{restatedheuristic}[2]{\def\heuristiclabel{#1}\begin{restatedheuristicx}[#2]\ignorespaces}{\end{restatedheuristicx}}
\makeatother
\AddToHook{env/restatedheuristic/begin}{\keeptogether}
\begin{document}
\thispagestyle{empty}\enlargethispage{2\baselineskip}\vspace*{-3.2em}
\begin{center}
{\LARGE\bfseries A subexponential quantum algorithm for the\\[2pt] supersingular endomorphism ring problem}\\[6pt]
{\small Anthropic \textperiodcentered{} December 2026}
\end{center}
\begin{abstract}
We give the first subexponential quantum algorithm for the supersingular endomorphism ring problem, on which the security of SQIsign, a third-round NIST signature candidate, and other isogeny-based schemes rests.  Our algorithm requires $L_p[1/2,\sqrt{3/8}]$ gates and $L_p[1/2,1/\sqrt6]$ qubits, conditional on the Riemann hypothesis for Rankin--Selberg $L$-functions; the best previously known algorithm, due to Biasse--Jao--Sankar~\cite{BJS}, requires $p^{1/4+o(1)}$ gates but only polynomially many qubits.  For the third-round parameters of SQIsign, we estimate that this cuts the cost of quantum key recovery from $2^{116}$, $2^{163}$, $2^{205}$ logical gates with the Biasse--Jao--Sankar algorithm to $2^{73}$, $2^{83}$, $2^{91}$ gates ($\pm5$ in the exponents) on $2^{42}$, $2^{51}$, $2^{58}$ qubits.
\end{abstract}
\section{Introduction}\label{sec:intro}

Computing the endomorphism ring of a supersingular elliptic curve over $\F_{p^2}$ is equivalent to finding an isogeny between two such curves \cite{EHL,Wes22,PW}, \cite[Theorem~1]{HWu}, the central problem of isogeny-based cryptography \cite[Problem~1]{TIP}. The best known algorithms take $p^{1/4+o(1)}$ quantum gates \cite{BJS} or, heuristically, $p^{1/3+o(1)}$ classical operations \cite{Wes}. We give the first subexponential quantum algorithm conditional on the generalized Riemann hypothesis for Rankin--Selberg $L$-functions. Unconditionally, we also compute the ring in classical polynomial time from one endomorphism $\beta$ such that $p$ is inert in $\Q(\beta)$ (Theorem~\ref{thm:C}). Put $\Lc c=\exp\bigl((c+o(1))\sqrt{\log p\,\log\log p}\bigr)$.

\begin{maintheorem}\label{thm:A}
Assume Heuristics~\ref{h:primes} to~\ref{h:round}. Given a prime $p>3$ and a supersingular elliptic curve $A$ over $\F_{p^2}$, Algorithm~\ref{alg:V} returns a basis of $\End(A)$ with probability $1-o(1)$, and otherwise a failure symbol. It uses $\Lc{\sqrt{3/8}}$ gates and $\Lc{1/\sqrt6}$ qubits, and it computes with abelian varieties of dimension at most $8$.
\end{maintheorem}
\noindent Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-round} prove three of the heuristics and part~(a) of Heuristic~\ref{h:primes} unconditionally, and the rest under the generalized Riemann hypothesis \GRH{} for Rankin--Selberg $L$-functions, see Section~\ref{sec:intro-heuristics}. So the conclusion holds under \GRH{} alone (Theorem~\ref{prop:heuristics}).

\step{Consequences under \GRH.} The same bounds hold for finding an isogeny \cite[Theorem~1]{HWu}. In SQIsign \cite{SQI,SQI3}, PRISM \cite{PRISM} and $\otimes$-MIKE \cite{RobM} the public key is a supersingular curve, and its endomorphism ring gives a secret key. So the algorithm recovers secret keys in quantum subexponential time. It also finds preimages and collisions for the CGL hash function \cite{CGL,EHL,Wes22}. Asymptotically, security against $2^\lambda$ gates requires that $\log p$ grow at least like $\lambda^2/\log\lambda$, in place of $\lambda$.\looseness=-1

\begin{mainestimate}\label{est:V}
For the primes $3\cdot2^{324}-1$, $27\cdot2^{500}-1$ and $17\cdot2^{664}-1$, the circuit of Section~\ref{sec:V-counts} computes $\End(A)$ with about $2^{73}$, $2^{83}$, $2^{91}$ logical gates in expectation, on about $2^{42}$, $2^{51}$, $2^{58}$ qubits. With less than twice as many gates, about $2^{38}$, $2^{46}$, $2^{52}$ qubits suffice. The estimated error of the exponents of the gates is $\pm5$.
\end{mainestimate}
These are the primes of the third-round submission of SQIsign \cite{SQI3,Ray} for the security categories 1, 3 and 5 of \cite{NIST}, which are defined by key search on AES. By this estimate (Table~\ref{tab:falls}, Section~\ref{sec:intro-estimate}), the parameters miss their categories by about $10$, $33$ and $57$ bits, counted in gates at unbounded depth.\looseness=-1

\medskip\noindent\begin{minipage}{\textwidth}\centering\small
\captionof{table}{Costs for the third-round primes of SQIsign, as base-2 logarithms, at unbounded depth.}\label{tab:falls}
\begin{tabular}{@{}cc@{\quad\ }cc@{\quad\ }cc@{\quad\ }c@{\quad\ }cc@{}}\toprule
&&\multicolumn2{@{}c@{\quad\ }}{this attack}&\multicolumn2{@{}c@{\quad\ }}{key search on AES}&search of \cite{BJS}&\multicolumn2{@{}c@{}}{classical \cite{Wes}}\\
category&bits of $p$&gates&qubits&gates&bits of $p$ to match&gates&operations&memory\\\midrule
1&326&\textbf{73}&42&83&510&116&136&119\\
3&505&\textbf{83}&51&116&1290&163&204&181\\
5&669&\textbf{91}&58&148&above 2048&205&265&238\\\bottomrule
\end{tabular}
\end{minipage}

\subsection{Results}\label{sec:intro-results}

We make the terms of Theorem~\ref{thm:A} precise and state two further theorems.\keeplead

\begin{definition}[the problem, the function {$\Lc c$}]\label{def:problem}
\leavevmode\begin{enumerate}
\item An \emph{efficient representation} \cite[Definition~2.1]{PW} of a homomorphism $\psi$ of elliptic curves is a string that contains their equations and from which a fixed algorithm computes the values of $\psi$ at points over $\F_{p^k}$, with length and running time polynomial in $\log p$, $\log(2+\deg\psi)$ and $k$.
\item An algorithm \emph{returns a basis} of $\End(A)$ if it returns efficient representations of four endomorphisms of degree $p^{O(1)}$ that generate this group. It \emph{solves the endomorphism ring problem} (\textsc{EndRing}, \cite[Problem~2.4]{PW}) if, given a prime $p>3$ and a supersingular elliptic curve $A$ over $\F_{p^2}$, it returns a basis of $\End(A)$ with probability at least $2/3$ and otherwise a failure symbol.
\item For $c\ge0$ put $\Lc c=\exp\bigl((c+o(1))\sqrt{\log p\,\log\log p}\bigr)$, for $p\to\infty$.
\item Unless other variables are named, \emph{polynomial} and $\poly$ mean polynomial in $\log p$.
\end{enumerate}
\end{definition}
The ring $\End(A)$ of endomorphisms over $\Fbar$ is a maximal order in a quaternion algebra. Gates are counted in the circuit model without random access memory, and a bound on their number also holds for the classical part of the algorithm (Convention~\ref{conv:main}). By Theorem~\ref{thm:A}, Algorithm~\ref{alg:V} solves the endomorphism ring problem under the heuristics. Here $\sqrt{3/8}=0.612\ldots$ and $1/\sqrt6=0.408\ldots$, and the dimension $8$ is that of isogeny interpolation \cite{Rob}. Under the same heuristics, $\Lc{1/(4c)}$ gates on $\Lc c$ qubits suffice for every algebraic $c\in(0,1/\sqrt6]$ (Remark~\ref{rem:V-qubits}).

The quantum part calls the following classical algorithm, which applies to a twist of every supersingular curve.

\begin{maintheorem}\label{thm:list}
There is a classical probabilistic algorithm that, given a prime $p>3$, an elliptic curve $E$ over $\F_{p^2}$ with $(p+1)^2$ points and a prime $\ell<p$, returns efficient representations of $\ell+1$ isogenies over $\F_{p^2}$ of degree $\ell$ from $E$ with distinct kernels in expected time $\ell\poly$.
\end{maintheorem}
The time is optimal up to the factor $\poly$, since the output has $\ell+1$ strings.

Algorithm~\ref{alg:V} describes an isogeny by its action on the $N$-torsion, where $N$ is a product of distinct primes $r\le\poly$. For primes $p$ of the form that SQIsign has used since \cite{West}, the integer $N$ can be divisible by a large power of two, and isogenies are computed with theta functions of level~$2$. We call such an $N$ a \emph{modulus} (Definition~\ref{def:level}(b)), and we say that the algorithm then runs \emph{at moduli}. The circuit of Estimate~\ref{est:V} is derived from the algorithm at moduli.
\begin{maintheorem}\label{thm:V}
Assume Heuristics~\ref{h:primes} to~\ref{h:round}, and let $a>0$. Let $p=c_02^f-1$ be a prime that is a square modulo $3$ or $7$, where $c_0$ is odd and $c_0\le(\log p)^a$. Then the conclusion of Theorem~\ref{thm:A} holds for Algorithm~\ref{alg:V} at moduli (Definition~\ref{def:V-modulus}).
\end{maintheorem}
If the least prime in a reduced residue class modulo $h$ is at most $h(\log h)^{O(1)}$, as is conjectured \cite{HB}, then such primes exist for all $f$ and a fixed $a$; it is not known that there are infinitely many. The condition modulo $3$ or $7$ is used only in Steps 5 and~7 of Algorithm~\ref{alg:V}, and the primes of the second-round and third-round submissions of SQIsign \cite{Ray} satisfy it. By Theorem~\ref{thm:A}, primes of another form have the same asymptotic bounds.

\step{Constants.} The theorems are asymptotic, and the algorithms in their proofs are not optimized. For example, the algorithm of Theorem~\ref{thm:cm}, which the proof of Theorem~\ref{thm:C} also uses, enumerates at least $r^{36}$ subgroups of a variety of dimension~$8$ for each odd $r\le2^{21}D^5$, where $1\le D\le\poly$ (Definition~\ref{def:D}, Lemma~\ref{lem:classes}, Fact~\ref{fact:dirichlet}). In this dimension the sampling of points in Section~\ref{sec:S-torsion} gives a constant of about $2^{2^{33}}$. The proof of Theorem~\ref{thm:V} avoids the enumeration (Section~\ref{sec:V-E0}), and it uses the sampling through the algorithms of Theorems~\ref{thm:interp} and~\ref{thm:list} and Lemma~\ref{lem:saturation}. The circuit of Estimate~\ref{est:V} uses neither.

\subsection{The heuristics and their proofs}\label{sec:intro-heuristics}

We prove Theorems~\ref{thm:A} and~\ref{thm:V} from five analytic statements on primes, fractions and automorphic forms. We state each of them as a heuristic, with the reason to expect it, before the first proof that applies it (Table~\ref{tab:inputs}). Their proofs, two of them conditional, are in Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-round}. Informally, we say what each heuristic states and how it is proved.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[Heuristic~\ref{h:primes} (sums over primes; page~\pageref{h:primes}):] the sums over primes of Dirichlet characters, and of squared absolute values of Hecke eigenvalues, differ from their main terms by at most about the square root of their length. It is the prime number theorem for Dirichlet and Rankin--Selberg $L$-functions, with the error term that the Riemann hypothesis gives. For Dirichlet $L$-functions this hypothesis is a theorem \cite{GRHLean}, so part~(a) holds. For Rankin--Selberg $L$-functions, part~(b) is equivalent to a part of \GRH{} (Section~\ref{sec:tools-primes}).
\item[Heuristic~\ref{h:fractions} (fractions in random intervals; page~\pageref{h:fractions}):] the number of fractions with prime denominators of a given size in a random interval has a variance of at most about its mean. The number of elements of $c^{-1}\Z$ in the interval has the period $1/c$ in the shift, so the numbers for different primes $c$ are almost uncorrelated.
\item[Heuristic~\ref{h:interp} (second moment, interpolation; page~\pageref{h:interp}):] at the low frequencies, which interpolation keeps, a function of the degree acts on the Gaussian state by its mean over nearby degrees. This bounds the second moment in Step~3 of Algorithm~\ref{alg:V}. The reason is that the isogenies $\psi:A\to Z$ of one degree $n\ge p^{1+\eps}$ with $p\nmid n$ are equidistributed in their target $Z$ and their direction $\psi/\sqrt n\in\Hom(A,Z)\otimes\R$, in the mean square. The transformation law of theta series reduces the heuristic to exponential sums, which are values of Hecke operators on automorphic forms for the quaternion algebra. The Ramanujan bound applies to all eigenvectors other than the constant function.
\item[Heuristic~\ref{h:filter} (second moment, filter; page~\pageref{h:filter}):] the Hecke eigenvalues at the primes up to $(\log p)^{1/2+o(1)}$ separate most cusp forms from most other eigenfunctions, as independent random variables would. The proof assumes \GRH. Commutators remove the component along the given cusp form, and the mean over most cusp forms is bounded by a trace. The main step bounds this trace by three times its diagonal term, which is a mean over independent eigenvalues with the Sato--Tate distribution (Proposition~\ref{prop:V-trace}).
\item[Heuristic~\ref{h:round} (discretization; page~\pageref{h:round}):] the discretization of the upper half-plane by integral binary quadratic forms of determinant about $p^2$ causes an error of at most $p^{-1/4}$ for most cusp forms. Poincar\'e's inequality bounds the error by a weighted Sobolev norm, whose mean square over most cusp forms is again bounded by a trace.
\end{description}
The Riemann hypothesis for Dirichlet $L$-functions is a theorem \cite{GRHLean}: these functions have no zero with real part above $1/2$. For Rankin--Selberg $L$-functions we assume, where stated, the generalized Riemann hypothesis in the following form.

\begin{assumption}{ass:grh}{GRH}
The Rankin--Selberg $L$-functions $L(s,g\times\bar g')$ \cite{JPSS} of holomorphic newforms $g,g'$ of weight~$2$ have no zero with real part above $1/2$.
\end{assumption}

\begin{maintheorem}\label{prop:heuristics}
\leavevmode\begin{enumerate}
\item Heuristic~\ref{h:primes}\textup{(a)} (sums over primes of Dirichlet characters) and Heuristics~\ref{h:fractions} (fractions in random intervals), \ref{h:interp} (second moment, interpolation) and~\ref{h:round} (discretization) hold.
\item Under \GRH, Heuristics~\ref{h:primes}\textup{(b)} (sums over primes of Hecke eigenvalues) and~\ref{h:filter} (second moment, filter) hold.
\item Assume \GRH. Given a prime $p>3$ and a supersingular elliptic curve $A$ over $\F_{p^2}$, Algorithm~\ref{alg:V} returns a basis of $\End(A)$ with probability $1-o(1)$, and otherwise a failure symbol. It uses $\Lc{\sqrt{3/8}}$ gates and $\Lc{1/\sqrt6}$ qubits, and it computes with abelian varieties of dimension at most $8$. For $a>0$ and the primes $p=c_02^f-1$ with odd $c_0\le(\log p)^a$ that are squares modulo $3$ or $7$, the same holds for the algorithm at moduli \textup{(Definition~\ref{def:V-modulus})}.
\end{enumerate}
\end{maintheorem}
Table~\ref{tab:II-inputs} lists the statements that give (a) and~(b), and part~(c) follows by Theorems~\ref{thm:A} and~\ref{thm:V}; see the end of Section~\ref{sec:V-round}. The reductions for the CGL hash function assume the Riemann hypothesis for class group characters of imaginary quadratic orders \cite[Theorems 7.4 and~8.3]{Wes22}. It follows from the Riemann hypothesis for Dedekind zeta functions, which is a theorem \cite{ERH}: the Dedekind zeta function of the ring class field of the order is, up to finitely many Euler factors, the product of the Hecke $L$-functions of these characters, and these $L$-functions have no pole except at $s=1$.

\begin{table}[hb]\centering\small
\caption{The heuristics and their proofs. A dash means that the proof is unconditional. Table~\ref{tab:inputs} shows where each heuristic is applied.}\label{tab:II-inputs}
\begin{tabular}{@{}llllc@{}}\toprule
&heuristic&statements&main tool&under\\\midrule
\ref{h:primes}&sums over primes&Fact~\ref{fact:dirichlet}, Lemma~\ref{lem:primesums}&prime number theorem&\GRH{} in (b)\\
\ref{h:fractions}&fractions in random intervals&Lemma~\ref{lem:V-variance}&Fourier series&--\\
\ref{h:interp}&second moment, interpolation&Theorem~\ref{thm:V-moment-interp}&Ramanujan bound&--\\
\ref{h:filter}&second moment, filter&Lemma~\ref{lem:V-exceptional}, Proposition~\ref{cor:V-filter}&trace of a commutator&\GRH\\
\ref{h:round}&discretization&Lemma~\ref{lem:V-exceptional}, Theorem~\ref{thm:V-round}&pre-trace bound&--\\\bottomrule
\end{tabular}
\end{table}

\subsection{The ring from one endomorphism}\label{sec:intro-one}

The last part of the algorithm is classical and also yields the next theorem, where $\disc\beta=(\trd\beta)^2-4\deg\beta$ and $\trd$ is the trace. Its terms are those of Definition~\ref{def:problem}.

\begin{maintheorem}\label{thm:C}
Let $a>0$. There is a classical probabilistic algorithm that, given a prime $p>3$, a supersingular elliptic curve $A$ over $\F_{p^2}$ and an efficient representation of an endomorphism $\beta\in\End(A)\setminus\Z$ such that $\log\deg\beta\le(\log p)^a$ and the exponent of $p$ in $\disc\beta$ is even, returns a basis of $\End(A)$ in expected polynomial time.
\end{maintheorem}
The last hypothesis says that $p$ is inert in $\Q(\beta)$. It fails for the Frobenius map of a curve over $\F_p$. For $\beta$ as in the theorem, vectorization, the inversion of the class group action on the curves that are primitively oriented by $\Z[\beta]$, takes classical polynomial time (Corollary~\ref{cor:vector}). Theorem~\ref{thm:C} and Corollary~\ref{cor:vector} are unconditional, and for $p\not\equiv1\pmod8$ their proofs do not use the Riemann hypothesis for Dirichlet $L$-functions (Remark~\ref{rem:grh}). Section~\ref{sec:overview-ring} explains the method, and Section~\ref{sec:II-one} gives the proofs. The transfer of the ring along an isogeny is Problem~6 in Section~\ref{sec:intro-related}.

\step{Consequences.} In SCALLOP \cite{SCALLOP}, its variants \cite{CLP,PEARL,PPS} and the key exchange of \cite{Hou}, each curve is published with an efficient representation of an endomorphism $\beta$ as in Theorem~\ref{thm:C}. It generates the order whose class group acts, or in \cite{PEARL} a suborder of known index, and then a division gives a generator (Theorem~\ref{thm:interp}(b)). So the rings of these curves can be computed and the class group action can be inverted in classical polynomial time (Theorem~\ref{thm:C}, Corollary~\ref{cor:vector}). The two results do not apply to CSIDH \cite{CSIDH} and to \cite{OE}, where $p$ ramifies.

\begin{remark}[where the Riemann hypotheses are used]\label{rem:grh}
The proof of Theorem~\ref{prop:heuristics}(c) uses a Riemann hypothesis only through two estimates for sums over primes: Fact~\ref{fact:dirichlet} for Dirichlet characters, which rests on the theorem of \cite{GRHLean}, and Lemma~\ref{lem:primesums} for pairs of newforms, which assumes \GRH. They enter the analysis of Algorithm~\ref{alg:V} as follows.
\begin{itemize}
\item Step~2 uses both, for the norms of its states (Proposition~\ref{prop:eigen}(c), Theorem~\ref{cor:V-prime}, Lemma~\ref{lem:V-Vtheta}(b)) and to separate newforms (Theorem~\ref{thm:V-moment-filter}).
\item Steps 4 and~6 use the first for the Riemann zeta function, to count primes in short intervals (Lemma~\ref{lem:V-means}).
\item Steps 5 and~7 use the first, to bound the integers $D$ and $D'$ of Definitions~\ref{def:D} and~\ref{def:W} and to find primes in residue classes (Lemma~\ref{lem:classes}).
\end{itemize}
So \GRH{} is used only in Step~2. Theorem~\ref{thm:C} and Corollary~\ref{cor:vector} use only the bound for $D$, which rests on Fact~\ref{fact:dirichlet}, so they are unconditional. If $p\not\equiv1\pmod8$, as for the parameters of SCALLOP \cite[Appendix~B]{SCALLOP} and of SQIsign, then $D\le2$, and the two results do not use the Riemann hypothesis for Dirichlet $L$-functions.
\end{remark}

\subsection{The estimate}\label{sec:intro-estimate}

\step{Sources.} In Table~\ref{tab:falls}, the gate counts for key search are those of \cite[Table~10]{JNRV}, and the sizes of $p$ next to them are the extrapolations below. The search of \cite{BJS} uses polynomially many qubits and is counted in the cost model of the estimate. It takes about $2^{43}$, $2^{80}$, $2^{114}$ times as many gates as the attack. The specification \cite[Section~8.2.1]{SQI3} gives the complexity $p^{1/4}$ for this search, which is $2^{81}$, $2^{126}$, $2^{167}$ before lower-order factors, and about $2^{72}$, $2^{112}$, $2^{148}$ queries for quantum claw finding in an ideal oracle model, an estimate that it calls highly optimistic. The last two columns evaluate the lower estimate in \cite{Wes} for the concrete cost, in operations in $\F_{p^2}$.

\step{Bounded depth.} NIST estimates the cost of key search in gates under a bound on the depth \cite{NIST}, with no bound on the width \cite[Section~1]{JNRV}. Section~\ref{sec:V-counts} gives fewer gates than for key search also at the depths $2^{96}$ and $2^{64}$, and it does not treat smaller depths. At depth $2^{64}$ the product of depth and width is below that of key search in the categories 3 and~5 and above it in category~1.

\step{Larger primes.} By extrapolation, the gate count at unbounded depth reaches that of key search for primes of about $510$ bits in category~1 and $1290$ bits in category~3, and it is below that of category~5 at $2048$ bits. An error of $\pm5$ in the exponent moves the first two sizes by about $100$ and $150$ bits, and optimized attacks may require larger primes. At the prime for category~3 the gate count is about that of key search in category~1, and at the prime for category~5 it is below that in category~3. The former prime is also that of PRISM for category~5 \cite[Table~2]{PRISM}.

\step{Two further bounds.} Section~\ref{sec:V-explicit} bounds the second moment of Heuristic~\ref{h:filter} for modified runs with another filter, with explicit constants (Theorem~\ref{thm:V-explicit}). Section~\ref{sec:V-law} bounds a second moment for the transformation law of theta series (Theorem~\ref{thm:V-moment-law}), on which the optimization of Step~5 in Section~\ref{sec:V-factor} rests. Both theorems belong to the analysis of Estimate~\ref{est:V}, and the first assumes \GRH.

\step{The counted circuit.} Estimate~\ref{est:V} is not rigorous and not covered by Theorem~\ref{prop:heuristics}. It assumes \GRH, its operation counts do not come from compiled circuits, and its circuit, the \emph{counted circuit}, differs from that of Theorem~\ref{thm:V} in every step. Table~\ref{tab:V-depart} lists the differences and what is proved for each. The main unproved inputs are the correctness of the arithmetic circuits (Sections~\ref{sec:V-lists} and~\ref{sec:V-iteration}), the analysis of Step~2 for composite degrees (Section~\ref{sec:V-opt-nested}), and the degree that suffices for a polynomial in that step (the eigenvalue filter, Definition~\ref{def:V-filter}). With the modified Step~2 of Theorem~\ref{thm:V-explicit}, for whose filter a second moment bound is proved and only its value comes from a model (Section~\ref{sec:V-numerical}), the circuit takes up to $2.5$ times as many gates.\looseness=-1

\subsection{Related work}\label{sec:intro-related}

\step{The general problem.}
The algorithm of \cite{Wes} also takes memory $p^{1/3+o(1)}$. Quantum claw finding \cite{Tani} on its lists uses $p^{2/9+o(1)}$ queries, which bounds the gate count only with quantum random access memory of that size. In the circuit model it takes $p^{1/3+o(1)}$ gates \cite{Mam}, or $p^{2/7+o(1)}$ with the algorithm of \cite{JS20}. So the best bound was $p^{1/4+o(1)}$ \cite{BJS}. Subexponential quantum algorithms are known if a class group acts, by reduction to a hidden shift problem \cite{CJS,Kup,Reg04}. For curves over $\F_p$ they take $\exp(O(\sqrt{\log p}))=\Lc0$ gates \cite{Kup,PR}, \cite[Section~6]{HW}, fewer than in Theorem~\ref{thm:A}. So the theorem does not affect CSIDH \cite{CSIDH}, where $\log p$ has to grow at least like $\lambda^2$. We use no class group action. The bound for curves over $\F_p$ was proved under the generalized Riemann hypothesis for class group characters of imaginary quadratic orders, which is now a theorem \cite{ERH}.

\step{Public keys with more data.}
In the encryption scheme POK\'E \cite{POKE} the action of the secret isogeny $\varphi$ on the $n$-torsion is public up to a scalar, for a power $n>2\deg\varphi$ of $3$. So a primitive $\varphi$ has the least degree among the isogenies with such an action, and the rings of its source and target give $\pm\varphi$ in polynomial time, compare \cite[Section~4]{FKMT}. For curves with one known endomorphism see Section~\ref{sec:intro-one} and the next paragraph.

\step{One endomorphism.}
Given $\beta$, the ring is computed in classical time $\abs{\disc\beta}^{1/4}\poly$ and in quantum subexponential time \cite[Theorems~1 and~2]{HW}, after \cite{WesO,ACL}, under the generalized Riemann hypothesis for class group characters of imaginary quadratic orders, which is now a theorem \cite{ERH}. This is the problem $\alpha$-\textsc{EndRing} of \cite{HW}. If $p$ is inert in $\Q(\beta)$, Theorem~\ref{thm:C} and Remark~\ref{rem:cm-large} replace both bounds by classical time polynomial in $\log p$ and $\log\deg\beta$.

The reduction of \cite{PW} calls an oracle for non-scalar endomorphisms (\textsc{OneEnd}) on many curves, while Theorem~\ref{thm:C} uses one endomorphism of $A$. In SQIsign, two accepting transcripts with one commitment and different challenges give an efficient representation of a non-scalar endomorphism $\beta$ of the public curve \cite[Theorem~17]{West}, and hence a secret key in classical polynomial time if $p$ is inert in $\Q(\beta)$. The varieties $U$ of Section~\ref{sec:overview-ring} occur in the module action \cite{RobM}.

\step{Open problems.}
Theorem~\ref{thm:C} solves one of the seven problems of \cite{TIP} and one case of another, and under \GRH{} Theorems~\ref{thm:A} and~\ref{prop:heuristics} solve a third. Here polynomial means polynomial in the length of the input.
\begin{itemize}
\item Problem~2 is vectorization. Corollary~\ref{cor:vector} and Remark~\ref{rem:cm-large} solve it if $p$ is inert in the quadratic field. If $p$ ramifies, then under \GRH{} Theorems~\ref{thm:A} and~\ref{prop:heuristics} with \cite[Corollary~5]{EL} reach the required time, $(\log p)^{O(1)}\exp((\log d)^c)$ for some $c<1/2$, on a quantum computer for the discriminants $-d$ with $\log p\le(\log d)^{1-\eps}$ and fixed $\eps>0$, where \cite{TIP} has $1/2-\eps$ in place of $1-\eps$.
\item Problem~5 asks for a primitive isogeny of given degree from a given supersingular curve, in subexponential time, and it admits quantum subroutines and assumptions such as the generalized Riemann hypothesis. It takes quantum time polynomial in the length of the input once the ring is known \cite{TIP}, \cite[Propositions 4 and~13]{HWu}, so Theorems~\ref{thm:A} and~\ref{prop:heuristics} solve it.
\item Problem~6 asks for a classical polynomial-time algorithm that computes $\End(E')$ from $\End(E)$ and an efficient representation of an isogeny $\varphi:E\to E'$ of known degree between supersingular curves. Every basis of $\End(E)$ contains an element $\alpha$ with $p\nmid\disc\alpha$, and $\beta=\varphi\alpha\varphi^\dagger$ has discriminant $(\deg\varphi)^2\disc\alpha$. So Theorem~\ref{thm:C} and Remark~\ref{rem:cm-large} solve it, with \cite[Propositions 1 and~13]{HWu} for the form of the output. Quantum polynomial-time algorithms are in \cite{CII,CP}.
\end{itemize}

\step{Isogenies of prime degree.}
The signature scheme PRISM rests on the hardness of computing an isogeny of prime degree $\ell$, for which the best known time, without computing the endomorphism ring, was $\ell^{2+o(1)}\poly$ \cite[Section~4.4]{PRISM}, \cite[Problem~5]{TIP}. For $\ell<p$, Theorem~\ref{thm:list} lowers it to $\ell\poly$, which still exceeds $2^\lambda$ for the degrees $\ell>2^\lambda$ of PRISM at the security level $\lambda$. The targets and the images of torsion points can be computed on elliptic curves only (Remark~\ref{rem:dimension-one}). The targets give the roots of $\Phi_\ell(j(E),X)$, where $\Phi_\ell$ is the modular polynomial, and this polynomial in $X$ was computed in time $\ell^{2+o(1)}\poly$ \cite[Theorems~6.3 and~6.7]{Rob22}. For supersingular $j\in\F_p$, the polynomial $\Phi_\ell(j,X)$ is computed in heuristic time $(\ell+p^{1/4})^{1+o(1)}$, by way of the endomorphism ring \cite[Section~1.1]{CELMP}. With the time $\ell^{2+o(1)}\poly$ in Theorem~\ref{thm:list}, the bound on the gates in Theorem~\ref{thm:A} would have $\sqrt{5/8}$ in place of $\sqrt{3/8}$.

\step{Quantum tools.}
Theorem~\ref{thm:V-extension} is amplitude amplification with two projectors \cite{Jor,MW,NWZ}, in the form of \cite{QSVT} and \cite[Theorem~6.1]{LMS}, at an approximate eigenvector, compare \cite{Wat,BCCKS}. The preparation is counted once, as is the setup in \cite{MNRS}. Errors of first order cancel in the mean of a randomized circuit, as in the mixing lemma of \cite{Cam,Has}. Lemma~\ref{lem:fourier} follows the quantum step of \cite{Regev}. The circuit of Lemma~\ref{lem:V-brandt}(b) erases an index with about $\sqrt\ell$ iterations, as in index erasure \cite{AMRR}. Joint eigenvectors of the Brandt operators for $N=1$ occur as quantum states in \cite{KSS,MDJ}, and \cite[Theorem~3.6]{MDJ} separates their eigenvalues at small primes under \GRH, after \cite{GH}. As in eigenstate filtering \cite{LT}, the filter of Section~\ref{sec:V-stage} is a polynomial in block encodings \cite{QSVT}; its parameters are written by phase estimation \cite{Kit}, as in \cite{KSS,MDJ}. Nested amplitude amplification with early aborts is studied in \cite{Amb} and \cite[Appendix~A]{ScSt}, and Shor's algorithm is applied to a superposition of integers in \cite[Section~5]{BBM}.

\step{Theta functions and gate counts.}
Theta coordinates of level $2$ give the group law in \cite{LR16} and chains of $2$-isogenies in \cite{RobN,DLRW,DMPR,Dar}. Gate counts for isogenies in superposition and for attacks on CSIDH are in \cite{BLMP,BoS,Pei,SQALE}, and in \cite{QGA} for isogenies in dimension~$4$. Gate counts for claw finding are in \cite{JaS,JS20,Mam}.

\step{Analytic tools.} References for the analytic tools are given where these are used.

\subsection{Guide to the paper}\label{sec:intro-organization}

\step{The idea.} Section~\ref{sec:overview} explains the algorithm informally. Section~\ref{sec:V-algorithm} states it and deduces Theorems~\ref{thm:A} and~\ref{thm:V} from three theorems, and each of the Sections~\ref{sec:V-fractions} to~\ref{sec:V-stage} begins with the idea of its step. Their statements use the notation of Sections~\ref{sec:tools} and~\ref{sec:isog}, which is listed on page~\pageref{sec:notation}.

\step{The proof.} Section~\ref{sec:tools} states the auxiliary results, Section~\ref{sec:isog} defines the states, and Section~\ref{sec:prime} outlines the proof of Theorem~\ref{thm:list}. Sections~\ref{sec:V-fractions} to~\ref{sec:V-stage} prove the three theorems, beginning with the last steps of the algorithm, and Section~\ref{sec:II-one} proves Theorem~\ref{thm:C}. Sections~\ref{sec:S-circuits} to~\ref{sec:S-list} and~\ref{sec:S-forms} prove Theorem~\ref{thm:list} and the auxiliary results in the form used here. Theorem~\ref{thm:V} also requires Sections~\ref{sec:V-special}, \ref{sec:VS-theta} and~\ref{sec:VS-moduli}, on which Theorem~\ref{thm:A} does not depend. Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-round} restate Heuristics~\ref{h:primes} to~\ref{h:round} in this order and prove them, Heuristic~\ref{h:primes}(b) and Heuristic~\ref{h:filter} under \GRH, and each of these sections recalls or cites the objects that it uses. A \emph{fact} is a statement that is cited from the literature or follows from cited statements by a standard argument.

\step{The cost.} Section~\ref{sec:V-counts}, which can be read after Sections~\ref{sec:overview}, \ref{sec:V-algorithm} and~\ref{sec:hecke} to~\ref{sec:V-opt}, derives Estimate~\ref{est:V} from the operation counts of Section~\ref{sec:V-counted}. Section~\ref{sec:V-counted} is a reference for these counts. It uses the notation of Sections~\ref{sec:S-list} to~\ref{sec:VS-moduli}, \ref{sec:VS-trace} to~\ref{sec:V-nested}, \ref{sec:V-law} and~\ref{sec:V-six} and is to be read after them. Sections~\ref{sec:V-nested} to~\ref{sec:V-six} treat the optimizations and the estimate. Sections~\ref{sec:V-nested} and~\ref{sec:V-explicit} assume \GRH, which implies the heuristics (Theorem~\ref{prop:heuristics}), and Sections~\ref{sec:V-law} and~\ref{sec:V-six} are unconditional. The four sections also use statements from the proofs in Sections~\ref{sec:S-forms-primes} and~\ref{sec:VS-equi} to~\ref{sec:V-round}. Theorems~\ref{thm:A}, \ref{thm:list}, \ref{thm:V}, \ref{prop:heuristics} and~\ref{thm:C} do not depend on them.

\step{The order of the proofs.} Sections~\ref{sec:S-circuits} to~\ref{sec:VS-moduli} contain the algorithmic tools, Sections~\ref{sec:S-forms} to~\ref{sec:V-round} the analytic statements, and Sections~\ref{sec:V-nested} to~\ref{sec:V-six} the proofs for the optimizations and the estimate. The text under the heading Proofs, before Section~\ref{sec:S-circuits}, lists the statements that each of them proves, and it says how Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-six} depend on each other.

\Needspace{15\baselineskip}\smallskip
Sections~\ref{sec:prime} to~\ref{sec:V-counted} depend on each other as follows, and the first line gives the heuristics that they use.
\par\smallskip{\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=4.5pt]},every node/.style={inner sep=3pt,align=center},
  bx/.style={draw,rounded corners=2pt},hr/.style={font=\footnotesize,text=black!70}]
\node (cm) at (0,0) {Section~\ref{sec:cm}:\\orientations};
\node (ring) at (2.45,0) {Section~\ref{sec:V-ring}:\\Steps 5, 7};
\node (cusp) at (4.7,0) {Section~\ref{sec:V-fractions}:\\Steps 4, 6};
\node (last) at (7.1,0) {Section~\ref{sec:V-last}:\\Step 3};
\node (prime) at (9.4,0) {Section~\ref{sec:prime}:\\Theorem~\ref{thm:list}};
\node (stage) at (11.7,0) {Section~\ref{sec:V-stage}:\\Step 2};
\node (hecke) at (14.15,0) {Section~\ref{sec:hecke}:\\theta series};
\foreach \s/\h in {cm/{Heuristic~\ref{h:primes}},ring/{Heuristic~\ref{h:primes}},cusp/{Heuristics~\ref{h:primes}, \ref{h:fractions}},last/{Heuristic~\ref{h:interp}},stage/{Heuristics~\ref{h:primes}, \ref{h:filter}, \ref{h:round}},hecke/{Heuristic~\ref{h:primes}}}{\node[hr] at ([yshift=0.72cm]\s.center) {\h};}
\node (tr) at (3.575,-1.1) {Theorem~\ref{thm:V-ring}};
\node (tg) at (7.1,-1.1) {Theorem~\ref{thm:V-gauss}};
\node (tp) at (11.7,-1.1) {Theorem~\ref{cor:V-prime}};
\node[bx,minimum width=10.2cm] (alg) at (7.6,-2.0) {Section~\ref{sec:V-algorithm}: Theorems~\ref{thm:A} and~\ref{thm:V}};
\node (mod) at (3.575,-3.05) {Section~\ref{sec:V-special}: moduli};
\node (opt) at (7.55,-3.05) {Section~\ref{sec:V-opt}: optimizations};
\node[bx] (est) at (12.3,-3.05) {Sections~\ref{sec:V-counts}, \ref{sec:V-counted}: Estimate~\ref{est:V}};
\draw[->] (cm) -- (ring); \draw[->] (prime) -- (last); \draw[->] (prime) -- (stage); \draw[->] (hecke) -- (stage);
\draw[->] (ring) -- (tr); \draw[->] (cusp) -- (tr); \draw[->] (last) -- (tg); \draw[->] (stage) -- (tp);
\foreach \s in {tr,tg,tp}{\draw[->] (\s) -- (\s|-alg.north);}
\draw[->] (mod) -- node[hr,right]{for Theorem~\ref{thm:V}} (mod|-alg.south);
\draw[->] (mod) -- (opt); \draw[->] (opt|-alg.south) -- (opt); \draw[->] (opt) -- (est); \draw[->] (est|-alg.south) -- (est);
\end{tikzpicture}\par}

\Needspace{19\baselineskip}\medskip
\shorttoc
\section{Overview}\label{sec:overview}

This section is informal and assumes Heuristics~\ref{h:primes} to~\ref{h:round}. For the ideas of their proofs see Section~\ref{sec:intro-heuristics}. \emph{Size} $x$ means $x^{1+o(1)}$, and the steps are those of Algorithm~\ref{alg:V}.

\subsection{Isogenies as states}\label{sec:overview-states}

For the input curve $A$ and a supersingular curve $Z$, the group $L_Z=\Hom(A,Z)$ is a lattice of rank~$4$, with the degree as quadratic form. No basis of it is known, but its finite quotients are explicit. Let $N$, the \emph{level}, be a product of distinct primes $r\le\poly$. An isogeny $\psi$ acts on the $N$-torsion by a matrix $M(\psi)$ modulo $N$, and on the tangent line by a scalar $\dd\psi\in\F_{p^2}$. The group $\cG=M_2(\Z/N)\times\F_{p^2}$ of the residue classes $(M(\psi),\dd\psi)$ is the quotient of $L_Z$ by $Np$ times its dual lattice. Two facts connect $L_Z$ with $\cG$.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Interpolation)] The method of the attacks on SIDH \cite{CD,MMPPW,Rob} computes $\psi$ from $\deg\psi$, $Z$ and $M(\psi)$ if $\deg\psi<N^2/16$. So we store $\psi$ as this triple, its interpolation data, which gives a state $\ket\psi$ of the computational basis that depends only on $\psi$.
\item[(Modularity)] The theta series $\theta(\tau)=\sum_\psi e^{2\uppi\ii\tau\deg\psi/(Np)}\ket{M(\psi),\dd\psi}$, $\im\tau>0$, is a modular form of weight~$2$, by the Poisson summation formula for $L_Z$. This is the \emph{transformation law}: for $\gamma\in\SL_2(\Z)$, phases and Fourier transforms of $\cG$ map $\theta(\tau)$ to a multiple of $\theta(\gamma\tau)$, in polynomial time.
\end{description}
For a probability distribution $\cD$ of degrees, let $\Psi[\cD]$ be the superposition of the isogenies from $A$ whose degree has the distribution $\cD$, uniform in the kernels of each order. Examples are the state $\Psi_Y$, uniform in the kernels of prime order in $(Y/2,Y]$, and, up to $O(1/p)$, the Gaussian state
\[\Theta_w\ \propto\ \sum_Z\abs{\Aut Z}^{-1/2}\sum_{\psi:A\to Z}e^{-2\uppi\deg\psi/w}\,\ket\psi,\]
in which all degrees up to about $w$, the \emph{squared width}, occur. The inner sum has the same coefficients as $\theta(\ii Np/w)$, so the map $\tau\mapsto-1/\tau$ exchanges the squared widths $w$ and $(Np)^2/w$. The algorithm starts from the degree $1$ and changes the distribution of the degree until it reaches $\Theta_w$ (Figure~\ref{fig:idea}). Read from the end, it rests on three statements, each of which uses modularity.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Ring)] One copy of $\Theta_w$, for some $w$ of size $p^2$, gives $\End(A)$ in polynomial time, by the transformation law of $\theta$ at cusps, that is, near rational $\tau$ (Steps 4 to~7, Theorem~\ref{thm:V-ring}).
\item[(Gaussian)] For $Y$ of size $p$, the state $\Psi_Y$ is mapped to $\Theta_w$ by the law for $\tau\mapsto-1/\tau$ (Step~3, Theorem~\ref{thm:V-gauss}).
\item[(Larger primes)] The state $\Psi_Y$ is mapped to $\Psi_{Y'}$ with $Y'$ of size $Y^2$, by the action of Hecke operators on theta series. This circuit is a \emph{run}. The first run leads from the degree $1$ to $Y>p^{1/\log\log p}$, so $O(\log\log\log p)$ runs reach primes of size $p$ (Step~2, Theorem~\ref{cor:V-prime}).
\end{description}

\noindent Steps 2 and~3 take $\Lc{\sqrt{3/8}}$ gates, and Steps 1 and~8 pass to a random curve $A$ and back.

\begin{figure}[tb]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=5pt]},
  st/.style={draw,rounded corners=2pt,fill=white,inner sep=3pt,minimum height=16pt},
  dot/.style={circle,inner sep=1.5pt},
  two/.style={->,thick,ink},three/.style={->,thick,rust},rest/.style={->,thick},
  lab/.style={inner sep=2pt,font=\footnotesize},lane/.style={anchor=west,align=left,text=black!75,inner sep=0pt,font=\footnotesize}]
  \foreach \y in {0.3,1.4,2.5,3.75}{\fill[black!5] (0,\y-0.42) rectangle (16.1,\y+0.42);}
  \fill[white] (1.75,2.05) rectangle (3.2,2.95);
  \node[lane] at (0.1,3.75) {all degrees};
  \node[lane] at (0.1,2.5) {one prime\\of size $Y$};
  \node[lane] at (0.1,1.4) {one prime\\of size $Y^2$};
  \node[lane] at (0.1,0.3) {one prime\\of size $p$};
  \draw[->,black!60] (1.9,-0.38) -- (16.1,-0.38) node[below left,inner sep=2pt,yshift=-2pt,text=black!75,text height=7pt,font=\footnotesize]{size of the degree};
  \foreach \x/\t in {2.3/$1$,3.9/$Y$,5.4/$Y^2$,6.9/$p$,9.1/$pY$,11.4/$p^2$,13.2/$p^4$}{\draw[black!60] (\x,-0.31)--(\x,-0.45) node[below,inner sep=2pt,text=black,text height=7pt,font=\footnotesize]{\t};}
  \node[st] (P1) at (2.3,2.5) {$\Psi_1$};
  \node[st] (PY) at (3.9,2.5) {$\Psi_Y$};
  \node[st] (PZ) at (5.4,1.4) {$\Psi_{Y'}$};
  \node[st] (Pp) at (6.9,0.3) {$\Psi_{Y_k}$};
  \node[st,minimum width=56pt] (th) at (9.1,3.75) {$\theta_f$, all $f$};
  \node[st] (T2) at (11.4,3.75) {$\Theta_{w_2}$};
  \node[st] (T3) at (13.2,3.75) {$\Theta_{w_3}$};
  \node[st] (End) at (15.35,3.75) {$\End(A)$};
  \node[dot,fill=ink] (a) at (8.65,2.5) {};
  \node[dot,fill=ink] (b) at (9.55,1.4) {};
  \node[dot,fill=rust] (c) at (11.4,0.3) {};
  \draw[two,densely dotted] (P1) -- (PY);
  \draw[two] (PY) -- node[lab,above,text=ink]{$y^{3/2}$} (a);
  \draw[two] (a) -- node[lab,left,text=ink,pos=0.62]{$\mu^{-1/2}$} (a|-th.south);
  \draw[two] (b|-th.south) -- node[lab,right,text=ink,pos=0.5]{$\mu^{-1/2}$} (b);
  \draw[two] (b) -- node[lab,above,text=ink]{$y^{3/2}$} (PZ);
  \draw[two,densely dotted] (PZ.south) |- (Pp.west);
  \draw[three] (Pp) -- node[lab,above,text=rust]{$y$} (c);
  \draw[three] (c) -- node[lab,right,text=rust,pos=0.52]{$\mu^{-1/2}$} (T2);
  \draw[rest] (T2) -- node[lab,above]{4} (T3);
  \draw[rest] (T3) -- node[lab,above]{5--7} (End);
  \node[lab,text=ink] at (6.9,1.95) {Step 2, one run};
  \node[lab,text=rust] at (10.55,0.85) {Step 3};
\end{tikzpicture}
\caption{The states of Algorithm~\ref{alg:V}, placed by the size of the degrees and by their prime factors above $y$. In Steps 2 and~3, horizontal arrows multiply or divide the degree by primes of size $y$, vertical arrows are amplifications, and the labels are the costs. Dotted arrows stand for the other runs. The last two arrows are labeled by their steps, which take polynomial time. The numbers $y$ and $\mu$ are those of Section~\ref{sec:overview-amp}, the cusp forms $\theta_f$ are those of Section~\ref{sec:overview-prep}, and $Y_k$, $w_2$, $w_3$ have the sizes $p$, $p^2$, $p^4$.}\label{fig:idea}
\end{figure}

\subsection{From the Gaussian state to the ring}\label{sec:overview-ring}

\step{One endomorphism.} Step~7 adapts the following classical method, which computes $\End(A)$ from one suitable endomorphism. Let $\dagger$ denote the dual, and let $\nu\in\End(A)$ have $\nu^\dagger=-\nu$ and a degree prime to $p$. The map $\nu$ and the map $-\nu^{(p)}$ of the Frobenius conjugate $A^{(p)}$ act on tangent vectors by the same scalar, while the Frobenius map $\Fr$ and its dual, the Verschiebung $\Ver$, act by $0$. So for $\alpha\in M_4(\Z)$ with $\alpha^\top\alpha=m$, the following map acts on tangent vectors by a scalar:
\[J=\begin{pmatrix}\nu&-\alpha^\top\Ver\\\Fr\,\alpha&-\nu^{(p)}\end{pmatrix}\in\End\bigl(A^4\times(A^{(p)})^4\bigr),\qquad J^2=-(\deg\nu+pm).\]
Let $D\le\poly$ be such that $-D$ is not a square modulo $p$. We replace $\nu$ by an integer multiple such that $\deg\nu+pm=DN^2$ for some $m$ and some level $N$, and we pass from the product to a quotient $U$ on which $J/N$ is an endomorphism. Let $E_0$ be a curve with an endomorphism $J_0$ of square $-D$ that acts by the same scalar. Since the scalars agree, the maps $v:E_0\to U$ with $(J/N)v=vJ_0$ form a lattice whose determinant is bounded in terms of $D$, while $\Hom(E_0,A)$ has determinant $p^2$. So the first lattice has generators $v$ with $v^\dagger v\le\poly$, and the reflections in them give many endomorphisms of $U$ of degree at most $\poly$. They are found by exhaustive search, and $\End(A)$ is computed from their composites with $A\to U$ and its dual (Theorem~\ref{thm:cm}). This also gives Theorem~\ref{thm:C}, where $\nu$ is obtained from $\beta$ (Section~\ref{sec:II-one}).

\step{One copy of $\Theta_w$.} Two isogenies $\psi,\psi'\in L_Z$ with $\dd\psi'/\dd\psi\notin\F_p$ give such an endomorphism, $\nu=\psi'^\dagger\psi-\psi^\dagger\psi'$. A measurement of $\Theta_w$ returns one isogeny, and two copies have the same target with probability $O(1/p)$. So we measure only $Z$ and the line $\F_p\,\dd\psi=\F_ps$. This leaves the Gaussian state of the lattice $L_s$ of the isogenies with tangent map in this line. On the group scheme $A[p]$, the composite $\Fr\,\psi$ is the same for all terms, up to a scalar. For $\dd\psi=s$, the graphs of this map and of its dual define a quotient $W_s$ of a product of four curves. This abelian variety is computed from $\psi$ and measured without changing the state (Step~5). The dual lattice of $L_s$ is $p^{-1}L_{s'}$, where $s/s'$ has trace $0$. So the transformation law maps the Gaussian state of $L_s$ to that of $L_{s'}$, and we measure an isogeny $\psi'\in L_{s'}$ (Step~6). A matrix like $J$, whose entries contain only $\psi'$, acts on $W_s^2$, so the pair $(W_s,\psi')$ takes the place of $\nu$ (Step~7).

\step{Cusps.} On $L_s$ the law acts on $M(\psi)$ alone. To apply it for $\tau\mapsto-1/\tau$ in Step~6, we would uncompute the degree, transform $M(\psi)$ and compute the new degree. But $\det M(\psi)$ gives the degree only modulo $N$, and one of the squared widths $w$ and $(Np)^2/w$ is at least $Np$, which leaves about $p$ or more values of the degree. So we keep the degree in a register. Its Fourier transform gives the values of the theta series on a horizontal line. We round the real part of each point to a superposition of nearby fractions with prime denominators $c$ of one size, and we apply the law at these cusps, which exchanges $w$ and $(cNp)^2/w$. Random shifts cancel the rounding errors of first order. There are enough fractions if $w>p^2N\poly$ (Heuristics~\ref{h:primes} and~\ref{h:fractions}), and interpolation applies if $w<N^2/\poly$. So we take $N$ of size $p^2$ and $w$ of size $p^4$, which $O(\log\log p)$ uses of the same circuit on $L_Z$ reach from the size $p^2$ (Step~4).

\subsection{Amplitude amplification from a second moment}\label{sec:overview-amp}

The superposition of the isogenies of prime degree $\ell$ from a curve is prepared from their \emph{list}, with about $\ell$ gates (Theorem~\ref{thm:list}). So we multiply degrees only by primes up to a bound $y$. This prepares a part $\op Pv$ of the state $v$ that we want, where $\op P$ projects onto a set of degrees that Shor's algorithm recognizes. Put $\mu=\norm{\op Pv}^2$. Amplitude amplification would use the projector onto $v$, and modularity gives a substitute. Let $\Pi$ be any projector that fixes $v$. The spectral measure of $v$ for $\Pi\op P\Pi$ has the mean $\mu$ and the second moment $\norm{\Pi\op Pv}^2$. If the second moment is $(1+o(1))\mu^2$, then $v$ is an approximate eigenvector of $\Pi\op P\Pi$, and about $\mu^{-1/2}$ uses of $\Pi$ and $\op P$ map the unit vector along $\op Pv$ to $v$, and back (Theorem~\ref{thm:V-extension}). The iterations do not contain the preparation of $\op Pv$, so the two costs add. In Steps 2 and~3 such an iteration has cost $\poly$.

Let the degrees in the set contain $m$ primes of size $y$, in different dyadic intervals, whose product has size $p^a$, and let each prime require $y^{b+o(1)}$ gates. By the prime number theorem, $\mu\ge(\log y)^{-m(1+o(1))}$. For $y=\Lc c$ the number $m$ is about $(a/c)\sqrt{\log p/\log\log p}$, and $\log y=(\log p)^{1/2+o(1)}$. Hence
\begin{equation}\label{eq:intro-balance}
y^b+\mu^{-1/2}\le\Lc{\max(bc,\,a/(4c))},\qquad\min_{c>0}\max(bc,\,a/(4c))=\sqrt{ab}/2 .
\end{equation}
Step~2 has $(a,b)=(1,3/2)$, which gives $\sqrt{3/8}$ at $c=1/\sqrt6$, and Step~3 has $(a,b)=(1,1)$ and the same $c$. The qubits hold a list of $y$ isogenies, so their number is $\Lc c$.

\subsection{The preparation of the Gaussian state}\label{sec:overview-prep}

\step{Isogenies of prime degree.} For the list of a curve $E$ we first compute one isogeny $E\to E'$ of degree $\ell$ and a generator $P$ of the kernel of its dual. Let $\zeta$ be a primitive $\ell$-th root of unity. The values of theta functions on the other $\ell$ quotients of $E$ of degree $\ell$ are sums $\sum_m\zeta^{jm^2}h(mP)$, $j\in\Z/\ell$, where $h$ is a translate of a theta function of $E'$. On a suitable twist, the $p^2$-power Frobenius map acts on points as the scalar $-p$, and it maps $\zeta^{m^2}$ to $\zeta^{(pm)^2}$. Hence the numbers $h(mP)+h(-mP)$ are the values at $\zeta^{m^2}$ of one polynomial modulo $X^\ell-1$ over a field of polynomial degree, and its $\ell$ coefficients give the $\ell$ sums. So the list of all $\ell+1$ isogenies is computed in time $\ell\poly$ (Theorem~\ref{thm:list}).

\step{Step 3.} Here $v=\Theta_w$, and we multiply the prime degrees in $\Psi_Y$ by primes of size $y$. The residue class $(M(\psi),\dd\psi)$ and a scalar that depends on $Z$ determine the degree modulo $Np$, and interpolation applies to the degrees up to $Np$ if $N>16p$. So we pass from $\ket\psi$ to its residue class and back at degrees of size $p^2$. In place of $\Pi$ we apply the Fourier transform of $\cG$ and interpolate, which maps $\Theta_w$ to $\Theta_{(Np)^2/w}$. Interpolation projects onto the residue classes of the isogenies of degree up to about $Np$, the \emph{low frequencies}, whose characters make at most $\poly$ oscillations in this range. The isogenies $\psi$ of one degree $n\ge p^{1+\eps}$ with $p\nmid n$ are equidistributed in the target $Z$ and in the \emph{direction} $\psi/\sqrt n\in L_Z\otimes\R$, in the mean square. So $\op P$, a function of the degree, acts at the low frequencies by its mean over nearby degrees. We take all multiples of the products of primes formed above, so that this mean is almost the constant $\mu$ (Lemma~\ref{lem:V-multiples}). This bounds the second moment (Heuristic~\ref{h:interp}).
\begin{itemize}
\item The degrees have size $p^2$. The purpose of Step~2 is to contribute a prime of size $p$, so that $a=1$.
\item Interpolation passes from kernels $H_1,H_2$ of coprime orders to $H_1+H_2$ and back. So a prime requires one list, and $b=1$.
\end{itemize}

\step{Step 2.} A run has $N$ of size $\sqrt{Y'}$, so that interpolation applies to its output. The run passes through degrees $n$ of size $pN$. There interpolation does not apply, and we use operators that do not depend on $A$. The isogenies of degree $n$ act on the pairs $(Z,M)$ by commuting Brandt operators, with eigenvalues $\sqrt n\,\lambda_f(n)$ on joint eigenvectors $f$. In this basis
\[\Psi[\cD]\ \approx\ \sum_fa_f\sum_n\cD(n)^{1/2}\lambda_f(n)\ket nf,\]
where only the $a_f$ depend on $A$. So it suffices to change the distribution for each $f$. Since $A$ is random after Step~1, it also suffices to bound the error in the mean over $f$.

For all $f$ but one, the $\sqrt n\,\lambda_f(n)$ are the Fourier coefficients of a cusp form $\theta_f$ of weight~$2$, by Eichler's correspondence. We store this form as the state $\sum_\tau(\im\tau)\ket\tau\,\theta_f(\tau)$, where $\tau$ runs over finitely many points of a fundamental domain (Heuristic~\ref{h:round}), and the Fourier transform of the degree gives the real part of $\tau$. All degrees prime to $N$ occur in $\theta_f$, and those of size $pN$ carry a proportion $1/\poly$ of its squared Petersson norm. The run multiplies the degree by primes of size $y$ and amplifies to $v=\theta_f$. The result does not depend on $Y$, so the inverses of the same two circuits for $Y'$ map it to $\Psi_{Y'}$.
\begin{itemize}
\item The primes of size $y$ have a product of at most $pN/Y=p^{1+o(1)}$, so $a=1$. This uses $Y'\le Y^2p^{o(1)}$, also in the first run, and it is the reason for taking several runs.
\item After an isogeny of prime degree $\ell$ is applied, its source remains in a register, as one of $\ell+1$ curves. About $\sqrt\ell$ iterations, each with a list of $\ell+1$ isogenies, erase it. So $b=3/2$.
\item The Hecke operators on the lattices $\Z+\Z\tau$ in $\C$ act on $\theta_f$ with the same eigenvalues $\sqrt\ell\,\lambda_f(\ell)$. In place of $\Pi$ we take a polynomial in these operators, the \emph{eigenvalue filter}, which almost fixes $\theta_f$ and almost annihilates most other eigenfunctions (Heuristic~\ref{h:filter}). It depends on the $\lambda_f(\ell)$ for $\ell\le\poly$. These are computed once, by phase estimation, and kept in registers, so the $\mu^{-1/2}$ iterations have no arithmetic on curves.
\end{itemize}

\step{Quantum steps.} Besides Shor's algorithm and phase estimation, three operations use interference. The transformation law at cusps changes the squared width in Step~4, and in Step~6 it converts the relative phases of the isogenies with a common target into the isogeny $\psi'$. The operators in place of $\Pi$ introduce the prime factors above $y$ into the degrees. Amplitude amplification replaces $1/\mu$ by $\mu^{-1/2}$. Step~5 is a classical algorithm in superposition, and Steps 1, 7 and~8 are classical.

\step{The counted circuit.} For the primes of SQIsign, three terms of Step~2 make up most of the gates, and the parameters balance them as in \eqref{eq:intro-balance}: the iterations of the filter, the multiplication by primes up to $y$, and the lists for several larger primes, which are added before each run as in Step~3. For the prime of $326$ bits, the first of three runs has $y=2^{19.5}$ and $\mu=2^{-72.5}$, so it makes about $\mu^{-1/2}\approx2^{36}$ iterations with $2^{34}$ gates each (Tables~\ref{tab:V-par} and~\ref{tab:V}).
\Needspace{8\baselineskip}
\section{Preliminaries}\label{sec:tools}

This section fixes the cost model and states the auxiliary results and the first heuristic. Sections~\ref{sec:tools-circuits} and~\ref{sec:V-tools} treat circuits, Sections~\ref{sec:tools-curves} and~\ref{sec:tools-ppav} curves and abelian varieties, and Sections~\ref{sec:tools-primes} and~\ref{sec:prime-products} primes.

Throughout the paper we put
\[q=p^2,\qquad T=\lceil\log p\rceil^4,\qquad\e(t)=e^{2\uppi\ii t},\qquad\cP_Y=\{\ell\text{ prime}:Y/2<\ell\le Y\}.\]
We write $\softO(t)$ for $t\poly$, and $a\ll b$ or $b\gg a$ for $a=O(b)$. The \emph{unit vector along} $v\ne0$ is $v/\norm v$. The number $T$ is chosen so that $e^{-\sqrt T}$ is smaller than every power of $1/p$ and Heuristic~\ref{h:primes} gives asymptotic formulas for the primes of size $T$.

\begin{convention}\label{conv:main}
\leavevmode\begin{enumerate}
\item The prime $p$ exceeds a constant; for the other primes exhaustive search suffices. This constant, and the implied constants and polynomials in a conclusion, may depend on those in the hypotheses and on the exponents $a$ and $c$ in $(\log p)^a$ and $\Lc c$.
\item Classical time is counted on multitape Turing machines. The strings in a set have one length and are ordered lexicographically. A statement on a family of algorithms refers to one machine that receives the index as an input.
\item Circuits consist of Clifford+T gates on arbitrary qubits, and we bound their size, not their depth. A \emph{quantum algorithm with $t$ gates} is a probabilistic machine of time $\softO(t)$ that constructs circuits with $t$ gates in total and receives the outcomes of measurements. Measured qubits may be used again.
\end{enumerate}
\end{convention}

\begin{definition}[negligible, Las Vegas]\label{def:negligible}
\leavevmode\begin{enumerate}
\item A quantity is \emph{negligible} if it is $O(p^{-a})$ for every $a$, uniformly in all other data. We write $\nearly$ for equality of numbers, vectors or operators up to an error of negligible norm.
\item A function is \emph{computed in time $t$} if a probabilistic algorithm of time $t$ returns its value with probability at least $2/3$.
\item An algorithm is \emph{Las Vegas} if it returns a correct answer with probability at least $2/3$ and otherwise a failure symbol. It runs \emph{in expected time $t$} if its output is always correct and its expected running time is at most $t$.
\end{enumerate}
\end{definition}
Negligible refers to the parameter $p$, not to $\log p$. Repetition and truncation convert the two kinds of algorithms in (c) into each other, and Las Vegas subroutines are repeated until failure has negligible probability. The algorithm in Definition~\ref{def:problem}(a) is Las Vegas.

\subsection{Operators and their cost}\label{sec:tools-circuits}

Orthogonal projectors, multiplications by functions of the degree and Hecke operators are not unitary, and they are often defined only on a subspace. A circuit realizes such an operator as a submatrix.\keeplead

\begin{definition}[block encoding, cost]\label{def:cost}
Let $\cH,\cH'$ be subspaces of the states of a register of polynomial length, in which shorter strings are padded with zeros, and let $\op X:\cH\to\cH'$ have norm at most $1$.
\begin{enumerate}
\item A circuit $\op U$ on the register and on ancilla qubits is a \emph{block encoding} of $\op X$ if $\tilde{\op X}=\bra0\op U\ket0$, where $\ket0$ is the zero state of the ancillas, satisfies $\tilde{\op X}\nearly\op X$ on $\cH$ and $\tilde{\op X}^*\nearly\op X^*$ on $\cH'$.
\item Let $1\le s\le t\le p^{O(1)}$. The operator $\op X$ \emph{has cost $t$ in space $s$} if a probabilistic algorithm of time $\softO(t)$ constructs a circuit on $\softO(s)$ qubits that is a block encoding of $\op X$, except with negligible probability. The inputs of this algorithm are $p$, $A$, the choices of Convention~\ref{conv:choices}, and the numbers, strings and circuits named in the statement. If no space is named, it equals the cost, and \emph{polynomial space} means $s=1$.
\item $\op X$ is \emph{efficient} if it has cost $\poly$.
\end{enumerate}
A map $v_a\mapsto v'_a$ between orthonormal families denotes the isometry from the span of the $v_a$ onto the span of the $v'_a$. In all other cases $\cH$ and $\cH'$ are the \emph{whole space}, that of all states of the register, unless they are named. The cost of a unit vector $v$ is that of $\ket v\bra0$.
\end{definition}
The two conditions in (a) take the place of the circuits for membership in $\cH$ and $\cH'$ in \cite{QSVT}. They say that $\tilde{\op X}\nearly\op X\oplus\op X'$ with $\op X':\cH^\perp\to\cH'^\perp$. So products such as $\tilde{\op X}\tilde{\op X}^*\tilde{\op X}$ restrict to the same products of $\op X$. Apply $\op U$ to a state $\rho$ on $\cH$ and measure the ancillas. The unnormalized state for the outcome $0$ is $\op X\rho\op X^*$, up to an error of negligible trace norm. If $v\in\cH$ and $\op Xv$ are unit vectors, then $\op U(v\otimes\ket0)\nearly\op Xv\otimes\ket0$.

The next two statements give the basic operators, and Lemma~\ref{lem:calculus} and Theorem~\ref{thm:svt} combine them.\keeplead

\begin{fact}[{\cite[Section~5]{Kit}, \cite{Shor}}]\label{fact:circuits}
For integers $m\ge1$ of polynomial length, the Fourier transform $\ket{m,a}\mapsto m^{-1/2}\sum_{a'<m}\e(aa'/m)\ket{m,a'}$, $0\le a<m$, and the map that appends to $\ket m$ the prime factorization of $m$ are efficient.
\end{fact}

\begin{lemma}[classical algorithms in superposition]\label{lem:classical}
Let $\cT$ be a set of strings, $m:\cT\to\Z_{\ge1}$ and $c:\cT\to\C$ functions with $\abs c\le1$, and $f$ an injective function on the pairs $(a,i)$ with $a\in\cT$ and $0\le i<m(a)$. Let all strings and integers have polynomial length. Suppose that $m$, $f$, $f^{-1}$ and a function $\tilde c\nearly c$ are computed in time $t\le p^{O(1)}$ by algorithms that may call an oracle for factoring such integers. Put $v_a=m(a)^{-1/2}\sum_{i<m(a)}\ket{f(a,i)}$.
\begin{enumerate}
\item If $\abs c=1$, then $\ket a\mapsto c(a)v_a$ has cost $t$.
\item If the indicator function of $\cT$ is also computed in time $t$ with this oracle, then $\sum_{a\in\cT}c(a)\ket{v_a}\bra a$ has cost $t$.
\end{enumerate}
\end{lemma}
Three cases recur: reversible computation $\ket{a,b}\mapsto\ket{a,b\oplus h(a)}$ \cite{Ben,PF}, the diagonal operators $\sum_ac(a)\proj a$, which use controlled rotations \cite{DN}, and the uniform superposition of a list $f(a,0),\dots,f(a,m(a)-1)$ that is computed from $a$.

\begin{lemma}[calculus of block encodings; {\cite[Section~4]{QSVT}}]\label{lem:calculus}
Let $\op X_j:\cH_j\to\cH'_j$ have cost $t_j$ in space $s_j$, for $1\le j\le k\le p^{O(1)}$. The following operators have cost $\sum t_j$ in space $\sum s_j$, summed over the $\op X_j$ that occur.
\begin{enumerate}
\item $\op X_1^*$, every $\op X\nearly\op X_1$ of norm at most $1$, and the restriction of $\op X_1$ to a map $\cK\to\cK'$ if $\op X_1\cK\subseteq\cK'\subseteq\cH_1'$ and $\op X_1^*\cK'\subseteq\cK\subseteq\cH_1$.
\item $\op X_1\otimes\dots\otimes\op X_k$ if $k\le\poly$, and $\op X_k\cdots\op X_1$ if $\cH'_j=\cH_{j+1}$ for $j<k$.
\item $\op X_k\cdots\op X_1$ on the whole space, if $\cH_1$ is the whole space and $\op X_j\cdots\op X_1\cH_1\subseteq\cH_{j+1}$ for $j<k$.
\item $c_1\op X_1+c_2\op X_2$, if $\cH_1=\cH_2$, $\cH'_1=\cH'_2$, $\abs{c_1}+\abs{c_2}\le1$ and $c_1,c_2$ are computed up to $\nearly$ in polynomial time, and $m^{-1}\sum_{a<m}\op X'_a$, if $\op X_1=\sum_{a<m}\proj a\otimes\op X'_a$ is the direct sum of operators $\op X'_a:\cK\to\cK'$.
\item $\op X_k\cdots\op X_1$ from $\cK_1$ onto its image, if $\op X_j$ is isometric on $\cK_j\subseteq\cH_j$ and $\op X_j\cK_j\subseteq\cK_{j+1}$. This operator has cost $\sum t_j$ in space $\max s_j$.
\end{enumerate}
\end{lemma}

\begin{definition}[polar factor]\label{def:polar}
The \emph{polar factor} of an operator with singular value decomposition $\op X=\sum_ib_i\ket{v_i'}\bra{v_i}$, $b_i>0$, is $\sgn\op X=\sum_i\ket{v_i'}\bra{v_i}$.
\end{definition}
Amplitude amplification is the case of rank one of the next theorem.

\begin{theorem}[singular vector transformation; {\cite[Theorem~26]{QSVT}}]\label{thm:svt}
Let $\op X=\sum_ib_i\ket{v_i'}\bra{v_i}:\cH\to\cH'$ be a singular value decomposition with all $b_i>0$, and let $b\in[0,1]$ be a rational number of polynomial length.
If $\op X$ has cost $t$ in space $s$ and $b_i\ge b\ge p^{-O(1)}$ for all $i$, then $\sgn\op X:\cH\to\cH'$ has cost $t/b$ in space $s$.
\end{theorem}
In applications, an explicit lower bound is rounded down to a rational number $b$, and a bound $\gg(\log p)^{-i}$ is replaced by $\lceil\log p\rceil^{-i-1}$. Section~\ref{sec:S-circuits} proves Lemmas~\ref{lem:classical} and~\ref{lem:calculus} and Theorem~\ref{thm:svt} with explicit errors. It treats operators on subspaces and gives a circuit that is constructed in time $\softO(t/b)$. Each application multiplies the cost by $\poly$ and maps negligible errors to negligible errors, and the applications below are nested to bounded depth.

\subsection{Maps with error}\label{sec:V-tools}

The steps of the algorithm are analyzed on one vector, or in the mean over an orthonormal family, with errors that are $o(1)$ and not negligible.\keeplead

\begin{definition}[maps with error]\label{def:V-error}
A randomized circuit $\op U$ with block $\op B=\bra0\op U\ket0$ \emph{maps $v$ to $v'$ with error $\eta_1$} if $v,v'$ are unit vectors and $\norm{(\mathbb E\op B)^*v'-v}\le\eta_1$. It has \emph{cost $t$ in space $s$} if it acts on $\softO(s)$ qubits and is constructed in time $\softO(t)$. If the data depend on a random curve or pair (Definition~\ref{def:V-states}), the \emph{root mean square error} is $(\mathbb E\eta_1^2)^{1/2}$.
\end{definition}
The mean of the block is taken before the norm, so terms of first order can cancel. By part~(c) of the next lemma, the probability of success drops by at most $2\eta_1$.

\begin{lemma}[rules for errors]\label{lem:V-error}
Let a randomized circuit with block $\op B$ map $v$ to $v'$ with error $\eta_1$.
\begin{enumerate}
\item If an independent circuit with separate ancillas maps $v'$ to $v''$ with error $\eta_2$, then the product maps $v$ to $v''$ with error $\eta_1+\eta_2$.
\item Let the unit vectors $v,v'$ be $\sum a_iv_i$ and $\sum a_iv'_i$, where the circuit maps $v_i\in\cH_i$ to $v'_i$ with error $\eta_{(i)}$, the spaces $\cH_i$ are orthogonal and $\op B^*v'_i\in\cH_i$. Then we may take $\eta_1^2=\sum\abs{a_i}^2\eta_{(i)}^2$.
\item $\mathbb E\bra{v'}\op B\rho\op B^*\ket{v'}\ge\bra v\rho\ket v-2\eta_1$ for every state $\rho$.
\item We may take $\eta_1^2=2-2\re\braket{v'}{(\mathbb E\op B)v}$, and the inverse circuit maps $v'$ to $v$ with this error.
\end{enumerate}
\end{lemma}
\begin{proof}
In (c) the left side is at least $\norm{\rho^{1/2}(\mathbb E\op B)^*v'}^2$. The other parts follow from $\norm{\op B}\le1$.
\end{proof}
By the Minkowski and Cauchy--Schwarz inequalities, (a) and the mean of (c) hold for root mean square errors.

The next theorem is amplitude amplification for a pair of approximate singular vectors. Theorem~\ref{thm:svt} treats exact singular vectors. For $\op X$ as in Definition~\ref{def:polar} and an odd function $F$ put $F(\op X)=\sum_iF(b_i)\ket{v_i'}\bra{v_i}$.\keeplead

\begin{theorem}[singular vector transformation for approximate singular vectors]\label{thm:V-extension}
Let $\op X:\cH\to\cH'$ have cost $t$ in space $s$, and let $a_*\in[p^{-O(1)},1]$ be a rational number. There is an odd polynomial $F$ such that $F(\op X)$ has cost $t/a_*$ in space $s$ and the following holds. Let $0\ne u\in\cH$, let $v\in\cH'$ be a unit vector, and let $a\ge a_*$ and $\eta_1\ge0$ satisfy
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Second moment)] $\norm{\op Xu-av}^2+\norm{\op X^*v-au}^2\le\eta_1^2a^2$.
\end{description}
Then the circuits for $F(\op X)$ and $F(\op X)^*$ map the unit vector along $u$ to $v$ and back, with errors $\nearly4\eta_1$.
\end{theorem}
\begin{proof}
Let $F$ be the polynomial of Lemma~\ref{lem:sign} for $\Delta=a_*/3$. Up to a negligible term, $\abs{F(x)-1}\le2\abs{x/a-1}$ on $[-1,1]$. Apply this to the Hermitian dilation $\mat0{\op X}{\op X^*}0$ and the vector $(v,u)$. Then $F(\op X)u-v$ and $F(\op X)^*v-u$ have norms at most $2\eta_1$, and $\abs{\norm u-1}\le2\eta_1$.
\end{proof}
The left side of (Second moment) is the squared residual of the approximate singular triple $(a,v,u)$, and the second moment about $a$ of the spectral measure of $(v,u)$ for the Hermitian dilation of $\op X$. Let $\Pi$ be a projector, $0\le\op P\le1$ and $0<\mu_0\le1$. For $\op X=\Pi\op P^{1/2}$, $a=\sqrt{\mu_0}$ and $u=\op P^{1/2}v/a$ the hypothesis holds with
\begin{equation}\label{eq:V-two}
\eta_1=\norm{\Pi(\op P-\mu_0)v}/\mu_0+2\norm{\Pi v-v}/\sqrt{\mu_0}.
\end{equation}
If $\Pi v=v$ and $\mu_0=\braket v{\op Pv}$, then $\norm{\Pi\op Pv}^2=(1+\eta_1^2)\mu_0^2$.

\begin{remark}[the costs add]\label{rem:additive}
The circuit alternates between $\op X$ and $\op X^*$, and it does not contain the preparation of $u$. So the cost of this preparation is added to the cost in the theorem. Amplitude amplification \cite{BHMT} with the reflection about the prepared vector would multiply the two costs.
\end{remark}

\subsection{Supersingular curves}\label{sec:tools-curves}

Among the twists of a supersingular curve over $\F_q$ we use one whose Frobenius endomorphism is an integer.\keeplead

\begin{definition}[maximal curves]\label{def:curve}
\leavevmode\begin{enumerate}
\item An abelian variety over $\F_q$ is \emph{maximal} if its $q$-power Frobenius endomorphism is $-p$. A \emph{maximal curve} is a maximal elliptic curve with an equation $\yc^2=\xc^3+a\xc+b$.
\item For homomorphisms $\psi,\psi':E\to E'$ of maximal curves, the dual is $\psi^\dagger$, the polar form of the degree is $\ip\psi{\psi'}=\psi^\dagger\psi'+\psi'^\dagger\psi$, and the \emph{tangent map} is the scalar $\dd\psi\in\F_q$ with $\psi^*(\dd\xc'/\yc')=\dd\psi\cdot\dd\xc/\yc$.
\item The $p$-power Frobenius map is $\Fr:E\to E^{(p)}$, and $\Ver=\Fr^\dagger$ is the Verschiebung.
\end{enumerate}
\end{definition}
The tangent map is additive and multiplicative. Homomorphisms of maximal varieties are defined over $\F_q$, and a variety that is isogenous over $\F_q$ to a maximal one, such as its quotient by a finite group of points, is maximal. Kernels are group schemes, identified with their points if their order is prime to $p$. Each supersingular $j$-invariant belongs to exactly one maximal curve up to isomorphism, and sums over curves run over these classes.

\begin{fact}[Deuring, Eichler, Pizer]\label{fact:curves}
Let $E,E'$ be maximal curves and $\OO=\End(E)$.
\begin{enumerate}
\item \textup{\cite[Theorems 42.1.9, 13.3.11, Lemma~42.4.1]{Voi}} The rings $\OO$ are, up to isomorphism, the maximal orders of the quaternion algebra over $\Q$ that is ramified at $p$ and $\infty$, with conjugation $\dagger$ and reduced norm $\deg$. The elements of degree divisible by $p$ form a two-sided ideal $\fP$ with $\fP^2=p\OO$ and $\OO/\fP\cong\F_q$.
\item $\Hom(E,E')$ has rank $4$ and determinant $p^2$ for $\ip\cdot\cdot$, and for every prime $\ell$ it contains an isogeny of degree prime to $\ell$.
\item \textup{\cite[42.3.8]{Voi}, \cite[Theorem~III.10.1]{Sil}} The mass formula $\sum_E\abs{\Aut E}^{-1}=(p-1)/24$ holds, and $\abs{\Aut E}\in\{2,4,6\}$.
\item \textup{\cite[Theorems 3 and 7]{BCC}, \cite{Piz}} For a prime $\ell\ne p$, the symmetrized Brandt matrix, with the entries $\#\{\varphi:E\to E',\ \deg\varphi=\ell\}\,(\abs{\Aut E}\abs{\Aut E'})^{-1/2}$, has the simple eigenvalue $\ell+1$ with eigenvector $(\abs{\Aut E}^{-1/2})_E$, and its other eigenvalues have absolute value at most $2\sqrt\ell$.
\end{enumerate}
\end{fact}
Part (b) is deduced from (a) and (d) in Section~\ref{sec:S-curves}.

Two computations of the same isogeny have to give the same string. So we need equations and bases of torsion groups that depend only on the $j$-invariant.

\begin{convention}[fixed choices]\label{conv:choices}
We fix once a non-square in $\F_q$ and, for the integers $r\le\poly$ that occur, an extension $K_r$ of $\F_{q^2}$ whose degree is the order of $q$ modulo $r$, with a primitive $r$-th root of unity $\zeta_r\in K_r$.
\end{convention}
The $r$-torsion points of all maximal varieties are defined over $K_r$.

\begin{lemma}[canonical forms and bases; {\cite{Sch,Mil,Vel}}]\label{lem:standard}
There are a maximal curve $Z_j$ for each supersingular $j$, the curve \emph{in canonical form}, and for each maximal curve $E$ a basis of $E[r]$ with Weil pairing $\zeta_r$, the \emph{canonical basis}, such that polynomial-time Las Vegas algorithms compute
\begin{enumerate}
\item from $j\in\F_q$: whether $j$ is supersingular, and then $Z_j$;
\item from $E$ and $r\le\poly$: the list of $E[r]$ and the canonical basis;
\item from $E$ and $\ell\le\poly$ equal to $1$ or a prime: the list of the isogenies of degree $\ell$ from $E$ to curves in canonical form, as rational maps.
\end{enumerate}
\end{lemma}

\step{The curves $A$ and $Z$.} From now on we replace the input curve by the curve $A$ in canonical form with the same $j$-invariant, and we transport endomorphisms by an isomorphism, which is defined over an extension of degree at most $6$. In registers and in sums, $Z$ is a curve in canonical form and $\ket Z=\ket{j(Z)}$.

The $N$-torsion can generate a field of superpolynomial degree, so we take products $N$ of primes $r\le\poly$ and compute in the fields $K_r$ separately. If $2^f$ divides $p+1$, the points of order $2^f$ are defined over $\F_q$, and their affine theta coordinates determine a basis modulo $2^{2f-1}$ (Section~\ref{sec:V-theta}).

\begin{definition}[levels and matrices]\label{def:level}
\leavevmode\begin{enumerate}
\item A \emph{smooth level} is a squarefree integer $N\le2^{\poly}$ whose prime factors lie in $[5,\poly]$. For $2\le x\le2^{\poly}$, the smooth level $\lev(x)$ is the first product $5\cdot7\cdot11\cdots$ of consecutive primes that exceeds $x$.
\item Let $p=c_02^f-1$ with an odd $c_0\le\poly$, and put $p'=(p-1)/2$. A \emph{modulus} is an integer $2^jN_1^2\le2^{\poly}$ with $4\le j\le2f-4$, where $N_1$ is odd, prime to $p'$ and $\poly$-powersmooth, that is, its prime power factors are at most $\poly$.
\item A \emph{level} is a smooth level or a modulus.
\item The \emph{matrix} $M(\psi)\in M_2(\Z/N)$ of $\psi:E\to E'$ at a smooth level $N$ is, modulo each prime $r\mid N$, the matrix of $\psi$ in the canonical bases of $E[r]$ and $E'[r]$. At a modulus $N$ it is the matrix in the canonical bases of $E[N]$ and $E'[N]$ of Section~\ref{sec:V-statements}.
\end{enumerate}
\end{definition}
Theorems~\ref{thm:A} and~\ref{thm:list} use smooth levels, and moduli are used for Theorem~\ref{thm:V}. The prime factors of $\lev(x)$ are $O(\log x)$, so $\lev(x)=O(x\log x)$. By omitting primes one obtains smooth levels of every size, up to a factor $\poly$, that are prime to a given integer of polynomial length. We have $M(\varphi\psi)=M(\varphi)M(\psi)$. A level is prime to $p$, and the bases in (d) have the same Weil pairing on all curves. So $\det M(\psi)\equiv\deg\psi$, and $M(\psi^\dagger)$ is the adjugate of $M(\psi)$.

The attacks on SIDH \cite{CD,MMPPW,Rob} compute an isogeny $\psi:E\to E'$ from its degree $n$ and its matrix. Informally, by Kani's lemma \cite{Kani}, an integer matrix $\alpha$ of size $4$ with $\alpha^\top\alpha=N^2-n$ completes $\psi$ to an endomorphism $\mat{\alpha^\top}{-\psi^\dagger}\psi\alpha$ of $E^4\times E'^4$ of the form $\varphi_2^\dagger\varphi_1$, where the kernels of $\varphi_1,\varphi_2$ lie in the $N$-torsion and are determined by $M(\psi)$.

\begin{theorem}[isogeny interpolation]\label{thm:interp}
Let $E,E',E''$ be maximal curves and $N$ a smooth level. Two homomorphisms $E\to E'$ of degree below $N^2/4$ with the same matrix are equal. The following tasks are solved by polynomial-time Las Vegas algorithms, where homomorphisms are input and output in efficient representation, and a bound $2^{\poly}$ on all integers and degrees is known.
\begin{enumerate}
\item Given $0\le n<N^2/4$ and $M\in M_2(\Z/N)$, decide whether some $\psi:E\to E'$ has degree $n$ and matrix $M$, and compute $\psi$.
\item Given $\psi,\psi':E\to E'$, $\varphi:E'\to E''$ and $m\ge1$, compute $\deg\psi$, $\dd\psi$, $M(\psi)$, $\psi+\psi'$, $\varphi\psi$ and $\psi^\dagger$, decide whether $m$ divides $\psi$, and compute $\psi/m$.
\item Let $n_1,n_2\ge1$ be coprime. Given $n_1$ and $\psi:E\to E'$ of degree $n_1n_2$, compute a curve $Z$ in canonical form and a factorization $\psi=\psi_2\psi_1$ with $\psi_1:E\to Z$ of degree $n_1$. Given $\psi_1,\psi_2$ of degrees $n_1,n_2$ from $E$, compute a curve $Z$ in canonical form and $\psi:E\to Z$ with kernel $\ker\psi_1+\ker\psi_2$.
\end{enumerate}
\end{theorem}
For $p\nmid n$ the theorem is in \cite[Section~6.4]{Rob} and \cite[Theorem~5.1, Remarks~5.20 and~5.23, Section~6]{RobS}. Section~\ref{sec:S-interp} proves it in the form stated. From Section~\ref{sec:isog} on, the states and operators use the bound $N^2/16$, which also holds at moduli (Proposition~\ref{cor:V-encoding}).

\subsection{Principally polarized abelian varieties}\label{sec:tools-ppav}

Apart from Convention~\ref{conv:S}, this subsection is used before Section~\ref{sec:S-circuits} only in Sections~\ref{sec:cm}, \ref{sec:V-ring} and~\ref{sec:V-special} to~\ref{sec:V-counted}.\keeplead

\begin{definition}[maximal ppavs]\label{def:ppav}
\leavevmode\begin{enumerate}
\item A \emph{maximal ppav} (principally polarized abelian variety) is a maximal abelian variety $V$ with a principal polarization $\lambda_V$. Products have the product polarization.
\item The \emph{adjoint} of $\psi:V\to W$ is $\psi^\dagger=\lambda_V^{-1}\psi^\vee\lambda_W$ (on $\End(V)$, the Rosati involution), and $\dd\psi$ is the map $\Lie V\to\Lie W$.
\item The map $\psi$ has \emph{polarized degree} $n\in\Z_{\ge0}$ if $\psi^\dagger\psi=n$, and it is an \emph{$n$-isogeny} if moreover $n\ge1$ and $\dim V=\dim W$. Isomorphisms are the $1$-isogenies.
\item For $m$ prime to $p$, a subgroup of $V[m]$ is \emph{maximal isotropic} if it is its own annihilator for the Weil pairing $e_m$.
\end{enumerate}
\end{definition}

\begin{fact}[{\cite[\S\S20, 21, 23]{MumAV}, \cite[Section~2.2]{CPW}}]\label{fact:ppav}
Let $\psi:V\to W$ be a homomorphism of maximal ppavs, and let $m,m'$ be prime to $p$.
\begin{enumerate}
\item On products the adjoint is the transposed matrix of the adjoints. The form $\Tr(\alpha^\dagger\alpha')$ on $\End(V)$, with the trace on a Tate module, is symmetric and positive definite.
\item $e_m$ is alternating and perfect, $e_m(\psi P,Q)=e_m(P,\psi^\dagger Q)$, and $e_{m}(m'P,Q)=e_{mm'}(P,Q)$ for $P\in V[mm']$ and $Q\in V[m]$.
\item If $\psi$ is an $n$-isogeny, so is $\psi^\dagger$. Two $n$-isogenies with the same source and kernel differ by an isomorphism. The kernels of the $m$-isogenies from $V$ are the maximal isotropic subgroups of $V[m]$, and $\ker\psi=\psi^\dagger(W[m])$ for an $m$-isogeny $\psi$.
\item For coprime $n_1,n_2$, an $n_1n_2$-isogeny $\psi$ is $\psi_2\psi_1$ with $n_i$-isogenies $\psi_i$, and $\ker\psi_1=(\ker\psi)[n_1]$.
\item \textup{\cite[Theorem~2.2]{PRS}, \cite[Proposition~5.1, Theorem~5.3]{JKP}} $V$ is superspecial: as an abelian variety it is isomorphic to a product of maximal curves.
\end{enumerate}
\end{fact}
Part (d) is used for $n_1=p$ and is proved in Section~\ref{sec:S-interp}. An integer matrix $\alpha$ acts on $V^k$ with its transpose $\alpha^\top$ as adjoint, so $\alpha^\dagger=\alpha^\top$, and it commutes with the diagonal map $V^k\to W^k$ induced by $\psi$, which we also denote by $\psi$.

The next lemma gives the maximal isotropic subgroups in Lemma~\ref{lem:cm-quotient} and in isogeny interpolation.\keeplead

\begin{lemma}[image and kernel]\label{lem:K}
Let $V$ be a maximal ppav, $N$ prime to $p$, and $\beta,\beta_0$ endomorphisms of the group $V[N]$, with adjoints for $e_N$, such that $\beta\beta^\dagger=0$ and $\beta^\dagger\beta_0+\beta_0^\dagger\beta=1$. Then $\beta^\dagger(V[N])=\ker\beta$, and this group is maximal isotropic.
\end{lemma}
\begin{proof}
The first relation gives one inclusion. If $\beta P=0$, then $P=\beta^\dagger\beta_0P$. The group $\ker\beta$ is the annihilator of $\beta^\dagger(V[N])$.
\end{proof}

At smooth levels, the algorithms represent a ppav by a projective embedding.\keeplead

\begin{definition}[theta models]\label{def:models}
A \emph{theta model} of a maximal ppav $V$ of dimension $g$ is the embedding $V\to\PP^{4^g-1}$ that is given by a symmetric theta structure of level $4$ \cite{Mum66}. It is written as the image of $0$, the theta null point, and points are written with first nonzero coordinate $1$. Efficient representations of maps $\psi$ are defined as in Definition~\ref{def:problem}(a), with $\Tr(\psi^\dagger\psi)$ in place of the degree, in theta models or, on curves, in the coordinates $\xc,\yc$.
\end{definition}
The theta models of $V$ are the composites of an isomorphism $V\to W$ with the theta models of $W$.

\begin{theorem}[computing with ppavs]\label{thm:ppav}
Let $V,W$ be maximal ppavs of dimension $O(1)$. The theta models of $V$ form a nonempty set of size $O(1)$ and are defined over $\F_{q^2}$, and the theta null point determines the image of $V$ as a ppav. Polynomial-time Las Vegas algorithms compute the following from theta models, with maps in efficient representation.
\begin{enumerate}
\item Theta models of $V\times W$ and of a product of maximal curves, with the inclusions and projections.
\item Sums of points and, for odd $r\le\poly$, the list of $V[r]$ and the pairing $e_r$.
\item The quotient $V\to V/H$ by a maximal isotropic subgroup $H\subseteq V[n]$, from generators of the groups $H[r]$, where $n$ is a product of polynomially many pairwise coprime odd integers $r\le\poly$.
\item All theta models of $V$ with the changes of coordinates, and all isomorphisms $V\to W$.
\end{enumerate}
\end{theorem}
These tasks are solved in the theta model of level $4$ in \cite[Theorem~6.25]{CPW}, see also \cite{LR16,CR}. The proof in Section~\ref{sec:S-theta} is self-contained. It adds the fields of definition $\F_{q^2}$ and $K_r$, so that the strings of points are unique, and it writes maps as forms, which can be evaluated at tangent vectors.

Sums of four squares give integer matrices $\alpha$ of size $4$ with $\alpha^\top\alpha=m$.\keeplead

\begin{lemma}[four squares; {\cite{RS,PT}}]\label{lem:squares}
There is a Las Vegas algorithm of time $(\log2m)^{O(1)}$ that, given $m\ge1$, writes $m=a_0^2+a_1^2+a_2^2+a_3^2$ with integers $a_i$ that have no common odd prime factor.
\end{lemma}
The condition on common factors is proved in Section~\ref{sec:S-curves}.

\begin{convention}\label{conv:S}
From Section~\ref{sec:V-algorithm} on, \emph{curve} and \emph{ppav} mean maximal curve and maximal ppav, and an integer is \emph{small} if it is at most $\poly$. Dimensions of abelian varieties are bounded by a constant, on which the constants in $O$ and $\poly$ depend.
\end{convention}

\subsection{Sums over primes}\label{sec:tools-primes}

The first heuristic gives primes with prescribed properties. Part~(b) is used from Section~\ref{sec:hecke} on, and newforms are recalled in Section~\ref{sec:hecke-eichler}.\keeplead

\begin{heuristic}[sums over primes]\label{h:primes}
Let $Y\ge2$ and $\mathfrak n\ge1$, and let $\ell\le Y$ run over the primes that do not divide $\mathfrak n$. The following formulas hold with absolute implied constants.
\begin{enumerate}
\item For every Dirichlet character $\chi$ modulo $\mathfrak n$, with $\epsilon_\chi=1$ if $\chi$ is principal and $\epsilon_\chi=0$ otherwise,
\[\sum_\ell\chi(\ell)\log\ell=\epsilon_\chi Y+O\bigl(\sqrt Y\log Y\log(Y\mathfrak n)\bigr).\]
\item For every newform $g=\sum_n\sqrt n\,\lambda_g(n)\,\e(n\tau)$ of weight $2$ whose conductor divides $\mathfrak n$,
\[\sum_\ell\abs{\lambda_g(\ell)}^2\log\ell=Y+O\bigl(\sqrt Y\log Y\log(Y\mathfrak n)\bigr).\]
\end{enumerate}
\end{heuristic}
Up to logarithmic factors, these are the bounds for sums of independent terms, where $\chi(\ell)$ has mean $\epsilon_\chi$ and $\abs{\lambda_g(\ell)}^2$ has mean $1$, as for the Sato--Tate distribution. Both parts follow from the Riemann hypothesis for the functions $L(s,\chi)$ and $L(s,g\times\bar g)$ by the prime number theorem for $L$-functions \cite[Theorem~5.15]{IK}. For $L(s,\chi)$ this hypothesis is a theorem \cite{GRHLean}, so part~(a) holds (Fact~\ref{fact:dirichlet}). Part~(b) holds under \GRH{} (Lemma~\ref{lem:primesums}). Conversely, by partial summation part~(b) implies the Riemann hypothesis for the functions $L(s,g\times\bar g)$, so it is equivalent to this part of \GRH. For $\mathfrak n\le p^{O(1)}$ the error terms are $o(Y)$ if $Y\ge T$.

Sections~\ref{sec:cm} and~\ref{sec:V-ring} use the order $\Z[\sqrt{-D}]$ for the following integer $D$. The prime $p$ is inert in $\Q(\sqrt{-D})$, and the condition modulo $4$ is that of Lemma~\ref{lem:V-forms}(a), on sums of three squares.\keeplead

\begin{definition}[the integer $D$]\label{def:D}
Let $D$ be the least positive integer with $D\equiv1$ or $2\pmod4$ such that $-D$ is not a square modulo $p$.
\end{definition}
It is $1$ if $p\equiv3\pmod4$ and $2$ if $p\equiv5\pmod8$. If $p\equiv1\pmod8$, then $-2$ is a square and the least non-square is odd, so $D$ is at most twice this number, which is $O((\log p)^2)$ by \cite{Ank} and the Riemann hypothesis for Dirichlet $L$-functions \cite{GRHLean}. The weaker bound in part~(a) of the next lemma suffices, and part~(b) is used in Lemma~\ref{lem:V-forms}. The lemma uses only part~(a) of Heuristic~\ref{h:primes}, which is a theorem (Fact~\ref{fact:dirichlet}). So it holds unconditionally, and so do the statements that use the heuristic only through it: Theorem~\ref{thm:cm}, Lemmas~\ref{lem:V-parameters} and~\ref{lem:V-forms}, and Propositions~\ref{prop:V-W} and~\ref{prop:V-cm}.

\begin{lemma}[primes in residue classes]\label{lem:classes}
Assume Heuristic~\ref{h:primes}\textup{(a)}.
\begin{enumerate}
\item Some prime $\ell\le T$ with $\ell\equiv1\pmod4$ is not a square modulo $p$, and $D\le T$.
\item There is an absolute constant $C$ such that every reduced residue class modulo an integer $h\ge2$ contains at least $h^2/\log h$ primes up to $Ch^3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Apply Heuristic~\ref{h:primes}(a) to the four real characters modulo $4p$. The sum of $\log\ell$ over these primes is $T/4+O(\sqrt T\log T\log p)>0$. If $p\equiv1\pmod4$, then $-\ell$ is not a square, so $D\le\ell$.

(b) Put $Y=Ch^3$. By the orthogonality of characters, the sum of $\log\ell$ over the primes $\ell\le Y$ in the class is at least $Y/h-O(\sqrt Y\log^2Y)$, which exceeds $Y/(2h)$ if $C$ is large. Divide by $\log Y$.
\end{proof}

\subsection{Products of primes}\label{sec:prime-products}

By the prime number theorem,
\begin{equation}\label{eq:direct-primes}
\abs{\cP_Y}\ge Y/(2\log_2Y)\qquad\text{for }Y\ge\log p .
\end{equation}
The algorithm requires levels whose size is prescribed up to a factor $2$.

\begin{lemma}[levels of prescribed size]\label{lem:levels}
Let $2T\le x\le p^{O(1)}$. The interval $(x,2x]$ contains the following levels, which are found in polynomial time.
\begin{enumerate}
\item A smooth level whose prime factors exceed $T$.
\item For $p$ as in Definition~\ref{def:level}\textup{(b)}, a modulus, which is a power of two if $x<p$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $r_1<r_2<\cdots$ be the primes above $T$, and let $N_1$ be the last of the numbers $1,r_1,r_1r_2,\dots$ with $2TN_1\le x$. It has $O(\log p)$ prime factors, so they and the next prime lie in $\cP_{2T}$ by \eqref{eq:direct-primes}, and $2T\le x/N_1<4T^2$. Multiply $N_1$ by a prime in $(x/N_1,2x/N_1]$, which exists by \eqref{eq:direct-primes}.

(b) We have $2^{2f-5}=p^{2-o(1)}>p$. Let $r_1<r_2<\cdots$ be the primes that do not divide $p-1$, and let $N_1$ be the first of the numbers $1,r_1,r_1r_2,\dots$ with $x\le2^{2f-5}N_1^2$. Its prime factors are $O(\log p)$, so $x/N_1^2\ge16$. Multiply $N_1^2$ by the power of two in $(x/N_1^2,2x/N_1^2]$.
\end{proof}

Products with one prime from each of $k$ dyadic intervals are the degrees from which the amplifications of Sections~\ref{sec:V-last} and~\ref{sec:V-stage} start. For sets $\cN,\cN'$ of integers, $\cN\cN'$ is the set of the products $nn'$.\keeplead

\begin{definition}[product set]\label{def:adapted}
The \emph{product set} of powers of two $Y_1<\dots<Y_k$ with $Y_1\ge\log p$ is $\cS=\cP_{Y_1}\cdots\cP_{Y_k}$, and we put
\[\mu_\cS=\prod_{j=1}^k\,(32\log_2Y_j)^{-1}.\]
\end{definition}
Multiplication is a bijection from $\prod_j\cP_{Y_j}$ onto $\cS$. Put
\begin{equation}\label{eq:u}
\ru=\sqrt{\log p/\log\log p},\qquad\text{so that }p^{c/\ru}=(\log p)^{c\ru}=\Lc c .
\end{equation}

The next lemma fixes the intervals, and it gives $y$ and $\mu$ in \eqref{eq:intro-balance} for $a=1$.\keeplead

\begin{lemma}[exponents]\label{lem:exponents}
Let $w\ge1$ and $k\ge1$. Let $Y_j=Y_j(w,k)$, $1\le j\le k$, be the $k$ consecutive numbers $2^i$, $i\in\Z$, in increasing order, whose product is at most $w$ and is maximal with this property.
\begin{enumerate}
\item We have $w/2^k<Y_1\cdots Y_k\le w$ and $2^{-k}w^{1/k}\le Y_j\le2^kw^{1/k}$.
\item Let $c>0$, $w\le p^{1+o(1)}$ and $k=(1+o(1))\,\ru\log w/(c\log p)$, and let $\cS$ be the product set of the $Y_j$. Then, uniformly in $w$, $k$ and $j$,
\[Y_j=\Lc c,\qquad2^k=\Lc0,\qquad\mu_\cS\ge1/\Lc{1/(2c)}.\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Doubling all $Y_j$ multiplies their product by $2^k$, so the product lies in $(w/2^k,w]$. Hence the geometric mean lies in $(w^{1/k}/2,w^{1/k}]$, and it differs from each $Y_j$ by a factor of at most $2^{(k-1)/2}$.

(b) We have $w^{1/k}=\Lc c$, $k\le(1/c+o(1))\ru$ and $32\log_2Y_j=(\log p)^{1/2+o(1)}$.
\end{proof}
For $w=p^{1+o(1)}$ the set $\cS$ has density $1/\Lc{1/(2c)}$ in $[1,w]$, which is also the density of the $Y_k$-smooth integers \cite[Section~3]{CEP}.
\Needspace{14\baselineskip}
\section{Superpositions of isogenies}\label{sec:isog}

This section defines the states of the algorithm and the operators that act on them. It uses Lemma~\ref{lem:classical}, isogeny interpolation and Theorem~\ref{thm:list}. Sections~\ref{sec:isog-disc} and~\ref{sec:isog-theta} prove the transformation law of the theta series, Sections~\ref{sec:isog-basis} to~\ref{sec:isog-states} give the definitions, and Sections~\ref{sec:isog-circuits} and~\ref{sec:projector-fourier} give the circuits.

\subsection{The discriminant form}\label{sec:isog-disc}
Let $E,Z$ be maximal curves. The group $L=\Hom(E,Z)$ is a lattice of rank $4$ with the quadratic form $\deg$. Informally, the algorithm uses a finite quotient of $L$ in which classes are computed without a basis of $L$, and whose Fourier transform maps Gaussian superpositions over $L$ to Gaussian superpositions over $L$. By the Poisson summation formula, the second property holds for the quotient by a multiple of the dual lattice. Since $L$ has determinant $p^2$, the quotient $L/NL\cong M_2(\Z/N)$ is not of this kind. The tangent map gives the missing factor at $p$.

\begin{definition}[residue class]\label{def:residue}
Let $E,Z$ be maximal curves and $N\ge1$ an integer prime to $p$. Fix bases of $E[N]$ and $Z[N]$ with the same Weil pairing, those of Definition~\ref{def:level} if $N$ is a level, and take matrices in these bases. The \emph{residue class} of $\psi\in\Hom(E,Z)$ is
\[x(\psi)=(M(\psi),\dd\psi)\in\cG=M_2(\Z/N)\times\F_q .\]
For $\kappa\in\F_p^\times$, let $\deg_\kappa:\cG\to\Z/Np$ be the quadratic form with
\[\deg_\kappa(M,a)\equiv\det M\pmod N,\qquad\deg_\kappa(M,a)\equiv\kappa\,a^{p+1}\pmod p,\]
and let $\ip\cdot\cdot_\kappa$ be its polar form.
\end{definition}
The residue class describes the restriction of $\psi$ to the group scheme $\ker(N\Fr)=E[N]\times\ker\Fr$, that is, the class of $\psi$ modulo the sublattice $NL^\circ$ of Proposition~\ref{prop:residues}.

\begin{proposition}[discriminant form]\label{prop:residues}
Let $E,Z$ be maximal curves, $L=\Hom(E,Z)$, $L^\circ=\{\psi\in L:\dd\psi=0\}$, and $N\ge1$ an integer prime to $p$.
\begin{enumerate}
\item $L^\circ=\Hom(E^{(p)},Z)\,\Fr=\{\psi\in L:p\mid\deg\psi\}$ and $pL=\{\psi\in L:p^2\mid\deg\psi\}$.
\item The maps $M$, $\dd$ and $x$ induce isomorphisms $L/NL\cong M_2(\Z/N)$, $L/L^\circ\cong\F_q$ and $L/NL^\circ\cong\cG$.
\item There is exactly one $\kappa=\kappa(E,Z)\in\F_p^\times$ such that $\deg\psi\equiv\deg_\kappa x(\psi)\pmod{Np}$ for all $\psi\in L$. We have $\dd(\psi^\dagger)=\kappa\,(\dd\psi)^p$ and $\kappa(E,E)=1$.
\item The dual lattice of $L$ is $p^{-1}L^\circ$.
\end{enumerate}
\end{proposition}
So the form $\deg/(Np)$ has integer values on $NL^\circ$, and the dual lattice for this form is $L$. The discriminant form of $NL^\circ$, that is, the group $L/NL^\circ$ with $\deg/(Np)$ modulo $1$, is $(\cG,\deg_\kappa/(Np))$.
\begin{proof}
(a) An isogeny has $\dd\psi=0$ if and only if it is inseparable, that is, if it factors through $\Fr$, of degree $p$ \cite[Chapter~II, Proposition~4.2(c), Corollary~2.12]{Sil}. The degree of a separable isogeny is the number of points in its kernel, which is prime to $p$. The product of two Frobenius maps is $-p$.

(b) A homomorphism that vanishes on $E[N]$ is divisible by $N$, so $L/NL\to M_2(\Z/N)$ is an injection of groups of order $N^4$. By (a) and Fact~\ref{fact:curves}(b), $L^\circ$ has determinant $p^4\cdot p^2$. Hence it has index $p^2$ in $L$, and the injection $L/L^\circ\to\F_q$ is onto. Finally $N^4$ and $p^2$ are coprime, and $NL\cap L^\circ=NL^\circ$.

(c) The congruence modulo $N$ follows from $e_N(\psi P,\psi Q)=e_N(P,Q)^{\deg\psi}$. By (a) and (b) for $Z=E$, the map $\dd\beta\mapsto\dd(\beta^\dagger)$ is an automorphism of the field $\F_q$. It is not the identity, because all $\beta+\beta^\dagger$ are integers. Hence $\deg\beta\equiv(\dd\beta)^{p+1}\pmod p$ on $\End(E)$. Applied to $\beta=\varphi_0\psi$ for a separable $\varphi_0:Z\to E$ (Fact~\ref{fact:curves}(b)), this gives the congruence modulo $p$ with $\kappa=(\dd\varphi_0)^{p+1}/\deg\varphi_0$. For $\psi\notin L^\circ$ we obtain
\begin{equation}\label{eq:state-kappa}
\kappa=\deg\psi/(\dd\psi)^{p+1}=\dd(\psi^\dagger)/(\dd\psi)^p ,
\end{equation}
which gives uniqueness and the two formulas. For $\psi\in L^\circ$ both tangent maps vanish by (a).

(d) By (c), $\ip L{L^\circ}\subseteq p\Z$. So the dual lattice contains $p^{-1}L^\circ$, and both have determinant $p^{-2}$.
\end{proof}

\subsection{The theta series}\label{sec:isog-theta}
The vector-valued theta series of the lattice $NL^\circ$ is
\begin{equation}\label{eq:theta}
\theta(\tau)=\sum_{\psi\in\Hom(E,Z)}\e\bigl(\tau\deg\psi/(Np)\bigr)\ket{x(\psi)}\ \in\ell^2(\cG),\qquad\im\tau>0 .
\end{equation}

\begin{theorem}[transformation law]\label{thm:theta}
Let $E,Z$ be maximal curves, $\kappa=\kappa(E,Z)$, $N\ge1$ an integer prime to $p$, and $\gamma=\mat abcd\in\SL_2(\Z)$. Then $\theta(\gamma\tau)=(c\tau+d)^2\,\omega(\gamma)\,\theta(\tau)$ in the following cases.
\begin{enumerate}
\item $c=0$ and $d=1$. Here $\omega(\gamma)\ket x=\e\bigl(b\deg_\kappa x/(Np)\bigr)\ket x$.
\item $c\ge1$ is prime to $Np$. Here, with $\bar cc\equiv1\pmod{Np}$,
\[\omega(\gamma)\ket x=-\frac1{N^2p}\sum_{x'\in\cG}\e\Bigl(\frac{\bar c\,(a\deg_\kappa x'-\ip x{x'}_\kappa+d\deg_\kappa x)}{Np}\Bigr)\ket{x'}.\]
\end{enumerate}
\end{theorem}
These are the formulas of the Weil representation of the discriminant form \cite[Section~4]{Bor}. For $\gamma=\mat0{-1}10$ the law reads
\begin{equation}\label{eq:poisson}
\theta(-1/\tau)=-\tau^2\,\op F_\kappa\,\theta(\tau),\qquad\op F_\kappa\ket x=\frac1{N^2p}\sum_{x'\in\cG}\e\bigl(-\ip x{x'}_\kappa/(Np)\bigr)\ket{x'},
\end{equation}
where $\op F_\kappa$ is the Fourier transform of the group $\cG$ of order $(N^2p)^2$. It is unitary for every $\kappa\in\F_p^\times$. Section~\ref{sec:projector-fourier} uses \eqref{eq:poisson}, Section~\ref{sec:V-fractions} uses primes $c$, and Section~\ref{sec:hecke} uses the component $\dd\psi=0$, which transforms under the matrices with $p\mid c$.
\begin{proof}
Part (a) is Proposition~\ref{prop:residues}(c). In (b) both sides are holomorphic, so we may take $\tau=-d/c+\ii v$ with $v>0$. Then $\gamma\tau=a/c+\ii/(c^2v)$ and $(c\tau+d)^2=-c^2v^2$.

\step{The case \eqref{eq:poisson}.} For the norm $\abs\psi^2=2\deg\psi$, the lattice $L=\Hom(E,Z)$ has covolume $p$ and dual lattice $p^{-1}L^\circ$, and $e^{-\uppi\abs\cdot^2/w}$ has the Fourier transform $w^2e^{-\uppi w\abs\cdot^2}$. The Poisson summation formula for $w=Np/v$ and the character attached to $\psi'/(Np)$, $\psi'\in L$, reads
\[\frac{v^2}{N^2p}\sum_{\psi\in L}e^{-2\uppi v\deg\psi/(Np)}\,\e\Bigl(-\frac{\ip\psi{\psi'}}{Np}\Bigr)=\sum_{\psi\in\psi'+NL^\circ}e^{-2\uppi\deg\psi/(vNp)}.\]
These are the coefficients of $\ket{x(\psi')}$ in $v^2\op F_\kappa\theta(\ii v)$ and in $\theta(\ii/v)$.

\step{The general case.} Let $\theta'$ be the series for the integer $cN$ and for bases that induce the fixed bases of $E[N]$ and $Z[N]$. It has values in $\ell^2(M_2(\Z/c))\otimes\ell^2(\cG)$. Write $\e(n/(cNp))=\e_c(n)\,\e(\bar cn/(Np))$ with a character $\e_c$ of order $c$. Accordingly, the Fourier transform is $\op F'\otimes\op F''$ with $\op F''\ket x=\op F_\kappa\ket{\bar cx}$. Put $\bv_j=\sum_{M\bmod c}\e_c(-j\det M)\ket M$. For $v'>0$, the vector $(\bra{\bv_j}\otimes1)\,\theta'(\ii cv')$ is $\theta(j/c+\ii v')$ multiplied by the phase $\e(-j\bar c\deg_\kappa x/(Np))$. Since $ad\equiv1\pmod c$,
\[-d\det M+\ip M{M'}\equiv-d\det(M-aM')+a\det M'\pmod c,\qquad\sum_{M\bmod c}\e_c(d\det M)=c^2 ,\]
so $\op F'\bv_{-d}=\bv_a$ and $\bra{\bv_a}\op F'=\bra{\bv_{-d}}$. Apply $\bra{\bv_a}\otimes1$ to $\theta'(\ii/(cv))=c^2v^2\,(\op F'\otimes\op F'')\,\theta'(\ii cv)$, with $v'=1/(c^2v)$ on the left and $v'=v$ on the right.
\end{proof}

In a weight $e^{-2\uppi\deg\psi/w}$ we call $w$ the \emph{squared width}: for $\abs\psi^2=2\deg\psi$ the weight is the Gaussian function $e^{-\uppi\abs\psi^2/w}$ of width $\sqrt w$. The law \eqref{eq:poisson} exchanges the squared widths $w$ and $(Np)^2/w$.

The next corollary gives the normalizing factors of the Gaussian states below and bounds their terms of large degree.\keeplead

\begin{corollary}[Gaussian mass of cosets]\label{cor:sums}
Let $E,Z$ be maximal curves, $a\in\F_q$ and $p^2\sqrt T\le w\le p^{O(1)}$. With $\psi$ running over $\Hom(E,Z)$,
\[\sum_{\dd\psi=a}e^{-2\uppi\deg\psi/w}\nearly\frac{w^2}{p^3},\qquad\sum_\psi e^{-2\uppi\deg\psi/w}\nearly\frac{w^2}p,\qquad\sum_{\deg\psi>w\sqrt T/2}e^{-2\uppi\deg\psi/w}\nearly0 .\]
\end{corollary}
\begin{proof}
The first sum is the coefficient of $\ket a$ in $\theta(\ii p/w)=(w/p)^2\,\op F_\kappa\,\theta(\ii w/p)$ for $N=1$. The term $\psi=0$ of $\theta(\ii w/p)$ gives $w^2/p^3$. At most $6\sigma_1(n)\le6n^2$ isogenies $E\to Z$ have degree $n$, where $\sigma_1(n)$ is the sum of the divisors. So the other terms have a sum of coefficients $O(e^{-w/p^2})$, and $e^{-\sqrt T}$ is negligible. Sum over $a$. The last sum is at most $e^{-\uppi\sqrt T/2}$ times the second sum for $2w$ in place of $w$.
\end{proof}

\subsection{Isogenies as basis vectors}\label{sec:isog-basis}
For a maximal curve $Z$ put
\[L_Z=\Hom(A,Z),\qquad L_Z^\circ=\{\psi\in L_Z:\dd\psi=0\},\qquad\kappa_Z=\kappa(A,Z).\]
By interpolation, the degree, the target and the matrix at a level form a string, the interpolation data \cite[Definition~5.21]{RobS}, that determines an isogeny of bounded degree and depends only on it. The transform $\op F_\kappa$ requires $\kappa_Z$ as well. This scalar is computed from a separable isogeny by \eqref{eq:state-kappa} and kept in the string. For $\psi\in L_Z^\circ$ it cannot be checked in this way, so we admit all values there. We bound the squared widths of states by $p^7$ and degrees by $p^8$.

\begin{definition}[vectors of isogenies and of subgroups]\label{def:kets}
Put $N_*=\lev(4p^4)$. Let $\cI$ be the set of pairs $(\psi,\kappa)$ of a homomorphism $\psi:A\to Z$ to a curve in canonical form and an element $\kappa\in\F_p^\times$ with $\deg\psi\le p^8$ and $\deg\psi\equiv\kappa\,(\dd\psi)^{p+1}\pmod p$.
\begin{enumerate}
\item The \emph{string} of $(\psi,\kappa)$ at a level $N$ with $\deg\psi<N^2/16$ is $(\deg\psi,j(Z),\kappa,M(\psi))$, with the matrix at the level $N$, and $\ket{\psi,\kappa}_N$ is its basis vector. Put $\ket{\psi,\kappa}=\ket{\psi,\kappa}_{N_*}$ and $\ket\psi=\ket{\psi,\kappa_Z}$. For $\deg\psi>p^8$ these symbols denote $0$.
\item For a group of points $H\subset A$ of order at most $p^8$, $\ket H$ is the unit vector along the sum of the $\ket\psi$ with $\ker\psi=H$, and $\psi_H$ is the one among these isogenies whose string at the level $N_*$ is least.
\end{enumerate}
\end{definition}
We have $\kappa=\kappa_Z$ unless $\dd\psi=0$. The isogenies with kernel $H$ form one orbit of $\Aut Z$, and the vectors $\ket H$, which are superpositions of isogenies and not of the points of $H$, are orthonormal. Before a Fourier transform the degree has to be uncomputed, which is possible for residue classes.

\begin{remark}[the role of the tangent map]\label{rem:tangent}
The degree is an input of interpolation. The Fourier transform of $M_2(\Z/N)$ alone exchanges a squared width $w$ on $\Hom(A,Z)$ with $pN^2/w$ on $\Hom(A^{(p)},Z)$. The matrix determines the degree modulo $N$, which leaves about $w/N$ and $pN/w$ values, and one of these numbers is at least $\sqrt p$. For residue classes the two numbers are $w/(Np)$ and $Np/w$. Interpolation itself uses only the matrix, so it requires $\deg\psi<N^2/4$, although the residue class determines $\psi$ if $\deg\psi<N^2p/4$.
\end{remark}

The following operators apply a function of the degree, pass from strings to residue classes and to matrices, and add subgroups. Proposition~\ref{cor:V-encoding} gives their costs.\keeplead

\begin{definition}[operators on strings]\label{def:operators}
Let $N$ be a level, at which residue classes and matrices are taken. The sums in \textup{(a)} to~\textup{(c)} run over pairs in $\cI$.
\begin{enumerate}
\item $f(\deg)=\sum f(\deg\psi)\,\proj{\psi,\kappa}$ for a function $f$ on the integers.
\item $\Res_N=\sum\ket{Z,\kappa,x(\psi)}\bra{\psi,\kappa}$, over the pairs with $\deg\psi\le TNp$.
\item $\Mat_N=\sum\ket{\deg\psi}\ket{Z,M(\psi)}\bra\psi$, over the pairs with $\psi$ separable and $\deg\psi<N^2/16$. The \emph{conversion of strings} to the level $N$ is $\sum\ket{\psi,\kappa}_N\bra{\psi,\kappa}$, over the pairs with $\deg\psi<N^2/16$.
\item For $k\le\poly$ and a set $\cT$ of $k$-tuples of pairwise coprime integers with products at most $p^8$, put $\Add=\sum\ket{H_1+\dots+H_k}\bra{H_1}\otimes\dots\otimes\bra{H_k}$, over the $H_j$ with $(\abs{H_1},\dots,\abs{H_k})\in\cT$.
\end{enumerate}
\end{definition}

\subsection{Hecke operators}\label{sec:isog-hecke}
An isogeny $\varphi:Z\to Z'$ acts on isogenies from $A$ by composition, and hence on their matrices.\keeplead

\begin{definition}[Hecke operators, orbit vectors]\label{def:pairs}
Let $N$ be a level, $M\in M_2(\Z/N)$, and $\varphi:Z\to Z'$ an isogeny of curves in canonical form.
\begin{enumerate}
\item Put $\varphi M=M(\varphi)M$ and $\varphi\ket{Z,M}=\ket{Z',\varphi M}$.
\item For $n\ge1$, the \emph{Hecke operator} $\op C_n$ maps $v=\ket{Z,M}$ to
\[\op C_nv=\sum_{Z'}\ \sum_{\varphi:Z\to Z',\ \deg\varphi=n}(\abs{\Aut Z}\abs{\Aut Z'})^{-1/2}\,\varphi v .\]
\item The \emph{orbit vector} of $(Z,M)$ is $\kket{Z,M}=\abs{\Aut Z}^{1/2}\,\op C_1\ket{Z,M}$.
\end{enumerate}
\end{definition}
The vector $\kket{Z,M}$ has norm $1$ if $N>1$ and $M$ is invertible, because $\deg(\alpha-1)\le4<N^2$ for $\alpha\in\Aut Z$. Let $H$ run over the kernels of the isogenies of degree $n$, and let $\varphi_H$ be any isogeny with kernel $H$ onto a curve in canonical form. Then
\begin{equation}\label{eq:tools-hecke}
\op C_n\kket{Z,M}=\sum_{H\subset Z}\kket{Z/H,\varphi_HM},\qquad\ket n\,\op C_n\kket{A,1}=\Mat_N\sum_{H\subset A}\ket H,
\end{equation}
the latter if $p\nmid n$ and $n<\min(p^8,N^2/16)$.

\subsection{The states}\label{sec:isog-states}

Step~3 of Algorithm~\ref{alg:V} ends in the first of the following states, and Step~2 in the second.\keeplead

\begin{definition}[Gaussian state, prime degrees]\label{def:theta}
For $4Tp^2\le w\le p^7$ and $2\le Y<p$, let $\Theta_w$ and $\Psi_Y$ be the unit vectors along
\[\sum_Z\abs{\Aut Z}^{-1/2}\sum_{\psi\in L_Z}e^{-2\uppi\deg\psi/w}\ket\psi\qquad\text{and}\qquad\sum_{\abs H\in\cP_Y}\ket H .\]
We call $\Theta_w$ the \emph{Gaussian state}. Let $c_w^{-1}$ be the norm of the first sum.
\end{definition}
By Corollary~\ref{cor:sums} and Fact~\ref{fact:curves}(c), we have $c_w^{-2}\nearly w^2(p-1)/(96p)$. The factor $\abs{\Aut Z}^{-1/2}$ gives all kernels of one order the same coefficient:
\begin{equation}\label{eq:state-theta}
(\proj n\otimes1)\,\Theta_w=c_w\,e^{-2\uppi n/w}\sum_{\abs H=n}\ket H\qquad\text{if }p\nmid n\text{ and }n\le p^8 .
\end{equation}
The terms with $\dd\psi=0$ have squared norm $\nearly p^{-2}$ in total. We keep them because the transformation law holds for the sum over all of $L_Z$.

Steps 2 and~3 pass through other distributions of the degree, and the measurement in Step~5 leaves the Gaussian state of a sublattice of $L_Z$. Let $\sigma_1(n)$ be the sum of the divisors of $n$, which is the number of subgroups of order $n$ of $A$ if $p\nmid n$, and on $\F_q$ let $\Tr$ be the trace to $\F_p$.

\begin{definition}[further states, random curves]\label{def:V-states}
\leavevmode\begin{enumerate}
\item For a probability distribution $\cD$ on integers prime to $p$ put $\Psi[\cD]=\sum_n(\cD(n)/\sigma_1(n))^{1/2}\sum_{\abs H=n}\ket H$. Let $\Psi_1$ be the vector $\ket H$ for $H=0$.
\item For a curve $Z$ in canonical form and $s\in\F_q^\times$ put $L_s=\{\psi\in L_Z:\dd\psi\in\F_ps\}$. Let $g_Z(w)$ and $g_s(w)$ be the unit vectors along the sums of the $e^{-2\uppi\deg\psi/w}\ket\psi$ over $\psi\in L_Z$ and over $\psi\in L_s$.
\item A \emph{random curve} is a curve $Z$ in canonical form with probability proportional to $\abs{\Aut Z}^{-1}$, the stationary distribution of random walks in isogeny graphs. A \emph{random pair} consists of a random curve and a uniform class $\F_p^\times s$ in $\F_q^\times/\F_p^\times$.
\end{enumerate}
\end{definition}
For given $s$, the $s'$ with $\Tr(s/s')=0$ form one class in $\F_q^\times/\F_p^\times$, and the dual lattice of $L_s$ is $p^{-1}L_{s'}$ by Proposition~\ref{prop:residues}. Let $\Theta'_w$ be $\Theta_w$ with the line $\F_p\,\dd\psi$ written in a further register. By Corollary~\ref{cor:sums}, with the probabilities of a random curve and of a random pair,
\begin{align}
\Theta_w&\nearly\textstyle\sum_Z\Pr(Z)^{1/2}\,g_Z(w),\label{eq:projector-overlap}\\
\Theta'_w&=\textstyle\sum_{Z,\,\F_p^\times s}\Pr(Z,\F_p^\times s)^{1/2}\,g_s(w)\ket{\F_ps}+O(p^{-1/2}).\label{eq:V-lines}
\end{align}

\subsection{Circuits}\label{sec:isog-circuits}

The next proposition contains the arithmetic on curves in Steps 2 to~4 and~6 of Algorithm~\ref{alg:V}.\keeplead

\begin{proposition}[isogenies at a level]\label{cor:V-encoding}
Let $N$ be a level and $1\le y<p$. The following hold with algorithms that compute with abelian varieties of dimension at most $8$, apart from those for $g$ and $\tilde c$ in \textup{(a)}.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Interpolation)] Theorem~\ref{thm:interp} holds for $N$, with $N^2/16$ in place of $N^2/4$.
\item[(Strings)] Distinct pairs in $\cI$ have distinct strings at the level $N$. Polynomial-time Las Vegas algorithms decide whether a string belongs to a pair $(\psi,\kappa)$, compute from it an efficient representation of $\psi$, and compute it from $\kappa$ and an efficient representation of $\psi$.
\item[(Operators)] The operators in \textup{(a)} to~\textup{(d)} are efficient, and those in \textup{(e)} and~\textup{(f)} have cost $y$.
\end{description}
\begin{enumerate}
\item $\sum_{\cI}c(\psi,\kappa)\,\ket{\psi,\kappa}\ket{g(\psi,\kappa)}\bra{\psi,\kappa}$, if $\abs c\le1$ and the string $g$ and a function $\tilde c\nearly c$ are computed from $\kappa$ and any efficient representation of $\psi$ in polynomial time with an oracle for factoring.
\item $\Res_N$, if $N>16Tp$.
\item $\Mat_N$ and the conversion of strings to the level $N$.
\item $\sum_H\ket H\bra{\psi_H}$, and $\Add$ if membership in $\cT$ is decided, and each element of $\cT$ is computed from its product, in polynomial time with an oracle for factoring.
\item $\sum_\ell\proj\ell\otimes\op C_\ell/(\ell+1)$, over the primes $\ell\le y$ that do not divide $N$, on the span of the $\ket\ell\ket{Z,M}$.
\item The map from $\ket n$, $1\le n\le y$, to the unit vector along $\sum_{\abs H=n}\ket H$, and the state $\Psi_Y$ for a power of two $Y$ with $\log p\le Y\le y$.
\end{enumerate}
\end{proposition}
The two kinds of level differ only in the proof of (Interpolation). The block encoding in (e) is that of Szegedy's quantum walk \cite{Sze}. Informally, we choose $\varphi$, apply it, and uncompute its dual, which is one of the isogenies from $Z'$.
\begin{proof}
For a smooth level, (Interpolation) is contained in Theorem~\ref{thm:interp} and Remark~\ref{rem:dimension}, and for a modulus it is proved at the end of Section~\ref{sec:VS-theta}. With Lemma~\ref{lem:standard}(a) it gives (Strings), for $N$ and for $N_*$. The other subroutines below are those of Lemma~\ref{lem:standard} and Theorem~\ref{thm:list}, which consist of interpolations and of arithmetic on curves. In (a) to~(d) we apply Lemma~\ref{lem:classical}(b), for which it remains to invert the maps on strings. This is immediate in (a).

(b) We have $TNp<N^2/16$, and $\deg\psi$ is one of the at most $T+1$ integers in $[0,TNp]$ that are congruent to $\deg_\kappa x(\psi)$ modulo $Np$. Interpolate with each of them.

(c) Interpolation at the level $N$ gives $\psi$, and \eqref{eq:state-kappa} gives $\kappa_Z$.

(d) The first operator is efficient since $\Aut Z$ can be listed (Lemma~\ref{lem:standard}). By Lemma~\ref{lem:calculus} it suffices to compute $\psi_H$, $H=H_1+\dots+H_k$, from the $\psi_{H_j}$ and conversely. The orders $n_j=\abs{H_j}$ are pairwise coprime, so Theorem~\ref{thm:interp}(c) gives the strings of $\psi_{H_1+\dots+H_j}$ for $j=2,\dots,k$ in turn. Conversely, compute the $n_j$ from $\abs H$ and write $\psi_H=\psi''\psi'$ with $\deg\psi'=n_j$. Then $\ker\psi'=H[n_j]=H_j$.

(e) Let $v=\ket{Z,M}$. Write $\varphi:Z\to Z'$ of degree $\ell$ as the string of $j(Z')$ and its matrix at the level $N_*$, and put
\[\op W\ket\ell v=\sum_\varphi\bigl((\ell+1)\abs{\Aut Z'}\bigr)^{-1/2}\ket\ell v\ket\varphi,\qquad\op S\ket\ell v\ket\varphi=\ket\ell(\varphi v)\ket{\varphi^\dagger},\]
and $0$ on the other basis vectors. The coefficient of $\varphi^\dagger$ in $\op W\ket\ell(\varphi v)$ is $((\ell+1)\abs{\Aut Z})^{-1/2}$, so $\op W^*\op S\op W$ is the operator in (e). Lemma~\ref{lem:classical}(b) applies to $\op S$ by (Interpolation): composition with $\varphi^\dagger$ and division by $\ell$ recover $M$. It applies twice to $\op W$. Write each kernel as the least string of an isogeny with this kernel (Lemma~\ref{lem:standard}(c)), append the uniform superposition of the sorted list of these $\ell+1$ strings, which is computed in time $\softO(y)$ by Theorem~\ref{thm:list}, and replace the string by the uniform superposition of its orbit under $\Aut Z'$.

(f) Write $n=\ell_1\cdots\ell_i$ with primes $\ell_j$, and put $n_j=\ell_1\cdots\ell_j$. An abelian group of order $n_j$ has a subgroup of order $n_{j-1}$. So we obtain the sorted list of the strings of the $\psi_H$ with $\abs H=n_j$ from the list for $n_{j-1}$: compose each of its isogenies with the $\ell_j+1$ isogenies of Theorem~\ref{thm:list} from its target, pass to the least strings, and omit repetitions. This takes time $\sigma_1(n_{j-1})\,\softO(\ell_j)=\softO(y)$. Lemma~\ref{lem:classical}(a) gives the map from $\ket n$ to the uniform superposition of the list for $n$, and we compose it with the first operator in (d) by Lemma~\ref{lem:calculus}(e).

Let $v_0$ be the uniform superposition of the integers in $(Y/2,Y]$. The vector $\sum_{\ell\in\cP_Y}((\ell+1)/Y)^{1/2}\proj\ell v_0$ has squared norm at least $1/(2\log_2Y)$ by \eqref{eq:direct-primes}. So the unit vector along it is efficient by Lemma~\ref{lem:classical}(b) and Theorem~\ref{thm:svt}, and its image under the map is $\Psi_Y$. Apply Lemma~\ref{lem:calculus}(c).
\end{proof}

\step{Three kinds of basis vectors.} From now on we identify $\ket{\psi,\kappa}$ with $\ket{\psi,\kappa}_N$ by the conversion of strings. So an isogeny is written in three ways.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
basis vector&degree $n$&level&use\\\midrule
$\ket{\psi,\kappa}_N$&$n<N^2/16$&$N$&the states; transforms at cusps (Section~\ref{sec:V-fractions})\\
$\ket{Z,\kappa,x(\psi)}$&$n\le TNp$&$N>16Tp$&Fourier transform of the residue class (Section~\ref{sec:V-last})\\
$\ket n\ket{Z,M(\psi)}$&$n<N^2/16$, $p\nmid n$&$N$&Brandt operators (Section~\ref{sec:V-stage})\\\bottomrule
\end{tabular}
\end{center}

\subsection{The Fourier transform on isogenies}\label{sec:projector-fourier}
We pass to residue classes, apply $\op F_\kappa$ and return to isogenies. This is the quantum step of Regev's reduction \cite{Regev}, with interpolation on both sides.\keeplead

\begin{lemma}[Fourier transform]\label{lem:fourier}
Let $N$ be a level with $16T^2p<N\le p^2$. The unitary operator $\op F'=\sum_{Z,\kappa}\proj{Z,\kappa}\otimes\op F_\kappa$ on the span of the $\ket{Z,\kappa,x}$ is efficient, $\op F'^*\ket{Z,\kappa,x}=\op F'\ket{Z,\kappa,-x}$, and
\[\op F'\Res_N\Theta_w\nearly\Res_N\Theta_{(Np)^2/w}\qquad\text{if }Np/\sqrt T\le w\le Np\sqrt T .\]
\end{lemma}
\begin{proof}
The operator $\op F'$ is the Fourier transform of $(\Z/N)^4\times\F_p^2$ followed by a linear change of coordinates. So it is efficient by Fact~\ref{fact:circuits} and Lemma~\ref{lem:classical}(a). Put $v=Np/w$ and $w^*=v^2w$. The terms of degree above $TNp$ are negligible for both $w$ and $w^*$, so Corollary~\ref{cor:sums} gives
\[\Res_Ng_Z(w)\nearly\frac{2\sqrt p}w\ket{Z,\kappa_Z}\,\theta(\ii v),\qquad\Res_Ng_Z(w^*)\nearly\frac{2\sqrt p}{v^2w}\ket{Z,\kappa_Z}\,\theta(\ii/v).\]
By \eqref{eq:poisson}, $\op F_{\kappa_Z}\theta(\ii v)=v^{-2}\theta(\ii/v)$. Apply \eqref{eq:projector-overlap}.
\end{proof}
\section{Isogenies of prime degree and Theorem~\texorpdfstring{\ref*{thm:list}}{C}}\label{sec:prime}

We outline the proof of Theorem~\ref{thm:list}. The theorem gives the costs of the Hecke operators $\op C_\ell$ and of the states $\Psi_Y$ in Proposition~\ref{cor:V-encoding}.

The points of order $\ell$ are defined over an extension of $\F_q$ whose degree can be $\ell-1$; see \cite{BDLS,BGLS} for one quotient with a known generator of the kernel. A curve with $(p+1)^2$ points over $\F_q$ is maximal, so the Frobenius map acts on points as the scalar $-p$. This allows us to compute all quotients at once. Informally, the quotient by the $j$-th subgroup is determined by polynomially many sums $\sum_m\zeta^{jm^2}h(m)$, where $\zeta$ is a primitive $\ell$-th root of unity, and the $\ell$ sums for one function $h$ are the $\ell$ coefficients of one polynomial.

The proof is in Section~\ref{sec:S-list}, and it has four steps. By Lemma~\ref{lem:standard} and Theorem~\ref{thm:interp}(a), we may assume that $\ell>T$, and it suffices to compute the targets and the images of the points $R$ of prime order $r\mid N_*$. Let $\varphi:E\to E_\infty$ be an isogeny with kernel $H_\infty$ of order $\ell$, and let $P$ generate $\ker\varphi^\dagger$. Steps 1 to~3 compute the quotients by the other subgroups $H_j$, $j\in\Z/\ell$, from $E_\infty$, $P$ and $M(\varphi)$.

\step{Step 1: the sums \textup{(Proposition~\ref{prop:sum})}.} Over $\C$, take $E=\C/(\Z+\Z\tau)$, $E_\infty=\C/(\Z+\Z\ell\tau)$, $\varphi(z)=\ell z$, $P=\tau$ and $\zeta=\e(1/\ell)$, so that $E/H_j=\C/(\Z+\Z(\tau+2j)/\ell)$. Sorting the terms of the Jacobi theta function $\vartheta(z,\tau)=\sum_{n\in\Z}\e(n^2\tau/2+nz)$ by the class $m$ of $n$ modulo $\ell$, we get
\[\vartheta\Bigl(z,\frac{\tau+2j}\ell\Bigr)=\sum_{0\le m<\ell}\zeta^{jm^2}\,\e\Bigl(\frac{m^2\tau}{2\ell}+mz\Bigr)\,\vartheta(\ell z+m\tau,\ell\tau).\]
So the theta function of $E/H_j$ is a weighted sum of values of the theta function of $E_\infty$ at the points $\varphi(z)+mP$, and $j$ enters only through $\zeta^{jm^2}$. Over $\F_q$, there is a function $F_j$ on $E$ with simple zeros on $H_j\setminus\{0\}$ and simple poles on $H_\infty\setminus\{0\}$, whose values at the points $R$ determine an equation of $E/H_j$ and the images of these points, and
\begin{equation}\label{eq:prime-sum}
F_j(R)=1+\sum_{0<m<\ell}\zeta^{jm^2}h(m).
\end{equation}
Here $h(m)$ is computed from $\xc(mP)$, $\yc(mP)$ and $\sigma(mP)$ by a fixed sequence of polynomially many field operations, with the coordinates of $\varphi R$ among the constants. The number $\sigma(mP)$ is $(-1)^{m-1}\sigma(P)^{m^2}$ times the value at $P$ of the $m$-th division polynomial, and $\sigma(P)$ is an $\ell$-th root of a quotient of two such values. The $\ell$ roots correspond to the $\ell$ subgroups $H_j$, as for radical isogenies \cite{CDV}.

\step{Step 2: $\ell$ sums from one polynomial \textup{(Lemma~\ref{lem:multiples})}.} Raising to the power $q$ maps $\zeta^{m^2}$ to $\zeta^{(pm)^2}$, and the values of $\xc,\yc,\sigma$ at $mP$ to their values at $-pmP$. Hence the ring $\cR=\F_q[X]/(X^\ell-1)$ contains elements with the values $\xc(mP)$ and $\sigma(mP)/\yc(mP)$ at $X=\zeta^{m^2}$, $0<m<\ell$. The operations that compute $h(m)$, carried out once in a quadratic algebra over $\cR\otimes K_r$, give an element $\mathbf h$ with the values $(h(m)+h(-m))/2$ at $\zeta^{m^2}$ and $0$ at the other roots of $X^\ell-1$. Then
\[\sum_{0<m<\ell}\zeta^{jm^2}h(m)=2\ell\cdot(\text{coefficient of $X^{-j}$ in $\mathbf h$})\qquad\text{for all }j\in\Z/\ell .\]
This gives \eqref{eq:prime-sum} for all $j$. The case $j=0$ also evaluates V\'elu's formulas for the group that is generated by a point of order $\ell$.

\step{Step 3: arithmetic in $\cR$ \textup{(Lemmas~\ref{lem:cofactor} to~\ref{lem:scale})}.} A product takes time $\softO(\ell)$, and $a\mapsto a^{q^i}$ permutes the coefficients. So the powers $a^{\lfloor q^i/n\rfloor}$, and the multiples of points by $\lfloor(-p)^i/n\rfloor$, take polynomially many such operations, by a recursion on $i$. They give inverses, random points of order $\ell$, the root $\sigma(P)$ and the elements of Step~2. If $\ell^2$ divides $\abs{\F_q(\zeta)^\times}$, all four steps represent each point of order $\ell$ as a multiple of a point of order $\ell^2$, which gives the root.

\step{Step 4: the isogeny $\varphi$ and the point $P$ \textup{(Lemma~\ref{lem:dual})}.} Let $\varphi$ be the quotient by the group that is generated by a random point of order $\ell$, and let $P$ be the image of a second one. Interpolation writes $\varphi$ as a composite of polynomially many projections and maps that are defined by forms of degree at most $\poly$. So $P$ is computed by polynomially many operations in a quadratic extension of $\F_q(\zeta)$.
\section{The algorithm}\label{sec:V-algorithm}

We fix the parameters, state the algorithm, and deduce Theorems~\ref{thm:A} and~\ref{thm:V} from three theorems, which are proved in Sections~\ref{sec:V-fractions} to~\ref{sec:V-stage}. Convention~\ref{conv:S} applies from now on: small means at most $\poly$, and curves and principally polarized abelian varieties (ppavs) are maximal, that is, their $q$-power Frobenius map is $-p$. Recall that $q=p^2$ and $T=\lceil\log p\rceil^4$. A level is a smooth level, which is a product of distinct small primes, or a modulus (Definition~\ref{def:level}). The Gaussian states of $L_Z$ and $L_s$ are $g_Z(w)$ and $g_s(w)$ (Definition~\ref{def:V-states}).

In the next definition, $Y_j$ and $N^{(j)}$ belong to Step~2, $N_2$ and $w_2$ to Step~3, and $N_3$ and $w_3$ to Steps 4 to~7.\keeplead

\begin{definition}[parameters, choice of the levels]\label{def:V-modulus}
\leavevmode\begin{enumerate}
\item Put $\eta=1/\lceil\log p\rceil$, $t_0=\lceil\log p\rceil^2$ and $C_0=T^2$. Fix levels $N_2,N_3$ and squared widths $w_2=p^{2+o(1)}$, $w_3=p^{4+o(1)}$ with
\begin{equation}\label{eq:V-moduli}
N_2\in[128\,C_0^2p,\,256\,C_0^2p],\quad w_2=t_0N_2p,\quad N_3\in[16\,t_0C_0p^2,\,32\,t_0C_0p^2],\quad w_3=C_0p^2N_3 .
\end{equation}
\item Powers of two $Y_k>\dots>Y_1>Y_0=1$ and levels $N^{(k)},\dots,N^{(1)}$ are defined by descending recursion. Let $Y_k$ be the power of two in $(p/4,p/2]$. For $j=k,k-1,\dots$ let $N^{(j)}$ be a level in $(4\sqrt{Y_j},8\sqrt{Y_j}]$. Let $Y_{j-1}$ be the power of two in this interval if $N^{(j)}>p^{3/\log\log p}$, and $Y_{j-1}=Y_0=1$ otherwise. This defines $k$, the number of runs in Step~2.
\item Algorithm~\ref{alg:V} runs \emph{at smooth levels} if $N_2$, $N_3$ and the levels of Steps 2 and~4 are smooth levels and those of Step~2 are \emph{$T$-rough}, that is, their prime factors exceed $T$. The algorithm runs at smooth levels unless moduli are named.
\item Let $p$ be as in Definition~\ref{def:level}(b) and a square modulo $D'\in\{3,7\}$. The algorithm runs \emph{at moduli} if these levels are moduli and those of Step~2 are powers of two.
\end{enumerate}
\end{definition}
Lemma~\ref{lem:levels} gives the levels in both cases, and Section~\ref{sec:V-filter} gives the reason for $T$-rough levels. Theorems~\ref{thm:V-ring} to~\ref{cor:V-prime} and Proposition~\ref{cor:V-width} hold for both kinds of level. The parameters, encodings and subroutines of Steps 5 and~7 depend on the case (Section~\ref{sec:V-ring}). The other parameters of Steps 2 to~4 are fixed in the proofs of Theorems~\ref{thm:V-gauss} and~\ref{cor:V-prime} and of Proposition~\ref{cor:V-width}(a).

Up to constants, $w_2$ is the least squared width from which Theorem~\ref{thm:V-fractions} leads to a larger one, and $N_3$ is the least level that satisfies its hypotheses for $L_s$. The factor $C_0=\eta^{-8}$ ensures that an interval of Algorithm~\ref{alg:V-fractions} contains at least $\eta^{-2}$ fractions in the mean. The terms of degree at least $t_0w$ of $\Theta_w$, $g_Z(w)$ and $g_s(w)$ are negligible by Corollary~\ref{cor:sums}.

\begin{algorithm}\label{alg:V}
\emph{Input:} $p$ and $A$. \emph{Output:} a basis of $\End(A)$ or a failure symbol, which is returned if an ancilla is not $0$.
\begin{enumerate}[label=\arabic*.]
\item Replace $A$ by the end of a random walk of $O(\log p)$ isogenies of degree $2$.
\item Prepare $\Psi_1$. For $j=1,\dots,k$, map $\Psi_{Y_{j-1}}$ to $\Psi_{Y_j}$ by a \emph{run}, that is, by the circuit of Theorem~\ref{cor:V-prime}, with $c=1/\sqrt6$ and the level $N^{(j)}$.
\item Multiply the degree by primes up to $\Lc{1/\sqrt6}$, by adding subgroups to the kernel, and pass to $\Theta_{w_2}$ by amplitude amplification (Theorem~\ref{thm:V-gauss} with $c=1/\sqrt6$).
\item Change the squared width to $w_3$ (Proposition~\ref{cor:V-width}(a)).
\item Compute and measure $Z$, the line $\F_p\,\dd\psi=\F_ps$ and a quotient $W_s$ of dimension $4$ (Proposition~\ref{prop:V-W}(a)).
\item Map $g_s(w_3)$ to $g_{s'}(w_3)$ with $\Tr(s/s')=0$, and measure an isogeny $\psi'\in L_{s'}$ (Proposition~\ref{cor:V-width}(b)).
\item From $W_s$ and $\psi'$ compute an admissible map from $A$ to a ppav (Definition~\ref{def:cm}), and then $\End(A)$ (Propositions~\ref{prop:V-W}(b), \ref{prop:V-cm}).
\item Transport the ring along the walk of Step~1.
\end{enumerate}
\end{algorithm}
Steps 2 and~3 prepare $\Theta_{w_2}$, and Steps 4 to~7 compute the ring from it:
\[\underbrace{\Psi_1\xrightarrow{\ 2\ }\cdots\xrightarrow{\ 2\ }\Psi_{Y_k}}_{\text{Theorem~\ref{cor:V-prime}}}\ \underbrace{\vphantom{\Psi_{Y_k}}\xrightarrow{\hspace{2.2em}3\hspace{2.2em}}}_{\text{Theorem~\ref{thm:V-gauss}}}\ \underbrace{\Theta_{w_2}\xrightarrow{\ 4\ }\Theta_{w_3}\xrightarrow{\ 5\ }\bigl(W_s,g_s(w_3)\bigr)\xrightarrow{\ 6\ }(W_s,\psi')\xrightarrow{\ 7\ }\End(A)}_{\text{Theorem~\ref{thm:V-ring}}}.\]

We state the three theorems in the order of their proofs, beginning with the last steps. Table~\ref{tab:inputs} names the heuristics and shows where they enter.\keeplead

\begin{theorem}[from the Gaussian state to the ring]\label{thm:V-ring}
Assume Heuristics~\ref{h:primes} and~\ref{h:fractions}, and let Algorithm~\ref{alg:V} run at smooth levels or at moduli. Steps 4 to~7 use polynomially many gates and compute with ppavs of dimension at most $8$. On every input state $\rho$ they return a basis of $\End(A)$ or a failure symbol, and a basis with probability at least $\bra{\Theta_{w_2}}\rho\ket{\Theta_{w_2}}-o(1)$.
\end{theorem}

\begin{theorem}[from a prime degree to the Gaussian state]\label{thm:V-gauss}
Assume Heuristic~\ref{h:interp}, let $c>0$ be algebraic, and let the level $N_2$ in \eqref{eq:V-moduli} be a smooth level or a modulus. There is a circuit of cost $\Lc{\max(c,1/(4c))}$ in space $\Lc c$ that maps $\Psi_{Y_k}$ to $\Theta_{w_2}$ with error $O(\eta^2)$.
\end{theorem}

\begin{theorem}[from one prime degree to the next]\label{cor:V-prime}
Assume Heuristics~\ref{h:primes}, \ref{h:filter} and~\ref{h:round}. Let $c>0$ be algebraic, let $N$ be a level that is $T$-rough or a power of two, let each of $Y,Y'$ be $1$ or a power of two above $p^{1/\log\log p}$, and let
\[p^{1/\log\log p}\le N<p,\qquad Y,Y'<\min(p,N^2/16),\qquad N\le p^{3/\log\log p}\min(Y,Y').\]
For a random curve $A$, there is a circuit of cost $\Lc{\max(3c/2,1/(4c))}$ in space $\Lc c$ that maps $\Psi_Y$ to $\Psi_{Y'}$ with root mean square error $O(1/\log p)$.
\end{theorem}
We take $c$ algebraic so that the parameters can be computed. Theorem~\ref{thm:V-ring} is proved in Sections~\ref{sec:V-fractions} to~\ref{sec:V-ring}, Theorem~\ref{thm:V-gauss} in Section~\ref{sec:V-last}, and Theorem~\ref{cor:V-prime} in Sections~\ref{sec:hecke} and~\ref{sec:V-stage}. Section~\ref{sec:V-special} adds the arithmetic at moduli.

\begin{proof}[Proof of Theorems~\ref{thm:A} and~\ref{thm:V}]
The algorithm runs at smooth levels in Theorem~\ref{thm:A} and at moduli in Theorem~\ref{thm:V}.

\step{Step 1.} Each step of the walk is the quotient by one of the three subgroups of order $2$, chosen uniformly (Lemma~\ref{lem:standard}). By Fact~\ref{fact:curves}(d), the end of the walk is a random curve up to a statistical distance $o(1)$.

\step{Steps 2 and 3.} Put $c=1/\sqrt6$, so that $3c/2=1/(4c)=\sqrt{3/8}$. The arithmetic on curves is that of Proposition~\ref{cor:V-encoding}, which bounds the dimension. We have $Y_j>p^{3/\log\log p}/2$ for $j\ge1$, so $N^{(j)}$ exists by Lemma~\ref{lem:levels}, and
\[Y_{j-1}/64\le(Y_j/64)^{1/2},\qquad Y_{j-1}<Y_j<(N^{(j)})^2/16,\qquad N^{(j)}\le p^{3/\log\log p}\,Y_{j-1}.\]
Hence $k=O(\log\log\log p)$, and Theorem~\ref{cor:V-prime} applies at the levels $N^{(j)}$. The sum of the $k$ errors is $o(1)$, and $\Psi_1$ is efficient by Proposition~\ref{cor:V-encoding}(f). By Theorem~\ref{thm:V-gauss} and Lemma~\ref{lem:V-error}(a), (c), the part $\rho$ of the state after Step~3 on which the ancillas are $0$ satisfies $\mathbb E\bra{\Theta_{w_2}}\rho\ket{\Theta_{w_2}}=1-o(1)$. The two steps use $\Lc{\sqrt{3/8}}$ gates and $\Lc{1/\sqrt6}$ qubits.

\step{Steps 4 to 7.} Apply Theorem~\ref{thm:V-ring}.

\step{Step 8.} For $\varphi:E\to E'$ of degree $2$ we have $\varphi^\dagger\End(E')\varphi\supseteq4\End(E)$, so Lemma~\ref{lem:saturation} with $m=4$ applies at each step of the walk, and Theorem~\ref{thm:interp}(b) gives the matrices of its input. The algorithm of the lemma is repeated until it returns a basis, at most $T$ times. Steps 1 and~8 take polynomial time, in dimension at most $8$ by Remark~\ref{rem:dimension}.
\end{proof}

\begin{remark}[fewer qubits]\label{rem:V-qubits}
With an algebraic $c\in(0,1/\sqrt6]$ in Steps 2 and~3, the same proof gives $\Lc{1/(4c)}$ gates on $\Lc c$ qubits.
\end{remark}

\begin{table}[htb]\centering\small
\caption{The heuristics, the sections that state them, and the steps of Algorithm~\ref{alg:V} and the statements whose proofs apply them. Table~\ref{tab:II-inputs} lists the statements that prove them.}\label{tab:inputs}
\begin{tabular}{@{}cllcl@{}}\toprule
&heuristic&section&steps&applied in\\\midrule
\ref{h:primes}&sums over primes&\ref{sec:tools-primes}&2, 4--7&\ref{lem:classes}, \ref{cor:V-prime}, \ref{lem:V-means}, \ref{prop:eigen}(c), \ref{lem:V-Vtheta}(b)\\
\ref{h:fractions}&fractions in random intervals&\ref{sec:V-fractions}&4, 6&\ref{lem:V-box}\\
\ref{h:interp}&second moment, interpolation&\ref{sec:V-last}&3&\ref{prop:V-last}\\
\ref{h:filter}&second moment, filter&\ref{sec:V-stage}&2&\ref{prop:V-totheta}\\
\ref{h:round}&discretization&\ref{sec:V-stage}&2&\ref{prop:V-totheta}\\\bottomrule
\end{tabular}
\end{table}

\Needspace{11\baselineskip}
\step{The amplifications.} Theorem~\ref{thm:V-extension}, the amplification of Section~\ref{sec:overview-amp}, is applied three times with a function $\op P$ of the degree, in Steps 2 and~3 and in an optimization of Step~5 (Section~\ref{sec:V-factor}), and once to a search (Lemma~\ref{lem:V-search}). The proofs of Theorems~\ref{thm:A} and~\ref{thm:V} use only the first two applications. The other two belong to the counted circuit of Estimate~\ref{est:V}.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
vector $v$&in place of $\proj v$&second moment from&statement\\\midrule
a theta series&filter on Hecke eigenvalues&trace of a commutator&Heuristic~\ref{h:filter}\\
$\Theta_w$&interpolation after a Fourier transform&Ramanujan bound&Heuristic~\ref{h:interp}\\
superposition of the $g_s(w)$&transformation law for $\Gamma_0(p^2)$&Ramanujan bound&Theorem~\ref{thm:V-moment-law}\\\bottomrule
\end{tabular}
\end{center}
\section{The transformation law at cusps}\label{sec:V-fractions}

We construct the circuits of Steps 4 and~6 of Algorithm~\ref{alg:V} (Proposition~\ref{cor:V-width}). Both apply the transformation law to a Gaussian state, on $L_Z$ in Step~4 and from $L_s$ to $L_{s'}$ in Step~6.

Informally, the argument is as follows. After the Fourier transform of Lemma~\ref{lem:fourier}, the degree is computed from the residue class $(M(\psi),\dd\psi)$, which determines it modulo $Np$. So the lemma treats the squared widths that differ from $Np$ by a factor of at most $\sqrt T$. On $L_s$ only the matrix is transformed, and its determinant gives the degree only modulo $N$. For $L_s$ and for larger squared widths we keep the register of the degree, whose Fourier transform evaluates the theta series on a horizontal line (Section~\ref{sec:overview-ring}). The transformation law relates the values near a cusp, a fraction with denominator $c$, to the values near another such fraction, and it exchanges the squared widths $w$ and $(cNp)^2/w$. So we round the real part of each point of the line to a superposition of nearby fractions, as in Jutila's variant of the circle method \cite{Jut}.

We state the law on $L_s$ and the circuit (Algorithm~\ref{alg:V-fractions}), which treats both lattices at once. Heuristics~\ref{h:primes} and~\ref{h:fractions} give the mean and the variance of the number of fractions in an interval, and Theorem~\ref{thm:V-fractions} bounds the error.

\begin{proposition}[change of width, second isogeny]\label{cor:V-width}
Assume Heuristics~\ref{h:primes} and~\ref{h:fractions}, and let $w\in[w_3/2,w_3]$ be held in a register.
\begin{enumerate}
\item There is a circuit of polynomial cost that maps $\Theta_{w_2}$ to $\Theta_w$ with error $O(\eta^2\log\log p)$.
\item There is a circuit of polynomial cost that maps $g_s(w)$ to $g_{s'}(w)$ with error $O(\eta^2)$ for all $Z$, $s$ and $s'$ with $\Tr(s/s')=0$.
\end{enumerate}
\end{proposition}

\subsection{The transform at cusps}

On $L_Z$ the law is Theorem~\ref{thm:theta}(b). On $L_s$ it takes the following form, which leads to the theta series of $L_{s'}$.\keeplead

\begin{lemma}[transformation law on $L_s$]\label{lem:V-law}
Let $N$ be prime to $p$, put $\theta_s(\tau)=\sum_{\psi\in L_s}\e(\tau\deg\psi/N)\ket{M(\psi)}$, and let $\Tr(s/s')=0$. Let $c\ge1$ be prime to $Np$, $p^2ad\equiv1\pmod c$ and $\re z>0$. With bars for inverses modulo $N$,
\[\op U\theta_s\Bigl(-\frac dc+\ii z\Bigr)=\frac1{(pcz)^2}\,\theta_{s'}\Bigl(\frac ac+\frac\ii{p^2c^2z}\Bigr),\quad\op U\ket M=\frac1{N^2}\sum_{M'}\e\Bigl(\frac{\bar c\,(a\det M'-\bar p\ip M{M'}+d\det M)}N\Bigr)\ket{M'}.\]
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:theta}(b) to $\gamma=\mat{pa}*c{pd}$ and $p\tau$. Here $-\omega(\gamma)$ is the tensor product of $\op U$ and a Fourier transform of $\F_q$, which maps the indicator function of $\F_ps$ to that of $\F_ps'$.
\end{proof}

We treat the two parts of Proposition~\ref{cor:V-width} at once, with the following notation.
\begin{enumerate}
\item \emph{The case of $L_Z$.} Put $N_0=Np$, $p_0=1$, $\op U=-\omega\mat a*cd$, $\theta_{\rm in}=\theta_{\rm out}=\theta$ and $g=g'=g_Z$.
\item \emph{The case of $L_s$.} Put $N_0=N$, $p_0=p$, $\theta_{\rm in}=\theta_s$, $\theta_{\rm out}=\theta_{s'}$, $g=g_s$ and $g'=g_{s'}$.
\end{enumerate}

\begin{algorithm}[transform at cusps]\label{alg:V-fractions}
\emph{Parameters:} a level $N$, squared widths $w,w'$, and independent uniform $\alpha,\alpha'\in[0,1)$ with $\lceil\log p\rceil^2$ bits. Put
\[v=N_0/w,\qquad v'=N_0/w',\qquad K=1/(p_0\sqrt{vv'}),\qquad G=\lceil1/(\eta v)\rceil .\]
Put $\alpha_u=\alpha+u/G$ and $I_u=[\alpha_u-\frac1{2G},\alpha_u+\frac1{2G})$ for $0\le u<G$, and define $G',\alpha'_u,I'_u$ in the same way. Let $\mathcal Q$ be the set of the fractions whose denominator is a prime $c\nmid Np$ with $\abs{c-K}\le\eta K/2$.
\begin{enumerate}[label=(\roman*)]
\item Project onto the $\ket{\psi,\kappa}_N$ of degree $n<\min(N^2/16,GN_0)$, and append $\dd\psi$ in the case of $L_Z$. Map $\ket n$ to $G^{-1/2}\sum_{u<G}\e(\alpha_un/N_0)\ket u$, by the Fourier transform of $\lfloor n/N_0\rfloor$ and phases.
\item Replace $\ket u$ by the uniform superposition of the $\ket{c,d}$ with $-d/c\in\mathcal Q\cap I_u$ (Lemma~\ref{lem:V-box}).
\item Apply $\op U$ for the $a$ with $p_0^2ad\equiv1\pmod c$ and $a/c\in\bigcup_uI'_u$, and replace $d$ by $-a$.
\item Apply the inverses of (ii) and~(i) for $G'$, $\alpha'_u$ and $I'_u$.
\end{enumerate}
\end{algorithm}
Up to scalars and errors, parts (i) to~(iv) are the maps
\[g(w)\ \mapsto\ \sum_u\ket u\,\theta_{\rm in}(\alpha_u+\ii v)\ \mapsto\ \sum_{c,d}\ket{c,d}\,\theta_{\rm in}\bigl(-\tfrac dc+\ii v\bigr)\ \mapsto\ \sum_{c,a}\ket{c,-a}\,\theta_{\rm out}\bigl(\tfrac ac+\ii v'\bigr)\ \mapsto\ g'(w').\]
For the denominator $K$, the transformation law exchanges the imaginary parts $v$ and $v'$. The intervals have length about $\eta v$, so rounding $\alpha_u$ and $K$ changes the coefficients by terms of order $\eta$, whose mean is $O(\eta^2)$.

Part (ii) gives all fractions almost the same amplitude if most intervals $I_u$ contain almost the same number of them. Since the shift $\alpha$ is random, it suffices to bound a variance.\keeplead

\begin{heuristic}[fractions in random intervals]\label{h:fractions}
Let $N$ be a level, $K\ge C_0/2$ and $\delta>0$, and let $\mathcal Q$ be the set of the fractions whose denominator is a prime $c\nmid Np$ with $\abs{c-K}\le\eta K/2$. For uniformly distributed $\alpha\in[0,1)$, the variance of $\abs{\mathcal Q\cap[\alpha,\alpha+\delta)}$ is at most $1+2\eta$ times its mean $\delta\abs{\mathcal Q/\Z}$.
\end{heuristic}
The fractions with one denominator $c$ are equally spaced, apart from a gap at each integer, so the variance of their number is at most its mean. The numbers for different primes are almost uncorrelated, by the Chinese remainder theorem. So the variance of the sum is at most about its mean, as for a Poisson variable. For the proof see Lemma~\ref{lem:V-variance}.

\begin{theorem}[cost and error of the transform at cusps]\label{thm:V-fractions}
Assume Heuristics~\ref{h:primes} and~\ref{h:fractions}. In the case of $L_Z$ and in the case of $L_s$, let $N\le p^3$ be a level and $C_0p_0^2N_0/2\le w,w'\le N^2/(16t_0)$. Algorithm~\ref{alg:V-fractions} and its inverse have polynomial cost, and they map $g(w)$ to $g'(w')$ and back with error $O(\eta^2)$.
\end{theorem}
The proof is in Section~\ref{sec:V-fractions-proof}. The lower bound on the squared widths makes the mean number of fractions in an interval exceed $\eta^{-2}$, and the variance is at most twice the mean by Heuristic~\ref{h:fractions}.

\begin{proof}[Proof of Proposition~\ref{cor:V-width}]
Part (b) is the case $N=N_3$, $w'=w$ of Theorem~\ref{thm:V-fractions}. In (a) each transform squares $w/p^2$, up to a factor $\poly$. A squared width $w^\circ<C_0pN_3$ is changed to $\min(N^2/(16t_0),C_0pN_3)$ at a level $N$ with $C_0pN\le w^\circ\le2C_0pN$ (Lemma~\ref{lem:levels}). The number $N/(32t_0C_0p)$ is at least $2$ for $w^\circ=w_2$ by \eqref{eq:V-moduli}, and it is at least squared in each step. The last transform is at $N_3$. Apply Lemma~\ref{lem:V-error}(a), (b) and \eqref{eq:projector-overlap}.
\end{proof}

\subsection{The error of the transform}\label{sec:V-fractions-proof}

We prove Theorem~\ref{thm:V-fractions}, in the notation of Algorithm~\ref{alg:V-fractions}. Lemma~\ref{lem:V-means} gives the number of the fractions, and Lemma~\ref{lem:V-box} gives the circuit of part~(ii). Then we compute the mean of the block up to $O(\eta^2)$. The functions of $\alpha,\alpha'$ below are smooth outside $p^{O(1)}$ points, with derivatives $p^{O(1)}$. So we may take $\alpha,\alpha'$ uniformly distributed in $[0,1)$, up to a negligible error.

\begin{lemma}[the number of fractions]\label{lem:V-means}
Assume Heuristic~\ref{h:primes}, and let $N\le p^3$ and $C_0/2\le K\le p^{O(1)}$. Then $\abs{\mathcal Q/\Z}=(1+O(\eta))\,\eta K^2/\log K$, and the mean of $K^2/c^2$ over $\mathcal Q/\Z$ is $1+O(\eta^2)$.
\end{lemma}
\begin{proof}
By Heuristic~\ref{h:primes}(a) for $\mathfrak n=1$ there are $\int_2^x\dd t/\log t+O(\sqrt x\log x)$ primes up to $x$, and $O(\log p)$ of them divide $Np$. Since $C_0\ge\eta^{-8}$, partial summation gives both claims.
\end{proof}

Informally, the pairs $(c,d)$ for one interval lie in a box in $\Z^2$ with $O(\log K)$ times as many points, so amplitude amplification gives their superposition.\keeplead

\begin{lemma}[superposition of the fractions in an interval]\label{lem:V-box}
Under the hypotheses of Theorem~\ref{thm:V-fractions} put $X_u=\abs{\mathcal Q\cap I_u}$ and $\bar X=\abs{\mathcal Q/\Z}/G$. There are numbers $\phi_u\in[0,1]$, which depend only on $\alpha_u$ modulo $1$, such that the operator $\sum_u\sum_{-d/c\in\mathcal Q\cap I_u}\phi_uX_u^{-1/2}\ket{c,d}\bra u$ is efficient and $\mathbb E\,\phi_u(X_u/\bar X)^{1/2}=1-O(\eta^2)$.
\end{lemma}
\begin{proof}
\step{Step 1: the counts.} Put $\mathrm a=\eta K^2/G$. The bounds on $w,w'$ give $K\ge C_0/2$ and $\mathrm a\ge\eta^2/(2p_0^2v')\ge\eta^2C_0/4$. Lemma~\ref{lem:V-means} gives $\bar X=(1+O(\eta))\,\mathrm a/\log K\ge\eta^{-2}$. By Heuristic~\ref{h:fractions}, $\mathbb EX_u=\bar X$ and $\operatorname{Var}X_u\le(1+2\eta)\bar X$.

\step{Step 2: a box.} For the norm $\abs{(c,d)}^2=(c/\eta K)^2+((d+\alpha_uc)G/K)^2$ the lattice $\Z^2$ has covolume $1/\mathrm a$. Let $b_1,b_2$ be a Gauss reduced basis, computed from the fractional part of $\alpha_u$, so that $\abs{b_1}\le\abs{b_2}$ and $\abs{b_1}\abs{b_2}\le2/(\sqrt3\,\mathrm a)$. Let $\mathcal B_u$ be the set of the lattice points whose coordinates differ from those of $(K,-\alpha_uK)$ by at most $\mathrm a\abs{b_2}$ and $\mathrm a\abs{b_1}$. By Cramer's rule it contains the lattice points at distance at most $1$, among them the $(c,d)$ with $-d/c\in\mathcal Q\cap I_u$. If $\abs{b_1}\ge1/\mathrm a$, then $\abs{\mathcal B_u}\le9\mathrm a^2\abs{b_1}\abs{b_2}\le11\mathrm a$. Otherwise $\abs{d+\alpha_uc}<1/(\eta K)$ for some $d$ and $0<c<\eta K/\mathrm a$, which has probability at most $2/\mathrm a$.

\step{Step 3: the circuit.} The operator $\sum_u\proj u\otimes\sum\abs{\mathcal B_u}^{-1/2}\ket{c,d}\bra0$, over the same $(c,d)$, is efficient by Lemma~\ref{lem:classical}, and its singular values are the $(X_u/\abs{\mathcal B_u})^{1/2}$. Apply Lemma~\ref{lem:sign} with $\Delta=1/(14\sqrt{\log K})$ and a negligible error, and uncompute $u$. Then $\phi_u\nearly1$ if $\abs{b_1}\ge1/\mathrm a$ and $t=X_u/\bar X\ge1/16$. The function $\frac{1+t}2-0.61\,(t-1)^2$ is at most $\sqrt t$, and it is negative for $t<1/16$. On the event $\abs{b_1}<1/\mathrm a$ we use $\sqrt t\le1+\abs{t-1}$ and the Cauchy--Schwarz inequality. Hence
\begin{equation}\label{eq:V-counts}
1-\mathbb E\,\phi_u\sqrt t\le0.61\operatorname{Var}t+\frac2{\mathrm a}+\Bigl(\frac2{\mathrm a}\operatorname{Var}t\Bigr)^{1/2}\le\Bigl(0.61+\frac2{\sqrt{\log K}}\Bigr)\frac{1+2\eta}{\bar X},
\end{equation}
up to a negligible term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V-fractions}]
The cost is polynomial by Proposition~\ref{cor:V-encoding}(a), (c), Fact~\ref{fact:circuits} and Lemmas~\ref{lem:classical} and~\ref{lem:V-box}, also if $w$ and $w'$ are held in registers. The inverse circuit has the same form, with the transformation law for $\op U^*$. So it suffices to bound $(\mathbb E\op B)g(w)-g'(w')$ for the block $\op B$. Roman numerals refer to the parts of Algorithm~\ref{alg:V-fractions}, and primed letters to part~(iv).

\step{The amplitudes.} Let $x=-d/c$ be uniformly distributed in $\mathcal Q/\Z$, and put $\phi=\phi_u(\bar X/X_u)^{1/2}$ for the $I_u$ that contains $x$. For given $\alpha$ the index $u$ has probability $X_u/(G\bar X)$. So $\mathbb E\phi^2\le1$, and $\mathbb E\phi=\mathbb E\,\phi_0(X_0/\bar X)^{1/2}=1-O(\eta^2)$ by Lemma~\ref{lem:V-box}. Hence $\mathbb E(\phi-1)^2\le2(1-\mathbb E\phi)=O(\eta^2)$. The map $x\mapsto a/c$ permutes $\mathcal Q/\Z$, so the same holds for $\phi'$. By the Cauchy--Schwarz inequality, $\mathbb E(\phi\phi'-1)=O(\eta^2)$ and $\mathbb E\abs{\phi\phi'-1}=O(\eta)$.

\step{The states.} By Corollary~\ref{cor:sums}, the coefficients of $g(w)$ and $g'(w')$ have the constant factors $\nearly\gamma_0v$ and $\gamma_0v'$ with $\gamma_0=2\sqrt{pp_0}/N_0$, the terms of degree above $N^2/16\ge t_0\max(w,w')$ are negligible, and those above $GN_0\ge w/\eta$ and $G'N_0\ge w'/\eta$ have norm $O(\eta^2)$. Put $t=(\alpha_u-x)/v$, $t'=(\alpha'_{u'}-a/c)/v'$ and $k=K^2/c^2$, so that $\alpha_u+\ii v=x+\ii v(1-\ii t)$ and $1/(p_0^2c^2v)=kv'$. Up to $O(\eta^2)$, the coefficient of the basis vector of the fraction is $\phi\abs{\mathcal Q/\Z}^{-1/2}\gamma_0$ times
\[v\,\theta_{\rm in}\bigl(x+\ii v(1-\ii t)\bigr)\quad\text{after (ii)},\qquad\frac{kv'}{(1-\ii t)^2}\,\theta_{\rm out}\Bigl(\frac ac+\frac{\ii kv'}{1-\ii t}\Bigr)\quad\text{after (iii)},\]
by Theorem~\ref{thm:theta}(b) and Lemma~\ref{lem:V-law}. Part (iv) replaces the fraction by $\phi'\abs{\mathcal Q/\Z}^{-1/2}\sum\e(-\alpha'_{u'}n'/N_0)\ket{n'}$, and it keeps the strings of isogenies of degree below $N^2/16$. Such an isogeny is determined by its matrix, so only $n'=\deg\psi$ remains in the term of $\psi$.

\step{The mean.} Put $y=2\uppi n'/w'$. By the formulas for the states, $(\mathbb E\op B)g(w)$ is obtained from $g'(w')$ by multiplying the terms of degree $n'$ by $\mathbb E[\phi\phi'\Phi]$, where
\[\Phi=\frac k{(1-\ii t)^2}\exp\Bigl(y-\ii yt'-\frac{yk}{1-\ii t}\Bigr)=1+(1-y)(k-1)+\ii(2-y)t-\ii yt'+O\bigl(\eta^2(1+y)^2e^{y/2}\bigr).\]
For fixed $x$ the numbers $t,t'$ are uniformly distributed in symmetric intervals of length at most $\eta$, and $\mathbb Ek=1+O(\eta^2)$ by Lemma~\ref{lem:V-means}. We have $\phi\phi'\Phi-1=(\Phi-1)+(\phi\phi'-1)+(\phi\phi'-1)(\Phi-1)$, so $\mathbb E[\phi\phi'\Phi]=1+O(\eta^2(1+y)^2e^{y/2})$ by the bounds for the amplitudes. The squared coefficients of $g'(w')$ are proportional to $e^{-2y}$, and Corollary~\ref{cor:sums} bounds the sum.
\end{proof}

The following remark is used only in Section~\ref{sec:V-others}.\keeplead

\begin{remark}[the constants]\label{rem:V-fractions-constants}
Let $\eta$ and $C_0$ be arbitrary with $K\ge2^{27}$ and $\eta\sqrt K\ge\log^2K$. By the Riemann hypothesis for Dirichlet $L$-functions \cite{GRHLean}, the error term in the number of primes is at most $\sqrt x\log x/(8\uppi)$ \cite{Schf}. So $\bar X\log K/\mathrm a$ lies in $[0.9,1.1]$, which suffices for \eqref{eq:V-counts} together with Lemma~\ref{lem:V-variance}, and $\delta_K=\mathbb Ek-1-\eta^2/12$ has absolute value at most about $\eta^2/(6\log K)+\log^2K/(2\uppi\sqrt K)$. The number $y$ has the density $4ye^{-2y}$. To second order, and with $\mathbb E(k-1)^2\approx\eta^2/3$, we have $\mathbb E\Phi-1=\eta^2(y^2-2y-2)/12+(1-y)\delta_K$, and the mean of $\abs{\Phi-1}^2$ is $5\eta^2/12$. So the error in Theorem~\ref{thm:V-fractions} is at most $\bigl(0.48\,\eta+(1-\mathbb E\phi)^{1/2}+(1-\mathbb E\phi')^{1/2}\bigr)^2+0.71\abs{\delta_K}$ to second order.
\end{remark}
\section{Oriented abelian varieties}\label{sec:cm}

We compute $\OO=\End(A)$ from a map of $A$ into an abelian variety $U$ with an action of $\Z[\sqrt{-D}]$ (Theorem~\ref{thm:cm}). At smooth levels this is the second part of Step~7 of Algorithm~\ref{alg:V}. The section is classical and uses only Section~\ref{sec:tools} and Proposition~\ref{prop:residues}, and in Section~\ref{sec:II-one} also Fact~\ref{fact:dirichlet}.

The integer $D$ is small (Lemma~\ref{lem:classes}(a)). Informally, a scalar tangent map then gives a lattice of small determinant. For a curve $E_0$, the dual lattice of $\Hom(E_0,U)$ is $p^{-1}$ times the kernel of the tangent map $v\mapsto\dd v$. Let $\sqrt{-D}$ act on $E_0$ and on $U$, by the same scalar on tangent vectors. On the sublattice of the maps that commute with $\sqrt{-D}$, the kernel of the tangent map consists of the multiples of $p$, so the factor $p^{-1}$ cancels. Hence this lattice has generators of small polarized degree, and the reflections in them give endomorphisms of $U$, which are found by exhaustive search. Their composites with $A\to U$ and its adjoint generate, with $1$, a group that contains $4Dp^i\OO$ for some $i$, and $\OO$ is its saturation.

Section~\ref{sec:cm-data} states the theorem, Section~\ref{sec:cm-one} obtains its input from skew endomorphisms with a scalar tangent map, and Section~\ref{sec:cm-lattice} gives the proof. Section~\ref{sec:II-one} applies the theorem to a curve with one given endomorphism (Theorem~\ref{thm:C}) and to vectorization (Corollary~\ref{cor:vector}).

\subsection{Maps into oriented varieties}\label{sec:cm-data}

Every homomorphism $v$ from a curve to a ppav has a polarized degree, because $v^\dagger v$ is its own dual.\keeplead

\begin{definition}[orientation, admissible map]\label{def:cm}
Let $U$ be a maximal ppav of dimension $g$.
\begin{enumerate}
\item An endomorphism $J$ of $U$ is \emph{skew} if $J^\dagger=-J$. An \emph{orientation} of $U$, by the order $\Z[\sqrt{-D}]$, is a skew endomorphism $J$ with $J^2=-D$. It has \emph{signature $(g,0)$} if $\dd J$ is a scalar.
\item An \emph{admissible map} from $A$ to $U$ is a homomorphism $\iota:A\to U$ such that $(\iota,J\iota):A^2\to U$ is injective on points for some orientation $J$ of signature $(g,0)$.
\item An admissible map is input and output as a theta model of $U$, a smooth level $N>p^3(\iota^\dagger\iota)^2$ and the values of $\iota$ at the canonical bases of the groups $A[r]$, $r\mid N$.
\end{enumerate}
\end{definition}
The polarized degree of $\iota$ may be divisible by $p$, as in Section~\ref{sec:V-ring}. The bound in (c) exceeds $p^2$ and the degrees of the maps $\iota^\dagger\alpha\iota$ for $\alpha\in\End(U)$ of polynomial polarized degree.

\step{The curve $E_0$.} Since $p$ is inert in $\Q(\sqrt{-D})$, this field embeds in $\OO\otimes\Q$ \cite[Proposition~14.6.7]{Voi}. So some maximal curve $E_0$ has an orientation $J_0$, by Fact~\ref{fact:curves}(a). In this section it is used only in proofs. For $p\equiv3\pmod4$ we have $D=1$ and $j(E_0)=1728$.

The role of the signature is seen on the lattice of oriented homomorphisms, that is, of the maps $v:E_0\to U$ with $Jv=vJ_0$. For $D=1$, the orientation $\mat0{-1}10$ of $A^2$ has a tangent map with two different eigenvalues. The lattice consists of the pairs $(u,-uJ_0)$ with $u\in\Hom(E_0,A)$, and its determinant is $16p^2$. If $\dd J$ is the scalar $\dd J_0$, then the determinant is bounded in terms of $D$ and $g$. This is Proposition~\ref{lem:cm-short}, a weak form of the description of such varieties by unimodular Hermitian modules \cite[Definition~4.8, Theorems~4.9 and~4.11]{RobM}.

\begin{theorem}[from an admissible map to the ring]\label{thm:cm}
Assume Heuristic~\ref{h:primes}\textup{(a)}. There is a probabilistic polynomial-time algorithm that returns a basis of $\End(A)$ or a failure symbol on every input, and a basis with probability at least $2/3$ if the input is an admissible map from $A$ to a maximal ppav of dimension $O(1)$.
\end{theorem}
The proof is in Section~\ref{sec:cm-lattice}. It uses the heuristic only for the bound $D\le T$ of Lemma~\ref{lem:classes}(a).

\subsection{From one endomorphism to an admissible map}\label{sec:cm-one}

Lemma~\ref{lem:Jone} treats the case in which an endomorphism of $A$ is given, and Section~\ref{sec:V-ring} adapts it to the case in which none is given. Lemma~\ref{lem:cm-quotient} is used in both cases.

A skew $\nu\in\OO$ has $(\dd\nu)^p=-\dd\nu$ by Proposition~\ref{prop:residues}(c). So
\[\nu^{(p)}=\Fr\,\nu\,\Fr^{-1}\in\End(A^{(p)})\]
satisfies $\dd(-\nu^{(p)})=\dd\nu$, while $\dd\Fr=\dd\Ver=0$. Hence for an integer $b$ the matrix $J(b\nu,\alpha)$ in \eqref{eq:finish-one} has a scalar tangent map, and its square is $-(b^2\deg\nu+pm)$ if $\alpha^\dagger\alpha=m$, where the adjoint $\alpha^\dagger$ of an integer matrix is its transpose (Section~\ref{sec:tools-ppav}). By Zarhin's trick every $m\ge0$ occurs. If $\dd\nu\ne0$, then $-\deg\nu\equiv(\dd\nu)^2$ is not a square modulo $p$, and neither is $-D$. So we can arrange that the square of $J(b\nu,\alpha)$ is $-DN^2$ for a smooth level $N$, and we pass to a quotient on which the endomorphism becomes divisible by $N$ (Lemma~\ref{lem:cm-quotient}).

For $y\in\Z^4$, let $[y]\in M_4(\Z)$ be the matrix of left multiplication by the Lipschitz quaternion $y_0+y_1\qi+y_2\qj+y_3\qk$. The norm is multiplicative, so
\begin{equation}\label{eq:finish-I}
[y]^\dagger[y']+[y']^\dagger[y]=[y][y']^\dagger+[y'][y]^\dagger=2\,y\cdot y'.
\end{equation}
In particular $[y']^\dagger[y]$ has the diagonal entries $y\cdot y'$, and $[y]$ is skew if $y_0=0$. For an endomorphism of a product with first factor $A$, the index $11$ denotes the entry from $A$ to $A$.

\begin{lemma}[skew matrices with scalar tangent map]\label{lem:Jone}
For a skew $\nu\in\OO$ and $\alpha\in M_4(\Z)$, the element
\begin{equation}\label{eq:finish-one}
J(\nu,\alpha)=\begin{pmatrix}\nu&-\alpha^\dagger\Ver\\\Fr\,\alpha&-\nu^{(p)}\end{pmatrix}\in\End\bigl(A^4\times(A^{(p)})^4\bigr)
\end{equation}
is skew, and its tangent map is the scalar $\dd\nu$. For $y,y'\in\Z^4$, the elements $J=J(\nu,[y])$ and $J'=J(0,[y'])$ satisfy
\[J^2=-\deg\nu-p\,y\cdot y,\qquad JJ'+J'J=-2p\,y\cdot y',\qquad J'_{11}=0,\qquad(J'J)_{11}=-p\,y\cdot y'.\]
\end{lemma}
\begin{proof}
The claim on the tangent map follows from $\dd(-\nu^{(p)})=\dd\nu$ and $\dd\Fr=\dd\Ver=0$. The off-diagonal blocks of $J^2$ and $JJ'+J'J$ vanish since $\Fr\,\nu=\nu^{(p)}\Fr$ and $\nu\Ver=\Ver\,\nu^{(p)}$. The diagonal blocks follow from $\Ver\,\Fr=p$, $\Fr\,\Ver=p$ and \eqref{eq:finish-I}.
\end{proof}
In the next lemma, $J'$ gives the maximal isotropy and the injectivity in Definition~\ref{def:cm}(b). The isogeny $\Phi$ and the denominator $p$ are used in Section~\ref{sec:V-ring}.\keeplead

\begin{lemma}[descent of a skew endomorphism]\label{lem:cm-quotient}
Let $V$ be a product of maximal curves with first factor $A$, let $N$ be a smooth level, and let $\Phi:V\to W$ be a $p^e$-isogeny of maximal ppavs, $e\ge0$. Let $J\in\End(V)\otimes\Z[1/p]$ and $J'\in\End(V)$ be skew with
\begin{equation}\label{eq:cm-relations}
J^2=-DN^2,\qquad JJ'+J'J=-2p,\qquad J'_{11}=0,\qquad(J'J)_{11}=-p,
\end{equation}
and let $\Phi J\Phi^{-1}$ be an endomorphism of $W$ whose tangent map is a scalar. Then $H=\Phi J(V[N])$ is maximal isotropic in $W[N]$. If $\varphi:W\to U$ is the quotient by $H$, then the restriction of $\varphi\Phi$ to $A$ is an admissible map.
\end{lemma}
\begin{proof}
\step{Maximal isotropy.} The integer $2p$ is invertible modulo $N$. Apply Lemma~\ref{lem:K} to $J$ and $J'/(2p)$, and use that $\Phi$ is bijective on the $N$-torsion and raises $e_N$ to the power $p^e$.

\step{The orientation.} Put $J_W=\Phi J\Phi^{-1}$, so that $H=J_W(W[N])$. The map $\varphi J_W/N$ is a homomorphism, and it vanishes on $H$ because its product with $J_W$ is $-DN\varphi$. So $J_U=\varphi J_W\varphi^{-1}/N$ is an endomorphism of $U$. It is an orientation with a scalar tangent map, since $\varphi\Phi$ has a polarized degree and $\dd\varphi$ is invertible.

\step{Injectivity.} Let $\iota,\iota'$ be the restrictions of $\varphi\Phi$ and $\varphi\Phi J'$ to $A$. Then $\iota'^\dagger\iota=-Np^eJ'_{11}=0$ and $\iota'^\dagger J_U\iota=-p^e(J'J)_{11}=p^{e+1}$. So $\iota'^\dagger J_U$ and $\iota'^\dagger$ map $\iota P+J_U\iota Q$ to $p^{e+1}P$ and $p^{e+1}Q$, and $A$ has no point of order $p$.
\end{proof}
For $\Phi=1$, the two lemmas and Theorem~\ref{thm:cm} give the ring from one endomorphism $\beta$ such that $p$ is inert in $\Q(\beta)$ (Theorem~\ref{thm:C}, proved in Section~\ref{sec:II-one}).

\subsection{The Hermitian lattice}\label{sec:cm-lattice}

Let $U$ be a maximal ppav of dimension $g$. The group $\cM=\Hom(E_0,U)$ is a positive definite lattice for the form $\ip v{v'}=v^\dagger v'+v'^\dagger v\in\Z$, and $\ip vv$ is twice the polarized degree of $v$. By Fact~\ref{fact:ppav}(e), $U$ is a product of maximal curves, and $\lambda_U$ is the composite of an automorphism of this abelian variety and the product polarization. So Proposition~\ref{prop:residues}(b) and~(d) extend to $\cM$, which has rank $4g$:
\begin{equation}\label{eq:cm-M}
\cM/\ell\cM\cong\Hom(E_0[\ell],U[\ell])\ \ (\ell\ne p),\qquad\cM/\cM^\circ\cong\F_q^g,\qquad\text{the dual lattice of $\cM$ is $p^{-1}\cM^\circ$,}
\end{equation}
where $\cM^\circ$ is the kernel of the tangent map. On the sublattice $\cM^+$ below, $v^\dagger v'$ is a Hermitian form with values in $\Q(J_0)$.

\begin{proposition}[generators of bounded polarized degree]\label{lem:cm-short}
Let $J$ and $J_0$ be orientations of a maximal ppav $U$ of dimension $g$ and of a maximal curve $E_0$, and let $\dd J$ be the scalar $\dd J_0$. Then the dual lattice of
\[\cM^+=\{v\in\Hom(E_0,U):Jv=vJ_0\}\]
is contained in $(2D)^{-1}\cM^+$, and $\cM^+$ is generated by its elements of polarized degree at most $4g^2D^2$.
\end{proposition}
\begin{proof}
The map $v\mapsto JvJ_0^{-1}$ is an isometric involution of $\cM\otimes\Q$. Right multiplication by a nonzero endomorphism of $E_0$ that anticommutes with $J_0$ exchanges its two eigenspaces. So $\cM^+$ has rank $2g$, and $\pi(v)=Dv-JvJ_0$ is $2D$ times the orthogonal projector onto $\cM^+\otimes\Q$.

\step{The dual lattice.} The map $\pi$ sends $\cM$ into $\cM^+$, and $\dd\pi(v)=2D\,\dd v$ because $\dd J=\dd J_0$. Hence the tangent map sends $\cM^+$ onto $\F_q^g$, with kernel $p\cM^+$ since this sublattice has index $p^{2g}$. The dual lattice of $\cM^+$ is the projection $(2Dp)^{-1}\pi(\cM^\circ)$ of the dual lattice of $\cM$, and $\pi(\cM^\circ)\subseteq p\cM^+$.

\step{Generators.} The nonzero vectors of the dual lattice satisfy $\ip vv\ge2/(2D)^2$. By the transference theorem \cite[Theorem~2.2]{Ban}, the covering radius of $\cM^+$ is at most $\sqrt2\,gD$. A lattice is generated by its vectors of length at most twice the covering radius, since a longer vector $v$ is $v'+(v-v')$ for a lattice vector $v'$ closest to $v/2$.
\end{proof}

Reflections in the generators of Proposition~\ref{lem:cm-short} give endomorphisms of $U$ whose polarized degree is bounded in terms of $g$ and $D$.\keeplead

\begin{lemma}[a subgroup of finite index]\label{lem:cm-index}
Let $\iota:A\to U$ be an admissible map and $g=\dim U$. Let $\cE$ be the set of the endomorphisms of $U$ of odd polarized degree $r\le r_0=2^9g^4D^5$. The group $\OO'$ generated by $1$ and the $\iota^\dagger\alpha\iota$, $\alpha\in\cE$, contains $4Dp^i\OO$ for some $i$.
\end{lemma}
\begin{proof}
Let $J$ be as in Definition~\ref{def:cm}(b), choose the sign of $J_0$ so that $\dd J_0=\dd J$, and let $\Z\cE$ be the group generated by $\cE$. A skew $S\in\End(U)$ with $S^2=-t$ and $t+4\le r_0$ lies in $\Z\cE$, because $1\in\cE$ and one of $1+S$, $2+S$ has odd polarized degree.

\step{Reflections.} Let $v\in\cM^+$ have polarized degree $m$. The endomorphism $m-2vv^\dagger$ is self-adjoint with square $m^2$, and it commutes with $J$ because $Jvv^\dagger=vJ_0v^\dagger=vv^\dagger J$. So $J(m-2vv^\dagger)$ is skew with square $-Dm^2$. For $m\le16g^2D^2$ it lies in $\Z\cE$, and so do $J$ and $2Jvv^\dagger$. This applies to the generators in Proposition~\ref{lem:cm-short} and to the sums of two of them. By bilinearity $2J(vv'^\dagger+v'v^\dagger)\in\Z\cE$ for all $v,v'\in\cM^+$. With $v'J_0$ in place of $v'$ this element is $2D(vv'^\dagger-v'v^\dagger)$.

\step{Restriction to $A$.} For primes $\ell\ne p$ the adjoint of $(\iota,J\iota)$ maps $U[\ell]$ onto $A[\ell]^2$. By \eqref{eq:cm-M}, the cokernel of $\cM\to\Hom(E_0,A)^2$, $v_0\mapsto(\iota^\dagger v_0,\iota^\dagger Jv_0)$, is therefore annihilated by a power $p^j$. For $u\in\Hom(E_0,A)$ let $v_0$ have the image $(0,p^ju)$. Then $v=Jv_0+v_0J_0$ lies in $\cM^+$, and $\iota^\dagger v=p^ju$. So $\OO'$ contains $2Dp^{2j}(uu'^\dagger-u'u^\dagger)$ for all $u,u'\in\Hom(E_0,A)$. The products $uu'^\dagger$ generate $\OO$, since $\beta\deg u'=(\beta u')u'^\dagger$ and the degrees of the $u'$ are coprime (Fact~\ref{fact:curves}(b)). Finally $2\beta=(\beta+\beta^\dagger)+(\beta-\beta^\dagger)$ with $\beta+\beta^\dagger\in\Z$.
\end{proof}

The ring $\OO$ is obtained from $\OO'$ by saturation at $p$ and at the primes of $4D$, as in \cite[Section~6]{PW}. Section~\ref{sec:S-saturation} proves the following form, whose algorithm verifies its output by interpolation on $A$ and by the value $p^2$ of the determinant.

\begin{lemma}[saturation]\label{lem:saturation}
There is a probabilistic polynomial-time algorithm that returns a basis of $\End(A)$ or a failure symbol on every input. It returns a basis with probability at least $2/3$ if the input consists of an integer $m\le\poly$, a smooth level $N>16p^2$ prime to $m$, and the matrices at level $N$ of polynomially many endomorphisms of degree below $N/4$ that generate a group containing $mp^i\End(A)$ for some $i$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:cm}]
An element $\alpha\in\cE$ of polarized degree $r$ is the quotient by a maximal isotropic subgroup of $U[r]$, followed by an isomorphism onto $U$. There are $r^{O(1)}$ such subgroups and $r\le\poly$ by Lemma~\ref{lem:classes}(a), so we can list $\cE$ by Theorem~\ref{thm:ppav}. Put $n=\iota^\dagger\iota$ and $\beta=\iota^\dagger\alpha\iota$. Then $\deg\beta\le rn^2$, because $n\alpha\iota-\iota\beta$ has polarized degree $n(rn^2-\deg\beta)$. Replace $N$ by $N/\gcd(N,D)$, which exceeds $4rn^2+16p^2$. The pairings $e_N(P,\beta Q)=e_N(\iota P,\alpha\iota Q)$ give the matrix of $\beta$. By Lemma~\ref{lem:cm-index}, Lemma~\ref{lem:saturation} applies to these matrices and the identity matrix, with $m=4D$. Each step is stopped at its time bound.
\end{proof}

\subsection{The ring from one endomorphism}\label{sec:II-one}

We prove Theorem~\ref{thm:C} and deduce Corollary~\ref{cor:vector}. Besides Sections~\ref{sec:cm-data} to~\ref{sec:cm-lattice}, this requires only Sections~\ref{sec:tools-curves} to~\ref{sec:tools-primes}, Proposition~\ref{prop:residues} and Fact~\ref{fact:dirichlet}. As in Section~\ref{sec:tools-curves}, we replace $A$ by the curve in canonical form with the same $j$-invariant, to which we transport $\beta$. Recall that $\lev(x)$ is the first product $5\cdot7\cdot11\cdots$ of consecutive primes that exceeds $x$ (Definition~\ref{def:level}). For $\Phi=1$ and in the notation of Lemma~\ref{lem:cm-quotient}, the admissible map is the restriction of $V\to V/J(V[N])$ to the first factor $A$, where $V=A^4\times(A^{(p)})^4$ as in \eqref{eq:finish-one}, and the algorithm of Theorem~\ref{thm:cm} computes a basis of $\OO$ from it.

Theorem~\ref{thm:cm} uses Heuristic~\ref{h:primes} only for the bound $D\le T$, which Lemma~\ref{lem:classes}(a) deduces from Heuristic~\ref{h:primes}(a), on Dirichlet characters. This part of the heuristic holds by Fact~\ref{fact:dirichlet} in Section~\ref{sec:S-forms-primes}, so Theorem~\ref{thm:cm} holds unconditionally.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\step{Step 1: a skew endomorphism of degree prime to $p$.} The degree of $\beta-\beta^\dagger$ is $-\disc\beta=p^{2j}n$ with $p\nmid n$. By Proposition~\ref{prop:residues}(a), $\nu=(\beta-\beta^\dagger)/p^j$ is a skew endomorphism of degree $n$ with $\dd\nu\ne0$, and we compute it by Theorem~\ref{thm:interp}(b). As $\dd\nu\notin\F_p$, the class $-n\equiv(\dd\nu)^2$ is not a square modulo $p$, and neither is $-D$.

\step{Step 2: the norm equation.} Put $N=\lev(2pn)$, and solve
\[nb^2+p\,y\cdot y=DN^2,\qquad b\in\Z,\quad y\in\Z^4,\]
as follows. There is an even $b\in(0,2p)$ with $nb^2\equiv DN^2\pmod p$. The integer $(DN^2-nb^2)/p$ is positive and congruent to $pD\not\equiv0$ modulo $4$, so by Lemma~\ref{lem:squares} we can write it as $y\cdot y$ with coprime $y_i$.

\step{Step 3: the quotient.} Take $y'$ with $y\cdot y'=1$. By Lemma~\ref{lem:Jone}, Lemma~\ref{lem:cm-quotient} applies to $J(b\nu,[y])$, $J(0,[y'])$ and $\Phi=1$. Using Theorem~\ref{thm:ppav}, compute the admissible map, in dimension $8$ and at the level $\lev(p^3N^2)$. Apply Theorem~\ref{thm:cm}, and repeat until a basis is returned.
\end{proof}

\begin{remark}\label{rem:cm}
If the exponent of $p$ in $\disc\beta$ is odd, then $\dd\nu=0$ for every skew $\nu\in\OO\cap\Q(\beta)$. So $J(\nu,\alpha)$ has tangent map $0$, and its square is not $-DN^2$.
\end{remark}

An embedding of an imaginary quadratic order $\mathfrak O$ into the endomorphism ring of a curve is a \emph{primitive orientation} if it does not extend to a larger order. For $\mathfrak O=\Z[\sqrt{-D}]$ an embedding is given by the image $J$ of $\sqrt{-D}$, an orientation in the sense of Definition~\ref{def:cm}. The class group of $\mathfrak O$ acts on the primitively oriented curves, and vectorization is the problem of inverting this action. In the \emph{effective} version, the output is an ideal that maps one given oriented curve to another and an efficient representation of the isogeny that this ideal defines on a third given curve, or the answer that there is no such ideal.

\begin{corollary}[vectorization]\label{cor:vector}
Let $a>0$. The effective $\mathfrak O$-vectorization problem \cite[Problem~2]{WesO} is solved in classical probabilistic polynomial time for the orders $\mathfrak O=\Z[\beta]$ such that $p$ is inert in $\Q(\beta)$ and $\log\beta\bar\beta\le(\log p)^a$, where each primitive orientation is input as an efficient representation of the image of $\beta$.
\end{corollary}
\begin{proof}
Compute the endomorphism rings of the first two curves by Theorem~\ref{thm:C}, embed them into one quaternion algebra \cite[Propositions 1 and~13]{HWu}, and apply \cite[Corollary~5]{EL}. The resulting ideal of $\mathfrak O$ generates the connecting ideal of two primitively oriented maximal orders, so it is invertible and its norm is prime to $p$. It maps the first curve to the second curve or to its Frobenius conjugate, and its isogeny from the third curve is computed by \cite[Theorem~2.9]{PR}. Primitivity gives $p\nmid\disc\beta$ and hence $\dd\beta\notin\F_p$. This scalar is preserved by the action and conjugated by $\Fr$, so it distinguishes the two orbits \cite[Theorem~1]{WesO}.
\end{proof}

\begin{remark}[large degrees]\label{rem:cm-large}
If $\deg\beta$ is part of the input, then Theorem~\ref{thm:C} and Corollary~\ref{cor:vector} hold for all degrees, with expected time polynomial in $\log p$ and $\log\deg\beta$. Let first $\log\deg\beta\le\sqrt p$. The primes that divide the levels in the proofs are $O(\log(p\deg\beta))$, so they lie below $p$, and the algorithms of Theorems~\ref{thm:interp}, \ref{thm:ppav} and~\ref{thm:cm} take time polynomial in $\log p$, in these primes and in the length of the input. For larger degrees, an exhaustive search over the inputs of Theorem~\ref{thm:interp}(a) gives a basis of $\End(A)$ with degrees at most $4p^2$ in time $p^{O(1)}$, and $\dd\beta$ is computed from the coordinates of $\beta$ in this basis \cite[Lemma~2]{WesO}.
\end{remark}
\section{From the Gaussian state to the ring}\label{sec:V-ring}

We construct Steps 5 and~7 of Algorithm~\ref{alg:V} (Propositions~\ref{prop:V-W} and~\ref{prop:V-cm}), and we prove Theorem~\ref{thm:V-ring}. The construction of the quotient $W_s$ and of its endomorphisms is the same for both kinds of level. We compute in theta models at smooth levels (Theorem~\ref{thm:ppav}) and with theta coordinates of level $2$ at moduli (Theorem~\ref{thm:V-present}). The proofs for moduli are completed in Sections~\ref{sec:V-E0} and~\ref{sec:VS-moduli}.

\step{The quotient $W_s$.} Informally, the argument is as follows. For separable $\psi\in L_s$ and $\psi'\in L_{s'}$ with $\Tr(s/s')=0$, the tangent map of $\psi'^\dagger\psi$ is not in $\F_p$, so the construction of Section~\ref{sec:cm-one} applies to the skew part of this endomorphism of $A$, as in the proof of Theorem~\ref{thm:C}. A measurement of $\psi$ destroys the state from which Step~6 obtains $\psi'$, while a measurement of a function of $Z$ and $s$ preserves it. For $\dd\psi=hs$, the restriction of $\Fr\,\psi/h$ to the group scheme $A[p]$ depends only on $Z$ and $s$. Since $A[p]$ has only the point $0$, we would describe this map by the quotient by its graph. But the kernel of a $p$-isogeny of ppavs is isotropic, and this graph is not. So we pass to surfaces with an action of a quadratic order in which $p$ splits. Their $p$-torsion is a product of two isotropic group schemes that are dual to each other, and we take the graph in one of them and its annihilator in the other. The quotient $W_s$ has dimension $4$.

\step{The two steps.} Each part of Proposition~\ref{prop:V-W} rests on one lemma and one norm equation. In (a) we compute the quotient for $\psi=1$ and push it forward along $\psi$, in superposition (Lemma~\ref{lem:V-step}). In (b) a skew matrix whose entries contain only $\psi'$ acts on $W_s^2$ with a scalar tangent map (Lemma~\ref{lem:V-J}), so that the pair $(W_s,\psi')$ replaces $\psi'^\dagger\psi$.

\subsection{The variety \texorpdfstring{$W_s$}{W\_s}}

We define the quadratic order, the surfaces on which it acts, and the kernel of the quotient.\keeplead

\begin{definition}[surfaces with an action of $\fo$]\label{def:V-W}
\leavevmode\begin{enumerate}
\item Let $D'$ be $1$ or a small prime. Put $\fo=\Z[\sqrt{-D'}]$ and $\abs a^2=a\bar a$, and let $\varpi\in\fo$ satisfy $\abs\varpi^2=cp$ with a small integer $c\ge1$. Put $\mathfrak p=p\fo+\varpi\fo$, and let $a_+,a_-\in\F_p$ be the classes of $a\in\fo$ modulo $\bar{\mathfrak p}$ and $\mathfrak p$.
\item For a curve $E$ in canonical form let $\varphi_E:E\to E_1$ be the isogeny of degree $D'$ with the least string in the list of Lemma~\ref{lem:standard}(c), and let $\sqrt{-D'}$ act on $\tilde E=E\times E_1$ by $\mat0{-\varphi_E^\dagger}{\varphi_E}0$. For $\psi:E\to E'$ put $\tilde\psi=\diag(\psi,\varphi_{E'}\psi\varphi_E^{-1})$.
\item Put $V'=\tilde A\times\tilde Z^{(p)}$. For $\psi\in L_Z$ with $\dd\psi=s\ne0$, let $H_s\subset V'[p]=V'[\bar{\mathfrak p}]\times V'[\mathfrak p]$ be the product of the graphs of $-\Fr\,\tilde\psi/\varpi$ on $\tilde A[\bar{\mathfrak p}]$ and of $\tilde\psi^\dagger\Ver/\bar\varpi$ on $\tilde Z^{(p)}[\mathfrak p]$.
\end{enumerate}
\end{definition}
As $p\nmid2cD'$, the ideals $\mathfrak p$ and $\bar{\mathfrak p}$ are distinct primes of norm $p$ with product $p\fo$, and $\bar a_\pm=a_\mp$. The surface $\tilde E$ is the quotient of the Serre tensor construction $\fo\otimes E=E^2$ by $0\times\ker\varphi_E$, and $a^\dagger=\bar a$ on $\tilde E$. The order acts on $\tilde E^{(p)}$ by the Frobenius conjugates, so it commutes with $\Fr$ and $\Ver$. The element $\tilde\psi$ commutes with $\fo$ and satisfies $\tilde\psi^\dagger\tilde\psi=\deg\psi$, and $\sqrt{-D'}\,\tilde\psi$ is a homomorphism. By Proposition~\ref{prop:residues}(a), $H_s$ depends only on $Z$ and $s$.

The quotients in Theorems~\ref{thm:ppav}(c) and~\ref{thm:V-present}(a) have kernels of order prime to $p$. The next lemma expresses the quotient by $H_s$ in terms of an explicit endomorphism $\Omega$ of $V'$ and an isogeny $\varphi'$ of polarized degree prime to $p$.

\begin{lemma}[the isogeny $\Phi'_s$]\label{lem:V-Omega}
There is a $p$-isogeny $\Phi'_s:V'\to W_s$ with kernel $H_s$, and $\fo$ acts on $W_s$. Let $\psi\in L_Z$ and $\beta\in\fo$ be such that $\beta\tilde\psi$ is a homomorphism and $\beta_+\dd\psi=s$. Then
\[\Omega=\begin{pmatrix}\bar\varpi&-\bar\beta\tilde\psi^\dagger\Ver\\\beta\Fr\,\tilde\psi&\varpi\end{pmatrix}\in\End(V')\]
has polarized degree $pN'$ with $N'=c+\abs\beta^2\deg\psi$. If $p\nmid N'$, then there is an $N'$-isogeny $\varphi':V'\to W_s$ with
\[\varphi'\Omega=N'\Phi'_s,\qquad\ker\Phi'_s=(\ker\Omega)[p],\qquad\ker\varphi'=\Omega(V'[N']).\]
\end{lemma}
\begin{proof}
The polarized degree is computed from $\Ver\,\Fr=p$, since $\tilde\psi$ commutes with $\fo$. An element $a\in\fo$ acts as $a_+$ on $V'[\bar{\mathfrak p}]$ and as $a_-$ on $V'[\mathfrak p]$. So on these groups $\Omega$ maps $(P,Q)$ to
\[\bigl(-\beta_-\tilde\psi^\dagger\Ver\,Q,\ \beta_+\Fr\,\tilde\psi P+\varpi Q\bigr)\qquad\text{and}\qquad\bigl(\bar\varpi P-\beta_+\tilde\psi^\dagger\Ver\,Q,\ \beta_-\Fr\,\tilde\psi P\bigr).\]
The maps $\Ver\,\Fr$ and $\Fr\,\Ver$ vanish on the $p$-torsion, so the kernels are the two graphs for $\beta_+\psi$. For given $\psi$ and $\beta_+$, some $\beta\in\sqrt{-D'}\,\fo$ has $\beta_-=0$, and then $p\nmid N'$. Apply Fact~\ref{fact:ppav}(c), (d). The group $H_s$ is stable under $\fo$.
\end{proof}

\subsection{Steps 5 and 7}

We first choose $D'$. The norm equations below are solved in the quaternion algebra over $\Q$ that is generated by anticommuting square roots of $-1$ and $-D'$, with the reduced norm $\abs{\delta_1}^2+\abs{\delta_2}^2$ for $\delta_1,\delta_2\in\fo\otimes\Q$. It is the algebra of Hamilton quaternions over $\Q$ if $D'\equiv1\pmod4$, and it has discriminant $D'$ if $D'\equiv3\pmod4$. So it has class number one if $D'\equiv1\pmod4$ or $D'\in\{3,7\}$, by the mass formula \cite[42.3.8]{Voi}. The first choice leads to quotients of odd polarized degree, as in Theorem~\ref{thm:ppav}(c), and the second to polarized degrees with a square odd part, as in Theorem~\ref{thm:V-present}(a).

Step~5 measures a string for $\Phi'_s$, which must not depend on the isogeny $\psi$ from which it is computed.\keeplead

\begin{definition}[parameters and encodings]\label{def:W}
\leavevmode\begin{enumerate}
\item \emph{At smooth levels}, $D'$ is $1$ if $p\equiv1\pmod4$, and otherwise the least prime congruent to $1$ modulo $4$ that is not a square modulo $p$. The element $\varpi$ is twice a nonzero element of least norm in a prime ideal of $\fo$ above $p$. Let $N_4$ be the product of the primes in $[5,T]$. A theta model of $W_s$ and the values of $\Phi'_s$ at the canonical bases of the groups $E[r]$, for the four factors $E$ of $V'$ and the primes $r\mid N_4$, form a string. The \emph{unique encoding} $\desc(\Phi'_s)$ is the least of these strings. Admissible maps are encoded as in Definition~\ref{def:cm}(c).
\item \emph{At moduli}, $D'\in\{3,7\}$ is the number of Definition~\ref{def:V-modulus}, and $c=1$. Fix $\kappa_0\in\F_p^\times$ such that $\abs a^2\ge p/4$ for all $a\ne0$ with $a_+=\pm\kappa_0a_-$. The unique encoding $\desc(\Phi'_s)$ is that of Theorem~\ref{thm:V-present}(c), and admissible maps are encoded as in Definition~\ref{def:V-embedding}.
\end{enumerate}
\end{definition}
We add $\varpi$ and, at moduli, $\kappa_0$ to the choices of Convention~\ref{conv:choices}. In (a) the factor $2$ in $\varpi$ gives $4\mid c$, which both parts of the proof of Proposition~\ref{prop:V-W} use. Theta models correspond under isomorphisms, so the set of the strings depends only on $Z$ and $s$ by Fact~\ref{fact:ppav}(c). In (b) the integer $D$ of Definition~\ref{def:D} is $1$, and the condition on $\kappa_0$ is used only to bound $b$ in Sections~\ref{sec:V-admissible} and~\ref{sec:VS-moduli}. By Lemma~\ref{lem:V-parameters}, the numbers $D'$ and $c$ in (a) are small under Heuristic~\ref{h:primes}, as Definition~\ref{def:V-W} requires.

\begin{lemma}[parameters at smooth levels]\label{lem:V-parameters}
Assume Heuristic~\ref{h:primes}\textup{(a)}. In Definition~\ref{def:W}\textup{(a)} we have $D'\le T$, and $\abs\varpi^2=cp$ with $4\mid c$ and $c<8\sqrt{D'}$. There is a polynomial-time Las Vegas algorithm that computes $D'$ and such an element $\varpi$ from $p$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:classes}(a) gives $D'\le T$. The number $-D'$ is a nonzero square modulo $p$. So a prime ideal above $p$ is a lattice in $\C$ of covolume $p\sqrt{D'}$, on which $p$ divides $\abs a^2$. Lattice reduction gives a nonzero element of least norm, which has $\abs a^2\le2p\sqrt{D'/3}$.
\end{proof}
The next two propositions give Steps 5 and~7 of Algorithm~\ref{alg:V}. The points $\xi_i$ occur only at moduli, where $p'=(p-1)/2$ and the unique encoding depends on these points.\keeplead

\begin{proposition}[the quotient and the admissible map]\label{prop:V-W}
Assume Heuristic~\ref{h:primes}\textup{(a)}. Let $Z$ be a curve in canonical form and $s,s'\in\F_q^\times$ with $\Tr(s/s')=0$. At moduli let moreover $\kappa_Zs^{p+1}=\pm\kappa_0$ and $\xi_1,\dots,\xi_4\in V'[p']$, and in \textup{(b)} let the $\xi_i$ be independent and uniformly distributed. Polynomial-time algorithms in dimension at most $8$ compute the following from $s$, strings of isogenies at the level $N_3$ and, at moduli, the $\xi_i$, except with probability $\poly/p$.
\begin{enumerate}
\item The unique encoding $\desc(\Phi'_s)$, from any $\psi\in L_s\setminus L_Z^\circ$.
\item An encoding of an admissible map from $A$ to a ppav of dimension $8$, from $\desc(\Phi'_s)$ and any $\psi'\in L_{s'}\setminus L_Z^\circ$.
\end{enumerate}
\end{proposition}

\begin{proposition}[the ring at both kinds of level]\label{prop:V-cm}
Assume Heuristic~\ref{h:primes}\textup{(a)}. There is a polynomial-time algorithm in dimension at most $8$ that returns a basis of $\End(A)$ or a failure symbol on every input. It returns a basis, except with probability $\poly/p$, if the input encodes an admissible map from $A$ to a ppav of dimension $8$.
\end{proposition}
\begin{proof}
At smooth levels, repeat the algorithm of Theorem~\ref{thm:cm} until it returns a basis, at most $T$ times. It computes quotients of the given ppav and interpolates on $A$, so the dimension is at most $8$ by Remark~\ref{rem:dimension}. Section~\ref{sec:V-E0} treats moduli.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V-ring}]
\step{The choices.} We fix an element $s$ in each class in $\F_q^\times/\F_p^\times$. At smooth levels let $s$ be the element whose first nonzero coordinate over $\F_p$ is $1$. At moduli, $-1$ is not a square modulo $p$, so each class contains one pair $\pm s$ with $\kappa_Zs^{p+1}=\pm\kappa_0$. Let $s$ be the element with the least string, and let the $\xi_i$ be functions of $Z$ and of random bits that are chosen first.

\step{Steps 4 to 6.} Step~5 projects onto the separable $\psi$ that have a string at the level $N_3$ and appends $g(\psi)=(Z,s,\desc(\Phi'_s))$. At the squared width $w_3$ the terms without such a string are negligible, because $t_0w_3\le N_3^2/16$. By Propositions~\ref{cor:V-width}, \ref{prop:V-W}(a) and~\ref{cor:V-encoding}(a) and by \eqref{eq:V-lines}, Steps 4 to~6 of Algorithm~\ref{alg:V} map $\Theta_{w_2}$ with error $o(1)$ to a superposition $v'$ of vectors $g_{s'}(w_3)\otimes\ket g$, whose terms in $L_Z^\circ$ have squared norm $O(1/p)$.

\step{Step 7.} This step is stopped at its time bound. Let $\op Q$ multiply each string by the probability that Step~7 returns a basis. Then $\norm{\op Q^{1/2}v'-v'}^2\le\braket{v'}{(1-\op Q)v'}$, which is $o(1)$ in the mean over the random bits by Propositions~\ref{prop:V-W}(b) and~\ref{prop:V-cm}. Apply Lemma~\ref{lem:V-error}(a) to~(c) with $\op Q^{1/2}$ as the last block.

\step{Gates and dimension.} The propositions cited above bound both, since the arithmetic on curves in Steps 4 and~6 is that of Proposition~\ref{cor:V-encoding}.
\end{proof}

\subsection{Ternary and quaternary quadratic forms}
The norm equations for parts (a) and~(b) of Proposition~\ref{prop:V-W} require representations by the quaternary form $\abs{\delta_1}^2+\abs{\delta_2}^2$ and by a ternary form. Parts (d) and~(a) of the next lemma give them at smooth levels, and parts (c) and~(b) at moduli. Part~(d) follows from the four-square theorem, and for the other parts we follow Dirichlet's proof of the three-square theorem \cite{PS}.

\begin{lemma}[representing integers by quadratic forms]\label{lem:V-forms}
Assume Heuristic~\ref{h:primes}\textup{(a)}, and let $m\ge1$. Las Vegas algorithms of time $(\log2m)^{O(1)}$ compute the following.
\begin{enumerate}
\item If $m\equiv1$ or $2\pmod4$: coprime integers $a_1,a_2,a_3$ with $a_1^2+a_2^2+a_3^2=m$.
\item If $D'\in\{3,7\}$ and $m$ is even and a nonzero square modulo $D'$: a number $\epsilon\in\{1,2\}$ and coprime integers $x,y,u$ with $x^2+D'y^2+D'u^2=\epsilon^2m$ and odd $x+y$.
\item If $D'\in\{3,7\}$, $D'\nmid m$ and $m>4D'^2$: a number $\epsilon\in\{1,2\}$ and $\delta_1,\delta_2\in\fo$ with $\abs{\delta_1}^2+\abs{\delta_2}^2=\epsilon^2m$ and odd $\abs{\delta_1}^2$.
\item If $D'\equiv1\pmod4$ and $D'\mid m$: elements $\delta_1,\delta_2\in\fo$ with $\abs{\delta_1}^2+\abs{\delta_2}^2=m$.
\end{enumerate}
\end{lemma}
\begin{proof}
In (a) and (b) we embed a vector of the required length into a lattice of rank $3$ that is determined by its determinant. A prime in a reduced residue class modulo $h$ is found among random elements of the class below $O(h^3)$, by Lemma~\ref{lem:classes}(b). The Jacobi symbol $\leg{-m}k$, $k>0$, depends only on $k$ modulo $4m$, and it is $-1$ for $k\equiv-1$. In rank $3$ the diagonal entries of a reduced Gram matrix have a product of at most twice the determinant \cite[Chapter~15]{CS}.

\step{Part \textup{(a)}.} Take a prime $\ell\equiv2m-1\pmod{4m}$, and put $\Delta=(\ell+1)/m$. We have $\leg{-m}\ell=\leg{-m}{2m-1}=\leg{-2}{2m-1}=1$, because $2m-1\equiv1$ or $3\pmod8$. So $-\Delta$ is a square modulo $\ell$, and $\Delta=\ell g_1-g_2^2$. The symmetric matrix with the rows $(\ell,g_2,0)$, $(g_2,g_1,1)$, $(0,1,m)$ has the leading minors $\ell$, $\Delta$ and $m\Delta-\ell=1$. A reduced basis of its lattice has two vectors of length $1$, so the lattice is isometric to $\Z^3$. Lattice reduction gives an isometry, and the image of the third basis vector is primitive.

\step{A lattice for \textup{(b)}.} Take a prime $\ell$ with $D'\ell\equiv-1\pmod{4m}$. Then $\Delta=(D'\ell+1)/m\equiv0\pmod4$, and $\leg{-m}\ell=1$ because $\leg{-m}{D'\ell}=\leg{-m}{D'}=-1$. So $-\Delta$ is a square modulo $4$ and modulo $\ell$, and $\Delta=2\ell g_1-g_2^2$ with $g_1$ even. The symmetric matrix with the rows $(2\ell,g_2,0)$, $(g_2,g_1,D')$, $(0,D',2D'm)$ has the leading minors $2\ell$, $\Delta$ and $2D'(m\Delta-D'\ell)=2D'$. For an even lattice of determinant $6$ or $14$ the diagonal entries of a reduced Gram matrix are $2,2,a$ with $a\le6$, and the other entries are $0$ or $\pm1$. The determinant is $4a-j$ with $j\in\{0,2,4\}$ if the first two vectors are orthogonal, and $3a-j$ with $j\in\{0,2,6\}$ otherwise. For the determinant $6$ we have $a=2$, and the lattice is the root lattice $A_1\oplus A_2$. The determinant $14$ occurs only as $4\cdot4-2$.

So our lattice is isometric to $\Z\times\Z[\frac{1+\sqrt{-D'}}2]$ with the form $2(t^2+\abs\gamma^2)$. Lattice reduction gives an isometry. The image of the third basis vector is primitive.

\step{Part \textup{(b)}.} The image satisfies $t^2+\abs\gamma^2=D'm$. The number $\abs\gamma^2$ is a square modulo $D'$ and $-1$ is not, so $t=D'u_0$ and $2\gamma=\sqrt{-D'}\,(x_0+y_0\sqrt{-D'})$ with $x_0\equiv y_0\pmod2$. Hence $4m=x_0^2+D'y_0^2+4D'u_0^2$. If $x_0$ is odd, take $\epsilon=2$ and $(x,y,u)=(x_0,2u_0,y_0)$. Otherwise take $\epsilon=1$. Exactly two of the coprime integers $x_0/2$, $y_0/2$, $u_0$ are odd, because $m$ is even, and we may exchange the last two.

\step{Part \textup{(c)}.} Every nonzero class modulo $D'$ is the sum of a square and a nonzero square. So (b) applies to $m-z^2>0$ for some $z\in[0,2D')$. Put $\delta_1=x+y\sqrt{-D'}$ and $\delta_2=\epsilon z+u\sqrt{-D'}$.

\step{Part \textup{(d)}.} Write $D'=d_1^2+d_2^2$ by Cornacchia's algorithm and $m/D'=a_0^2+a_1^2+a_2^2+a_3^2$ by Lemma~\ref{lem:squares}. Put $\delta_1=d_1a_0-d_2a_1+a_2\sqrt{-D'}$ and $\delta_2=d_2a_0+d_1a_1+a_3\sqrt{-D'}$.
\end{proof}

\subsection{Pushforward along \texorpdfstring{$\psi$}{psi}}

Lemma~\ref{lem:V-Omega} expresses $\Phi'_s$ by an $N'$-isogeny, where $N'-c$ is $\deg\psi$ times a norm from $\fo$. In general $N'$ is not a product of small primes. So we compute $\Phi'_s$ in one case in which $N'$ is small, and we push it forward along $\psi$. For $Z=A$ and $\psi=\beta=1$ we have $N'=c+1$, which is odd at smooth levels and $2$ at moduli, and $\Phi'_1=\varphi'\Omega/(c+1)$ is computed by one quotient. In the next lemma $\Phi'_*$ is the pushforward of $\Phi'_s$ by an isogeny $B$, and $\beta_W$ is the pushforward of $B$ by $\Phi'_s$. The adjoint $\beta_W^\dagger$ is the first component of a homomorphism $\iota$ of polarized degree $R^2$.
\[\begin{tikzcd}[row sep=1.3em,column sep=3.2em]
\tilde A\times\tilde Z^{(p)}\arrow[r,"B"]\arrow[d,"\Phi'_s"']&\tilde A\times\tilde Z_*^{(p)}\arrow[d,"\Phi'_*"]\\
W_s\arrow[r,"\beta_W"]&W_*\arrow[r,"\iota"]&W_s\times\tilde Z_*^{(p)}\times\tilde Z_*^{(p)}
\end{tikzcd}\]

\begin{lemma}[pushforward]\label{lem:V-step}
Let $\psi_*:Z\to Z_*$ be an isogeny of degree $n$ of curves in canonical form, and let $s\in\F_q^\times$. Let $R\ge1$ be prime to $p$, and let $\beta\in\sqrt{-D'}\,\fo$ and $\delta_1,\delta_2\in\fo$ satisfy
\begin{equation}\label{eq:V-step}
n\abs\beta^2+p\,\bigl(\abs{\delta_1}^2+\abs{\delta_2}^2\bigr)=R^2 .
\end{equation}
Let $\Phi'_*:V'_*\to W_*$ be the isogeny of Lemma~\ref{lem:V-Omega} for the curve $Z_*$ and the number $s\beta_+\dd\psi_*/R$. Put $B=\diag(R,\beta\tilde\psi_*^{(p)})$ and $U=W_s\times(\tilde Z_*^{(p)})^2$. There is a homomorphism $\iota:W_*\to U$ of polarized degree $R^2$ with
\begin{equation}\label{eq:V-iota}
\iota\,\Phi'_*(P,Q)=\bigl(\Phi'_sB^\dagger(P,Q),\,p\delta_1Q,\,p\delta_2Q\bigr),\qquad\iota^\dagger\bigl(\Phi'_s(P,0),Q,0\bigr)=\Phi'_*(RP,\bar\delta_1Q).
\end{equation}
\end{lemma}
\begin{proof}
Let $\dd\psi=s$, so that $\psi_1=(\beta_+/R)\psi_*\psi$ defines $\ker\Phi'_*$. On $V'[\bar{\mathfrak p}]$ the map $B$ sends $(P,-\Fr\,\tilde\psi P/\varpi)$ to $(RP,-\Fr\,\tilde\psi_1RP/\varpi)$. On $V'[\mathfrak p]$ it sends $(\tilde\psi^\dagger\Ver\,Q/\bar\varpi,Q)$ to $(\tilde\psi_1^\dagger\Ver\,Q_*/\bar\varpi,Q_*)$ with $Q_*=\beta_-\tilde\psi_*^{(p)}Q$, because $n\beta_+\beta_-=R^2$ in $\F_p$. So $\beta_W\Phi'_s=\Phi'_*B$ for a homomorphism $\beta_W$, and $\beta_W^\dagger\Phi'_*=\Phi'_sB^\dagger$. Let $\iota$ have the components $\beta_W^\dagger$ and $\delta_1,\delta_2$ times the second component of $\Phi_*'^\dagger$. By \eqref{eq:V-step}, $\iota\Phi'_*$ has polarized degree $pR^2$.
\end{proof}
By Lemma~\ref{lem:split}(a), $W_*$ is a factor of a quotient of $U$ of polarized degree $R^2$. So one quotient in dimension $8$ leads from $\Phi'_s$ to $\Phi'_*$, compare \cite[Proposition~2.7, Remark~2.12]{PR}. Lemma~\ref{lem:V-forms}(c), (d) gives solutions of the norm equation \eqref{eq:V-step}.

\begin{proof}[Proof of Proposition~\ref{prop:V-W}\textup{(a)}]
Let $\dd\psi=hs$ and $n=\deg\psi$. For the integer $R$ below take $\beta\in\sqrt{-D'}\,\fo$ with $\beta_+=R/h$, $\beta_-=Rh/n$ and $\abs\beta^2\le D'(1+D')p^2/4$, and put $m=(R^2-n\abs\beta^2)/p\in\Z$.

\step{At smooth levels, the map $\iota$.} Put $R=N_4$. Then $m$ is positive, since $n\le p^8$, and divisible by $D'$. So Lemma~\ref{lem:V-forms}(d) gives a solution of \eqref{eq:V-step}. Lemma~\ref{lem:V-step} for $\Phi'_1$ and $\psi$ gives $\iota:W_s\to U=W_1\times(\tilde Z^{(p)})^2$. Theorem~\ref{thm:ppav}(c), (a) gives theta models of $W_1$ and $U$, and the map $\varphi'$ with $\varphi'\Omega_1=(c+1)\Phi'_1$, where $\Omega_1=\mat{\bar\varpi}{-\Ver}\Fr\varpi$. Theorem~\ref{thm:interp} gives the entries of $\Omega_1B^\dagger$, which are homomorphisms of curves. So $(c+1)\,\iota\Phi'_s$ has an efficient representation, by the first formula in \eqref{eq:V-iota}.

\step{At smooth levels, division by integers.} We have to divide by integers that need not be prime to $R$. Let $r\mid R$ be a prime and $k\mid(c+1)R^2$. Every point of $V'[r^2]$ has the form $kP$ with $P\in V'[r^i]$ for a small power $r^i$, $i\ge2$. So the values of a homomorphism on $V'[r^2]$ are computed from an efficient representation of its product with $k$. Here we embed $K_r$ and $K_{r^2}$ into $K_{r^i}$ over $\F_{q^2}$. The values do not depend on the embeddings, since the maps are defined over $\F_{q^2}$.

\step{At smooth levels, the quotient.} For $k=c+1$ we obtain the values of $\iota\Phi'_s$, which is evaluable (Definition~\ref{def:evaluable}) by Corollary~\ref{cor:evaluable}(a). Hence Lemma~\ref{lem:split}(b) applies to $\iota$ and $\psi_0=\Phi'_s$. It gives a theta model of $W_s$ and the map $\iota^\dagger$, whose composite with $(c+1)\,\iota\Phi'_s$ is $(c+1)R^2\Phi'_s$. For $k=(c+1)R^2$ we obtain the values of $\Phi'_s$ on $V'[r]$. Theorem~\ref{thm:ppav}(d) gives all strings of Definition~\ref{def:W}(a). Only maps of curves are interpolated, so the dimension is at most $8$ by Remark~\ref{rem:dimension}.

\step{At moduli.} Fix $R\ge pN_3$, divisible by $4$, such that $2^8R^2$ is a modulus prime to $c_0D'$. We have $\abs\beta^2\le14p^2$. Apply Lemma~\ref{lem:V-forms}(c) to $m$, and Lemma~\ref{lem:V-quotient} to $\Phi'_1$, $\psi$, $\epsilon R$ and $\epsilon\beta$.
\end{proof}

\subsection{The orientation}\label{sec:V-orient}

The following elements take the place of $J(\nu,\alpha)$ in Lemma~\ref{lem:Jone}, and their entries do not involve $\psi$. Put $\sigma=\diag(1,-1)\in\End(V')$. For $\psi'\in L_Z$ of degree $n'$ and $b\in\sqrt{-D'}\,\fo$, the element
\[J_b=\frac1p\begin{pmatrix}0&-\bar b\varpi\,\tilde\psi'^\dagger\Ver\\b\bar\varpi\,\Fr\,\tilde\psi'&0\end{pmatrix}\in\End(V')\otimes\Z[1/p]\]
is skew, and its square is $-cn'\abs b^2$. It commutes with $\fo$ and anticommutes with $\sigma$. A matrix $S\in M_2(\fo)$ acts on $V'^2$ and on $W_s^2$, and it commutes with the diagonal maps $\sigma$, $J_b$ and $\Phi'_s$. So $(J_b+S\sigma)^2=S^2-cn'\abs b^2$.

\begin{lemma}[the tangent map]\label{lem:V-J}
Let $s,s'\in\F_q^\times$ with $\Tr(s/s')=0$, let $\psi'\in L_{s'}$, let $b\in\sqrt{-D'}\,\fo$ with $cb_+=\kappa_Zs^{p+1}b_-$, and let $S\in M_2(\fo)$. Then $\Phi'_s(J_b+pS\sigma)\Phi_s'^{-1}$ is an endomorphism of $W_s^2$ whose tangent map is a scalar.
\end{lemma}
The proof rests on two identities of maps from $\tilde A\times\tilde Z$ to $V'$, with $\Omega$ as in Lemma~\ref{lem:V-Omega}:
\begin{equation}\label{eq:finish-local}
\Omega\begin{pmatrix}\varpi&0\\0&\Fr\end{pmatrix}=\begin{pmatrix}p&0\\0&\varpi\,\Fr\end{pmatrix}\begin{pmatrix}c&-\bar\beta\tilde\psi^\dagger\\\beta\tilde\psi&1\end{pmatrix},\qquad J_b\begin{pmatrix}\varpi&0\\0&\Fr\end{pmatrix}=\begin{pmatrix}\varpi&0\\0&\Fr\end{pmatrix}\begin{pmatrix}0&-\bar b\tilde\psi'^\dagger\\cb\tilde\psi'&0\end{pmatrix}.
\end{equation}
Informally, the tangent map of the last matrix has two eigenvalues, which are conjugate over $\F_p$. The last factor in the first identity is a change of coordinates over $\Z_p$, after which each eigenvalue is the tangent map of one diagonal block. Then $\Fr$ is applied to the second surface, and this replaces the second eigenvalue by its conjugate.

\begin{proof}[Proof of Lemma~\ref{lem:V-J}]
The map lies in $\End(W_s^2)\otimes\Z[1/p]$, so we may tensor all groups of homomorphisms with $\Z_p$. In Lemma~\ref{lem:V-Omega} let $\dd\psi=s$, $\beta_+=1$ and $\beta_-=0$, and put $n=\deg\psi$, which is prime to $p$. Then $N'\equiv c\pmod p$, so $\varphi'/N'$ is invertible. It commutes with $\fo$, and we may replace $\Phi'_s$ by $\Omega$. It suffices to show that $\Omega\,p\sigma\,\Omega^{-1}$ and $\Omega J_b\Omega^{-1}$ are endomorphisms of $V'$ whose tangent maps are $0$ and a scalar. Recall that $\dd\Fr=\dd\Ver=0$.

\step{The map $p\sigma$.} The blocks of $N'\,\Omega\,p\sigma\,\Omega^{-1}=\Omega\sigma\Omega^\dagger$ are $\pm p(2c-N')$ on the diagonal, $2\varpi\beta\,\Fr\,\tilde\psi$ and its adjoint.

\step{The map $J_b$.} Put $\gamma=\bar b\beta\,\tilde\psi'^\dagger\tilde\psi$, $\nu=c(\gamma-\gamma^\dagger)$, $\nu_1=\tilde\psi\nu\tilde\psi^{-1}$ and $\lambda=cb\tilde\psi'+\beta\tilde\psi\gamma$. The last factor in the first identity of \eqref{eq:finish-local} has the inverse $\mat1{\bar\beta\tilde\psi^\dagger}{-\beta\tilde\psi}c/N'$. Conjugation by this factor, and then by $\diag(p,\varpi\,\Fr)$, gives
\[\begin{pmatrix}0&-\bar b\tilde\psi'^\dagger\\cb\tilde\psi'&0\end{pmatrix}\longmapsto\frac1{N'}\begin{pmatrix}\nu&-c\lambda^\dagger\\\lambda&-\nu_1\end{pmatrix}\longmapsto\frac1{N'}\begin{pmatrix}\nu&-\alpha_1^\dagger\Ver\\\Fr\,\alpha_1&-\nu_1^{(p)}\end{pmatrix}=\Omega J_b\Omega^{-1},\qquad\alpha_1=\frac{\varpi\lambda}p,\]
compare \eqref{eq:finish-one}. By Proposition~\ref{prop:residues}(c), the number $t_1=\dd(\psi'^\dagger\psi)=\kappa_Zs(\dd\psi')^p$ has trace $0$ and $\dd(\psi^\dagger\psi')=t_1^p=-t_1$, so $p$ divides $\ip\psi{\psi'}$. We have
\[\lambda=(cb-n\bar b\beta^2)\,\tilde\psi'+\ip\psi{\psi'}\,\bar b\beta^2\tilde\psi,\]
and $cb-n\bar b\beta^2\in\bar{\mathfrak p}$ because $n\equiv\kappa_Zs^{p+1}$. So $\alpha_1$ is a homomorphism. The tangent maps of $\tilde\psi'^\dagger\tilde\psi$ and $\tilde\psi^\dagger\tilde\psi'$ are the scalars $t_1$ and $-t_1$. Hence that of $\nu$ and of $\nu_1$ is the product of $t_1$ and the integer $c(\bar b\beta+b\bar\beta)$. This scalar has trace $0$, so it is also the tangent map of $-\nu_1^{(p)}$.
\end{proof}

\subsection{The admissible map}\label{sec:V-admissible}

We outline the proof of Proposition~\ref{prop:V-W}(b) for both kinds of level, and then we give it at smooth levels. Section~\ref{sec:VS-moduli} treats moduli. For $a\in\Q\sqrt{-D'}$ and $\alpha\in\fo\otimes\Q$, the element
\[J(a,b,\alpha)=J_b+\begin{pmatrix}a&-\bar\alpha\\\alpha&-a\end{pmatrix}\sigma\ \in\End(V'^2)\otimes\Q\]
is skew, and its square is $-\abs a^2-cn'\abs b^2-\abs\alpha^2$. We solve the norm equation
\[p^2\abs a^2+cn'\abs b^2+p^2\abs\alpha^2=DN^2\]
for a level $N$, first modulo $p^2$, which gives $b$. Then we descend $J(pa,b,p\alpha)$ as in Lemma~\ref{lem:cm-quotient}.
\begin{itemize}
\item At smooth levels, the values of $\Phi'_s$ are read from its encoding. The form $\abs a^2+\abs\alpha^2$ is equivalent over $\Q$ to the sum of three squares, and Lemma~\ref{lem:V-forms}(a) gives $a$ and $\alpha$ with denominator $D'$. Conjugation by a $D'$-isogeny $A^4\times(Z^{(p)})^4\to V'^2$ removes the denominator (Lemma~\ref{lem:V-hamilton}).
\item At moduli, the isogeny $\Phi'_s$ is evaluated by interpolation, because the endomorphism $\mat{p'}{-\Phi_s'^\dagger}{\Phi'_s}{p'}$ of $V'\times W_s$ has polarized degree $p'^2+p=(\frac{p+1}2)^2$. The choice of $\kappa_0$ gives a solution $b$ modulo $p^2$ with $\abs b^2=O(p^3)$, and Lemma~\ref{lem:V-forms}(b) gives $a$ and $\alpha$ in $\fo$.
\end{itemize}

\step{Smooth levels.} The matrices $[y]$ are those of \eqref{eq:finish-I}, in the basis $1,\qi,\qj,\qk$. We identify $\tilde E^2$ with $E^2\times E_1^2$.

\begin{lemma}[Lipschitz quaternions]\label{lem:V-hamilton}
Let $D'=d_1^2+d_2^2$ with integers $d_1,d_2$, and put $\mathsf d=\mat{d_1}{-d_2}{d_2}{d_1}$. For a curve $E$ in canonical form, $\chi_E=\diag(\mathsf d,\varphi_E):E^4\to\tilde E^2$ is a $D'$-isogeny. For $\psi:E\to E'$ and $y\in\Z^4$ with $y_0=0$,
\begin{gather*}
\tilde\psi\chi_E=\chi_{E'}\psi,\qquad\chi_E^{-1}\sqrt{-D'}\,\chi_E=\begin{pmatrix}0&-\mathsf d^\top\\\mathsf d&0\end{pmatrix}\in M_4(\Z),\\
\chi_E[y]\chi_E^\dagger=D'y_1\begin{pmatrix}0&-1\\1&0\end{pmatrix}+\sqrt{-D'}\,\mathsf d\begin{pmatrix}y_2&y_3\\y_3&-y_2\end{pmatrix}\in M_2(\fo).
\end{gather*}
\end{lemma}
\begin{proof}
The first claims follow from $\mathsf d^\top\mathsf d=\mathsf d\mathsf d^\top=\varphi_E^\dagger\varphi_E=D'$. We have $[y]=\mat{y_1\mathsf i}{-\mathsf y}{\mathsf y}{y_1\mathsf i}$ with $\mathsf i=\mat0{-1}10$ and $\mathsf y=\mat{y_2}{y_3}{y_3}{-y_2}$. The matrix $\mathsf d$ commutes with $\mathsf i$, and $\mathsf y\mathsf d^\top=\mathsf d\mathsf y$. So the blocks of $\chi_E[y]\chi_E^\dagger$ on $E^2\times E_1^2$ are $D'y_1\mathsf i$ on the diagonal, $-\mathsf d\mathsf y\,\varphi_E^\dagger$ and $\mathsf d\mathsf y\,\varphi_E$.
\end{proof}
The Frobenius conjugate $\chi_E^{(p)}$ satisfies the last two formulas, and $\Fr\,\chi_E=\chi_E^{(p)}\Fr$. We identify $V'^2$ with $\tilde A^2\times(\tilde Z^{(p)})^2$.

\begin{proof}[Proof of Proposition~\ref{prop:V-W}\textup{(b)} at smooth levels]
\step{Step 1: the norm equation.} Put $N=\lev(p^8)/\gcd(\lev(p^8),D')$, so that $p^7<N<p^9$ and $D'N\mid N_4$, and put $t=\kappa_Zs^{p+1}$. We solve
\[cn'\abs b^2+p^2\,y\cdot y=DN^2,\qquad b\in\sqrt{-D'}\,\fo,\quad cb_+=tb_-,\qquad y\in\Z^4,\quad y_0=0.\]
The number $s/\dd\psi'$ has trace $0$, so $-n't=(n's/\dd\psi')^2$ is not a square in $\F_p^\times$, and neither is $-D$. Fix $b_-$ with $n'tb_-^2=DN^2$. On $\fo/p^2\fo\cong(\Z/p^2)^2$ the norm is the product of the two components. So some $b\in\sqrt{-D'}\,\fo$ has this $b_-$, $cn'\abs b^2\equiv DN^2\pmod{p^2}$ and $\abs b^2\le D'(1+D')p^4/4$, and then $cb_+=tb_-$. The integer $(DN^2-cn'\abs b^2)/p^2$ is positive because $n'\le p^8$, and it is congruent to $D$ modulo $4$ because $4\mid c$. By Definition~\ref{def:D} and Lemma~\ref{lem:V-forms}(a) we can write it as $y\cdot y$ with $y_0=0$ and coprime $y_i$. Take $y'\in\Z^4$ with $y'_0=0$ and $y\cdot y'=1$.

\step{Step 2: the relations.} Put $V=A^4\times(Z^{(p)})^4$ and $\chi=\diag(\chi_A,\chi_Z^{(p)}):V\to V'^2$. On $V$ let $[y]$ act on both factors, let $\sigma=\diag(1,-1)$, and put
\[J=\chi^{-1}J_b\chi+p[y]\sigma,\qquad J'=[y']\sigma .\]
By Lemma~\ref{lem:V-hamilton}, the entries of $p\chi^{-1}J_b\chi$ are integer multiples of $\Fr\,\psi'$ and $\psi'^\dagger\Ver$, and this map commutes with $[y]$ and $[y']$ because $J_b$ commutes with $M_2(\fo)$. It is skew and anticommutes with $\sigma$. So $J$ and $J'$ are skew, and \eqref{eq:cm-relations} follows from \eqref{eq:finish-I}.

\step{Step 3: the tangent map.} Write $\Phi'_s\chi=\chi'\Phi$ with a $p$-isogeny $\Phi:V\to W$ and a $D'$-isogeny $\chi':W\to W_s^2$ (Fact~\ref{fact:ppav}(d)), and put $J_W=\Phi J\Phi^{-1}$.
\[\begin{tikzcd}[row sep=1.3em,column sep=3.2em]
A\arrow[r,hook]&V\arrow[r,"\Phi"]\arrow[d,"\chi"']&W\arrow[r,"\varphi"]\arrow[d,"\chi'"]&U\\
&V'^2\arrow[r,"\Phi'_s"]&W_s^2
\end{tikzcd}\]
By Lemma~\ref{lem:V-hamilton}, $\chi J\chi^\dagger=J_{D'b}+pS\sigma$ with $S\in M_2(\fo)$. By Lemma~\ref{lem:V-J}, $D'^2J_W=\chi'^\dagger\Phi'_s(\chi J\chi^\dagger)\Phi_s'^{-1}\chi'$ is an endomorphism whose tangent map is a scalar. The map $p^2J_W=\Phi\,pJ\,\Phi^\dagger$ is an endomorphism, and $p\nmid D'$. So Lemma~\ref{lem:cm-quotient} applies and gives the quotient $\varphi:W\to U$.

\step{Step 4: the quotient.} The kernel of the $D'N$-isogeny $\varphi\chi'^\dagger:W_s^2\to U$ is the sum of $\Phi'_s\chi(V[D'])$ and $\Phi'_s\chi J(V[N])$, by Fact~\ref{fact:ppav}(c). Theorems~\ref{thm:interp} and~\ref{thm:ppav}(a), (b) give a theta model of $W_s^2$ and generators of these groups from $\psi'$ and $\desc(\Phi'_s)$, and Theorem~\ref{thm:ppav}(c) gives the isogeny. The admissible map is the restriction of $\varphi\Phi=(\varphi\chi'^\dagger)\Phi'_s\chi/D'$ to $A$, of polarized degree $pN$. Compute its values at the level $N_4/D'>p^3(pN)^2$. The dimension is at most $8$, as in part~(a).
\end{proof}
\section{From a set of multiples to the Gaussian state}\label{sec:V-last}

We construct Step~3 of Algorithm~\ref{alg:V} and prove Theorem~\ref{thm:V-gauss}. We map a state $\Psi[\cD]$ to $\Theta_w$ by way of a state whose degrees are the multiples of the integers in the support of $\cD$.

Informally, the argument is as follows. At degrees up to $TNp<N^2/16$ an isogeny is computed from its residue class. So the Fourier transform of Lemma~\ref{lem:fourier} acts on isogenies. It maps $\Theta_w$ to $\Theta_{w'}$ with $ww'=(Np)^2$, and it takes the place of $\ket{\Theta_{w'}}\bra{\Theta_w}$ in the amplification by Theorem~\ref{thm:V-extension}. Interpolation keeps only the low frequencies, those of degree up to $TNp$, at which a function of the degree acts by its mean over nearby degrees (Heuristic~\ref{h:interp}). So we take a set of degrees that has about the same density at all sizes, and a set of multiples has this property (Lemma~\ref{lem:V-multiples}). Proposition~\ref{prop:V-last} treats general sets. In the proof of Theorem~\ref{thm:V-gauss}, the support of $\cD$ is a product set (Definition~\ref{def:adapted}) with one prime in $\cP_{Y_k}$ and primes of size $\Lc c$, and the multiples have cofactors up to $\Lc0$.

The following condition ensures that a multiple $n\le n_*$ determines its divisor in the set, and that the cofactor is prime to this divisor and to $p$ (Lemma~\ref{lem:V-multiples}(a)).\keeplead

\begin{definition}[separated set]\label{def:V-separated}
A set $\mathcal U$ of positive integers prime to $p$ is \emph{$n_*$-separated} if it is primitive, that is, no element divides another one, and if each $m\in\mathcal U$ exceeds $n_*/p$ and is $(n_*/m)$-rough, that is, all its prime factors exceed $n_*/m$.
\end{definition}

\begin{proposition}[from a separated set to the Gaussian state]\label{prop:V-last}
Assume Heuristic~\ref{h:interp}. Let $t_*\in[1,\sqrt T]$ be an integer, $N$ a level with $16T^2p<N\le p^2$, and $\cD$ a distribution on a set $\mathcal U$ of integers. Let $k_*,k^*,\mu_*,\mu_0$ be numbers with the following properties.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Separation)] $\mathcal U$ is $Np$-separated, and $1\le k_*\le Np/m\le k^*$ for $m\in\mathcal U$.
\item[(Density bounds)] $p^{-1/6}\le\mu_*\le\mu_0\le1$, and $h(m)=\mu_0\cD(m)m^2/\sigma_1(m)\le1$ for $m\in\mathcal U$.
\item[(Computability)] $h$ and membership in $\mathcal U$ are computed in polynomial time with an oracle for factoring.
\end{description}
Then there is a circuit of cost $k^*+\mu_*^{-1/2}$ in space $k^*$ that maps $\Psi[\cD]$ to $\Theta_{t_*Np}$ with error $O\bigl(\eta_0\mu_0^{-1/2}+t_*^3k_*^{-1/2}+p^{-1/6}\bigr)$, where $\eta_0^2=(1+4\uppi t_*)e^{-4\uppi t_*}$.
\end{proposition}
The circuit multiplies the degree by a cofactor up to $k^*$. Then it applies Theorem~\ref{thm:V-extension}, with about $\mu_*^{-1/2}$ uses of an operator that contains one Fourier transform and one interpolation, from residue classes to isogenies. Put
\[\sigma_0(n)=\sum_{d\mid n}1,\qquad\sigma^*(n)=\sum_{d\mid n,\ p\nmid d}d .\]
The number of kernels of isogenies of degree $n$ from a curve is $\sigma^*(n)$.

\begin{lemma}[sets of multiples]\label{lem:V-multiples}
Let $\mathcal U$ be $n_*$-separated with $1\le k_*\le n_*/m$ for $m\in\mathcal U$.
\begin{enumerate}
\item An integer $n\in[1,n_*]$ has at most one divisor $m\in\mathcal U$, and then $n/m$ is prime to $pm$.
\item Extend $h:\mathcal U\to[0,1]$ by $h(n)=h(m)$ to the $n\le n_*$ with such a divisor and by $0$ to the others, and put $\mu_0=\sum_mh(m)\sigma_1(m)/m^2$. Then $\sum_{n\le x}(h(n)-\mu_0)\sigma^*(n)\ll\mu_0n_*^2k_*^{-1/2}$ for $x\le n_*$.
\end{enumerate}
\end{lemma}
\begin{proof}
The divisor $m$ is the $(n_*/m)$-rough part of $n$, its largest $(n_*/m)$-rough divisor, and of two such parts one divides the other. So the sum is $\sum_mh(m)\sigma_1(m)S(x/m)-\mu_0(S(x)-pS(x/p))$, where $S(x)=\sum_{k\le x}\sigma_1(k)=\uppi^2x^2/12+O(x^{3/2})$ for $x>0$ \cite[Theorem~324]{HaW}. Use $m\le n_*/k_*$ and $k_*<p$.
\end{proof}

The next heuristic bounds the left side of (Second moment) in the amplification by the sums in Lemma~\ref{lem:V-multiples}(b), which give the number $\eta_2$ for $g=h-\mu_0$.\keeplead

\begin{heuristic}[second moment, interpolation]\label{h:interp}
Let $t_*\in[1,\sqrt T]$ be an integer, $N$ a level with $16T^2p<N\le p^2$, and $w=Np/t_*$. Let $\Res$ be the restriction of $\Res_N$ to the degrees up to $t_*^2Np$, and put $\op F=\Res^*\op F'\Res$ with the operator $\op F'$ of Lemma~\ref{lem:fourier}. Let $g:\Z\to[-1,1]$ vanish outside $[1,Np]$, and let $\abs{\sum_{n\le x}g(n)\sigma^*(n)}\le\eta_2w^2$ for all $x$. Then $\norm{\op Fg(\deg)\Theta_w}\ll t_*\eta_2+p^{-1/3}$.
\end{heuristic}
On the span of the $\ket\psi$ we have
\[\op F=\frac1{N^2p}\sum_Z\ \sum_{\psi,\psi'\in L_Z,\ \deg\le t_*^2Np}\e\bigl(-\ip\psi{\psi'}/(Np)\bigr)\ket{\psi'}\bra\psi .\]
For $\deg\psi\le Np$ the numbers $\ip\psi{\psi'}/(Np)$ are at most $2t_*$ in absolute value. So the coefficients of $\op Fg(\deg)\Theta_w$ are sums of $g(\deg\psi)$ against functions on $L_Z\otimes\R$ with $O(t_*)$ oscillations in this range. If the isogenies $\psi$ of degree $n$ are equidistributed in their target $Z$ and their direction $\psi/\sqrt n$, then only their number $\sigma^*(n)$ matters. The means over the directions have bounded variation, so partial summation gives the first term. The second term bounds the deviation. It comes from the Ramanujan bound \cite[Th\'eor\`eme~8.2]{Del} for Hecke operators on functions of a curve and a direction. For the proof see Theorem~\ref{thm:V-moment-interp}.

\begin{proof}[Proof of Proposition~\ref{prop:V-last}]
Put $w=Np/t_*$ and $a=\sqrt{\mu_0}$, and extend $h$ as in Lemma~\ref{lem:V-multiples}. The divisor $m$ of $n$ is its $(Np/m)$-rough part, so it is computed by factoring. We may assume that the error term is less than a suitable constant.

\step{The cofactor.} For given $m$, prepare $\Psi[\cD_m]$ for the distribution $\cD_m(k)$ on $[1,Np/m]$ that is proportional to $\sigma_1(k)e^{-4\uppi mk/w}$, and apply $\Add$ for the pairs $(m,k)$. The register for $k$ is prepared by Theorem~\ref{thm:svt}, and Proposition~\ref{cor:V-encoding}(f), (d) applies, since $k\le k^*$ and $k<p$. The sum of these weights is $(c_wm)^{-2}(1+O(\eta_0^2+t_*^2k_*^{-1/2}))$. By \eqref{eq:state-theta}, the result differs from $h(\deg)^{1/2}\Theta_w/a$ by the same error.

\step{The amplification.} Take $\Res$, $\op F'$ and $\op F$ as in Heuristic~\ref{h:interp}. Let $\op P$ multiply $\ket{Z,\kappa,x}$ by $h(n)$, where $n\equiv\deg_\kappa x\pmod{Np}$ and $1\le n\le Np$. Apply $\Res$, and then Theorem~\ref{thm:V-extension} with $\op X=\Res^*\op F'\op P^{1/2}$, $u=\Res\,h(\deg)^{1/2}\Theta_w/a$ and $v=\Theta_{t_*Np}$. For both squared widths $w''$, the part of $\Theta_{w''}$ of degree $0$ or above $t_*w''$ has squared norm $\eta_0^2+O(1/p)$. By Lemma~\ref{lem:fourier}, $\op F'\Res_N\Theta_w\nearly\Res_Nv$. With $g=h-\mu_0$ on $[1,Np]$ we get
\[\op X^*v=au+O(\eta_0+p^{-1/2}),\qquad\op Xu=av+\op Fg(\deg)\Theta_w/a+O(\eta_0+p^{-1/2}).\]
Apply Heuristic~\ref{h:interp} with $\eta_2=O(\mu_0t_*^2k_*^{-1/2})$, and divide by $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V-gauss}]
Put $t_*=t_0$ and $k_*=t_0^8$, let $m$ be an integer within $1$ of $\ru/c$, and let $y_j=Y_j(N_2p/(k_*Y_k),m)=\Lc c$ be as in Lemma~\ref{lem:exponents}. Let $\mathcal U$ be the product set of $y_1,\dots,y_m,Y_k$ (Definition~\ref{def:adapted}). For $n\in\mathcal U$ the number $N_2p/n$ lies between $k_*$ and $k^*=4^{m+1}k_*=\Lc0$, so $\mathcal U$ is $N_2p$-separated. The states $\Psi_{y_j}$ have cost $\Lc c$ by Proposition~\ref{cor:V-encoding}(f). The operator $\Add$ for $\cT=\cP_{y_1}\times\dots\times\cP_{y_m}\times\cP_{Y_k}$ is efficient by part~(d), and it maps the tensor product of the $\Psi_{y_j}$ and $\Psi_{Y_k}$ to $\Psi[\cD]$, where $\mu_0\cD(n)=h(n)\sigma_1(n)/n^2$ with $h(n)=n^2/(y_1\cdots y_mY_k)^2\le1$. By \eqref{eq:direct-primes}, $\mu_0$ lies between $\mu_*=\mu_{\mathcal U}\ge1/\Lc{1/(2c)}$ and $1$. So Proposition~\ref{prop:V-last} applies at the level $N_2$, with cost $\Lc{1/(4c)}$ in space $\Lc0$ and error $O(1/t_0)$. Apply Lemma~\ref{lem:V-error}(a).
\end{proof}
\section{Brandt operators and theta series}\label{sec:hecke}

Step~2 of Algorithm~\ref{alg:V} uses degrees $n$ of size $pN$ at a level $N<p$. They exceed the bound $N^2/4$ of Theorem~\ref{thm:interp}, so interpolation at the level $N$ does not apply to them, and we use the Brandt operators $\op B_n$, which do not depend on $A$. This section diagonalizes them (Proposition~\ref{prop:eigen}), attaches a cusp form to each eigenvector but one (Propositions~\ref{prop:kernel-law} and~\ref{prop:kernel-eichler}), and defines the space of functions on which the amplifications of Section~\ref{sec:V-stage} act.

The section uses Theorem~\ref{thm:theta}, the theory of newforms and, in Proposition~\ref{prop:eigen}(c), Heuristic~\ref{h:primes}(b). The results are stated for smooth levels, and Lemma~\ref{lem:V-two}(a) extends them to powers of two.

Let $\tau=u+\ii v$ be a point of the upper half-plane $\HH$, and let $\Gamma_0(p)$ be the group of the matrices in $\SL_2(\Z)$ whose lower left entry is divisible by $p$.

\step{Outline.} Informally, theta series relate two commuting actions on the pairs $(Z,M)$ of a curve and a matrix modulo $N$. Isogenies act from the left, by $M\mapsto M(\varphi)M$, and they give the Brandt operators, whose circuits compute a list of isogenies. Matrices act from the right, by permutations of strings, and after a Fourier transform in one column this action is the Weil representation (Section~\ref{sec:hecke-theta}). For a vector $f$ in the space $\cW^0$ of Definition~\ref{def:brandt}, the vectors $\op B_nf$ are, up to unitary maps, the coefficients of $\e(n\tau/N)$ in a vector-valued cusp form $\theta_f$ for $\Gamma_0(p)$.
A point of $\Gamma_0(p)\backslash\HH$ is a lattice $\Lambda\subset\C$ with a sublattice of index $p$, up to homothety, so $\theta_f$ is a function of a curve $Z$ and a lattice $\Lambda$. Its sum $\op C_\ell\theta_f$ over the isogenies of degree $\ell$ equals its sum $\op T_\ell\theta_f$ over the sublattices of index $\ell$ (Remark~\ref{rem:kernel-lattices}). So in Section~\ref{sec:V-stage} we compute the eigenvalues with the $\op C_\ell$, and the iterations of the amplifications use the $\op T_\ell$.

\subsection{Brandt operators}\label{sec:staged}
The Hecke operator $\op C_n$ of Definition~\ref{def:pairs} multiplies $\det M$ by $n$. We divide the second column of $M$ by $n$, so that all operators act on one space, that of functions on the supersingular points of the modular curve $X(N)$.\keeplead

\begin{definition}[Brandt operators]\label{def:brandt}
Let $N>1$ be a level.
\begin{enumerate}
\item The \emph{Brandt module} $\cW$ is the space with the orthonormal basis of the distinct vectors $\kket{Z,M}$, $M\in\SL_2(\Z/N)$. The \emph{Eisenstein vector} $f_0$ is the unit vector along their sum, and the \emph{cuspidal subspace} $\cW^0$ is its orthogonal complement in $\cW$.
\item For $n\ge1$ prime to $N$, the \emph{Brandt operator} $\op B_n$ on $\cW$ is $\op C_n$ followed by the permutation $M\mapsto M\diag(1,n)^{-1}$.
\item For a finite set $\cN$ of such $n$ put $\op B[\cN]=\sum_{n\in\cN}\ket n\otimes\op B_n$.
\end{enumerate}
\end{definition}
Let $Y<\min(p,N^2/16)$, and let no prime in $\cP_Y$ divide $N$. By \eqref{eq:tools-hecke}, the efficient operator $\Mat_N$, followed by the permutations in (b), maps $\Psi_Y$ to the unit vector along $\op B[\cP_Y]\kket{A,1}$. We identify the two vectors and write
\[\Psi_Y=\op B[\cP_Y]\kket{A,1}\,\big/\,\norm{\op B[\cP_Y]\kket{A,1}}.\]
 The map from $f$ to the unit vector along $\op B[\cP_Y]f$ is not linear. We replace it by the polar factor of $\op B[\cP_Y]$, which agrees with it on common eigenvectors of the $\op B_n$.

\begin{proposition}[eigenbasis]\label{prop:eigen}
Let $N$ be a smooth level with $1<N<p$. The vector $f_0$ is an eigenvector of all $\op B_n$. There are an orthonormal basis $(f_i)_{i\ge1}$ of $\cW^0$ and multiplicative functions $\lambda_i$ on the positive integers prime to $N$ with the following properties.
\begin{enumerate}
\item $\op B_nf_i=\sqrt n\,\lambda_i(n)f_i$.
\item $\abs{\lambda_i(n)}$ is at most the number of divisors of $n$.
\item Under Heuristic~\ref{h:primes}, $\sum_{\ell\in\cP_Y,\ \ell\nmid pN}\abs{\lambda_i(\ell)}^2\ge\frac12\abs{\cP_Y}$ for integers $Y\ge T$.
\end{enumerate}
\end{proposition}
The proof is in Section~\ref{sec:hecke-eichler}. For $n$ prime to $pN$, the eigenvalues are Fourier coefficients of newforms of weight $2$ (Proposition~\ref{prop:kernel-eichler}). For primes $n\ne p$, part~(b) is the Ramanujan bound for isogeny graphs with level structure \cite{CoL}, \cite[Theorem~3.10]{PW}.

By Proposition~\ref{prop:eigen}(a),
\begin{equation}\label{eq:staged-product}
\op B[\cN]f_i=\Bigl(\sum_{n\in\cN}\sqrt n\,\lambda_i(n)\ket n\Bigr)\otimes f_i .
\end{equation}
These vectors are pairwise orthogonal. Let $\sgn\op B[\cN]$ be the polar factor of the restriction $\cW^0\to\ell^2(\cN)\otimes\cW^0$. It maps $f_i$ to the unit vector along \eqref{eq:staged-product}, or to $0$ if this vector is zero.

Under Heuristic~\ref{h:primes}, the operator $\sgn\op B[\cP_y]$ has cost $y^{3/2}$ in the range of Lemma~\ref{lem:V-brandt}(b). Informally, the superposition of the isogenies of degree $\ell$ from $Z$ has cost $\ell$, but it leaves $Z$ in a register. The operator $\op B_\ell/(\ell+1)$ has the same cost and removes $Z$, and its eigenvalues on $\cW^0$ are $O(\ell^{-1/2})$. A single eigenvalue may vanish, so we take the sum over all primes of one size.

\subsection{Vector-valued cusp forms}\label{sec:hecke-forms}
Put
\[\gamma_1=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad\gamma_2=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad\delta_n=\begin{pmatrix}1&0\\0&n\end{pmatrix}.\]
The Fourier coefficients of a vector-valued form lie in different eigenspaces of $\gamma_1$, and the $\delta_n$ map them to one space, as in Definition~\ref{def:brandt}. Terms with a fractional index $n/\ell$ are omitted.

\begin{definition}[cusp forms, Hecke operators on lattices in $\C$]\label{def:forms}
Let $N\ge1$ be prime to $p$, and let $\varrho$ be a unitary representation of $\GL_2(\Z/N)$ on a space $\cY$ of finite dimension, with $\varrho(-1)=1$. Write $\varrho(a)$ for the action of a scalar matrix, the inverse of the diamond operator $\langle a\rangle$.
\begin{enumerate}
\item $S_2(\varrho)$ is the space of the holomorphic functions $F:\HH\to\cY$ with
\begin{equation}\label{eq:kernel-law}
F(\gamma\tau)=(c\tau+d)^2\varrho(\gamma)F(\tau)\quad\text{for }\gamma=\mat abcd\in\Gamma_0(p)
\end{equation}
and finite Petersson norm $\norm F^2=\int_{\Gamma_0(p)\backslash\HH}\norm{F(\tau)}^2\dd u\,\dd v$.
\item We write $F(\tau)=\sum_na_F(n)\,\e(n\tau/N)$, and $b_F(n)=\varrho(\delta_n)^{-1}a_F(n)$ for $n$ prime to $N$.
\item For a prime $\ell\nmid pN$ put $\op T_\ell F(\tau)=\sum_\delta\ell\,d^{-2}\varrho(\delta)^{-1}F(\delta\tau)$, where $\delta=\mat ab0d$ runs over the integer matrices with $ad=\ell$ and $0\le b<d$.
\item $\cY_n$ is the eigenspace of $\varrho(\gamma_1)$ for $\e(n/N)$, and $\varrho$ is \emph{generic} if $\cY_1$ generates the representation $\cY$.
\end{enumerate}
\end{definition}
By \eqref{eq:kernel-law} for $\gamma_1$ we have $a_F(n)\in\cY_n$. For $n$ prime to $N$ we have $\cY_n=\varrho(\delta_n)\cY_1$, so all $b_F(n)$ lie in $\cY_1$. An operator on $\cY$ that commutes with $\varrho$ acts on the values of the $F\in S_2(\varrho)$ and commutes with the $\op T_\ell$, and so does its adjoint.

The next lemma gives the action of $\op T_\ell$ on the $b_F(n)$, which determine $F$ if $\varrho$ is generic.\keeplead

\begin{lemma}[Fourier coefficients]\label{lem:kernel-cusp}
Let $N$ and $\varrho$ be as in Definition~\ref{def:forms}, and let $\ell\nmid pN$ be a prime.
\begin{enumerate}
\item A holomorphic function $F$ with \eqref{eq:kernel-law} lies in $S_2(\varrho)$ if and only if $F(\tau)$ and $\tau^{-2}F(-1/\tau)$ are series in positive powers of $\e(\tau/(pN))$. The space $S_2(\varrho)$ has finite dimension.
\item $\op T_\ell$ acts on $S_2(\varrho)$, we have $\op T_\ell^*=\varrho(\ell)\op T_\ell$, and for $n$ prime to $N$
\begin{equation}\label{eq:kernel-hecke}
b_{\op T_\ell F}(n)=b_F(\ell n)+\ell\,\varrho(\ell)^{-1}b_F(n/\ell).
\end{equation}
\item Let $\varrho$ be generic and $F\in S_2(\varrho)$. If $b_F(n)=0$ for all $n$ prime to $N$, then $F=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (b) are proved as for scalar forms (Section~\ref{sec:S-forms-expansion}). In (c), the values of $F$ are orthogonal to the spaces $\varrho(\delta_d)\cY_1$, $d\in(\Z/N)^\times$. By \eqref{eq:kernel-law} the span of the values is stable under $\Gamma_0(p)$, which maps onto $\SL_2(\Z/N)$. Every element of $\GL_2(\Z/N)$ is a product $\gamma\delta_d$ with $\det\gamma=1$, so the values are orthogonal to $\cY$.
\end{proof}

\subsection{Theta series}\label{sec:hecke-theta}
Let $\Lambda\subset\C$ be a lattice with basis $x_1,x_2$. An element of $Z[N]\otimes\Lambda$ has the form $m_1\otimes x_1+m_2\otimes x_2$, where the points $m_1,m_2\in Z[N]$ are the columns of a matrix $M$. A change of basis by $\gamma$ replaces $M$ by $M\gamma^{-1}$, and an isogeny $\varphi$ replaces $M$ by $\varphi M$. So right multiplication is a representation that commutes with the $\op C_n$ and permutes strings. The Fourier transform in one column intertwines it with the Weil representation of the form $\det$ on $M_2(\Z/N)$, under which theta series transform. Only degrees prime to $N$ occur in Definition~\ref{def:brandt}, so we take a generic subrepresentation.

\begin{definition}[right multiplication, partial Fourier transform]\label{def:kernel-curves}
Let $N>1$ be a level. For $\delta\in\GL_2(\Z/N)$ and a matrix $M=(m_1,m_2)$ with columns $m_1,m_2$ put
\[\varrho(\delta)\ket{Z,M}=\ket{Z,M\delta^{-1}},\qquad\op F_{\mathrm c}\ket{Z,(m_1,m_2)}=\frac1N\sum_{m'\in(\Z/N)^2}\e\Bigl(\frac{\det(m',m_2)}N\Bigr)\ket{Z,(m_1,m')}.\]
Let $\cV$ be the span of the $\kket{Z,M}$, $M\in M_2(\Z/N)$, let $\cY$ be the representation generated by $\op F_{\mathrm c}\cW$, and write $S_2(\cY)$ for $S_2(\varrho|_\cY)$.
\end{definition}

\begin{remark}[lattices in $\C$]\label{rem:kernel-lattices}
Let $F\in S_2(\cY)$ and $\tau=x_1/x_2\in\HH$. Multiply the coordinate of $F(\tau)$ at $\ket{Z,M}$ by $\abs{\Aut Z}^{1/2}\operatorname{vol}(\C/\Lambda)\,x_2^{-2}$. By \eqref{eq:kernel-law}, the product depends only on $Z$, $\Lambda$, the sublattice $\Z px_1+\Z x_2$ and the element of $Z[N]\otimes\Lambda$. On these functions, $\op C_\ell$ is the sum over the $\ell+1$ isogenies of degree $\ell$ with target $Z$, up to automorphisms of the source, and $\op T_\ell$ is the sum over the $\ell+1$ sublattices of index $\ell$ (Figure~\ref{fig:kernel-tie}).
\end{remark}

\begin{figure}[htb]\centering
\begin{tikzpicture}[font=\footnotesize,>={Stealth[length=5pt]},cv/.style={draw,circle,fill=white,inner sep=0.8pt,minimum size=15pt}]
  \node[cv,thick] (Z) at (2.3,0.72) {$Z$};
  \foreach \i/\y in {1/1.4,2/0.72,3/0.04}{\node[cv] (Z\i) at (0.3,\y) {$Z_\i$};\draw[->,rust,thick] (Z\i) -- (Z);}
  \node[rust,align=center] at (1.3,-0.55) {$\op C_2$: three isogenies of degree $2$};
  \begin{scope}[shift={(9.0,0.2)},x={(0.75cm,0cm)},y={(0.25cm,0.62cm)}]
    \foreach \a in {-1,...,5}{\foreach \b in {-0,...,2}{\fill[black!70] (\a,\b) circle[radius=1.3pt];}}
    \foreach \a in {-1,1,3,5}{\foreach \b in {0,1,2}{\draw[ink,thick] (\a,\b) circle[radius=3.2pt];}}
    \draw[->,thick] (1,0) -- node[below,inner sep=3pt]{$x_2$} (2,0);
    \draw[->,thick] (1,0) -- node[left,inner sep=3pt,pos=0.55]{$x_1$} (1,1);
  \end{scope}
  \node at (13.9,0.82) {$\Lambda$};
  \node[ink,align=center] at (10.8,-0.55) {$\op T_2$: three sublattices of index $2$ (one is circled)};
  \draw[<->,dashed] (Z) -- node[above,align=center]{$m_1\otimes x_1+m_2\otimes x_2$} node[below]{$\in Z[N]\otimes\Lambda$} (7.9,0.72);
\end{tikzpicture}
\caption{The two Hecke operators of degree $2$, without the sublattice of index $p$. An isogeny $Z_i\to Z$ of degree prime to $N$ identifies $Z_i[N]\otimes\Lambda$ with $Z[N]\otimes\Lambda$, and $Z[N]\otimes\Lambda'=Z[N]\otimes\Lambda$ for a sublattice $\Lambda'$ of index prime to $N$.}\label{fig:kernel-tie}
\end{figure}

The next lemma collects the relations between $\op C_n$, $\op B_n$, $\varrho$ and $\op F_{\mathrm c}$.\keeplead

\begin{lemma}[Hecke relations, Weil representation]\label{lem:kernel-rules}
Let $N>1$ be a smooth level, $\ell\nmid pN$ a prime, $n\ge1$ and $a,d\in(\Z/N)^\times$.
\begin{enumerate}
\item $\op C_\ell\op C_n=\op C_{\ell n}+\ell\,\varrho(\ell)^{-1}\op C_{n/\ell}$ and $\op C_p\op C_n=\op C_n\op C_p=\op C_{pn}$. The operator $\op C_p$ is unitary on $\cV$, and $\op B_\ell f_0=(\ell+1)f_0$, $\op B_pf_0=f_0$.
\item If $n$ is prime to $N$, then $\op C_n^*=\varrho(n)\op C_n$, $\op F_{\mathrm c}\op C_n=\varrho(\delta_n)\op C_n\op F_{\mathrm c}$, and $\op F_{\mathrm c}\op B_n=\op C_n\op F_{\mathrm c}$ on $\cW$.
\item With the polar form $\ip\cdot\cdot$ of $\det$,
\[\op F_{\mathrm c}^*\varrho(\gamma)\op F_{\mathrm c}\ket{Z,M}=\begin{cases}\e(\det M/N)\ket{Z,M}&\text{if }\gamma=\gamma_1,\\\varrho(\diag(a,d^{-1}))\ket{Z,M}&\text{if }\gamma=\diag(a,d),\\N^{-2}\sum_{M'}\e(-\ip M{M'}/N)\ket{Z,M'}&\text{if }\gamma=\gamma_2.\end{cases}\]
\end{enumerate}
\end{lemma}
The proof is a computation (Section~\ref{sec:S-forms-rules}). The projector onto $\cV$ is $\op C_1$, which commutes with $\op F_{\mathrm c}$ by (b). So $\op F_{\mathrm c}\cW$ is the eigenspace of $\varrho(\gamma_1)$ in $\cV$ for $\e(1/N)$, by (c). Hence $\cY_1=\op F_{\mathrm c}\cW$, the representation $\cY$ is generic, and it is stable under the $\op C_n$ and their adjoints. We have $\varrho(-1)=1$ on $\cV$ because $-1\in\Aut Z$.

We deduce the law for $\Gamma_0(p)$ from Theorem~\ref{thm:theta}, first for the theta series of one pair of curves. The projection onto $\cY$ of a linear combination of these series gives $\theta_f$ (Proposition~\ref{prop:kernel-law}).\keeplead

\begin{lemma}[theta series of a pair of curves]\label{lem:kernel-pair}
Let $N>1$ be a smooth level, $E,Z$ curves in canonical form and $M_1\in\SL_2(\Z/N)$. The series
\[\theta^\circ(\tau)=\sum_{\varphi\in\Hom(E,Z)}\e(\tau\deg\varphi/N)\,\op F_{\mathrm c}\ket{Z,M(\varphi)M_1}\]
satisfies \eqref{eq:kernel-law} for $\varrho$ on the span of the $\ket{Z,M}$, and $\tau^{-2}\theta^\circ(-1/\tau)$ is a power series in $\e(\tau/(pN))$ whose constant term does not depend on $E$ and $M_1$.
\end{lemma}
\begin{proof}
\step{Step 1: the component $\dd\psi=0$.} Let $\theta$ be the series \eqref{eq:theta} for $L=\Hom(E^{(p)},Z)$. Since $(E^{(p)})^{(p)}=E$, Proposition~\ref{prop:residues}(a) gives $L^\circ=\Hom(E,Z)\Fr$ with $\Fr:E^{(p)}\to E$. Use the coordinates $(M(\psi)M_0,\dd\psi)$ with $M_0=M(\Fr)^{-1}M_1$. Then $\theta^\circ=(\op F_{\mathrm c}\otimes\bra0)\,\theta$. Since $p\det M_0=1$, the form $\deg_\kappa/(Np)$ is the sum of $\det/N$ and a form on $\F_q$, so the operator $\omega(\gamma)$ of Theorem~\ref{thm:theta}(b) is a tensor product.

\step{Step 2: the coset $\Gamma_0(p)\gamma_2$.} Let $\gamma=\mat abcd$ with $c\ge1$ prime to $Np$ and $p\mid d$. The first factor of $\omega(\gamma)$ is $\op F_{\mathrm c}^*\varrho(\gamma)\op F_{\mathrm c}$, by Lemma~\ref{lem:kernel-rules}(c) and $\gamma\equiv\gamma_1^{a/c}\diag(c^{-1},c)\,\gamma_2^{}\gamma_1^{d/c}\pmod N$. In the second factor all entries in the row of $0$ are $-1/p$, because $p\mid d$. Hence
\[(c\tau+d)^{-2}\varrho(\gamma)^{-1}\theta^\circ(\gamma\tau)=-\frac1p\sum_{\psi\in L}\e\Bigl(\frac{\tau\deg\psi}{Np}\Bigr)\op F_{\mathrm c}\ket{Z,M(\psi)M_0}\]
does not depend on $\gamma$. The case $\gamma_2$ gives the second claim.

\step{Step 3: the group $\Gamma_0(p)$.} Comparing $\gamma_2$ with $\gamma'\gamma_2$ gives \eqref{eq:kernel-law} for the $\gamma'\in\Gamma_0(p)$ whose lower right entry is positive and prime to $N$, among them $\gamma_1$. Every element of $\Gamma_0(p)$ has the form $\pm\gamma'\gamma_1^j$, and $\varrho(-1)\theta^\circ=\theta^\circ$.
\end{proof}

\begin{proposition}[theta series]\label{prop:kernel-law}
Let $N>1$ be a smooth level and $f\in\cW^0$. There is exactly one $\theta_f\in S_2(\cY)$ with $b_{\theta_f}(n)=\op F_{\mathrm c}\op B_nf$ for all $n\ge1$ prime to $N$. It satisfies $\op C_\ell\theta_f=\op T_\ell\theta_f$ for all primes $\ell\nmid pN$.
\end{proposition}
\begin{proof}
Multiply the series of Lemma~\ref{lem:kernel-pair} by $\braket{E,M_1}f(\abs{\Aut E}\abs{\Aut Z})^{-1/2}$ and sum over $E$, $M_1$ and $Z$. Both constant terms are multiplied by $\sum\braket{E,M_1}f\abs{\Aut E}^{-1/2}$, which is a multiple of $\braket{f_0}f=0$. So the sum is $\sum_{n\ge1}\op F_{\mathrm c}\op C_nf\,\e(n\tau/N)$, and its projection $\theta_f$ onto $\cY$ lies in $S_2(\cY)$ by Lemma~\ref{lem:kernel-cusp}(a). By Lemma~\ref{lem:kernel-rules}(b) we have $b_{\theta_f}(n)=\op C_n\op F_{\mathrm c}f=\op F_{\mathrm c}\op B_nf$. By \eqref{eq:kernel-hecke} and Lemma~\ref{lem:kernel-rules}(a), $b_{\op T_\ell\theta_f}(n)=\op C_\ell\op C_n\op F_{\mathrm c}f=b_{\op C_\ell\theta_f}(n)$. Lemma~\ref{lem:kernel-cusp}(c) gives the last claim and the uniqueness.
\end{proof}
We denote the space of these theta series (theta lifts) by
\[S_\theta=\{\theta_f:f\in\cW^0\}\subseteq S_2(\cY).\]

\subsection{Eichler's correspondence with level structure}\label{sec:hecke-eichler}
We compare the eigenvalues of $\op C_\ell$ and $\op T_\ell$ through scalar forms. For a character $\chi$ modulo $\mathfrak n$, let $S_2(\mathfrak n,\chi)$ be the space of cusp forms of weight $2$ for $\Gamma_0(\mathfrak n)$ with character $\chi$, that is, of the holomorphic $\phi=\sum_na_\phi(n)\,\e(n\tau)$ of finite Petersson norm with $\phi(\gamma\tau)=\chi(d)(c\tau+d)^2\phi(\tau)$. We call $\phi\ne0$ an \emph{eigenform} with eigenvalues $\sqrt\ell\,\lambda(\ell)$ if
\[a_\phi(\ell n)+\chi(\ell)\,\ell\,a_\phi(n/\ell)=\sqrt\ell\,\lambda(\ell)\,a_\phi(n)\qquad\text{for all $n\ge1$ and all primes $\ell\nmid\mathfrak n$.}\]
A newform of weight $2$ \cite[Definition~5.8.1]{DS} is written as $g=\sum_n\sqrt n\,\lambda_g(n)\,\e(n\tau)$ with $\lambda_g(1)=1$, and $\cond(g)$ is its conductor.

\begin{fact}[newforms; {\cite[Corollary~4.6.20]{Miy}, \cite[Proposition~5.8.5]{DS}, \cite[Th\'eor\`eme~8.2]{Del}}]\label{fact:kernel-newforms}\leavevmode
\begin{enumerate}
\item An eigenform $\phi\in S_2(\mathfrak n,\chi)$ is a linear combination of the functions $g(d\tau)$ with $d\cond(g)\mid\mathfrak n$, for a newform $g$, the \emph{newform of $\phi$}. The eigenvalues are the $\sqrt\ell\,\lambda_g(\ell)$, and $g$ is determined by them and by $\chi$.
\item Let $g$ be a newform and $\ell\nmid\cond(g)$ a prime. Then $\abs{\lambda_g(\ell^j)}\le j+1$ for $j\ge1$, and $\abs{\lambda_g(\ell)^2-\lambda_g(\ell^2)}=1$.
\end{enumerate}
\end{fact}

Part (a) of the next proposition is a case of the correspondence of Eichler, Shimizu and Jacquet--Langlands \cite{Eic,Shi}, \cite[Theorem~14.4]{JL}. Part~(b) uses the steps of its proof. It is the multiplicity one statement behind Heuristic~\ref{h:filter}, and it is applied in Sections~\ref{sec:VS-trace} and~\ref{sec:V-explicit}.

\Needspace{9\baselineskip}
\begin{proposition}[Eichler's correspondence]\label{prop:kernel-eichler}
Let $N>1$ be a smooth level. There are an orthonormal basis $(f_i)_{i\ge0}$ of $\cW$ with first vector $f_0$, multiplicative functions $\lambda_i$ on the positive integers prime to $N$, and newforms $g_i$, $i\ge1$, of conductors dividing $pN^2$ with the following properties.
\begin{enumerate}
\item $\op B_nf_i=\sqrt n\,\lambda_i(n)f_i$ for $n$ prime to $N$, $\abs{\lambda_i(p^j)}=p^{-j/2}$, and $\lambda_i(n)=\lambda_{g_i}(n)$ for $i\ge1$ and $n$ prime to $pN$.
\item The orthogonal complement of $S_\theta$ in $S_2(\cY)$ has an orthogonal basis of joint eigenvectors of the $\op C_\ell$ and $\op T_\ell$, for the primes $\ell\nmid pN$. On each of them the eigenvalues are $\sqrt\ell\,\lambda_i(\ell)$ and $\sqrt\ell\,\lambda_g(\ell)$, for an index $i\ge0$ and a newform $g$ of conductor dividing $pN^2$, with $g\ne g_i$ if $i\ge1$.
\end{enumerate}
\end{proposition}
\begin{proof}
The scalar products of the $b_F(n)$ with an eigenvector in $\cY_1$ are the coefficients of a scalar cusp form. This attaches a newform to the eigenvalues of the $\op T_\ell$ on $F$ and, through $\theta_{f_i}$, to those of the $\op C_\ell$. The main step shows that $F$ is determined by $b_F(1)$ if the two newforms are equal. Let $n$ run over the positive integers prime to $N$, $\ell$ over the primes that do not divide $pN$, and $a$ over $(\Z/N)^\times$.

\step{Step 1: the basis.} By Lemma~\ref{lem:kernel-rules} and induction on $n$, the operators $\op C_n$ and $\varrho(a)$ on $\cY_1$ are normal and commute, $\op C_{nn'}=\op C_n\op C_{n'}$ for coprime $n,n'$, and $\op F_{\mathrm c}f_0$ is a joint eigenvector. Complete it to an orthonormal basis of joint eigenvectors $f_i'=\op F_{\mathrm c}f_i$, with
\[\op C_nf_i'=\sqrt n\,\lambda_i(n)f_i',\qquad\varrho(a)^{-1}f_i'=\chi_i(a)f_i'.\]
This gives the first two claims of (a), since $\op C_{p^j}=\op C_p^j$ is unitary. By Lemma~\ref{lem:kernel-cusp}(c), these operators act on $\theta_{f_i}$ by the same scalars as on $f_i'$.

\step{Step 2: scalar forms.} For $F\in S_2(\cY)$ put
\[[f_i',F](\tau)=\sum_n\braket{f_i'}{b_F(n)}\,\e(n\tau)=\braket{f''}{F(N\tau)},\qquad f''=\sum_{j\in(\Z/N)^\times}\varrho(\delta_j)f_i'.\]
For $\gamma=\mat abcd\in\Gamma_0(pN^2)$ we have $N\gamma\tau=\gamma'(N\tau)$ with $\gamma'=\mat a{bN}{c/N}d\in\Gamma_0(p)$. Modulo $N$ we have $\gamma'\equiv a\delta_{d/a}$, so $\varrho(\gamma')^{-1}f''=\chi_i(a)f''=\overline{\chi_i(d)}f''$. The $\gamma'$ form a subgroup of finite index, so the norm is finite and $[f_i',F]\in S_2(pN^2,\chi_i)$. If $F$ is an eigenvector of all $\op T_\ell$, then $[f_i',F]$ is zero or an eigenform with the same eigenvalues, by \eqref{eq:kernel-hecke}.

\step{Step 3: $p$ divides the conductor.} For $i\ge1$ let $g=g_i$ be the newform of $[f_i',\theta_{f_i}]=\sum_n\sqrt n\,\lambda_i(n)\,\e(n\tau)$. Among the $g(d\tau)$ with $d\mid pN^2$, only $g(\tau)$ and $g(p\tau)$ have nonzero coefficients at indices prime to $N$. This completes (a) and gives a number $\alpha$ with $\lambda_i(p^j)=\lambda_g(p^j)+\alpha\lambda_g(p^{j-1})$ for $j\ge1$. Eliminating $\alpha$ between $j=1$ and $j=2$ gives
\[\lambda_g(p)^2-\lambda_g(p^2)=\lambda_g(p)\lambda_i(p)-\lambda_i(p^2).\]
If $p\nmid\cond(g)$, then by Fact~\ref{fact:kernel-newforms}(b) the left side has absolute value $1$ and the right side has absolute value at most $2p^{-1/2}+p^{-1}<1$. Hence $p\mid\cond(g_i)$.

\step{Step 4: the two newforms.} On $S_2(\cY)$ the operators $\op C_\ell$, $\op T_\ell$ and $\varrho(a)$ are normal, they commute by Lemma~\ref{lem:kernel-cusp}(b),~(c), and they preserve $S_\theta$ by Step~1. So the complement of $S_\theta$ has an orthogonal basis of joint eigenvectors $F$. Let $I$ be the set of the $i\ge0$ such that the $\op C_\ell$ and $\varrho(a)$ have the same eigenvalues on $f_i'$ as on $F$. These operators act on values, so the $b_F(n)$ lie in the span of the $f_i'$ with $i\in I$. By Lemma~\ref{lem:kernel-cusp}(c), $[f_i',F]\ne0$ for some $i\in I$, and we take for $g$ its newform.

\step{Step 5: multiplicity one.} Suppose that $i\ge1$ and $g=g_i$, so that $\op T_\ell F=\op C_\ell F$. Then $0\notin I$, since $\abs{\lambda_i(\ell)}\le2<(\ell+1)/\sqrt\ell=\lambda_0(\ell)$. So $b_F(1)=\op F_{\mathrm c}f$ with $f$ in the span of the $f_j$, $j\in I$, which lies in $\cW^0$. All operators act on $F'=F-\theta_f$ by the same scalars as on $F$, and $b_{F'}(1)=0$. Let $j\in I$. By Fact~\ref{fact:kernel-newforms}(a), the form $[f_j',F']$ is zero or has the newform $g$, so it is a linear combination of the $g(d\tau)$. Here $d\mid N^2$ by Step~3, and $d=1$ does not occur because the first coefficient is zero. The other $g(d\tau)$ have no term of index prime to $N$, so $[f_j',F']=0$. Hence all $b_{F'}(n)$ vanish, and $F=\theta_f\in S_\theta$ by Lemma~\ref{lem:kernel-cusp}(c), a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:eigen}]
Take the basis of Proposition~\ref{prop:kernel-eichler}. Part (b) follows from Fact~\ref{fact:kernel-newforms}(b) and $\abs{\lambda_i(p^j)}\le1$.
For (c) apply Heuristic~\ref{h:primes}(b) to $Y$ and $Y/2$, with $g=g_i$ and $\mathfrak n=pN^2\le p^3$. The error terms are $o(Y)$, so the sum with the factors $\log\ell$ is $Y/2+o(Y)$. Use $\log\ell\le\log Y$ and $\abs{\cP_Y}\sim Y/(2\log Y)$.
\end{proof}

\begin{example}\label{ex:kernel-tests}
Let $p=11$ and $N=5$. Then $\dim\cW=50$, $\dim S_2(\cY)=200$ and $\dim S_\theta=49$. Let $g_i$ have conductor $11$. The forms with values in the representation generated by $\op F_{\mathrm c}f_i$ form a space of dimension $4$. On it $\op C_2=-2$, and $\op T_2$ has the eigenvalues $-2$, $1$, $1\pm\sqrt2$ of $g_i$ and of the three newforms in $S_2(55,1)$.
\end{example}
The filter of Section~\ref{sec:V-stage} separates $\theta_{f_i}$ from most other eigenvectors in such a space (Heuristic~\ref{h:filter}).

\subsection{Induction to the modular group}\label{sec:S-forms-induced}
Section~\ref{sec:V-stage} applies the $\op T_\ell$ to functions that are not holomorphic. For this we pass from $\HH$ to the group $G=\GL_2(\R)^+$ of bases of lattices in $\C$, on which $\op T_\ell$ acts from the left.
Let $N$, $\varrho$ and $\cY$ be as in Definition~\ref{def:forms}. Put
\[\Gamma=\SL_2(\Z),\qquad\Gamma_\infty=\{\pm\gamma_1^j:j\in\Z\},\qquad\cF=\{\tau\in\HH:\abs u\le1/2,\ \abs\tau\ge1\},\]
so that $\cF$ is a fundamental domain of $\Gamma$, and let $\Gamma(\mathfrak n)$ be the kernel of reduction modulo $\mathfrak n$.

 We use the Iwasawa decomposition and the Haar measure
\begin{equation}\label{eq:kernel-iwasawa}
x=\begin{pmatrix}1&u\\0&1\end{pmatrix}\begin{pmatrix}v^{1/2}&0\\0&v^{-1/2}\end{pmatrix}\mathrm k_t,\qquad\mathrm k_t=\begin{pmatrix}\cos t&\sin t\\-\sin t&\cos t\end{pmatrix},\qquad\dd x=\frac{\dd u\,\dd v}{v^2}\,\frac{\dd t}\uppi,
\end{equation}
with $v>0$ and $0\le t<2\uppi$. Then $x\ii=u+\ii v$. Since $-1=\mathrm k_\uppi$ lies in $\Gamma$, almost every fiber of $\Gamma\backslash{\SL_2(\R)}\to\Gamma\backslash\HH$ has measure $1$ for $\dd t/\uppi$.

\begin{definition}[functions on lattices in $\C$]\label{def:kernel-tests}\leavevmode
\begin{enumerate}
\item $\cH$ is the Hilbert space of the functions $F:G\to\cY$ that are invariant under positive scalars, satisfy $F(\gamma x)=\varrho(\gamma)F(x)$ for $\gamma\in\Gamma_0(p)$, and are square-integrable on $\Gamma_0(p)\backslash{\SL_2(\R)}$ for the measure in \eqref{eq:kernel-iwasawa}. Put $\op T_\ell F(x)=\sum_\delta\varrho(\delta)^{-1}F(\delta x)$, with $\delta$ as in Definition~\ref{def:forms}(c).
\item We identify $F\in S_2(\varrho)$ with the function $x=\mat abcd\mapsto(\det x)(c\ii+d)^{-2}F(x\ii)$ in $\cH$.
\end{enumerate}
\end{definition}

A modular form for $\Gamma_0(p)$ is a modular form for $\Gamma$ with values in an induced representation. So a point of $\Gamma_0(p)\backslash\HH$ is stored as a point of $\cF$ and a point of $\PP^1(\F_p)$. A point $\xi=(c:d)$ of $\PP^1(\F_p)$ is a line of row vectors, the stabilizer of $\xi_0=(0:1)$ in $\Gamma$ is $\Gamma_0(p)$, and $\gamma\mapsto\xi_0\gamma$ is a bijection from $\Gamma_0(p)\backslash\Gamma$ to $\PP^1(\F_p)$.

\begin{definition}[equivariant functions]\label{def:kernel-space}\leavevmode
\begin{enumerate}
\item Put $\cX=\cY\otimes\ell^2(\PP^1(\F_p))$. An integer matrix $\delta$ of determinant prime to $pN$ acts on $\cX$ by $\varrho(\delta)(y\otimes\ket\xi)=\varrho(\delta)y\otimes\ket{\xi\delta^{-1}}$.
\item A function $F=\sum_\xi F_\xi\otimes\ket\xi$ from $G$ to $\cX$ is \emph{equivariant} if it is invariant under positive scalars and $F(\gamma x)=\varrho(\gamma)F(x)$ for $\gamma\in\Gamma$. Its norm is given by $\norm F^2=\int_{\Gamma\backslash{\SL_2(\R)}}\norm{F(x)}^2\dd x$.
\item For a prime $\ell\nmid pN$ let $\Delta_\ell$ be the set of integer matrices of determinant $\ell$, and put $\op T_\ell F(x)=\sum_{\delta\in\Gamma\backslash\Delta_\ell}\varrho(\delta)^{-1}F(\delta x)$.
\item A function $F$ on $G$ that is invariant under positive scalars has \emph{weight} $2$ if $F(x\mathrm k_t)=e^{2\ii t}F(x)$. Then $\tilde F$ denotes the function on $\HH$ with $F(x)=(\det x)(c\ii+d)^{-2}\tilde F(x\ii)$ for $x=\mat abcd$.
\end{enumerate}
\end{definition}

\begin{lemma}[induced representation]\label{lem:induction}
The map $F\mapsto F_{\xi_0}$ is a bijection from the equivariant functions to the functions $G\to\cY$ that are invariant under positive scalars and satisfy $F(\gamma x)=\varrho(\gamma)F(x)$ for $\gamma\in\Gamma_0(p)$. It preserves the norm, and it commutes with right translations, with the $\op T_\ell$ and with the operators on $\cY$ that commute with $\varrho$.
\end{lemma}
\begin{proof}
An equivariant function satisfies $F_{\xi_0\gamma}(x)=\varrho(\gamma)^{-1}F_{\xi_0}(\gamma x)$ for $\gamma\in\Gamma$. This formula defines the inverse map, and it gives the equality of the norms, as $\gamma$ runs over $\Gamma_0(p)\backslash\Gamma$. The matrices $\delta$ of Definition~\ref{def:forms}(c) represent the cosets $\Gamma\backslash\Delta_\ell$ and fix $\xi_0$.
\end{proof}
By Lemma~\ref{lem:induction} we identify $\cH$ with the space of measurable equivariant functions of finite norm. In weight $2$, equivariance and the norm take the form
\begin{equation}\label{eq:S-law}
\tilde F(\gamma\tau)=(c\tau+d)^2\varrho(\gamma)\tilde F(\tau)\ \ \text{for }\gamma=\mat abcd\in\Gamma,\qquad
\norm F^2=\int_\cF\norm{\tilde F}^2\dd u\,\dd v,
\end{equation}
and $\tilde F_{\xi_0\gamma}(\tau)=(c\tau+d)^{-2}\varrho(\gamma)^{-1}\tilde F_{\xi_0}(\gamma\tau)$. So $F\mapsto\tilde F_{\xi_0}$ is a unitary map onto $S_2(\varrho)$ from the space
\[\cH^{\mathrm{hol}}=\{F\in\cH:F\text{ has weight $2$ and $\tilde F$ is holomorphic}\}.\]
This is the identification of Definition~\ref{def:kernel-tests}(b), and we write $a_F(n)$, $b_F(n)$ also for $F\in\cH^{\mathrm{hol}}$.
The operators $\op T_\ell$ on $\cH$ have norm at most $\ell+1$ and commute with right translations (Lemma~\ref{lem:kernel-hecke}).
\section{From one prime degree to the next}\label{sec:V-stage}

We construct the runs of Step~2 of Algorithm~\ref{alg:V}, and we prove Theorem~\ref{cor:V-prime}.

\step{Notation.} Throughout this section $N$ is a level with $16\le N<p$ that is $T$-rough or a power of two, and $Q=pN$. So $N$ is a product of distinct small primes above $T$ or a modulus $2^j$. We use the notation of Section~\ref{sec:hecke}. So $\cH=\cH(\varrho)$ is a space of functions on bases of lattices in $\C$ with values in $\cX=\cY\otimes\ell^2(\PP^1(\F_p))$ that are equivariant under $\Gamma=\SL_2(\Z)$, it contains $S_2(\varrho)$, and $\cF$ is the standard fundamental domain of $\Gamma$.

\step{Outline.} A run, the circuit of Theorem~\ref{cor:V-prime}, consists of the four maps \eqref{eq:staged-chain}. The circuits of the last two are the inverses of those of the first two, with $Y'$ in place of $Y$. Informally, the argument is as follows.
\begin{itemize}
\item For a random curve all eigenvectors $f_i$ of the Brandt operators have the same mean squared amplitude. So it suffices to change the distribution of the degree for each $i$, with an error that is bounded in the mean over $i$.
\item The first map multiplies the degree by primes, up to the size $Q$, and the last map removes primes. Both consist of polar factors of Brandt operators (Lemma~\ref{lem:V-brandt}).
\item The other two maps lead to the theta series of $f_i$ and back (Proposition~\ref{prop:V-totheta}). Its Fourier expansion contains $\lambda_i(n)$ for all degrees $n$ prime to $Q$, so it connects the multiples of the primes in $\cP_Y$ with those of the primes in $\cP_{Y'}$.
\item These two amplifications use a product of polynomials in the $\op T_\ell$, the filter of Definition~\ref{def:V-filter}. Its factor at $\ell$ has a peak at the eigenvalue of the theta series. So it almost fixes the theta series and almost annihilates most other eigenfunctions (Heuristic~\ref{h:filter}).
\item The eigenvalues at the primes up to $(\log p)^{1/2+o(1)}$ are computed once and kept in registers. The $\op T_\ell$ do not act on the curve, so an iteration has no arithmetic on curves. A point of $\cF$ is stored as an integral binary quadratic form (Heuristic~\ref{h:round}).
\end{itemize}

\subsection{The eigenbasis}
We extend the results of Section~\ref{sec:hecke} to powers of two, and we choose the eigenbasis so that each theta series has values in an irreducible representation $\varrho_i$. The number $\varsigma_i$ below enters the norm of $\theta_{f_i}$ (Lemma~\ref{lem:V-Vtheta}(b)).
Let $g_i$ be the newforms of Proposition~\ref{prop:kernel-eichler}, and put $\phi(N)=\abs{(\Z/N)^\times}$.

\begin{lemma}[the representations $\varrho_i$]\label{lem:V-two}
Let $N$ be a level with $16\le N<p$ that is $T$-rough or a power of two.
\begin{enumerate}
\item Lemmas~\ref{lem:kernel-rules} and~\ref{lem:kernel-pair} and Propositions~\ref{prop:eigen}, \ref{prop:kernel-law} and~\ref{prop:kernel-eichler} hold for $N$, with a basis $(f_i)$ such that the $f_i'=\op F_{\mathrm c}f_i$ generate pairwise orthogonal irreducible representations $\varrho_i$, and $\theta_{f_i}\in S_2(\varrho_i)$.
\item Let $\op P^\times$ project $\cY$ onto the sum of the spaces $\cY_d$, $d\in(\Z/N)^\times$. The mean of $\varrho(\gamma)^*\op P^\times\varrho(\gamma)$ over $\gamma\in\SL_2(\Z/N)$ acts on $\varrho_i$ as the number $\varsigma_i=\phi(N)/\dim\varrho_i\le1$. If $N$ is $T$-rough, then $\varsigma_i=1-O(\eta^3)$. If $N$ is a power of two, then $\varsigma_i\in\{\frac13,\frac23,1\}$ is a function of the eigenvalues of the $\varrho(1+\frac N2b)$, $b\in M_2(\F_2)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The proofs of the cited statements use only that $N\ge3$ is prime to $p$. Let $\varrho'\subset\cY$ be irreducible. Then $\varrho'\cap\cY_1\ne0$, because $\cY$ is generic.

\step{Multiplicity one.} Let $\op Q$ project onto $\varrho'\cap\cY_1$, $\delta=\mat abcd$ and $c'=\gcd(c,N)$. By $\gamma_1^{aN/c'}\delta=\delta\gamma_1^{dN/c'}$ we have $\op Q\varrho(\delta)\op Q=0$ unless some $\gamma_1^t\delta$ has equal diagonal entries. So the anti-automorphism that exchanges $a$ and $d$ fixes the algebra of the $\op Q\varrho(\delta)\op Q$, which is therefore commutative (Gelfand's trick), and $\op Q$ has rank $1$. Write the joint eigenspaces of the $\op C_n$ in $\cY$ as orthogonal sums of irreducible representations, and choose the $f_i'$ on their lines in $\cY_1$. The component of $\theta_{f_i}$ with values orthogonal to $\varrho_i$ is $0$ by Lemma~\ref{lem:kernel-cusp}(c).

\step{The mean.} The projector $\op P^\times$ has rank $\phi(N)$ on $\varrho'$ and commutes with the $\varrho(\delta_d)$. So the mean is also the mean over $\GL_2(\Z/N)$, and it is $\phi(N)/\dim\varrho'$ by Schur's lemma.
\begin{itemize}
\item Let $N$ be $T$-rough. Then $\varrho'$ is a tensor product of irreducible representations of the groups $\GL_2(\F_r)$, for the at most $\log p$ primes $r\mid N$, and their dimensions are at most $r+1$ \cite[\S5.2]{FH}. So the mean is at least $\prod_r(r-1)/(r+1)\ge1-2(\log p)/T$.
\item Let $N$ be a power of two. By Clifford's theorem, the joint eigenvalues $(-1)^{\Tr(xb)}$ belong to one conjugacy class of $x\in M_2(\F_2)$, with equal multiplicities. Since $\op P^\times$ projects onto $x_{21}=1$, the class is not scalar, and the mean is the proportion of these $x$. It is $\frac23$ for trace $0$, and $\frac13$ or $1$ for trace $1$ and determinant $0$ or $1$.\qedhere
\end{itemize}
\end{proof}

\subsection{The four maps of a run}
We reduce Theorem~\ref{cor:V-prime} to means over the eigenvectors. Fix a basis as in Lemma~\ref{lem:V-two}(a) and a rational number $\nu_0\in(0,\frac14]$. The value $\frac14$ suffices for the theorem, and Section~\ref{sec:V-counted} takes a smaller one. Put
\[\hat\theta_i=\theta_{f_i}/\norm{\theta_{f_i}},\qquad\tilde\lambda_i(n)=\lambda_i(n)\sqrt{n/\sigma_1(n)},\qquad\cN_1=\{n\in[\nu_0Q,Q]:\gcd(n,Q)=1\}.\]
After $\Mat_N$ we multiply the matrix by a random $M_0\in\SL_2(\Z/N)$. For a random curve, $\kket{A,M_0}=\sum_ia_if_i$ is a random element of a basis of $\cW$. For degrees below $N^2/16$ that are prime to $Q$ we have, as in Section~\ref{sec:staged},
\begin{equation}\label{eq:V-uniform}
\Psi[\cD]=\sum_{i\ge0}a_iu_i[\cD],\qquad u_i[\cD]=\sum_n\cD(n)^{1/2}\tilde\lambda_i(n)\ket nf_i,\qquad\mathbb E\,a_i\overline{a_j}=\frac{[i=j]}{\dim\cW}.
\end{equation}
Here $[\,\cdot\,]$ is the Iverson bracket, and $\dim\cW=(p-1)\abs{\SL_2(\Z/N)}/24\asymp pN^3$ by Fact~\ref{fact:curves}(c). So for a circuit that does not depend on $A$ and $M_0$, the mean of a squared error is the mean over all $i$ of the squared errors on the $u_i[\cD]$, and $i=0$ contributes $O(1/p)$, since $\tilde\lambda_0^2=\sigma_1$. For distributions $\cD_0,\cD_0'$ of the degrees in $\Psi_Y,\Psi_{Y'}$ and $\cD,\cD'$ of their multiples of size $Q$, the four maps are
\begin{equation}\label{eq:staged-chain}
u_i[\cD_0]\ \longmapsto\ u_i[\cD]\ \longmapsto\ \theta_i^\flat\ \longmapsto\ u_i[\cD']\ \longmapsto\ u_i[\cD'_0],
\end{equation}
where $\theta_i^\flat$ is a discretization of $\hat\theta_i$. Lemma~\ref{lem:V-brandt} gives the first and the last map, the \emph{outer maps}, and Proposition~\ref{prop:V-totheta} gives the other two, the two \emph{amplifications} of the run.

\begin{lemma}[cost of the Brandt operators]\label{lem:V-brandt}
Let $y<p$, and let $\ell$ run over the primes up to $y$ that do not divide $N$.
\begin{enumerate}
\item The operator $\sum_\ell\proj\ell\otimes\op B_\ell/(\ell+1)$ on the span of the $\ket\ell f_i$, $i\ge1$, has cost $y$.
\item Assume Heuristic~\ref{h:primes}. The operator $\sum_x\proj x\otimes\sgn\op B[\cP_x]$, over the integers $x\in[T,y]$ such that no prime in $\cP_x$ divides $N$, has cost $y^{3/2}$ in space $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Compose the operator of Proposition~\ref{cor:V-encoding}(e) with the permutation $M\mapsto M\delta_\ell^{-1}$. The vectors $\ket\ell f_i$ are eigenvectors of the composite and of its adjoint by Lemma~\ref{lem:kernel-rules}(b), and we restrict it by Lemma~\ref{lem:calculus}(a).

(b) Let $v_x$ be the uniform superposition of the $\lceil x/2\rceil$ integers in $(x/2,x]$. The operators $\sum_x\ket xv_x\bra x$ and $\sum_x\sum_{\ell\in\cP_x}\frac{\ell+1}{x+1}\proj{x,\ell}$ are efficient by Lemma~\ref{lem:classical}(b). Their composite with the operator in (a) is $\sum_x\proj x\otimes\op B[\cP_x]/((x+1)\lceil x/2\rceil^{1/2})$. Proposition~\ref{prop:eigen}(c) holds for $N$ by Lemma~\ref{lem:V-two}, so $\norm{\op B[\cP_x]f_i}^2\ge\frac14x\abs{\cP_x}$. By \eqref{eq:direct-primes} the singular values are $\gg(y\log y)^{-1/2}$. Apply Theorem~\ref{thm:svt}.
\end{proof}

\begin{proposition}[from degrees to theta series]\label{prop:V-totheta}
Assume Heuristics~\ref{h:primes}, \ref{h:filter} and~\ref{h:round}, and let $c>0$ and $N\ge p^{1/\log\log p}$. There are unit vectors $\theta_i^\flat$, $i\ge1$, with the following property. Let $\cD$ be a distribution on $\cN_1$, $\mu_*\ge1/\Lc c$ a rational number, and suppose that
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Norm)] $\norm{u_i[\cD]}=1+O(\eta)$ for $i\ge1$,
\item[(Weight)] a function $h_0=(1+O(\eta))\,\mu Q\cD\le1$ with $\mu\ge\mu_*$ is computed in polynomial time with an oracle for factoring.
\end{description}
Then there is a circuit of cost $\mu_*^{-1/2}$ in polynomial space that does not depend on $A$ and maps the unit vector along $u_i[\cD]$ to $\theta_i^\flat$ and back, with errors whose squares have mean $O(\eta^2)$ over $i\ge1$.
\end{proposition}
The proof is in Sections~\ref{sec:V-totheta} to~\ref{sec:V-flat}. For a uniform $\cD$ we may take for $h_0$ the indicator function of its support and for $\mu$ the density of the support in $[1,Q]$.

\begin{proof}[Proof of Theorem~\ref{cor:V-prime}]
\step{The degrees.} Put $Q_1=Q/Y$, so that $N<Q_1\le p^{1+o(1)}$, and $k=\lceil\ru\log Q_1/(c\log p)\rceil$, $y_j=Y_j(Q_1,k)=\Lc c$. Let $\cD_0$ be the distribution of the degree $m$ in $\Psi_Y$. Let $\cD$ be the distribution of $n=m\ell_1\cdots\ell_k\in(Q/4,Q]$, where $\ell_j$ is chosen with probability proportional to $\ell_j+1$, in $\cP_{y_j}$ for $j<k$, and in $\cP_x$ with $x=\lfloor Q_1/(\ell_1\cdots\ell_{k-1})\rfloor\in[y_k,4^ky_k]$ for $j=k$. Then $\ell_1<\dots<\ell_k<m$ unless $m=1$, and these primes do not divide $Q$, because the prime factors of $N$ are small.

\step{The multiplication by primes.} Let $\op K$ be the composite of $\sgn\op B[\cP_{y_j}]$, $j<k$, of $\sgn\op B[\cP_x]$, controlled by $x$, and of the multiplication $\ket{m,\ell_1,\dots,\ell_k}\mapsto\ket n$, which is inverted by factoring. It has cost $\Lc{3c/2}$ in space $\Lc c$ by Lemmas~\ref{lem:V-brandt}(b) and~\ref{lem:classical}. By Heuristic~\ref{h:primes}, $\sum\ell\abs{\lambda_i(\ell)}^2$ and $\sum(\ell+1)$ over $\ell\in\cP_x$ are $(1+O(x^{-1/3}))\operatorname{li}^*(x)$ for $y_1\le x<p$ and $i\ge1$, where $\operatorname{li}^*(x)=\operatorname{li}(x^2)-\operatorname{li}(x^2/4)=\int_{x/2}^xt\,\dd t/\log t$. So $u_i[\cD_0]$ and $u_i[\cD]$ have norm $1+O(\eta)$, and $\op Ku_i[\cD_0]=u_i[\cD]+O(\eta)$ by \eqref{eq:staged-product}, since $\lambda_i$ is multiplicative. On the support of $\cD$ put $h_0(n)=(n/Q)\,\operatorname{li}^*(y_k)/\operatorname{li}^*(x)$. Then (Weight) holds with $\mu=Q^{-2}\sum_m\sigma_1(m)\prod_j\operatorname{li}^*(y_j)\ge1/\Lc{1/(2c)}$, as in Lemma~\ref{lem:exponents}(b).

\step{The circuit.} Apply $\Mat_N$, the permutation $M\mapsto MM_0\delta_m^{-1}$, $\op K$ and the circuit of Proposition~\ref{prop:V-totheta} with $1/(2c)$ in place of $c$, and then the inverses of the same circuits for $Y'$. By convexity, the squared error is at most the mean of the squared errors for fixed $M_0$.
\end{proof}

\subsection{From degrees to theta series}\label{sec:V-totheta}
The rest of this section proves Proposition~\ref{prop:V-totheta}. We apply Theorem~\ref{thm:V-extension} to a discretization $\op X^\flat$ of the operator
\[\op X=\op G\,\op V\,h^{1/2}.\]
Here $h$ is a function of the degree, the isometry $\op V$ maps the $\ket nf_i$ to functions on $\cF$ (Definition~\ref{def:V-V}), and $\op G$ is the filter (Section~\ref{sec:V-filter}), which is controlled by registers for the eigenvalues (Section~\ref{sec:V-registers}). Heuristic~\ref{h:filter} bounds the second moment for $\op X$, and Heuristic~\ref{h:round} bounds the error of the discretization (Section~\ref{sec:V-flat}).

We expand $\hat\theta_i$ at the cusp of width $Q$. We use its values on the part $v>1$ of $\cF$, in the components at the $p$ points $(1:x)$ of $\PP^1(\F_p)$. Fix a smooth function $\mathsf g_0\ne0$ with values in $[0,1]$ and compact support in $(1,\infty)$ that is computed in polynomial time.
\begin{definition}[from degrees to functions]\label{def:V-V}
Let $n$ run over $\cN_1$, and let $N\bar N\equiv1\pmod p$.
\begin{enumerate}
\item $\op Q_n$ projects $\cX$ onto the eigenspace $\cX_n$ of $\varrho(\gamma_1)$ for $\e(n/Q)$, and $\beta_n$ is the positive multiple of $\mathsf g_0(v)\e(n\tau/Q)$ with $\int\abs{\beta_n(\ii v)}^2\dd v=1$.
\item Put $\op R_mf_i=\varrho(\delta_{m/p})f_i'\otimes p^{-1/2}\sum_x\e(mx\bar N/p)\ket{1:x}$ for $m$ prime to $Q$. The isometry $\op V_n:\cX_n\to\cH$ maps $b$ to the function of weight $2$ that is $\beta_nb$ on $\cF$, and $\op V$ maps $\ket nf_i$ to $\op V_n\op R_nf_i$.
\item For $h:\cN_1\to[0,1]$ put $\op P_h=\sum_nh(n)\op V_n^{}\op V_n^*$, $\mu_i=\braket{\hat\theta_i}{\op P_h\hat\theta_i}$ and $e_i=(\op P_h-\mu_i)\hat\theta_i$.
\item $\mathsf w_0(\nu)=4\uppi\nu\bigl(\int\mathsf g_0e^{-4\uppi\nu v}\dd v\bigr)^2/\int\mathsf g_0^2e^{-4\uppi\nu v}\dd v$ and $\mathsf w(n)=\mathsf w_0(n/Q)\,\sigma_1(n)/n$.
\end{enumerate}
\end{definition}
The functions $\op V_nb$ are incomplete Poincar\'e series, and $\op P_h$ and $\mu_i$ take the place of $\op P$ and $\mu_0$ in \eqref{eq:V-two}. The $\op V_n$ have orthogonal images, $\op P_h=\op Vh\op V^*$ because the $\op R_nf_i$ form a basis of $\cX_n$, and $\mathsf w_0\asymp1$ on $[\nu_0,1]$.

By the next lemma, $\op V^*\hat\theta_i$ has the form of the vectors $u_i[\cD]$, with a multiple of $\mathsf w$ in place of $\cD$.\keeplead

\begin{lemma}[coefficients of the theta series]\label{lem:V-Vtheta}
Let $i\ge1$.
\begin{enumerate}
\item Let $F\in\cH^{\mathrm{hol}}$ have $\tilde F_{\xi_0}=\theta_{f_i}$. For every $n\ge1$ prime to $Q$, the coefficient of $\e(n\tau/Q)$ in $\tilde F$ is $\sqrt{n/p}\,\lambda_i(n)\op R_nf_i$ times a number of absolute value $1$ that does not depend on $n$.
\item Assume Heuristic~\ref{h:primes}. There is a number $\mathrm z_i$ with $\abs{\mathrm z_i}^2=N/(4\uppi\norm{\theta_{f_i}}^2)$ and
\begin{equation}\label{eq:V-Vtheta}
\op V^*\hat\theta_i=\mathrm z_i\sum_n\mathsf w(n)^{1/2}\tilde\lambda_i(n)\ket nf_i,\qquad\abs{\mathrm z_i}^2=\frac{12\varsigma_i}{p\,\phi(N)}\prod_{\ell\nmid Q}\Bigl(1-\frac{\abs{\tilde\lambda_i(\ell)}^2-1}\ell\Bigr)\gg\frac1{Q\log p}.
\end{equation}
\end{enumerate}
\end{lemma}
The factor before the product is $(12+O(\eta^3))/Q$ if $N$ is $T$-rough, and $24\varsigma_i/Q$ if $N$ is a power of two.
\begin{proof}
(a) The formula in Step~2 of the proof of Lemma~\ref{lem:kernel-pair}, for $\gamma_2$, shows that the component of $\theta_{f_i}$ at $(1:0)$ has the terms $-p^{-1}\e(n\tau/Q)\op F_{\mathrm c}\op C_n\op C_p^{-1}f_i$ for $n$ prime to $N$. By Lemma~\ref{lem:kernel-rules}(a), (b), $\op F_{\mathrm c}\op C_n\op C_p^{-1}f_i$ is $\sqrt n\lambda_i(n)\varrho(\delta_{n/p})f_i'$ times a number of absolute value $1$ that does not depend on $n$, and the component at $(1:x)$ has the further factor $\e(nx\bar N/p)$. The component at $\xi_0$ is a series in $\e(\tau/N)=\e(p\tau/Q)$.

(b) Part (a) gives the first formula in \eqref{eq:V-Vtheta}, and $\abs{\mathrm z_i}^2$ is $N$ times the harmonic weight of $\theta_{f_i}$. By Lemma~\ref{lem:kernel-norm} for $\varrho_i$ and Lemma~\ref{lem:V-two}(a),~(b), $\varsigma_i\norm{\theta_{f_i}}^2$ is $(p+1)N^2/(48\uppi)$ times the residue at $1$ of $\sum_{\gcd(n,N)=1}\abs{\lambda_i(n)}^2n^{-s}$. At $s=1$, the quotients of its Euler factors by those of the zeta function are $1-1/r$ for the primes $r\mid N$, $p/(p+1)$ and the inverses of the factors in \eqref{eq:V-Vtheta}, because
\[\sum_j\abs{\lambda_i(\ell^j)}^2x^j=\frac{1+x}{(1-x)\bigl((1+x)^2-\abs{\lambda_i(\ell)}^2x\bigr)}.\]
By Heuristic~\ref{h:primes} the product converges, and its part above $T$ is $1+o(1)$. Each factor is at least $(1-1/\ell)^3$, since $\abs{\lambda_i(\ell)}\le2$ by Proposition~\ref{prop:eigen}(b), so the part below $T$ is $\gg(\log T)^{-3}$. Finally $\varsigma_i\ge\frac13$ and $\phi(N)\le N$.
\end{proof}

\subsection{The filter}\label{sec:V-filter}
Put $\tilde{\op T}_\ell=\op T_\ell/\sqrt\ell$, let $\chi_i$ be the character of $g_i$, so that $\varrho(a)^{-1}f_i'=\chi_i(a)f_i'$, and let $\chi_i(\ell)^{1/2}$ have its argument in $[0,\uppi)$. On $\cH(\varrho_i)$ the following operators are self-adjoint and commute, and $\hat\theta_i$ is a joint eigenvector:
\[\op X_\ell=\chi_i(\ell)^{-1/2}\tilde{\op T}_\ell,\qquad\op X_\ell\hat\theta_i=x_{i\ell}\hat\theta_i\qquad(\ell\nmid Q).\]
In place of $\proj{\hat\theta_i}$ we use a product of polynomials in the $\op X_\ell$ whose coefficients depend on approximations $\tilde x_\ell$ of the $x_{i\ell}$.

\begin{definition}[eigenvalue filter]\label{def:V-filter}
Let $d$ be even and $F_d(\sin\phi)=\sin((d+1)\phi)/((d+1)\sin\phi)$ the normalized Dirichlet kernel. For a bound $z_0\ge3$ and numbers $\tilde x_\ell\in[-2,2]$, the \emph{eigenvalue filter}, or \emph{filter}, $\op G$ is the product over the primes $\ell\le z_0$ with $\ell\nmid2N$ of $F_d\bigl(\sqrt\ell\,(\op X_\ell-\tilde x_\ell)/(\ell+1+\sqrt\ell\abs{\tilde x_\ell})\bigr)$. Let $b_i$ be its eigenvalue on $\hat\theta_i$.
\end{definition}
For $\op X=\op G\op Vh^{1/2}$, $v=\hat\theta_i$, $u=h^{1/2}\op V^*v/\sqrt{\mu_i}$ and $a=b_i\sqrt{\mu_i}$, the hypothesis (Second moment) of Theorem~\ref{thm:V-extension} holds with $\eta_1=\norm{\op Ge_i}/(b_i\mu_i)$.
The next heuristic bounds $\norm{\op Ge_i}$ for almost all $i$, in the following sense.

\begin{definition}[almost all indices]\label{def:V-almost}
We say that \emph{almost all $i$} have a property if it fails for a proportion $O(\eta^2)$ of the indices $i\ge1$.
\end{definition}

\begin{heuristic}[second moment, filter]\label{h:filter}
Let $N$ be a level with $p^{1/\log\log p}\le N<p$ that is $T$-rough or a power of two, let $c>0$ and $h:\cN_1\to[0,1]$. Let $C_1$ be large in terms of $c$, and let $\op G$ be the filter of Definition~\ref{def:V-filter} with $z_0=C_1\ru(\log\log p)^2$ and $d\ge C_1\sqrt{z_0}$. For almost all $i$, the vector $e_i$ of Definition~\ref{def:V-V}\textup{(c)} satisfies $\norm{\op Ge_i}^2\le1/\Lc c$ for all values of the $\tilde x_\ell$ with $\abs{\tilde x_\ell-x_{i\ell}}\le1/C_1$.
\end{heuristic}
Here $\ru=\sqrt{\log p/\log\log p}$, as in \eqref{eq:u}. The vector $e_i$ has norm at most $1$ and is orthogonal to $\hat\theta_i$. So it is a combination of other joint eigenfunctions of weight $2$ of the $\op X_\ell$ in $\cH(\varrho_i)$, among them Maass forms and Eisenstein series. By multiplicity one (Proposition~\ref{prop:kernel-eichler}(b) for holomorphic forms), none of them has all the eigenvalues $x_{i\ell}$. The factor of $\op G$ at $\ell$ is close to $0$ unless the eigenvalue is close to $x_{i\ell}$. If the eigenvalues behave as independent random variables with the Sato--Tate distribution, then each of the approximately $2C_1\sqrt{\log p\log\log p}$ primes lowers the squared norm by a constant factor, which gives $1/\Lc c$ if $C_1$ is large.

\step{Twists.} The twists of $g_i$ by real characters $\epsilon$ modulo $N$ are not independent of $g_i$, since their eigenvalues are the $\epsilon(\ell)x_{i\ell}$. For a power of two, $\epsilon$ is a character modulo $8$, and half of the primes separate the twist from $g_i$. A $T$-rough level as above has more real characters than there are patterns of signs at the primes up to $z_0$, so some $\epsilon\ne1$ is $1$ at all of them. But twists occur in $\cH(\varrho_i)$ only for a proportion $O(\sum_{r\mid N}1/r)$ of the $i$, which is the reason for $T$-rough levels (Lemma~\ref{lem:V-exceptional}).

\step{The proof.} Under \GRH, Proposition~\ref{cor:V-filter} bounds the mean of $\norm{\op Ge_i}^2$ over all but a proportion $O(\eta^3)$ of the $i$, by way of the trace of the square of a commutator.

\subsection{The registers}\label{sec:V-registers}
Registers for the $\tilde x_\ell$ control $\op G$. They are written by an isometry, whose adjoint uncomputes them.\keeplead

\begin{lemma}[eigenvalue registers]\label{lem:V-registers}
Let $z,1/\eps\le\poly$. There is an efficient isometry $f_i\mapsto f_i\otimes\varphi_i$ on $\cW^0$ such that each basis vector that occurs in $\varphi_i$ contains $\chi_i$, rational numbers $\tilde x_\ell\in[-2,2]$ for the primes $\ell\le z$ with $\ell\nmid2N$ and, if $N$ is a power of two, $\varsigma_i$. Each $\tilde x_\ell$ takes polynomially many values, and the terms with $\abs{\tilde x_\ell-x_{i\ell}}>\eps$ for some $\ell$ have negligible norm.
\end{lemma}
The proof uses part~(b) of the next lemma. Amplitude estimation \cite{BHMT} entangles the estimate with the ancillas of the block encoding. To return the ancillas to $0$, we take the block of its circuit, whose singular values are bounded below, and pass to the polar factor. The polynomial $S_j$ below is $(-1)^j$ times the Chebyshev polynomial of the first kind of degree $2j+1$.

\begin{lemma}[Grover iterations, coherent eigenvalue estimation]\label{lem:V-estimate}
Let $\op Y$ have cost $t$ in space $s$, and put $S_j(\sin\phi)=\sin((2j+1)\phi)$.
\begin{enumerate}
\item If $\op Y=\sum\proj a\otimes\op Y_a$ and integers $0\le j(a)<k\le p^{O(1)}$ are computed in polynomial time, then $\sum\proj a\otimes S_{j(a)}(\op Y_a)$ has cost $kt$ in space $s$.
\item Let $\op Y$ be self-adjoint and $p^{-O(1)}\le\eps\le1$ rational. An isometry of cost $t/\eps$ in space $s$ appends a unit vector $\varphi(x)$ to the eigenvectors with eigenvalue $x$. Each basis vector that occurs in $\varphi(x)$ contains a multiple $\tilde x$ of $\eps$, and the terms with $\abs{\tilde x-x}>\eps$ have negligible norm.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Copy $a$ into a second register. By Steps 1 and~4 of the proof of Lemma~\ref{lem:sign}, $\op Q^j\op U$ is a block encoding of $S_j(\op Y)$, and $\op Q$ is the identity if its reflections and its sign are omitted. Control them by the copy, so that $j(a)$ of $k$ factors act, and uncompute the copy.

(b) Let $\sin\phi=\frac12+\frac14x$, let $m$ be the least power of two above $64/\eps$, and put $v_\phi=m^{-1/2}\sum_{j<m}e^{2\ii j\phi}\ket j$. By (a), the operator
\[m^{-T/2}\sum_{j_1,\dots,j_T<m}\ket{j_1,\dots,j_T}\otimes S_{j_1+\dots+j_T}\bigl(\tfrac12+\tfrac14\op Y\bigr)\]
has cost $t/\eps$ in space $s$. It appends the vector $(e^{\ii\phi}v_\phi^{\otimes T}-e^{-\ii\phi}v_{-\phi}^{\otimes T})/(2\ii)$, which has norm at least $\frac12$ because $\abs{\braket{v_\phi}{v_{-\phi}}}\le1/(m\sin2\phi)\le\frac12$. Apply Theorem~\ref{thm:svt} and $T$ Fourier transforms modulo $m$. In each of the two terms, the new $j_1,\dots,j_T$ are independent, and each satisfies $\abs{\uppi\min(j,m-j)/m-\phi}\le\uppi/m$ with probability at least $8/\uppi^2$ \cite[Theorem~11]{BHMT}. So the median $j'$ of the $\min(j,m-j)$ has this property except with probability $2^T(1-8/\uppi^2)^{T/2}$. Append a multiple of $\eps$ within $\frac34\eps$ of $4\sin(\uppi j'/m)-2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:V-registers}]
The group $(\Z/N)^\times$ and, if $N$ is a power of two, the group of the matrices $1+\frac N2b$, $b\in M_2(\F_2)$, act on $\cV$ by permutations of strings. The first group is a product of cyclic groups whose orders are small or powers of two, so generators and discrete logarithms are computed in polynomial time. For such a group, the uniform superposition of its elements, the controlled action and a Fourier transform append the character to each joint eigenvector \cite{Kit}. Apply this isometry to $f'_i$, compute $\chi_i$ or $\varsigma_i$, which is the same for all characters that occur (Lemma~\ref{lem:V-two}), and apply the adjoint. On the span of the $f_i$ with these registers, the operator $\chi_i(\ell)^{-1/2}\op B_\ell/(\ell+1)$ is efficient by Lemma~\ref{lem:V-brandt}(a), and it has the real eigenvalues $x_{i\ell}\sqrt\ell/(\ell+1)$. Apply Lemma~\ref{lem:V-estimate}(b) with $\eps/(2z)$ for each $\ell$, and Lemma~\ref{lem:calculus}(e). Let $\tilde x_\ell$ be within $\eps/2$ of the point of $[-2,2]$ that is nearest to $\tilde x(\ell+1)/\sqrt\ell$.
\end{proof}

\subsection{Discretization}\label{sec:V-flat}
The point $\tau$ is stored as an integral binary quadratic form whose determinant is about $r_*^2$. The group $\Gamma$ permutes these forms, and a bijection of $\Z^3$ approximates $\tau\mapsto\tau/\ell$. We define an operator $\op S$ from the part of weight $2$ of $\cH$ to the states of a register and an operator $\op X^\flat$ in place of $\op X=\op G\op Vh^{1/2}$.
To this end we write $\op T_\ell/(\ell+1)$ as a block of a unitary operator $\op I_\ell$, express $\op G$ by the $\op I_\ell$, and replace $\op I_\ell$ by an operator on binary forms.

Let $\cK$, the space of an ancilla register, have a finite orthonormal basis that $\Gamma/\{\pm1\}$ permutes, let $\cH[\cK]$ be the part of weight $2$ of $\cH$ for $\cX\otimes\cK$, and write $\phi=v\tilde F$. Fix an integer $r_*\ge z_0^3$, and let $\ell\le z_0$ be a prime that does not divide $2N$.

\begin{definition}[binary quadratic forms]\label{def:V-forms}
Write $\bx\in\R^3$ as $\mat{x_1}{x_2}{x_2}{x_3}$. For $g=\mat**cd\in G$ and positive definite $\bx$ put $g\cdot\bx=g\bx g^\top/\det g$, $r=\sqrt{\det\bx}$, $\tau(\bx)=(x_2+\ii r)/x_3$ and $\upsilon(g,\tau)=(c\tau+d)^2/\abs{c\tau+d}^2$. A \emph{binary form} is such an $\bx\in\Z^3$.
\end{definition}
So $\tau(\bx)$ is the root in $\HH$ of $x_3X^2-2x_2X+x_1$, a CM point if $\bx$ is a binary form, and $\upsilon$ is the unitary automorphy factor of weight $2$. We have $\tau(g\cdot\bx)=g\tau(\bx)$ and $\dd^3\bx=2r^2\dd r\,\dd u\,\dd v/v^2$, and the open cone $\hat\cF$ of reduced forms, given by $2\abs{x_2}<x_3<x_1$, lies over the interior of $\cF$.

\step{The operator $\op I_\ell$.} Put $g^*=\ell g^{-1}$ and $\cK_\ell=\ell^2(\Gamma\backslash\Delta_\ell)$, with the action by right multiplication. Define $\op I_\ell$ on $\cH[\cK_\ell]$ by
\[(\op I_\ell\phi)_{\Gamma g}(\tau)=\upsilon(g,\tau)^{-1}\varrho(g)^{-1}\phi_{\Gamma g^*}(g\tau).\]
This operator is unitary, and its block for the uniform superposition in $\cK_\ell$ is $\op T_\ell/(\ell+1)$.

\step{The filter as a block.} The argument of $F_d$ in Definition~\ref{def:V-filter} is the block of the product $\op U_\ell$ of the controlled operator $\chi_i(\ell)^{-1/2}\op I_\ell$ and of gates on one further qubit. We have $F_d=(d+1)^{-1}\sum_{\abs k\le d/2}(-1)^kT_{2\abs k}$ with the Chebyshev polynomials $T_j$ of the first kind. So the factor of $\op G$ at $\ell$ is a mean of blocks of products of at most $d$ operators $\op U_\ell^{\pm1}$ and of reflections that commute with $\Gamma$ \cite[Lemma~9, Theorem~17]{QSVT}.

\begin{definition}[discretized operators]\label{def:V-round}
Let $l_0=C_2z_0^2$ with a large integer $C_2$, and use the maximum norm on $\R^3$. The \emph{cell} of a binary form is the cube of side $1$ around it. A binary form is \emph{interior} if its cell lies in $\hat\cF$, and \emph{deep} if all points within $5l_0$ do.
\begin{enumerate}
\item Fix a smooth $\mathsf g_*$ with support in $[1,2]$ and $\int2t^2\mathsf g_*^2\,\dd t=1$, of which a multiple is computed in polynomial time. Put $\phi^\uparrow(\bx)=r_*^{-3/2}\mathsf g_*(r/r_*)\phi(\tau(\bx))$ and $\op SF=\sum\ket\bx\int\phi^\uparrow$, over the interior forms and their cells. The isometry $\op V^\flat$ is $\op V$ with the unit vector along the sum of $(v\beta_n)^\uparrow(\bx)\ket\bx$ over the interior forms in place of $\beta_n$.
\item Put $\mathsf b(\ell x_1+e,x_2,x_3)=(x_1,x_2,\ell x_3+e)$ for $0\le e<\ell$, $\mathsf b_\delta(\bx)=\mathsf b(\gamma_1^j\cdot\bx)$ for $\delta=\mat1j0\ell$ with $\abs j<\ell/2$, and $\mathsf b_\delta=\mathsf b^{-1}$ for $\delta=\diag(\ell,1)$. For deep $\bx$ choose $\gamma\in\Gamma$ with $\bx'=\gamma\cdot\mathsf b_\delta(\bx)$ in the closure of $\hat\cF$, and put $g=\gamma\delta$. Then $\op I_\ell^\flat=\sum\upsilon(g,\tau(\bx))^{-1}\ket{\bx,\Gamma\delta}\bra{\bx',\Gamma g^*}\otimes\varrho(g)^{-1}$, over the pairs $(\bx,\delta)$ with $r\le3r_*$ and interior $\bx'$.
\item $\op X^\flat=\op G^\flat\op V^\flat h^{1/2}$, where $\op G^\flat$ has $\op I_\ell^\flat$ and $\op I_\ell^{\flat*}$ in place of $\op I_\ell$ and $\op I_\ell^{-1}$.
\end{enumerate}
\end{definition}
The $\mathsf b_\delta$ are bijections of $\Z^3$ with $\abs{\delta^{-1}\cdot\mathsf b_\delta(\bx)-\bx}\le\ell^2$. So for deep $\bx$ the matrix $\pm g^*$ is the element of its coset that maps $\bx'$ into $\hat\cF$, and $(\bx,\delta)$ is computed from $(\bx',\Gamma g^*)$.

\begin{lemma}[norm and cost of the discretized operators]\label{lem:V-flat}
Let $d\le\poly$ and $z_0\le(\log p)^{2/3}$, let $\op S$ and $\op X^\flat$ be the operators of Definition~\ref{def:V-round} for $r_*=p$, and let each $\tilde x_\ell$ lie in a fixed set of polynomial size.
\begin{enumerate}
\item $\norm{\op S}\le1$.
\item If $h$ is computed in polynomial time with an oracle for factoring, then $\op X^\flat$, controlled by registers for $\chi_i$ and the $\tilde x_\ell$, is efficient.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This holds for every $r_*$, because the cells of the interior forms are disjoint subsets of $\hat\cF$ of volume $1$.

(b) The $\op I_\ell^\flat$ are efficient by Lemma~\ref{lem:classical}(b). For $\op V^\flat$ apply Theorem~\ref{thm:svt} to weights on the uniform superposition of the $\bx$ with $\abs\bx\le4t_0r_*$. The numbers $\abs{(v\beta_n)^\uparrow(\bx)}^2$ are $O(r_*^{-3})$, and their sum over the interior forms is a Riemann sum for an integral of value $1$, so the singular values are $\gg t_0^{-3/2}$. Then replace $M$ by $M\delta_{n/p}$, uncompute $n$ modulo $N$ from the determinant, and apply $\op F_{\mathrm c}$ and the Fourier transform of $n$ modulo $p$ (Lemma~\ref{lem:kernel-rules}(c)).
\end{proof}

It remains to compare $\op X^\flat$ with $\op X$ on the two vectors of (Second moment).\keeplead

\begin{heuristic}[discretization]\label{h:round}
Let $N$ be a level with $p^{1/\log\log p}\le N<p$ that is $T$-rough or a power of two, and let $h:\cN_1\to[0,1]$, $d\le\poly$ and $z_0\le(\log p)^{2/3}$. Put $\op X=\op G\op Vh^{1/2}$, let $\op S$ and $\op X^\flat$ be the operators of Definition~\ref{def:V-round} for $r_*=p$, and let each $\tilde x_\ell$ run over a fixed set of polynomial size. Almost all $i$ satisfy, for all these values of the $\tilde x_\ell$,
\[\norm{(\op X^\flat-\op S\op X)h^{1/2}\op V^*\hat\theta_i}^2+\norm{(\op X^{\flat*}\op S-\op X^*)\hat\theta_i}^2+1-\norm{\op S\hat\theta_i}^2\le p^{-1/2}.\]
\end{heuristic}
The discretization moves a point $\tau=u+\ii v$ of $\cF$ by a hyperbolic distance of at most $v\poly/r_*$, and the points of the forms that are not deep lie near the boundary of $\cF$ or have $v>r_*/\poly$. These regions have hyperbolic area $\poly/r_*$, and in the mean over $i$ the squared norm on them is at most $p^{o(1)}$ times their area (Lemma~\ref{lem:V-localtrace}). Theorem~\ref{thm:V-round} bounds the means of the three terms over all but a proportion $O(\eta^3)$ of the $i$ by $p^{-1+o(1)}$.

\begin{proof}[Proof of Proposition~\ref{prop:V-totheta}]
\step{The weight $h$.} Take $z_0$ and $d\le\poly$ as in Heuristic~\ref{h:filter} with $3c$ in place of $c$. Let $h\le1$ be $c_1h_0/\mathsf w$ with a constant $c_1>0$, where $\mathsf w_0$ is replaced by a step function with rational values $(1+O(\eta))\mathsf w_0$. By \eqref{eq:V-Vtheta}, $h^{1/2}\op V^*\hat\theta_i$ is $\mathrm z_i\sqrt{c_1\mu Q}\,u_i[\cD]$ up to a relative error $O(\eta)$, so $\mu_i\gg\mu_*/\log p$.

\step{The registers.} Apply the isometry of Lemma~\ref{lem:V-registers}, with a precision below $1/C_1$ that gives $b_i\ge\frac12$ outside a negligible part. Let $\theta_i^\flat$ be the unit vector along $\bar{\mathrm z}_i\op S\hat\theta_i\otimes\varphi_i$, or arbitrary if this is $0$.

\step{The amplification.} For each value of the registers outside the negligible part (Lemma~\ref{lem:V-error}(b)), apply Theorem~\ref{thm:V-extension} to $\op X^\flat$, which is efficient by Lemma~\ref{lem:V-flat}, the unit vector along $\op S\hat\theta_i$ and $a_*^2\asymp\mu_*/\log p$. If $\norm{\op S\hat\theta_i}\ge\frac12$, then $\mu_i^2\eta_1^2$ is $O(1)$ times the sum of $\norm{\op Ge_i}^2$ and the left side of the inequality in Heuristic~\ref{h:round}. By Heuristics~\ref{h:filter} and~\ref{h:round}, almost all $i$ have $\norm{\op S\hat\theta_i}\ge\frac12$ and $\eta_1^2\le1/\Lc c$ for all these values. The errors are at most $2$, so the other $i$ contribute $O(\eta^2)$.
\end{proof}
\section{The primes \texorpdfstring{$c_02^f-1$}{c0 2\^{}f - 1}}\label{sec:V-special}

In Sections~\ref{sec:V-special} to~\ref{sec:V-counted}, $p=c_02^f-1$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. The form of $p$ enters in three places.
\begin{itemize}
\item The points of order $2^f$ are defined over $\F_q$. So moduli take the place of smooth levels, and isogenies are computed with theta functions of level~$2$ (Section~\ref{sec:V-theta}).
\item The order $\Z[\sqrt{-D'}]$ has class number one for $D'\in\{1,2,3,4,7\}$, and among these orders a prime $p\equiv7\pmod8$ can split only in those for $D'=3$ and $7$. If $p$ is a square modulo $D'$, the order has an element of norm $p$, so that $c=1$ in Definition~\ref{def:V-W} (Section~\ref{sec:VS-moduli}).
\item The integer $D$ of Definition~\ref{def:D} is $1$, and an isogeny onto a power of one curve replaces the search for endomorphisms in Theorem~\ref{thm:cm} (Section~\ref{sec:V-E0}).
\end{itemize}

\subsection{Theta functions of level 2}\label{sec:V-theta}

Theta coordinates $\vartheta$ of level $2$ have $2^g$ entries in place of $4^g$. Section~\ref{sec:VS-theta} computes with their affine lifts, the cubical points of \cite[Section~4.5]{RobC}, and it rests on two ideas.

\step{Precision.} The $2^f$-torsion is rational, and its affine coordinates determine a basis to twice this precision. The symplectic lifts modulo $n^2$ of a basis $(b_i)$ of the Tate module modulo $n$ form a torsor under the symmetric matrices $S$ modulo $n$, and $S$ multiplies the coordinates of $\sum m_ib_i/n$ by $\zeta_n^{-m^\top Sm}$. So the coordinates of the $b_i/n$ and of their pairwise sums fix the basis modulo $n^2/2$ for $n=2^f$. Hence moduli up to $2^{2f-4}$ require no extension of large degree, and the matrix at this modulus gives interpolation by $2$-isogenies up to the degree $p^4/\poly$. For odd $n$ the same coordinates fix the basis modulo $n^2$, and $n^2$-isogenies are computed by sums over groups of order $n$, compare \cite{LR}. This explains the form $2^jN_1^2$, $j\le2f-4$, of a modulus (Definition~\ref{def:level}).

\step{Denominators.} For a $2$-isogeny $\varphi:V\to V'$ and suitable coordinates, the duplication formula reads
\[\op H\bigl(\vartheta(P+Q)\,\vartheta(P-Q)\bigr)=\vartheta'(\varphi P)\,\vartheta'(\varphi Q),\]
where products are entrywise and $\op H$ is the Hadamard transform. The generic algorithms take $Q=0$ and divide by the dual theta constants $\vartheta'(0)$, which can vanish at any step of a chain of isogenies. Gluing steps are treated by translates of $P$ \cite[Chapter~7, Section~12]{RobN}, \cite[Algorithm~9]{DMPR} or with a point $Q$ of order $8$ \cite[Section~4]{Dup}. We take for $Q$, at every step, multiples of a random \emph{auxiliary point} $\xi\in V[p']$, $p'=(p-1)/2$, compare \cite{EK}, and we keep the coordinates of $P+i\xi$ for $\abs i\le2$, compare \cite[Theorem~2.4]{LR16}. On every ppav and for $i\ne0$, a coordinate vanishes at such a point with probability $O(\log p/p)$.

\smallskip For each curve $E$ and each modulus $N$, Section~\ref{sec:V-statements} defines a symplectic \emph{canonical basis} of $E[N]$, which depends only on the equation. For the ppavs of dimension $g\le8$ and their points it defines \emph{encodings} by strings, which depend on a random point $\xi$ and have $O(2^g)$ coordinates for a point. The next theorem is a short form of the statements of that section.

\begin{theorem}[computing with encodings]\label{thm:V-present}
With the hypotheses, inputs and outputs of Theorem~\ref{thm:V-level2} and Lemma~\ref{lem:V-string}, probabilistic polynomial-time algorithms compute the following in dimension at most $8$, except with probability $\poly/p$.
\begin{enumerate}
\item Products, Frobenius conjugates and factors of ppavs, sums of points, and quotients whose polarized degree divides a modulus and has a square odd part.
\item Interpolation at a modulus $N$, which for curves applies to all degrees below $N^2/16$.
\item For a $p$-isogeny $\Phi:V'\to W$ from a product of curves and points $\xi_1,\dots,\xi_4\in V'[p']$: a unique encoding $\desc(\Phi)$, which depends only on $\ker\Phi$ and the $\xi_i$, and from it encodings of $W$ if the $\xi_i$ are random.
\end{enumerate}
\end{theorem}

\subsection{An isogeny onto \texorpdfstring{$E_0^8$}{E0\^{}8}}\label{sec:V-E0}

Here $D=1$, and admissible maps are encoded as in Definition~\ref{def:V-embedding}.

\begin{proof}[Proof of Proposition~\ref{prop:V-cm} at moduli]
Let $\iota:A\to U$ be the admissible map, $J$ the orientation of $U$, and $J_0$ the orientation of $E_0:\yc^2=\xc^3+\xc$ with $\dd J_0=\dd J$. Put $\cM^+=\{v\in\Hom(E_0,U):Jv=vJ_0\}$. We compute an isogeny $U\to E_0^8$ and obtain the ring from its composite with $\iota$.

\step{A $2^8$-isogeny $\varphi':U\to E_0^8$ with $\varphi'J=J_0\varphi'$.} The products $v^\dagger v'$ on $\cM^+$ commute with $J_0$, so they lie in $\Z[J_0]$, and $\cM^+$ is unimodular for $\ip\cdot\cdot/2$ by Proposition~\ref{lem:cm-short}. Its rank is at most $16$, so it has a vector of polarized degree $1$ or $2$ \cite[Chapter~16]{CS}, and a vector $v$ of polarized degree $2$ after multiplication by $1+J_0$. The isotropic group $H_0=v(E_0[2])$ is generated by a point $P$ and $JP$. As $J$ is unipotent on $H_0^\perp/H_0$, linear algebra gives a maximal isotropic $H\supseteq H_0$ in $U[2]$ with $JH=H$. By Lemma~\ref{lem:split}(a), $U/H$ has a curve as a factor.

We try all $P\in U[2]$, and we find the factors of $U/H$ that are curves (Theorem~\ref{thm:V-level2}(c)). Let $\pi:E\to U/H$ be the inclusion of such a factor. The component $\pi^\dagger J\pi$ of $J\pi$ has the tangent map $\dd J\ne0$, and $J\pi$ has polarized degree $1$. So the other component vanishes, and $E$ is $E_0$ with $J_0$. Repeat with the other factor, on which the orientation is known modulo the next lower power of $2$, and apply $1+J_0$ to the factors $E_0$.

\step{The ring.} Let $\varphi_1,\dots,\varphi_8:A\to E_0$ be the components of $\varphi'\iota$. For $v\in\cM^+$ we have $2^8v=\varphi'^\dagger(\varphi'v)$ with $\varphi'v\in\Z[J_0]^8$. The last step of the proof of Lemma~\ref{lem:cm-index} shows that $\iota^\dagger\cM^+\supseteq p^j\Hom(E_0,A)$ for some $j$, and that the products $uu'^\dagger$ of elements of $\Hom(E_0,A)$ generate $\End(A)$. So $\sum_i\Z[J_0]\varphi_i$ contains $2^8p^j\Hom(A,E_0)$. Steps 1 and~2 of Algorithm~\ref{alg:cm} apply to this group, with the kernel of the tangent map in place of $\fP$. The elements that vanish on $A[2^8]$ form the group $2^8\Hom(A,E_0)$. A reduced basis $(u_i)$ of $\Hom(A,E_0)$ has degrees at most $4p^2$ \cite[Proposition~1.6]{LLL}. Apply Lemma~\ref{lem:saturation} to the $u_i^\dagger u_k$ up to $T$ times, with $m=1$. Each step is stopped at its time bound.
\end{proof}
\section{Two optimizations}\label{sec:V-opt}

The counted circuit contains the following modifications of Steps 2 and~5 of Algorithm~\ref{alg:V}. For a given bound $y$ on the primes, the first raises the number $\mu$ of Section~\ref{sec:overview-amp}, and it removes the factoring from most iterations. The second lowers the cost of the quotient $W_s$ (Table~\ref{tab:V}). They do not change the constants $\sqrt{3/8}$ and $1/\sqrt6$, and the proof of Theorem~\ref{thm:V} does not use them. Propositions~\ref{prop:V-nested} and~\ref{cor:V-factor} assume \GRH, which implies the five heuristics (Theorem~\ref{prop:heuristics}). The statements of Sections~\ref{sec:V-law} and~\ref{sec:V-six}, on which the second optimization rests, are unconditional.

\subsection{Smooth degrees and early aborts}\label{sec:V-opt-nested}

For Step~2 of Algorithm~\ref{alg:V} we define a \emph{run with early aborts}, which differs from the run of Theorem~\ref{cor:V-prime} at a power of two $N$ in four respects. The definitions and proofs are in Section~\ref{sec:V-nested}.
\begin{itemize}
\item \emph{Degrees.} The degree is $n=ma\ell_1\cdots\ell_k$, where $m$ is the degree of the input, $a$ is the $z_1$-smooth part for a small bound $z_1$, and $\ell_1>\ell_2>\cdots$ are arbitrary primes in $(z_1,y]$. Its distribution $\cD$ is given by step functions (Definition~\ref{def:V-table}), and the weight $h$ depends on the distribution $\cD_0$ of $m$.
\item \emph{Primes.} The circuit $\op K$ of the outer maps appends the factor $a$ from the registers of Lemma~\ref{lem:V-registers}, and each $\ell_j$ by about $\frac\uppi2\sqrt x$ uses of $\op B_\ell/(\ell+1)$ in place of a polar factor, for a bound $x$ on $\ell_j$ (Remark~\ref{rem:V-sized}). Its mean squared error is $O(\eps_{\cD})$ (Lemma~\ref{lem:V-K}), and the main term of $\eps_{\cD}$ is the probability that a second sample of $\ell_j$ divides $n$ (Definition~\ref{def:V-seq}).
\item \emph{Early aborts.} The tests $b\in\mathcal B_1\supseteq\dots\supseteq\mathcal B_{J-1}$ on the $y'$-smooth part $b$ of $n$, for a small $y'$, reject degrees with few small prime factors and are decided by trial division, and the $J$-th test is the weight $h$. They define the projectors $\op P_j$ of Lemma~\ref{lem:V-nest}, whose operator $\op A_J^*$ replaces the polynomial of Theorem~\ref{thm:V-extension}. So the degree is factored only in the iterations for the last test.
\item \emph{Iterations.} The numbers $c_1,\dots,c_{J-1}$ of Lemma~\ref{lem:V-nest} are fixed, and $c_J$ is computed from approximations of the $\mu^{(j)}$, which are functions of the registers, up to a given bound $c^*$.
\end{itemize}
All $\op A_j$ use the same projector $\Pi$, which is given by the circuit of the filter.

\begin{lemma}[search with early aborts; compare {\cite[Appendix~A]{ScSt}}]\label{lem:V-nest}
Let $\op P_1\ge\dots\ge\op P_J$ and $\Pi$ be projectors, $\Pi v=v$, $\norm v=\mu^{(0)}=1$, $\mu^{(j)}=\norm{\op P_jv}^2>0$ and $e^{(j)}=\Pi\op P_jv-\mu^{(j)}v$. For odd $c_1,\dots,c_J$ with product $t$ put $\op A_0=1$, $\sin\phi_1=\sqrt{\mu^{(1)}}$ and
\[\op A_j=\bigl(\op A_{j-1}(2\Pi-1)\op A_{j-1}^*(1-2\op P_j)\bigr)^{(c_j-1)/2}\op A_{j-1},\qquad\sin\phi_{j+1}=\sin(c_j\phi_j)\sqrt{\mu^{(j+1)}/\mu^{(j)}}.\]
Then
\[\textstyle\norm{\op P_J\op A_Jv-\sin(c_J\phi_J)\op P_Jv/\sqrt{\mu^{(J)}}}\le2t^2\sum_j\norm{e^{(j)}}.\]
If $\mu^{(j)}\le\mu^{(j-1)}/2$ for all $j$, then the left side is also at most $\frac52t(\sum_j\norm{e^{(j)}}^2/\mu^{(j)})^{1/2}$.
\end{lemma}
By Eichler's trace formula, the numbers $\abs{\lambda_i(n)}^2$ have the joint moments of independent variables with the Plancherel measures, as long as the product of the $n$ is below $pN^3/T$ (Lemma~\ref{lem:V-moments}). The two lemmas bound the error of one run (Theorem~\ref{thm:V-run}).

\begin{proposition}[runs with early aborts]\label{prop:V-nested}
Assume \GRH. The conclusion of Theorem~\ref{thm:V} holds if Step~2 of Algorithm~\ref{alg:V} consists of runs with early aborts, with the data of Corollary~\ref{cor:V-smooth}.
\end{proposition}
The runs of Section~\ref{sec:V-counts} have composite degrees $m$ and lie outside the range of Corollary~\ref{cor:V-smooth} (Table~\ref{tab:V-depart}). The circuit of Lemma~\ref{lem:V-circuits}(c) maps the output of each of them to the input of the next.

\subsection{Splitting the isogeny}\label{sec:V-factor}

Step~5 of Algorithm~\ref{alg:V} computes a quotient of polarized degree $R^2$ from a solution $\beta,\delta_1,\delta_2$ of the norm equation \eqref{eq:V-step}. At moduli most of its cost comes from the odd part of $R$, which has size $p^2$. We amplify to degrees that are products of factors below $p$, split the isogeny, and apply Lemma~\ref{lem:V-step} once for each factor, with a small odd part of $R$. Then $\abs\beta^2$ is below $p^2\poly/n$ for a factor of degree $n$, and we take for $\abs\beta^2/D'$ a prime in a residue class.

The amplification requires a projector $\Pi$ as in Section~\ref{sec:overview-amp}. A Fourier transform of the degree evaluates $\theta_s$ on a horizontal strip that covers $\Gamma_0(p^2)\backslash\HH$ about $C_0/2$ times. We apply Theorem~\ref{thm:V-extension} with the projector onto the functions that satisfy the transformation law (Section~\ref{sec:V-law}).

Write the degree $n$ as the first part of the register. For a vector $v$ and a set $\cN$ of integers put
\begin{equation}\label{eq:components}
v[\cN]=\text{the unit vector along }\textstyle\sum_{n\in\cN}(\proj n\otimes1)\,v.
\end{equation}

\begin{algorithm}[Step 5 with splitting]\label{alg:V-factor}
Steps 4 and~6 are controlled by a register that determines a squared width $w\in[w_3/2,w_3]$, and $v_s$ is the superposition of the $g_s(w)$ over this register (Definition~\ref{def:V-grid}). The set $\cN$ consists of multiples of products of four primes below $p$, and $\cN'\subseteq\cN$ of the degrees for which the primes $\abs\beta^2/D'$ are found (Definition~\ref{def:V-solved}).
\begin{enumerate}[label=\arabic*.]
\item Compute and measure $Z$ and $s$, and map $v_s$ to $v_s[\cN]$ (Corollary~\ref{cor:V-law}).
\item Project onto the $\psi\in L_s$ with degree in $\cN'$, and compute and measure $\desc(\Phi'_s)$ (Proposition~\ref{prop:V-six}).
\item Map $v_s[\cN]$ back to $v_s$.
\end{enumerate}
\end{algorithm}

\begin{proposition}[splitting]\label{cor:V-factor}
Assume \GRH. The conclusion of Theorem~\ref{thm:V} holds with Algorithm~\ref{alg:V-factor} in place of Step~5. Besides interpolations, $2$-isogenies and isogenies of degree $D'$ of curves, this step computes four quotients in dimension $6$ with polarized degrees up to $p^4\poly$ and six in dimension $8$ with polarized degrees up to $p^2\poly$.
\end{proposition}
\begin{proof}
The register is prepared by Theorem~\ref{thm:svt}. By Corollary~\ref{cor:V-law} and Proposition~\ref{prop:V-six}, the two maps and the projection have root mean square errors $o(1)$. Apply \eqref{eq:V-lines} and Lemma~\ref{lem:V-error}(a), (b).
\end{proof}
\section{The cost for SQIsign}\label{sec:V-counts}

The constants in Theorems~\ref{thm:A} and~\ref{thm:V} are too large for a count at cryptographic sizes (Section~\ref{sec:intro-results}). The counted circuit runs at moduli (Section~\ref{sec:V-special}), contains the two optimizations of Section~\ref{sec:V-opt}, and replaces the general subroutines by the circuits of Section~\ref{sec:V-counted}, which also gives the details of the counts. We fix the cost model, count gates, qubits and depth, and list the proved and the unproved inputs (Table~\ref{tab:V-depart}).

The numbers of the steps refer to Algorithm~\ref{alg:V}, and the symbols $Q$, $\op B_\ell$, $\op T_\ell$, $\op V$, $h$, $b_i$, $\mu_i$, $r_*$ to Sections~\ref{sec:hecke} and~\ref{sec:V-stage}. The circuit $\op K$ is that of Definition~\ref{def:V-seq}. Triples of numbers refer to the primes of Estimate~\ref{est:V}, which are squares modulo $7$, $7$ and $3$.

\subsection{The cost model}

We count logical gates with all-to-all connectivity, and idle qubits are free. This is the G-cost of \cite[Definition~2.4]{JaS}. Bit operations of Step~7 count as gates. Put $b_x=\log_2x$. A Toffoli gate counts as $22$ gates, the number for one bit of an adder: $13$ for a Toffoli gate with the target $\ket0$, $3$ for its measurement-based uncomputation and $6$ controlled-not gates \cite{Gid18}. A product in $\F_q$ counts as $3b_p^2$ Toffoli gates. It consists of three products of integers with about $b_p^2$ each \cite{Lit}, \cite[Table~B.1]{BLMP}, and of $O(1)$ additions, since $p\equiv-1\pmod{2^f}$. A product in $\cR=\F_q[X]/(X^\ell-1)$, $\ell\le y$, counts as $c_\cR y$ Toffoli gates, where
\[c_\cR=(2b_p+b_y)(b_y+1)(250+4b_y)+9b_p^2 .\]
The cost of Step~2 is expressed in the costs of four subroutines, the \emph{unit costs}. Sections~\ref{sec:V-lists} to~\ref{sec:V-arraycount} derive them and $c_\cR$.
\begin{itemize}
\item $G_{\rm list}(y)$, one list of the isogenies of a prime degree up to $y$: $27b_y^2+270b_y+30b_p+1300$ products in $\cR$.
\item $G_{\op K}(y)$, the multiplication by the primes up to $y$: the cost of $5.7\,\frac\uppi2\sqrt y$ uses of $\op B_\ell$ with $\ell$ of size $y$, each with $2b_y^2+35b_y+0.6b_p+270$ products in $\cR$, and $19\,G_{\rm list}(y)$.
\item $G_{\rm it}$, one Grover iteration: $2k$ uses of the $\op T_\ell$, where $k$ is the total degree of the filter, each with $300b_{r_*}+100b_p+95b_N+5b_\upsilon^2+9000$ Toffoli gates, and $120b_p^2$ Toffoli gates for $\op V$ and $\op V^*$. Here $b_\upsilon$ is the number of bits of the phase $\upsilon$ (Definition~\ref{def:V-forms}). A factor $\omega$ accounts for the weight $h$ and the early aborts.
\item $G_{\rm int}(N)$, one interpolation with its inverse for $N\le2^f$: $2^9(227\,b_N\log_2b_N+260\,b_N+15400)$ products in $\F_q$.
\end{itemize}

\subsection{Gates, qubits and depth}

Step~2 consists of three runs as in Section~\ref{sec:V-opt-nested}. In the range of interpolation a prime requires only one list, as in Step~3. So before a run, the operator $\Add$ on kernels (Definition~\ref{def:operators}) multiplies the degree by primes in $(y,y_1]$, at the cost of $j_1$ lists. The run replaces these degrees by products of arbitrary primes above those of the next use of $\Add$. Its second amplification has $y/4$ in place of $y$. For a parameter $I$, the matrix at $N$ has about $I^2$ lifts to the modulus $I^{2/3}N$ with the known determinant, so a quantum search with $I$ Grover iterations extends the range of interpolation to $I^{4/3}N^2/16$ (Lemma~\ref{lem:V-search}). The bound $Y$ on the degrees of the input and the output of the run is the minimum of this number and $2^{-15}\sqrt{pN^3}$, which comes from the error term of Lemma~\ref{lem:V-moments}. One run takes
\begin{equation}\label{eq:V-count}
1.5\,\tfrac\uppi4\bigl(\mu^{-1/2}+\mu'^{-1/2}\bigr)G_{\rm it}+G_{\op K}(y)+G_{\op K}(y/4)+j_1G_{\rm list}(y_1)+2I\,G_{\rm int}(I^{2/3}N)
\end{equation}
gates. Here $\mu$ and $\mu'$ are the means of $b_i^2\mu_i$, with the eigenvalue $b_i$ of the filter, in the two amplifications without the early-abort tests, the factor $1.5$ accounts for the variation of $\mu_i$, and the factor $2$ counts the searches at the two ends of the run. We take $r_*=2^{98}\mu^{-2}$ and $b_\upsilon=23+\frac12\log_2(1/\mu)$. The parameters of Table~\ref{tab:V-par} nearly minimize the sum.

\begin{table}[!ht]\centering\small
\caption{Parameters of Step 2, as base-2 logarithms except for $j_1$ and $k$.}\label{tab:V-par}
\begin{tabular}{@{}lrrr@{\qquad}rrr@{\qquad}rrr@{}}\toprule
bits of $p$&\multicolumn3c{326}&\multicolumn3c{505}&\multicolumn3c{669}\\
run&1&2&3&1&2&3&1&2&3\\\midrule
$N$&60&160&322&79&224&490&92&286&646\\
$y$&19.5&17.8&16.6&25.4&23.4&22&30.1&28&26.4\\
$y_1$&25.5&24&22&34&31.5&30.5&40.5&38.5&37\\
$j_1$&5.5&8&11&5.5&9&14&5.5&10&15\\
$I$&16.5&13.5&0&25.5&21&0&31.5&27&0\\
$1/\mu$&72.5&67.7&63.5&90.0&85.8&81.4&104.3&99.6&95.0\\
$k$&2150&1980&1800&2600&2450&2240&3000&2850&2640\\
$\omega$&0.45&0.55&1.0&0.85&1.0&1.8&1.35&1.65&2.7\\
$G_{\rm it}$&34.1&34.1&34.5&35.1&35.3&36.1&36.1&36.4&37.5\\
$1/\mu'$&62.3&36.7&10&79.3&50.0&10&93.9&58.7&10\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[!ht]\centering\small
\caption{Numbers of gates, as base-2 logarithms. With the class number $h(-p)$, the last row counts $\frac\uppi4\bigl(p/(12h(-p))\bigr)^{1/2}$ Grover iterations, each of which computes and uncomputes an isogeny of degree $2^{b_p/2}$, with about $20\,b_p$ products in $\F_q$ in each direction \cite[Section~4.2]{DJP}, \cite[Algorithm~2, Appendix~A]{CH}.}\label{tab:V}
\begin{tabular}{@{}lrrr@{}}\toprule
bits of $p$&326&505&669\\\midrule
Step 2, iterations&70.9&80.8&88.9\\
Step 2, circuits $\op K$&70.6&81.0&89.1\\
Step 2, lists&71.0&81.2&89.0\\
Step 2, searches&66.7&77.2&84.2\\
eigenvalues, distributions of degrees, the operator $\Add$&66.6&68.8&72.3\\
Step 3, amplification to $\Theta_{w_2}$&67.8&71.0&78.9\\
Steps 4 and 6, transforms at cusps&65.6&67.1&68.8\\
Step 5, the quotient $W_s$ (without splitting: 74, 77, 79)&67.3&69.5&71.1\\
Step 7, the ring&68.7&72.2&73.7\\
inverse of the probability of success&0.65&0.5&0.5\\
\textbf{expected total}&\textbf{73.3}&\textbf{83.1}&\textbf{91.1}\\\midrule
search of \cite{BJS}&116&163&205\\\bottomrule
\end{tabular}
\end{table}

The first three rows of Table~\ref{tab:V}, which have no arithmetic in higher dimension, make up $84$, $98$ and $99$ per cent of the sum. The totals correspond to about $2^{69}$, $2^{79}$, $2^{87}$ Toffoli gates. The search of \cite{BJS} ends at a curve over $\F_p$, and these curves have the proportion $12h(-p)/p$, with the class number $h(-p)$ \cite{DG}. This proportion is $7$ to $10$ times $p^{-1/2}$. Claw finding on the lists of \cite{Wes} takes $p^{2/9+o(1)}$ queries but more gates than the search of \cite{BJS}: $2^{246}$ for $512$ bits with Tani's algorithm \cite[Table~7]{Mam}, and $p^{2/7+o(1)}$ with the algorithm of \cite{JS20}.

\step{Error.} The decimals in Table~\ref{tab:V} are not significant, and Estimate~\ref{est:V} rounds the totals. The error $\pm5$ allows a factor $2^3$ in the unit costs, a factor $2$ for the arithmetic in $\cR$ and a factor $2$ for the values from random models.

\step{Qubits.} A list takes about $200\,b_py_1$ qubits (Section~\ref{sec:V-lists}), which is $2^{41.5}$, $2^{50.6}$, $2^{57.5}$ in the first run. The filter takes about $2^{14}$ qubits, the tests on the degree at most $100\,b_Q^2\le2^{28}$, and Step~5 about $2^{38}$, $2^{39}$, $2^{40}$. For fewer qubits take four runs with $y_1=2^{22},2^{29},2^{35}$. The numbers $b_N$ are $34,83,176,322$ for the first prime, $40,110,246,490$ for the second and $48,148,325,646$ for the third, and $b_y=19.8,25.6,30.4$ in the first run. Then the circuits $\op K$ recompute the values that exceed $200\,b_py_1$ qubits, with $43$ lists in place of $19$ and a factor $\frac43$ for the uses of $\op B_\ell$, and the exponents for Step~2 rise by about $0.7$.

\step{Other sizes.} We count the gates of the first run, add $1$ to the exponent and extrapolate $\log\omega$ linearly. This gives $2^{106}$, $2^{124}$, $2^{139}$ gates for primes of $1024$, $1536$, $2048$ bits. The gate count reaches the $2^{83.4}$ and $2^{115.6}$ gates of key search on AES-128 and AES-192 for about $510$ and $1290$ bits, and it is below the $2^{148}$ gates for AES-256 at $2048$ bits \cite[Table~10]{JNRV}.

\step{Bounded depth.} The depth is at most the number of gates. So Estimate~\ref{est:V} applies at the largest value $2^{96}$ of MAXDEPTH in \cite{NIST}, where key search takes $2^{83}$, $2^{126}$, $2^{190}$ gates \cite[Table~12]{JNRV}.

For the depth $2^{64}$ we take adders of logarithmic depth in the amplifications of Step~2, with about six times as many gates \cite[Table~2]{HJN}. One use of $\op T_\ell$ has about $140+3b_\upsilon$ consecutive additions of depth about $2^8$ and two divisions by the constant $\ell$. Assume that the divisions, $\op V^\flat$ and the tests on the degree have a smaller depth, so that an iteration has depth $2^{-5.4}G_{\rm it}$ to $2^{-6}G_{\rm it}$, and that the rest of the circuit has depth at most $2^{62}$. We choose the parameters of all runs anew, with $I\le2^{32}$, so that the amplifications have depth at most $3\cdot2^{62}$. In the first run $y$ rises to $2^{20},2^{30.5},2^{41}$ and $y_1$ to $2^{26},2^{41},2^{56.5}$. This takes about $2^{74}$, $2^{91}$, $2^{108}$ gates on $2^{42}$, $2^{58}$, $2^{74}$ qubits, and the thresholds of the NIST security categories 1, 3 and 5 are $2^{93}$, $2^{157}$, $2^{221}$ gates \cite{NIST}. A further factor $2$ in the depth of an iteration adds about $0.2$, $0.9$, $1.3$ to the exponents of the gates. At the depth $2^{64}$ the gate count reaches the first threshold for primes of about $525$ bits. The DW-cost, the product of depth and width, is about $2^{106}$, $2^{122}$, $2^{138}$, against $2^{97}$, $2^{161}$, $2^{225}$ for key search \cite[Table~13]{JNRV}.

\subsection{Proved and unproved inputs}\label{sec:V-numerical}

Table~\ref{tab:V-depart} lists the differences between the circuit of Theorem~\ref{thm:V} and the counted circuit. The estimate assumes \GRH, and \emph{proved} means proved under this hypothesis. \emph{Model} means the main term of an asymptotic formula for integers with restricted prime factors \cite{HT,Sai}, which is computed from the Dickman and Buchstab functions or from the Poisson--Dirichlet distribution, or a value for independent Hecke eigenvalues.

\begin{table}[!htbp]\centering\footnotesize
\caption{The counted circuit against the circuit of Theorem~\ref{thm:V}.}\label{tab:V-depart}
\begin{tabular}{@{}l>{\raggedright}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}\toprule
step&difference&justification\\\midrule
all&interpolation with theta functions of level $2$ in place of Theorem~\ref{thm:interp}, also in Lemma~\ref{lem:saturation}&proved, Theorem~\ref{thm:V-level2}(e), Remark~\ref{rem:V-split}\\\addlinespace[2pt]
all&no repetition of the algorithms of Theorem~\ref{thm:V-level2}; interpolation checked at one random point; sums over kernels computed as traces&proved, Remark~\ref{rem:V-once}, Section~\ref{sec:V-others}\\\addlinespace[2pt]
1, 8&one cyclic isogeny in place of the walk, linear algebra modulo $2^{f+68}$&proved, Section~\ref{sec:V-others}\\\addlinespace[2pt]
2&smooth degrees, early aborts, Grover iterations&proved asymptotically, Proposition~\ref{prop:V-nested}\\\addlinespace[2pt]
2&three runs on composite degrees, with $N$ from $p^{0.14}$ to $p^{0.99}$, and $\Add$ between them&use of $\Add$ proved, Lemma~\ref{lem:V-circuits}; outside the range of Corollary~\ref{cor:V-smooth}\\\addlinespace[2pt]
2&four runs, for fewer qubits&moments of Lemma~\ref{lem:V-K} from the model\\\addlinespace[2pt]
2&interpolation above the degree $N^2/16$ by a search&proved, Lemma~\ref{lem:V-search}\\\addlinespace[2pt]
2&degree $k$ of the filter&model: first term of Theorem~\ref{thm:V-moment-filter}, outside its range\\\addlinespace[2pt]
2&$\mu$, $\mu'$, $\omega$, factor $1.5$&model\\\addlinespace[2pt]
2&the circuit of Section~\ref{sec:V-iteration} for $\op G^\flat\op V^\flat$; bounds on the $j$-th prime in place of Remark~\ref{rem:V-sized}&correctness of the circuit not proved\\\addlinespace[2pt]
2&size of $r_*$; size of the tables and $8$ fractional bits in Lemma~\ref{lem:V-conditional}; one phase estimation and one step of amplification in place of the circuit of Lemma~\ref{lem:V-estimate}(b)&numerical\\\addlinespace[2pt]
2, 3&the circuit of Section~\ref{sec:V-lists} in place of Theorem~\ref{thm:list}, measurement-based uncomputation, pebbling, a few primes $\ell$ omitted&identities proved, Lemmas~\ref{lem:V-perm}, \ref{lem:V-dual}; correctness of the circuit not proved\\\addlinespace[2pt]
2 to 6&probability of success&model; errors of consecutive maps assumed orthogonal\\\addlinespace[2pt]
3 to 6&$t_0=2$, $C_0=2^{26}$, another set $\mathcal U$, Grover iterations, a few curves $Z$ omitted&outside the stated ranges; expressions of the proofs evaluated numerically; densities from the model\\\addlinespace[2pt]
5&splitting of the isogeny&proved asymptotically, Proposition~\ref{cor:V-factor}; numerical constants, Remark~\ref{rem:V-constants}\\\addlinespace[2pt]
7&a factor $E_0$ is sought among $2^8$ hyperbolic planes in place of $2^{28}$, for each of the $2^{16}$ points of $U[2]$; a power of two replaces a factor of the level&proved, Section~\ref{sec:V-others}\\\midrule
2&the modified runs of Section~\ref{sec:V-explicit}, with the tangent map in the states and another filter, which are not part of the counted circuit&bound for the second moment proved, Theorem~\ref{thm:V-explicit}; degree of the filter from the model, under the hypothesis (Divisors) of Section~\ref{sec:V-explicit-primes}; adds $1.2$ to $1.3$ to the exponents\\\bottomrule
\end{tabular}
\end{table}
\section{The counted circuit}\label{sec:V-counted}

This section is a reference for Section~\ref{sec:V-counts}: it gives the parameters and the operation counts on which that section rests. It is written in the notation of Sections~\ref{sec:S-list} to~\ref{sec:VS-moduli}, \ref{sec:VS-trace} to~\ref{sec:V-nested}, \ref{sec:V-law} and~\ref{sec:V-six} and is to be read after them. We use the cost model and the notation of Section~\ref{sec:V-counts}, where $b_x=\log_2x$, and \emph{model} has the meaning of Section~\ref{sec:V-numerical}. The numbers of the steps refer to Algorithm~\ref{alg:V} at moduli, and triples of numbers to the primes of Estimate~\ref{est:V}. The level $N$ of a run is a power of two, and the notation for runs is that of Section~\ref{sec:V-nested}. The items on the filter and on the discretization also use the notation of Sections~\ref{sec:VS-trace} and~\ref{sec:V-round}. The arithmetic, with arrays and cubical nets, is described in the notation of Sections~\ref{sec:S-list} and~\ref{sec:VS-theta}, and Steps 5 and~7 in that of Sections~\ref{sec:VS-moduli}, \ref{sec:V-law} and~\ref{sec:V-six}.

If $a$ is known in Theorem~\ref{thm:V-extension}, then $\uppi/(4a)$ Grover iterations take the place of $F$. By $1-\sin(\uppi x/2)\le\uppi^2(x-1)^2/8$ they lower the overlap by at most about $\uppi^2\eta_1^2/16$. The \emph{loss} of a map is $1$ minus the squared overlap of its output with the target vector.

\subsection{The runs of Step 2}
We take $z_1=300$, $k_2=5$, $J=3,4,4$ and angles $c_j\phi_j$ of about $1/2$ for $j<J$. The degree of the input of a run is at most $Y$, and its part on the primes in $(y,y_1]$ is at most $y_1^{j_1}$. Its $y_1$-rough part is at most the bound $Y$ of the preceding run, and it is $1$ in the first run. The $j$-th list is built for a bound on the $j$-th prime, as in Remark~\ref{rem:V-sized}, and the sum of these bounds differs from $j_1y_1$ by less than $y_1$. The degree of the output is at most $Y$ and has no prime factor up to the next bound $y_1$, or up to $y_2$ after the last run. Let $\alpha$ be the saddle point for the smooth part $x$ of the degree, the solution of $\sum_{2<\ell\le y}\log\ell/(\ell^\alpha-1)=\mathbb E\log x$, which is $0.71$, $0.76$, $0.79$ in the first amplification.
\begin{itemize}
\item \emph{Densities.} The numbers $\mu,\mu'$ are about $2^{-1.6}$ times the densities of the integers of size $pN/16$ whose $y$-rough part satisfies the above bounds for the input, or whose $(y/4)$-rough part satisfies those for the output. This factor is the product of the weight $7\int_{\nu_0}^1\mathsf w_0(\nu)(16\nu)^{\alpha-1}\dd\nu\approx0.58$ of the odd degrees, for $\mathbb E_i\varsigma_i=7/12$, $\nu_0=2^{-12}$ and $\mathsf g_0=1$ on $[1.3,2^{11}]$, the corrections $2(1-2^{-\alpha})$ and $(\alpha-1)\zeta(\alpha)$ to Dickman's function \cite{Sai}, $0.9$ for the bounds $y^{(j)}$ of Section~\ref{sec:V-lists}, and $b_i^2\approx0.94$. In the later runs $\mu$ has a further factor $0.6$ for the distribution of the degree of the input. In the last amplification $h$ is scaled down to $\mu'=2^{-10}$.
\item \emph{Filter.} A majorant $\Phi$ with $\Phi(\lambda,\lambda)\ge1$ and $\mathbb E^{\rm ST}\Phi\le\mu$ has length at least $1/\mu$ (Remark~\ref{rem:V-range}), which is outside the range of Theorem~\ref{thm:V-moment-filter} in all runs. We use the value of its first term for independent eigenvalues, without the factor $\log N$ and the constants of the commutators, which would raise $k$ by about a third. By Remark~\ref{rem:V-twist} the sum over $\epsilon$ may be replaced by $\mu_i^2$ times the square of the filter on half of the primes, or by $p^{-\Omega(1)}$ for the early-abort tests, and we omit it. The factor for $\ell$ divides the first term by about
\[\frac{1.2\,d\sqrt\ell}{\ell+1+\sqrt\ell\abs{\tilde x_\ell}}\cdot\frac{1-\ell^{-\alpha/2}}{1+\ell^{-\alpha/2}}.\]
We take $d\approx50$ and the least $z_0$ for which the product of these numbers exceeds $2^{11}/\mu$. The loss in Lemma~\ref{lem:V-nest} is then about $0.002$ in the model, and the lemma bounds the norm of the error by $0.2$.
\item \emph{Discretization.} A point of $\PP^1(\F_p)$ is stored as a coset state, the superposition of the multiples of a row. The proof of Proposition~\ref{prop:V-round} gives $k^2z_0^3$ in place of $d^2z_0^5$. Take $D_0=2^{10}$ and the numerical values $\prod S_\ell\le2^{4.5},2^5,2^{5.3}$ in Remark~\ref{rem:V-schur}, and $2^{12}$ for the implied constant, without its factor $\norm{\op\Delta^2\op V}^2\approx2^{35}$. Then the bound is $2^{-11}\mu^2$ for $r_*\mu^2=2^{95},2^{98},2^{100}$ in the first runs. The counts take $r_*\mu^2=2^{98}$ for all primes and runs (Section~\ref{sec:V-counts}); a further factor $2^{10}$ in $r_*$ adds about $0.01$ to the exponents.
\item \emph{The factor $\omega$.} The test for $h_j$, $j<J$, is a lower bound for the part of the degree on the primes in $(23,y'_j]$, with $y'_j=2^{12},2^{16}$ for the first prime and $2^{13},2^{17},2^{20}$ for the others. The weight $h_J$ requires a factorization. By Lemma~\ref{lem:V-nest}, there are $(c_j-1)/(c_1\cdots c_j)$ tests for $h_j$ for each iteration. So $\omega=(2\sin\frac12)^{1-J}\omega_1^{-1/2}(1+\omega_2)$, where $\omega_1$ is the proportion of the degrees that pass the early-abort tests and $\omega_2$ is the ratio of the cost of the tests to that of the filter. In the first runs we take the following values.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
bits of $p$&326&505&669\\\midrule
bits of the lower bounds&$20,\,84$&$22,\,63,\,116$&$22,\,59,\,112$\\
$\log_2(1/\mu^{(j)})$, $j<J$&$4.7,\,17.8$&$4.7,\,11.5,\,20.4$&$4.7,\,10.7,\,19.5$\\
$\omega_1$, $\omega_2$&$0.77,\,0.11$&$0.61,\,0.23$&$0.35,\,0.32$\\\bottomrule
\end{tabular}
\end{center}
\item \emph{Eigenvalues and distributions of degrees.} Each register of Lemma~\ref{lem:V-registers} is written by one phase estimation for $\frac12+\frac12\op Y$, in place of $\frac12+\frac14\op Y$ in the proof of Lemma~\ref{lem:V-estimate}(b), with $2^{11}$ Grover iterations and a sine window, and one step of amplitude amplification takes the place of the polar factor. So a run has $2\cdot3\cdot2^{12}$ uses of $\op B_\ell$ for each odd prime $\ell\le z_1$. For $\ell=3$ and for the primes with $q^{\ell-1}\equiv1\pmod{\ell^2}$, which are $29,41$ for the first prime $p$ and $5,43,107$ for the second, a use computes and uncomputes a list by Lemmas~\ref{lem:standard} and~\ref{lem:scale}. The three runs together take $2^{64.8}$, $2^{66.1}$, $2^{66.6}$ gates.

Logarithms in Lemma~\ref{lem:V-conditional} have $8$ fractional bits. The vectors $\bs$ in its proof have $2^8b_Q$ values in the first coordinate, and we allow $2^{14}$ values for the other coordinates together, with fewer fractional bits. Each $\op K_j$ has one table of the numbers $\Upsilon_\ell[\bs]$, for the primes up to its bound, and reads it at most $10k_2$ times, with $42$ gates for an entry of $48$ bits. The tables of the three runs together take $2^{61.4}$, $2^{67.3}$, $2^{72.1}$ gates.
\item \emph{The operator $\Add$} is applied to at most $41$, $47$, $49$ primes in Steps 2 and~3. Each takes two quotients as in Lemma~\ref{lem:V-split}, at a tenth of the cost of an interpolation above $2^f$, and at most two such interpolations. This takes $2^{66.0}$, $2^{67.8}$, $2^{69.3}$ gates.
\item \emph{Search.} The squared error in Lemma~\ref{lem:V-search} is below $2^{-280}$ times a constant.
\item \emph{Omitted terms.} Classical subroutines with a constant probability of failure, such as sums of squares and the random choices for a list, are repeated. This adds less than $0.1$ to the exponents.
\item \emph{Success.} Each amplification contributes to the probability of success the factor $\exp\bigl(-0.41\eps-0.62\sum_{z_1<\ell\le y}(\ell^{-\alpha}-\ell^{-1})^2-0.02\bigr)$, and the product of these factors is $2^{-0.45}$, $2^{-0.31}$, $2^{-0.28}$. Here $\eps$ is the first sum in $\eps_{\cD}$, which is at most $0.07$. The term $0.02$ contains the loss from the bound $c^*$, which is $1.5$ times the value of $c_J$ for the mean of $\mu_i$. We have $c_J=c^*$ for about a tenth of the $i$, and this loss is below $0.008$. The coefficient $0.62$ is $\uppi^2/16$, the others are values of $\mathbb E^{\rm Pl}$, and the errors of the moments are below $2^{-8}$ in all runs (Remark~\ref{rem:V-moments}).
\end{itemize}

\subsection{The other steps}\label{sec:V-others}
We take $t_0=t_*=2$, $C_0=2^{26}$, $N_2\approx2^{59}p$ and $N_3\approx2^{31}p^2$. Each truncation of the degree has the error $\eta_0=2^{-15.8}$, and the curves $Z$ with a nonzero element of degree below $T$ in $L_Z$ are omitted. The maps below multiply the probability of success by about $2^{-0.2}$ if their losses are added, and by $2^{-0.33}$ if the angles between their outputs and the target vectors are added.
\begin{itemize}
\item \emph{Sums over kernels.} The Frobenius map of the field of $x$ permutes the terms of $\sum_i\vartheta[x+iy]$, so one term of each orbit and a trace give this sum. For $x$ of order $2^f$ and $r\nmid p+1$, the formula $\vartheta(x+y)^q=\vartheta(x-py)$ fixes the scalar of $\vartheta[x+y]$.
\item \emph{Errors without repetition.} In Theorem~\ref{thm:V-level2}(e), except in Step~7, the entries are compared at one random point of $E[p']$ and not modulo primes $r$. A nonzero difference is $2^{j+2}\delta$ with $\deg\delta\le N_1^4/4$, so it vanishes at this point with probability at most $N_1^4/(4p'^2)$. The error in Remark~\ref{rem:V-once} is below $2^{-75}$ by Lemma~\ref{lem:V-zeros}.
\item \emph{Interpolation up to $2^f$} uses cubical nets only on curves. In Proposition~\ref{prop:V-interp} the arrays of the $\tau_i$ on $U_1,U_2$ are the images of those of $e_i/2^{j+2}$ and $\tilde e_i/4$. The proof of Lemma~\ref{lem:V-frame}(c) for $\nu=4$ gives their pairwise sums up to signs, which change only $S$. The first columns of $\Phi'$ and $\Phi_\beta$ are compared on a basis of $E[2^{j+2}]$, by the rows $0$ and $1$, which determine a point of a product of curves. For $N_1=1$ this comparison decides without error whether the isogeny exists.
\item \emph{Interpolation above $2^f$} computes and compares cubical nets in dimension $8$. With its inverse it takes $2^{58.4},2^{60.0},2^{61.5}$ gates at $N_2$ and $2^{59.1},2^{60.6},2^{62.2}$ at $N_3$ (Section~\ref{sec:V-arraycount}). A second uncomputation, which bounds the number of qubits, doubles these numbers.
\item \emph{Step 3, amplification to $\Theta_{w_2}$.} The set $\mathcal U$ consists of the products $m$ of the degree of the input and distinct primes in $(k^*,y_2]$ with $k_*\le N_2p/m\le k^*$ (Lemma~\ref{lem:V-circuits}(c)), where $k_*=2^9$, $k^*=2^{12},2^{12},2^{16}$ and $y_2=2^{22},2^{25},2^{32}$. Then $\mu_0=2^{-12.4},2^{-13.1},2^{-10.5}$, there are about five lists, and $\eta_1\le0.06$ by numerical integration. There are $\frac\uppi4\mu_0^{-1/2}$ iterations, each with four interpolations at $N_2$, one for each integer up to $t_*^2N_2p$ in the class of the degree modulo $N_2p$.
\item \emph{Steps 4 and 6, transforms at cusps.} The $11$, $11$, $12$ transforms have four interpolations each, which we count at $N_3$, and $\eta$ between $0.03$ and $0.12$. Part~(ii) of Algorithm~\ref{alg:V-fractions} uses the polynomial of \cite[Theorem~26]{QSVT}, of degree at most $2^{12}$. The errors have a sum below $0.045$ (Remark~\ref{rem:V-fractions-constants}).
\item \emph{Step 5, the quotient $W_s$.} We take $k_*=2^{150}$, $y^*=2^{-40}p$, $y_*^5=4n_*$, $r_*=2^{30}K_0$, $i_0=10$ and $B_0=2^{40}$, with $2^{46}$ for $R_5$, and $2^{16}$ numbers $t_k$ in place of $T$. Then $\mu_0=2^{-12.2},2^{-11.5},2^{-11.3}$, $\eta_1\le0.04$ by Remark~\ref{rem:V-constants}, which omits fewer curves since $\log p<T$, and the proportion of $\cN\setminus\cN'$ is below $0.015$ by Remark~\ref{rem:V-constant}. The amplifications and the norm equations take fewer than $2^{62}$ gates. The odd part of $R$ has $365$, $548$, $710$ bits in the first splitting, and that of $R_0\cdots R_5$ has about $170$, $190$, $190$ bits. Section~\ref{sec:V-arraycount} counts the quotients.
\item \emph{Step 7, the ring.} The square root of the odd part of $N$ has $270$, $408$, $530$ bits. The matrices modulo $2^{2f-1}$ replace a factor of the level of Definition~\ref{def:V-embedding}. The product of its other primes has $860$, $1320$, $1720$ bits, and each of them requires two arrays. In the proof of Proposition~\ref{prop:V-cm} at moduli (Section~\ref{sec:V-E0}), the $2$-torsion of the factor $E_0$ is the image of $v(E_0[4])$. It is generated by the images of $P'$ and $JP'$ for some $P'$ with $2P'=P$, and these $P'$ have $2^8$ images.
\item \emph{Steps 1 and 8} are classical, and their cost does not affect the totals. By the Ramanujan bound, the target of a random cyclic isogeny $\varphi$ of degree $2^i$ is a random curve up to a statistical distance $i\sqrt{p/2^i}$. We take $i=f+60$. The group $\sum_k\Z[J_0]\varphi_k\varphi$ contains $2^{i+8}p^j$ times all maps from the input curve to $E_0$, and its Gram matrix is $2^i$ times that of $\sum_k\Z[J_0]\varphi_k$. So the end of Step~7 applies with $2^{i+8}$ in place of $2^8$, also in the matrix of $\iota$. After the division by $2^{i+8}$ the level exceeds $p^3$. This suffices because a reduced basis has degrees $O(p)$, as the dual lattice has no nonzero vector of degree below $1/p$.
\end{itemize}

\subsection{Arithmetic on lists}\label{sec:V-lists}

The counted circuit for $\op B_\ell/(\ell+1)$ rests on two identities. We prove them and outline the circuit.

Let $\ell\ge5$, and write $\zeta=\zeta_\ell$ and $\mathfrak g_\ell=\sum_{i<\ell}\zeta^{i^2}\in\F_q$ for the quadratic Gauss sum. The \emph{list} of $(V,\vartheta,y,z)$ in Corollary~\ref{cor:V-list} consists of
\[L_\infty=\mathfrak g_\ell\vartheta\qquad\text{and}\qquad L_j=\sum_{i<\ell}\zeta^{ji^2}\ru_{iy}\vartheta\quad(j\in\Z/\ell).\]

\begin{lemma}[signed permutations; compare the Gleason--Prange theorem {\cite[Chapter~16]{MS}}]\label{lem:V-perm}
The list of $(V,\vartheta,y+z,z)$ has $L'_\infty=L_\infty$ and $L'_j=L_{j+1}$. The list of $(V_y,L_0/\mathfrak g_\ell,-z,y)$ has $L'_\infty=L_0$, $L'_0=\leg{-1}\ell L_\infty$ and $L'_j=\leg j\ell L_{-1/j}$ for $0<j<\ell$.
\end{lemma}
\begin{proof}
We have $\ru_{i(y+z)}\vartheta=\zeta^{i^2}\ru_{iy}\vartheta$ and $\ru_{-kz}\ru_{iy}\vartheta=\zeta^{-2ik}\ru_{iy}\vartheta$. The sum of $\zeta^{jk^2-2ik}$ over $k$ is $\leg j\ell\mathfrak g_\ell\zeta^{-i^2/j}$ for $j\ne0$ and $\ell\,[i=0]$ for $j=0$, and $\mathfrak g_\ell^2=\leg{-1}\ell\ell$.
\end{proof}
So $\SL_2(\F_\ell)$ acts on the lists for the curve $V/\langle\bar y\rangle$ by signed permutations, and one of them moves a given quotient to $\infty$. By \eqref{eq:steps-sum}, the $L_j(x)$ are the coefficients of the $X^{-j}$ in an element of $\cR$ whose values at the $\zeta^{i^2}$ give the $\vartheta(x+iy)+\vartheta(x-iy)$. This gives the $\xc$-coordinates of the multiples of $\bar y$, and it remains to pass to the kernel of the dual isogeny.

On a curve $E:\yc^2=\xc^3+a\xc+b$ put $\omega_E=\dd\xc/(2\yc)$ and $u=-\xc/\yc$, and let $\lambda(P,P')$ be the slope of the line through $P$ and $P'$. For $R$ of order $\ell$ let the Miller function $F_R$ have the divisor $\ell(R)-\ell(0)$, and define $D_R$ and $G_1(R)$ by
\[D_R=\dd F_R/(\ell F_R\,\omega_E)=-1/u-G_1(R)+O(u).\]
The number $G_1(R)$ is a value of Hecke's Eisenstein series of weight $1$.

\begin{lemma}[kernel of the dual isogeny]\label{lem:V-dual}
\leavevmode\begin{enumerate}
\item The function $G_1$ is odd, and $G_1(R+R')=G_1(R)+G_1(R')+\lambda(R,R')$ if $R+R'\ne0$.
\item Let $\varphi:E\to E'$ have the kernel $\langle P\rangle$ of order $\ell$, and let it be normalized, $\varphi^*\omega_{E'}=\omega_E$. There is a generator $Q$ of $\ker\varphi^\dagger$ with $G_1(jQ)=\sum_{0<t<\ell}\zeta^{tj}G_1(tP)$ for $0<j<\ell$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $D_0=0$. A comparison of poles and of divisors gives $D_R=\lambda(\,\cdot\,,-R)-G_1(R)$, $D_{-R}(X)=-D_R(-X)$ and $D_R(X+P)=D_{R-P}(X)-D_{-P}(X)$ for $P\in E[\ell]$. The constant terms at $X=0$, for $P=-R'$, give (a).

(b) The function $h_j=\sum_t\zeta^{tj}D_{tP}$ has simple poles at the points of $\langle P\rangle$, and $h_j(X+P)=\zeta^jh_j(X)$. So its zeros form a fiber $\varphi^{-1}(Q_j)$ with $\varphi^\dagger Q_j=0$, and $h_j^\ell$ is a multiple of $F_{Q_j}\circ\varphi$. Compare the constant terms in $\dd h_j/(h_j\omega_E)=D_{Q_j}\circ\varphi$, where $h_j=1/u-\sum_t\zeta^{tj}G_1(tP)+O(u)$ and $u'\circ\varphi=u+O(u^3)$. The function $h_1^j/h_j$ on $E'$ shows that $Q_j=jQ_1$.
\end{proof}

\step{The list of a quotient.} By (a), the values of $G_1$ solve the linear equations $G_1(2R)-2G_1(R)=\lambda(R,R)$, which have one solution if $2^{\ell-1}\not\equiv1\pmod p$, and $6\,\xc(Q)=3\lambda(Q,Q)^2-\lambda(Q,2Q)^2+\lambda(Q,3Q)^2-\lambda(2Q,2Q)^2$. The products of two $\yc$-coordinates follow from the differences $\xc(P+P')-\xc(P-P')$. The odd function $t\mapsto G_1(tP)$ is stored in $\cR$ after division by a multiple of an odd character modulo $\ell$, and then the sum in (b) is one multiplicative convolution of coefficients. One $\ell$-th root gives the list of the quotient. We omit the primes $\ell$ with $q^{\ell-1}\equiv1\pmod{\ell^2}$, the Wieferich primes to the base $q$, so that the root is a power.

The given list is determined by an $\ell$-th root in the same way. We multiply that root by the $\ell$-th root of the ratio of the two radicands. So one extraction of a root serves to compute the list of the quotient and to uncompute the given list. Points of order $N$ are mapped by Lemma~\ref{lem:V-vector}(e).

\step{Reflections.} A list is stored up to a scalar: the first entry of $L_\infty(0)$, which is not $0$ by Lemma~\ref{lem:V-vector}(e), is made $1$ after each permutation. Take each curve $Z$ with the image of the canonical basis of $A[4]$. Its lists correspond to the pairs $\pm(y,z)$ modulo $\ell$, because a list gives $\vartheta(0)$ and $\vartheta(y)$, and an automorphism that is $\pm1$ on the $4$-torsion is $\pm1$. They form one orbit of $\SL_2(\F_\ell)$, and we keep their uniform superposition. The passage to the list of the quotient maps $a\bar y$ to $Q/a$ and multiplies the root by a fixed number, so it is a bijection from the lists for $Z$ with $V$ at $\infty$ onto those for $V$ with $Z$ at $\infty$, the flip-flop shift of a coined quantum walk. The reflection about the uniform superposition of the $\ell+1$ quotients is a reflection of an index register, conjugated by the signed permutation that moves the entry at $\infty$ to the index.

\step{The subring.} Let $\cR_0\subset\cR$ be fixed by the conjugation of the coefficients composed with $X\mapsto X^{\pm1}$. It has $\ell$ coefficients in $\F_p$. If $\pm p$ is not a square modulo $\ell$ for one of the signs, a function on the squares is an element of $\cR_0$. For the other primes, a quarter of all, and one of the signs, $\cR_0$ has one factor $K$ (Convention~\ref{def:ring}) for each orbit of the Frobenius map on the squares, and two functions are stored in one element of $\cR$. So a product of two functions counts as half a product in $\cR$.

\step{Products.} The coefficients are written in a residue number system, modulo $(2b_p+b_y)/b_\pi$ primes $\pi$ of $b_\pi=b_y+11$ bits with a large power of $2$ in $\pi+1$. We count Toffoli gates, and each other gate as $1/22$.
\begin{itemize}
\item For a signed window of $5$ bits, a circuit reads one of $16$ constants of $j$ bits with $18+j/2$ gates for each constant. With the sign and the uncomputation this takes $0.55\,j+19$ \cite[Sections~4.1, 5.1]{HJN}, \cite{GidW}.
\item A root of unity of norm $1$ in $\F_{\pi^2}$ acts by three shears, that is, additions of a multiple of one coordinate to the other. A shear has $b_\pi/5$ windows, as many additions of $b_\pi+4$ bits and a reduction with $4.5\,b_\pi$, in all $b_\pi(0.31\,b_\pi+9.2)$.
\item A truncated split-radix transform \cite{DH,vdH} of length $n\approx2.2\,y$ has $n(\log_2n-\frac83)$ shears and $2n\log_2n$ additions modulo $\pi$ with $3b_\pi$ each. A product in $\F_{\pi^2}$ takes $4.5\,b_\pi^2$, for three products of integers with their reductions.
\item By such windows, the residues of an element of $\F_p$ take $0.7\,b_p^2$, and the explicit Chinese remainder theorem \cite{BeSo} with the reduction modulo $X^\ell-1$ takes $0.85\,b_p^2$.
\end{itemize}
Three transforms, the products of their entries and the inverse circuit take $(2b_p+b_y)(4.1b_y^2+259b_y+58)$ for each coefficient, which is the first term of $c_\cR$ up to $2\%$. Eight conversions to residues and four conversions back give $9b_p^2$.

\step{Uncomputation.} On $\cR_0$, a transform with its conversion takes about a twelfth of a product in $\cR$. A square or a product by a stored transform has two transforms, and another product has three. With measurement-based uncomputation each is executed three times: once with measured ancillas, once for the phases and once backward, compare \cite{Gid,KoSS}. So they count as about $0.52$ and $0.75$ products in $\cR$. A norm, the product of the conjugates under a cyclic group of substitutions $X\mapsto X^a$, takes $1.5\,b_y$ products by windows of $2$ bits, a third of them by stored transforms. An inversion takes one norm.

\step{One use of $\op B_\ell$.} On $\cR_0$ the $p$-th power is a substitution, and the root is computed by Lemma~\ref{lem:cofactor} for $m=p$, $n=\ell^2$ and an exponent below $\ell$. The bits of the exponent depend on $\ell$, so each of the $b_y$ rounds combines the cases $i=j$ and $i=1$ of the formula in its proof. A round has four exponents of $2b_y$ bits with common squarings. Windows of $3$ bits for the variable base and of $5$ bits for the three fixed bases give $2b_y(1+\frac13+\frac35)$ steps. With the first power and the precomputed powers, the root takes $3.9\,b_y^2+3b_y+1.15\,b_p+60$ squares or products by stored transforms.

The computation of the list of the quotient and the uncomputation of the given list each count as $22\,b_y$ products with three transforms: $15\,b_y$ for six norms (which map three points), three inversions and two addition chains of the same length for the $\yc$-coordinates, $4.7\,b_y$ for the radicand, with $14$ transforms for each bit in Definition~\ref{def:bracket}(a), and $2.3\,b_y$ for the rest. The root is taken on all orbits of the Frobenius map at once. On each orbit it differs from the required one by a power of $X$, which Corollary~\ref{cor:V-list}(b) for a small $i$ gives with one product for each orbit. We omit the primes with more than $2^8$ orbits, about $0.3\%$, and count $310$ products in $\cR_0$, that is, about $235$ in $\cR$.

\step{One list.} We follow Section~\ref{sec:S-list}, with Lemma~\ref{lem:V-dual} in place of Lemma~\ref{lem:dual}, and count products in $\cR_0$. On a twisted Edwards curve a doubling takes $8$ and an addition $10$, or $9$ for an affine point, and a step of the Montgomery ladder takes $10$ \cite[Sections~3, 4.1]{HWCD}.
\begin{itemize}
\item The idempotent of Lemma~\ref{lem:ring}(b) takes $14b_p+21b_y$, for $14$ repetitions with a norm and a power with the exponent $(p-1)/2$.
\item The non-square $\Delta$ of that lemma and the random point in the proof of Lemma~\ref{lem:roots}(c) take $2b_p+58b_y$, for twice $16$ trials with one norm, a square root and the powers of $\Delta$.
\item For the cofactor apply Lemma~\ref{lem:cofactor} with $m=-p$ and $n=\ell$. The first multiple takes $10.3\,b_p$, by windows of $4$ bits. For each of $b_y$ bits, a round has a doubling, a third of an addition, and one addition of one of four precomputed points for the three fixed bases. The rounds take $20.3\,b_y^2+19b_y$.
\item The multiples in Step~3 of the proof of Lemma~\ref{lem:multiples} take $104b_y+640$, for eight ladders of $b_y$ bits, eight of $8$ bits and $16$ inversions.
\item The passages to the kernel of the dual isogeny and to the chosen quotient take $44b_y$, the root with $40$ precomputed powers takes $4.2\,b_y^2+1.25\,b_p$, and the orbits take $310$.
\end{itemize}
With the precomputations, the sum is $24.5\,b_y^2+247b_y+27.5\,b_p+1200$. Each random choice fails with probability at most $2^{-13}$ in the mean over $\ell$.

The circuit stores $200$ elements of $\cR_0$: $60$ for a product, $56$ for constants and intermediate values, and $28$ points with three coordinates. There are $1800$ to $5000$ operations on the curve, and $\binom{29}3=3654$. So an operation is executed about three times in the pebbling strategy of \cite[Theorem~3.6]{KoSS}, once more to store its intermediate values and twice for the uncomputation. With $2.2$ transforms in the mean, a product counts as $6\cdot2.2/12=1.1$ products in $\cR$. This gives $G_{\rm list}$.

\step{The circuits $\op K_j$.} For $k_2=5$ we have $k_1\approx0.32\sqrt\ell$, so $\op K_j$ has $1.6\sqrt\ell$ uses of $\op B_\ell$. We impose $\ell_j\le y^{(j)}=y\min(1,2^{5(3-j)/16})$, which keeps $0.9$ of the degrees in the model. The sums of $(y^{(j)}/y)^{3/2}$ and of $y^{(j)}/y$ are $5.6$ and $7.1$, and $1.6\cdot5.6=5.7\,\frac\uppi2$. Each $\op K_j$ computes three lists and uncomputes three. The qubits of a list for the $y_1$ of the first run hold more than half of the intermediate values of a list for $y$. With stored values, wider windows and one passage to a quotient, the latter takes $0.45\,G_{\rm list}$, and $6\cdot0.45\cdot7.1\approx19$.

\subsection{One Grover iteration}\label{sec:V-iteration}
The numbers of gates in this subsection count Toffoli gates. An addition, a comparison or a controlled swap takes one for each bit \cite{Gid18}. The choice between addition and subtraction is controlled by Clifford gates, so a multiple $tx$ with $\abs t<2^{j-1}$ is added in $j+1$ steps, by $2t=1+\sum_{i<j}\pm2^i$. An iteration applies the circuit for $\op G^\flat\op V^\flat$ and its inverse. The operator $\op G^\flat$ has $d$ uses of $\op I_\ell^\flat$ or $\op I_\ell^{\flat*}$ for each odd prime $\ell\le z_0$, so $k$ is $d$ times the number of these primes. We give means over $\ell$ for $z_0=241$, where $\ell$ has $b=6.7$ bits. For $z_0=193$ and $283$ they change by $4\%$.

\step{Binary forms.} The entries $x_2,x_3$ have about $b_{r_*}$ bits, and $x_1$ has twice as many. These lengths take the place of the condition $r\le3r_*$. We compute $(\bx',g)$ on a copy of $\bx$. Then we erase $\bx$ by the inverse of the same computation for $(\bx',\Gamma g^*)$, whose output differs from $\bx$ by a vector that depends only on $g$ and $e$. The quotients in the Gauss reduction of $\mathsf b_\delta(\bx)$ are at most about $\ell/(\sqrt3\,c^2)$ for $c=1,2,5,12,\dots$ in turn. So there are $n_1=3.3$ quotients with $n_2=19$ steps, and a step takes three additions. In units of $b_{r_*}$, each of the two computations takes
\begin{itemize}
\item $3b+5$ for $\gamma_1^j$, which adds one multiple to $x_2$ and one to $x_1$,
\item $2b+15$ for $\mathsf b^{\pm1}$, which is a long division, a product by $\ell$ and three swaps,
\item $2b+3n_1+3n_2+3$ for the reduction, where only the first quotient acts on all bits of $x_1$.
\end{itemize}
The tests for deep and interior forms, the vector, the control and the reflection add $10+4+8+3$. The sum is about $300$. The quotients, $g$, $e$ and the vector take about $60$ products of $10$ bits and $200$ additions of $15$ bits, that is, $9000$ gates.

\step{The matrix and the row.} The $b+1+n_2$ steps also act on the two rows of $M$. With two products by $\ell^{\pm1}$, the swaps and the control, this takes $4b+4n_1+2n_2+16\approx95$ additions of $b_N$ bits. The row modulo $p$ is multiplied by $g^*$ over $\Z$ and reduced, by $2b+2n_1+n_2+14$ additions. The two quotients by $p$ are erased with the residues of the new entries modulo $\ell$, by $4b+4$ additions, and with their leading $2b_\upsilon$ bits, by $7b+16$ additions of this length. The sum $84\,b_p+126\,b_\upsilon$ is about $100\,b_p$.

\step{The phase.} Let $(c,d')$ be the second row of $g$. We have $\upsilon=1$ for $c=0$ and $v\le2\ell/\sqrt3$ otherwise, so the leading $b_\upsilon+8$ bits of the entries suffice. The number $r$ takes two truncated products and a square root, $1.8\,b_\upsilon^2$ gates, and it serves two consecutive uses. The number $cx_2+d'x_3+\ii cr$ takes $0.4\,b_\upsilon^2$, and its argument takes $b_\upsilon^2$ by the CORDIC algorithm \cite{Vol}. With the uncomputation and $0.3\,b_\upsilon^2$ for the rotations, the sum is about $5b_\upsilon^2$. An amplification has about $2^{13}\mu^{-1/2}$ uses, whose errors add. So $b_\upsilon$ consists of $13+\frac12\log_2(1/\mu)$ bits, $4$ bits for a total error $2^{-4}$ and $6$ guard bits.

\step{The operator $\op V^\flat$.} The coset state requires one multiplication in place modulo $p$. It takes $32\,b_p^2$ gates, for $2b_p$ steps of the binary Euclidean algorithm with $4b_p$ gates in each direction and $8b_p$ gates on the other factor \cite[Section~3]{Sch26}. The Fourier transform modulo $p$, the operations modulo $N$ and the coordinates $(k,x_3)$ of Definition~\ref{def:V-grid} add at most $3+6+4$ times $b_p^2$. The amplitudes are prepared from boxes for dyadic ranges of $v$ as in \cite{SLSB}, with seven evaluations of $80\,b_\upsilon^2$ gates. So $\op V^\flat$ and $\op V^{\flat*}$ take $90\,b_p^2+1120\,b_\upsilon^2\approx120\,b_p^2$ gates.

\step{Tests on the degree.} The least common multiple of the integers up to $y'$ has about $1.44\,y'$ bits, and it is reduced modulo $n$ by one addition for each bit. With the uncomputation this takes $2.9\,y'b_Q$ gates, and the greatest common divisor with $n$ takes $20\,b_Q^2$ for each part. Let $n'$ be the quotient of $n$ by the parts that these tests have found. A product modulo $n'$ takes $2b_{n'}^2$ gates, and a power with an exponent of $jb_{n'}$ bits takes $2.5\,jb_{n'}^3$. A factorization as in \cite[Sections~5.2, 5.3]{BBM} and \cite{Eke} consists of two executions of order finding, $16$ powers with $j=2.5$, and common divisors and primality tests. They take $20+100+20$ times $b_{n'}^3$ gates, and $280\,b_{n'}^3$ with the uncomputation.

\subsection{Operations on arrays}\label{sec:V-arraycount}
We count products for each of the $2^g$ coordinates of an array, and we omit the maps $\op H$, which consist of additions. The inverses of fixed vectors are stored, and the inverse of another vector takes $3$ products \cite[Section~10.3.1]{Mon}.

\step{Points of order $2^f$.} Let $x\in2^{-f}\mathbf T_2$. By Lemma~\ref{lem:V-admissible}(b) the row $-i$ is the conjugate of the row $i$ over $\F_q$. A product in $\F_{q^2}$ takes $3$ products in $\F_q$, and $2$ if a factor or the value lies in $\F_q$. So $\beta_0,\dots,\beta_3$ take $2,2,2,3$. For the rows $0,1,2$, a $2$-isogeny takes $3+4+4=11$ products and its adjoint $3+4+19=26$. For the vectors $\beta_j$, their products and the last division, an addition with a fixed difference takes $7+8+8=23$ if the vectors of one summand are given. A doubling takes $5+8+5=18$, by \eqref{eq:V-add} for $i=0,2$ and by $[2x+\xi,2\xi]\,\beta_1(0)=\beta_3(x)\,\beta_{-1}(x)$, which follows as in Lemma~\ref{lem:V-riemann}.

\step{Points of odd order.} We keep the rows $0,1,2$ and count products in their field: $9$ for an addition with a fixed difference, $12$ for a step from $x+iy$ to $x+(i+1)y$, $14$ for a sum of three points and $2g+24$ for Lemma~\ref{lem:V-array}(b). In a field of degree $k$ over $\F_q$, a product takes the minimum of $3kc_\cR$, for $y=k$, and $3k^{1.585}b_p^2$ Toffoli gates. The first number counts one product of polynomials and two for the reduction \cite[Chapter~9]{vzGG}, and the second counts Karatsuba's method in place for a sparse defining polynomial, compare \cite{vH}. In Step~7 a product takes the minimum of $7.5\,kc_\cR$ and $6\,k^{1.585}b_p^2$ bit operations, since nothing is uncomputed, an addition takes $5$ for each bit and a product of integers about $2b_p^2$ \cite[Appendix~B]{BLMP}.

\step{Interpolation up to $2^f$.} By \cite[Section~4.2.2]{DJP}, a chain of length $j$ takes about $14.2\,j\log_2j$ products for each of its $g$ arrays, since $2^{-18/14.2}+2^{-11/14.2}\approx1$. This gives $227=2\cdot8\cdot14.2$ in $G_{\rm int}$. For each bit of $N$ we add $2\cdot42$ products for the base arrays and the inverses, $8\cdot11$ for the $\tilde e_i/4$, $2(11+26)$ for the basis and $11$ for the arrays on curves. The term $15400$ counts the rows $0$ and $1$ of the $\tau_a$: on each of $U_1,U_2$ there are $28$ sums of two points with $130$ products and $219$ sums of three points with $18$. The factor $2^9$ counts the coordinates and the inverse circuit.

\step{Interpolation above $2^f$.} The matrix $\gamma_0$ in the proof of Lemma~\ref{lem:V-frame}(d) is a product of $2^8$ elementary matrices. Each of them changes $16$ arrays by a ladder \cite[Algorithm~1]{DJP}, with $17\cdot23+18+3$ products for each bit of the order, and the orders have $844$, $1020$, $1697$ bits in total. This gives about $2^{18}f$ products. In Step~1 of the proof of Proposition~\ref{prop:V-chain}(b), each of $g^2$ pairs takes $16$ products for a doubling and $10$ for a $2$-isogeny, and the four chains with their cubical nets add $2^{15.1}f$ at $N_2$ and $2^{15.7}f$ at $2^{2f-4}$. At $N_3$, each of the five or six primes of the odd part adds $16$ sums $\sum_i\vartheta[x+iy]$.

\step{Quotients.} Let $o_r$ be the order of $p$ modulo $r$. For each prime $r$ of the odd part, a quotient has $2$ points $y$ in a splitting, $4$ in Lemma~\ref{lem:V-quotient} and $8$ in Step~7. For each of them the sum $\sum_i\vartheta[x+iy]$ is computed for the following $x$.
\begin{itemize}
\item The remaining points $y$ for $r$ and their pairwise sums, with all $r$ terms.
\item For each prime $r'$ that is treated after $r$, the $3$, $10$ or $36$ generators of a cubical net, over the field of degree $\lcm(o_r,o_{r'})$.
\item The $78$ or $136$ generators of the cubical net of order $2^f$, and $40$ further points in Lemma~\ref{lem:V-quotient}.
\end{itemize}
For a point of a basis, the array of $x+y$ and its scalar take $2g+24+9\log_2(rr')$ products by Lemma~\ref{lem:V-array}(b), (f), where $r'$ is replaced by $r$ for the order $2^f$ and by $p'$ for the $\xi_i$. Then $i$ runs from $1$ until each orbit of the Frobenius map has occurred. We take the primes below $6000$ with the least values of $o_rr^e/\log r$, for the best $e\in[0,1]$, in increasing order of $r$. Step~5 keeps the arrays after each sum and the values within one sum, and a factor $4$ accounts for two uncomputations. Its gates have the following base-2 logarithms.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
bits of $p$&326&505&669\\\midrule
the first splitting&65.6&68.6&70.3\\
values of $\psi$ at three arrays for each of its primes&64.5&67.5&69.1\\
odd parts of the six quotients&66.1&66.5&68.0\\
cubical nets of order $2^f$, ten interpolations&63.7&65.3&66.8\\\bottomrule
\end{tabular}
\end{center}
\clearpage
\phantomsection\addcontentsline{toc}{section}{\texorpdfstring{\protect\numberline{}}{}\textbf{Proofs}}
\begin{center}{\LARGE\bfseries Proofs}\end{center}
\noindent Sections~\ref{sec:S-circuits} to~\ref{sec:V-six} prove statements that Sections~\ref{sec:overview} to~\ref{sec:V-counted} use, among them Heuristics~\ref{h:primes} to~\ref{h:round}. The table lists the statements of the preceding sections that each section proves, and Theorems~\ref{thm:V-explicit} and~\ref{thm:V-moment-law}, which are stated in Sections~\ref{sec:V-explicit} and~\ref{sec:V-law}. Convention~\ref{conv:S} applies. Sections~\ref{sec:S-circuits} to~\ref{sec:VS-moduli} treat circuits and algorithms for curves and abelian varieties. Sections~\ref{sec:S-forms} to~\ref{sec:V-round} are analytic: Section~\ref{sec:S-forms} treats modular forms, and Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-round} prove Heuristics~\ref{h:primes} to~\ref{h:round} in this order, Heuristic~\ref{h:primes}(b) and Heuristic~\ref{h:filter} under \GRH, which gives Theorem~\ref{prop:heuristics}(a) and~(b). Sections~\ref{sec:V-nested} to~\ref{sec:V-six} belong to the analysis of Estimate~\ref{est:V}: Sections~\ref{sec:V-nested}, \ref{sec:V-law} and~\ref{sec:V-six} treat the two optimizations of Section~\ref{sec:V-opt}, and Section~\ref{sec:V-explicit} treats modified runs with another filter. Sections~\ref{sec:V-nested} and~\ref{sec:V-explicit} assume \GRH, which implies the heuristics (Theorem~\ref{prop:heuristics}), and Sections~\ref{sec:V-law} and~\ref{sec:V-six} are unconditional. Sections~\ref{sec:S-circuits} to~\ref{sec:S-list} and~\ref{sec:S-forms} complete the proofs of Theorems~\ref{thm:A} and~\ref{thm:list}, and Sections~\ref{sec:VS-theta} and~\ref{sec:VS-moduli} that of Theorem~\ref{thm:V}. In Sections~\ref{sec:VS-moduli} and~\ref{sec:V-nested} to~\ref{sec:V-six}, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. Section~\ref{sec:VS-theta} assumes only that $p$ is as in Definition~\ref{def:level}(b).

\step{Dependence of the sections.} Sections~\ref{sec:S-forms-primes}, \ref{sec:VS-fractions} and~\ref{sec:VS-equi} are independent of each other. The proof of Theorem~\ref{thm:C} in Section~\ref{sec:II-one} uses Fact~\ref{fact:dirichlet}, and Section~\ref{sec:VS-trace} uses Section~\ref{sec:S-forms-primes} in the proof of Theorem~\ref{thm:V-moment-filter}. Of Section~\ref{sec:VS-trace}, Section~\ref{sec:V-round} uses only Lemmas~\ref{lem:V-exceptional} and~\ref{lem:V-totrace} and the Casimir operator. The proof of Theorem~\ref{thm:V-moment-law} in Section~\ref{sec:V-law} uses Fact~\ref{fact:dirichlet} and Section~\ref{sec:VS-equi}, and Section~\ref{sec:V-explicit} uses Sections~\ref{sec:VS-trace}, \ref{sec:V-round} and~\ref{sec:V-nested}. Sections~\ref{sec:V-round} and~\ref{sec:V-explicit} also use Section~\ref{sec:S-forms}. Section~\ref{sec:V-nested} uses Sections~\ref{sec:S-forms-primes}, \ref{sec:VS-trace} and~\ref{sec:V-round}, and Section~\ref{sec:V-six} uses Sections~\ref{sec:S-interp}, \ref{sec:VS-theta}, \ref{sec:VS-moduli} and~\ref{sec:V-law}. The remarks in Sections~\ref{sec:VS-trace}, \ref{sec:V-round}, \ref{sec:V-explicit} and~\ref{sec:V-law} are used only in the analysis of Estimate~\ref{est:V}.
\begin{center}\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}\toprule
&statements proved&&statements proved\\\midrule
\ref{sec:S-circuits}&Lemmas~\ref{lem:classical}, \ref{lem:calculus}, Theorem~\ref{thm:svt}&\ref{sec:VS-fractions}&Heuristic~\ref{h:fractions}\\
\ref{sec:S-curves}&Fact~\ref{fact:curves}(b), Lemmas~\ref{lem:standard}, \ref{lem:squares}&\ref{sec:VS-equi}&Heuristic~\ref{h:interp}\\
\ref{sec:S-theta}&Theorem~\ref{thm:ppav}&\ref{sec:VS-trace}&Heuristic~\ref{h:filter} under \GRH\\
\ref{sec:S-interp}&Theorem~\ref{thm:interp}, Fact~\ref{fact:ppav}(d), Lemma~\ref{lem:saturation}&\ref{sec:V-round}&Heuristic~\ref{h:round}, Theorem~\ref{prop:heuristics}\\
\ref{sec:S-list}&Theorem~\ref{thm:list}&\ref{sec:V-nested}&Lemma~\ref{lem:V-nest}, Proposition~\ref{prop:V-nested}\\
\ref{sec:VS-theta}&Theorem~\ref{thm:V-present}, Proposition~\ref{cor:V-encoding} for moduli&\ref{sec:V-explicit}&Theorem~\ref{thm:V-explicit}\\
\ref{sec:VS-moduli}&Proposition~\ref{prop:V-W} at moduli&\ref{sec:V-law}&Steps 1 and 3 of Algorithm~\ref{alg:V-factor},\\
\ref{sec:S-forms}&Lemmas~\ref{lem:kernel-cusp}(a), (b), \ref{lem:kernel-rules}&&Theorem~\ref{thm:V-moment-law}\\
\ref{sec:S-forms-primes}&Heuristic~\ref{h:primes}, part~(b) under \GRH&\ref{sec:V-six}&Step 2 of Algorithm~\ref{alg:V-factor}\\\bottomrule
\end{tabular}
\end{center}
\section{Circuits}\label{sec:S-circuits}

We prove Lemmas~\ref{lem:classical} and~\ref{lem:calculus} and Theorem~\ref{thm:svt}, first with explicit errors. In this section $0<\eta<1/2$, $\poly$ means polynomial in $\log p$ and $\log(1/\eta)$, and $\softO(x)=x\,(\log x)^{O(1)}\poly$. The value $\eta=2^{-\lceil\log p\rceil^2}$ is negligible and gives $\poly$ and $\softO$ their meaning in the other sections.

\subsection{The circuit model}

The gates are the Hadamard gate, the $\uppi/8$ gate and its inverse, and the controlled-not gate on arbitrary pairs of qubits. Every circuit below with $t$ gates is constructed in time $\softO(t)$, because the constructions of \cite{PF,DN,Kit,Shor} are uniform and all others are explicit.

\begin{definition}[errors]\label{def:block}
Let $\op B:\cH\to\cH'$ be an operator as in Definition~\ref{def:cost}, and let $\op U$ be a circuit with the \emph{block} $\tilde{\op B}=\bra0\op U\ket0$.
\begin{enumerate}
\item $\op U$ is a \emph{block encoding of $\op B$ with error $\eta$} if $\norm{(\tilde{\op B}-\op B)v}\le\eta\norm v$ for $v\in\cH$ and $\norm{(\tilde{\op B}^*-\op B^*)v'}\le\eta\norm{v'}$ for $v'\in\cH'$.
\item $\op U$ \emph{implements $\op B$ with error $\eta$} on a subspace $\cK\subseteq\cH$ on which $\op B$ is isometric if $\norm{\op U(v\otimes\ket0)-\op Bv\otimes\ket0}\le\eta\norm v$ for $v\in\cK$.
\end{enumerate}
A circuit $\sum_a\proj a\otimes\op U_a$ is \emph{controlled} by the register that holds $a$.
\end{definition}
In both senses the error does not change if further registers are present on which the circuit does not act, and the error of a controlled circuit is the largest of the errors of the $\op U_a$.

\begin{fact}[{\cite[Section~5]{Kit}, \cite{DN}}]\label{fact:rotation}
On inputs of $b$ bits, $(b+\log(1/\eta))^{O(1)}$ gates implement with error $\eta$ the Fourier transform of Fact~\ref{fact:circuits}, the rotation $\ket c\ket0\mapsto\ket c\bigl(c\ket0+\sqrt{1-\abs c^2}\ket1\bigr)$ for $\abs c\le1$, and the phase $\ket t\mapsto\e(t)\ket t$ for $t\in\R$.
\end{fact}
This includes the global phase: if $\op U$ is close to a multiple of $\diag(\lambda^{-1},\lambda)$ and $\op X$ is the bit flip, then $\op U\op X\op U^*\op X$ is close to $\diag(\lambda^{-2},\lambda^2)$.

\subsection{The calculus}

\begin{lemma}[calculus of block encodings with errors]\label{lem:blocks}
Let $\op U_i$ be a block encoding of $\op B_i:\cH_i\to\cH_i'$ with error $\eta_i$, for $i=1,2$.
\begin{enumerate}
\item If $\op U$ implements $\op B$ on $\cK$ with error $\eta'$, then $\op U^*$ implements $\op B^{-1}$ on $\op B\cK$, and $\op U$ is a block encoding of $\op B:\cK\to\op B\cK$, both with error $\eta'$. If moreover $\op U'$ implements $\op B'$ on $\op B\cK$ with error $\eta''$ and with the same ancilla register, then $\op U'\op U$ implements $\op B'\op B$ on $\cK$ with error $\eta'+\eta''$. If $\op B$ is isometric on $\cK$ and $\norm{(\tilde{\op B}-\op B)v}\le\eta'\norm v$ for $v\in\cK$, then $\op U$ implements $\op B$ on $\cK$ with error $\sqrt{2\eta'}$.
\item $\op U_1$ is a block encoding of the restrictions in Lemma~\ref{lem:calculus}\textup{(a)} with error $\eta_1$, and of every $\op B:\cH_1\to\cH_1'$ of norm at most $1$ with error $\eta_1+\norm{\op B-\op B_1}$. If $\cH$ is the whole space, the first condition of Definition~\ref{def:block}\textup{(a)} implies the second for all $v'$.
\item $\op U_1^*$, $\op U_1\otimes\op U_2$ and, with separate ancilla registers, $\op U_2\op U_1$ are block encodings of $\op B_1^*$, $\op B_1\otimes\op B_2$ and, if $\cH_1'=\cH_2$, of $\op B_2\op B_1$, with the errors $\eta_1$, $\eta_1+\eta_2$ and $\eta_1+\eta_2$.
\item Let $\cH_1=\cH_2$ and $\cH'_1=\cH'_2$, and let $c_1,c_2\in\C$ with $\abs{c_1}+\abs{c_2}\le1$ be computed to precision $\eta$ in polynomial time. One controlled use of each $\op U_i$ and $\poly$ other gates form a block encoding of $c_1\op B_1+c_2\op B_2$ with error $\abs{c_1}\eta_1+\abs{c_2}\eta_2+O(\eta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (b), (c) and the first two claims of (a) follow from the definitions, with $\norm{\op X^*}=\norm{\op X}$ for the last claim of (b). For a unit vector $v\in\cK$,
\[\norm{\op U(v\otimes\ket0)-\op Bv\otimes\ket0}^2=2-2\re\braket{\op Bv}{\tilde{\op B}v}\le2\eta'.\]
For (d), take a linear combination of unitaries: prepare a further ancilla register in a superposition, control the circuits by it, multiply each branch by the phase of its coefficient, and undo the preparation. A third branch, of probability $1-\abs{c_1}-\abs{c_2}$, flips an ancilla.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:calculus}]
Sums of $p^{O(1)}$ negligible errors or probabilities and square roots of negligible errors are negligible, and a control multiplies the number of gates by a constant. So (a), (b), (e) and the first claim of (d) follow from Lemma~\ref{lem:blocks}. In (c) replace $\tilde{\op X}_1,\dots,\tilde{\op X}_k$ in turn by $\op X_1,\dots,\op X_k$. The errors add, and Lemma~\ref{lem:blocks}(b) applies. For the mean, the register that holds $a$ becomes an ancilla register: prepare the uniform superposition of the $a<m$, apply the circuit and undo the preparation.
\end{proof}

\subsection{Classical algorithms}

Two terms of a superposition interfere only if they agree in all registers, so the ancillas have to return to $\ket0$. For a probabilistic algorithm we first fix one choice of the random bits that is correct for all inputs.\keeplead

\begin{lemma}[reversible circuits for probabilistic algorithms]\label{lem:clean}
Let $\cT$ be a finite set of strings of one length.
\begin{enumerate}
\item Let a function $f$ on $\cT$ be computed in time $t$. One can construct, by a probabilistic algorithm, a circuit of $\softO(t\log2\abs\cT)$ gates and qubits that, with probability at least $1-\eta$, implements $\ket a\ket b\mapsto\ket a\ket{b\oplus f(a)}$, $a\in\cT$, with error $0$.
\item Let $f$ be a function on $\cT$, and let a circuit with at most $t$ gates and qubits, followed by a measurement, return $f(a)$ on input $\ket a\ket0$ with probability at least $2/3$ for each $a\in\cT$. Then $\softO(t)$ gates implement $\ket a\ket b\mapsto\ket a\ket{b\oplus f(a)}$, $a\in\cT$, with error $\eta$.
\item If $f$ is injective on $\cT$, and both $f$ and its inverse on $f(\cT)$ are computed as in \textup{(a)} or \textup{(b)}, then $\ket a\mapsto\ket{f(a)}$, $a\in\cT$, is implemented with the sum of the numbers of gates and the sum of the errors.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Choose the random bits of $O(\log(\abs\cT/\eta))$ runs. For fixed $a$ the most frequent output differs from $f(a)$ with probability at most $\eta/\abs\cT$, and we sum over $a$. A machine that runs in time $t'$ is simulated by a Boolean circuit of size $O(t'\log t')$ \cite{PF}. This circuit is made reversible by keeping the value of every gate, copying the result and running backward \cite{Ben}.

(b) Run the circuit on $O(\log(1/\eta))$ copies of $a$ and compute the majority. This circuit $\op U$ is controlled by $a$, and the part of $\op U\ket a\ket0$ in which the majority differs from $f(a)$ has norm at most $\eta/2$. Hence adding the majority to $b$ differs from adding $f(a)$ by at most $\eta$. Then $\op U^*$ restores the ancilla register.

(c) Compute $f(a)$, add $f^{-1}(f(a))$ to $a$, and swap the two registers.
\end{proof}

Part (b) for Shor's algorithm gives the second map of Fact~\ref{fact:circuits}, with error $\eta$.

\step{Oracles.} Part (a) holds for machines with an oracle for a function $h$ on strings of polynomial length, if $\ket a\ket b\mapsto\ket a\ket{b\oplus h(a)}$ is counted as one gate: the query tape becomes part of the state of the machine.

\begin{proof}[Proof of Lemma~\ref{lem:classical}]
Take the circuits of Lemma~\ref{lem:clean}(a) for all functions, and replace the oracle gates by the circuit for factoring. We may assume that $\abs{\tilde c}\le1$. Compute $m(a)$ and $\tilde c(a)$, apply the Fourier transform modulo $m(a)$ to $\ket0$, rotate an ancilla by $\tilde c(a)$ (Fact~\ref{fact:rotation}), and uncompute both values. Then replace $(a,i)$ by $f(a,i)$ (Lemma~\ref{lem:clean}(c)). On the span of $\cT$ the block is $\nearly\op B=\sum_ac(a)\ket{v_a}\bra a$, and (a) follows from Lemma~\ref{lem:blocks}(a). For (b), first write on an ancilla whether $a\notin\cT$. Then the block is $\nearly\op B$ on the whole space, and Lemma~\ref{lem:blocks}(b) applies.
\end{proof}

\subsection{Singular values}\label{sec:S-polar}

For a singular value decomposition $\op B=\sum_is_i\ket{v_i'}\bra{v_i}$ and an odd function $f$ put $f(\op B)=\sum_if(s_i)\ket{v_i'}\bra{v_i}$. The degree of the polynomial $f$ will be as large as $\Lc c$, so we give a circuit with explicit phases. Its last step is the Newton--Schulz iteration for the polar factor, compare \cite{MF}.

\begin{lemma}[amplification to the polar factor]\label{lem:sign}
Let $0<\Delta<1/2$. There is an odd real polynomial $f$ of degree $d=O\bigl(\Delta^{-1}\log^5(1/\Delta)\log^2(1/\eta)\bigr)$ with the following properties.
\begin{enumerate}
\item $0\le f\le1$ on $[0,1]$, and $f\ge1-\eta$ on $[\Delta,1]$.
\item Let $\op U$ be a block encoding of $\op B:\cH\to\cH'$ with error $\eta'$ and at most $\mathrm w\ge1$ ancillas. Then $d$ uses of $\op U$ or $\op U^*$, $\softO(\mathrm wd)$ other gates and $O(\mathrm w+\log d)$ further qubits form a block encoding of $f(\op B)$ with error $\eta+d^2\eta'$.
\item If all nonzero singular values of $\op B$ are at least $\Delta$, the circuit of \textup{(b)} is a block encoding of $\sgn(\op B)$ with error $2\eta+d^2\eta'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The polynomial is a composite $f=f_2\circ\dots\circ f_2\circ f_1$. A mean $f_1$ of Grover iterations raises all singular values in $[\Delta,1]$ above $1/O(\log(1/\Delta))$, and the iterates of a cubic polynomial $f_2$ converge to $1$. Let $\op P_0$ be the projector onto the zero state of the ancilla register, and $\tilde{\op B}=\op P_0\op U\op P_0$.

\step{Step 1: Grover iterations.} Let $\op Z=2\op P_0-1$ and $\op Q=-\op U\op Z\op U^*\op Z$. Let $v,v'$ be unit vectors in the range of $\op P_0$ with $\tilde{\op B}v=\sin\phi\cdot v'$ and $\tilde{\op B}^*v'=\sin\phi\cdot v$, where $0\le\phi\le\uppi/2$. Then $\op Uv=b(\phi)$, where
\[b(t)=\sin t\cdot v'+\cos t\cdot v'',\qquad\op P_0v''=0 .\]
The projector $\op U\op P_0\op U^*$ fixes $b(\phi)$ and maps $v'$ to $\sin\phi\cdot b(\phi)$. Hence on the span of $v'$ and $b(\phi)$ it is the projector onto $b(\phi)$, and
\[\op U\op Z\op U^*\,b(t)=b(2\phi-t),\qquad-\op Z\,b(t)=b(-t),\qquad\op Q\,b(t)=b(t+2\phi).\]
It follows that $\op Q^j\op U$ has the block $S_j(\tilde{\op B})$, where $S_j(\sin\phi)=\sin((2j+1)\phi)$.

\step{Step 2: a mean of iterations.} For $j\ge1$ the function $S_j$ changes sign on $[0,1]$, while the means over $j<2^i$ are non-negative. Let $i_0$ be least with $2^{i_0}\Delta\ge1$, and let $m$ be the least power of $2$ above $i_0$. Prepare the uniform superposition of the $i<m$, and then that of the $j<2^{i'}$, $i'=\min(i,i_0)$, by Hadamard gates. Apply $\op Q^j\op U$, where only the reflections $\op Z$ and the sign are controlled by $j$, and undo the preparation. This takes fewer than $2^{i_0+1}<4/\Delta$ uses of $\op U$ or $\op U^*$. The block is $f_1(\tilde{\op B})$ with
\[f_1(\sin\phi)=\frac1m\sum_{i<m}2^{-i'}\sum_{j<2^{i'}}\sin((2j+1)\phi)=\frac1m\sum_{i<m}\frac{\sin^2(2^{i'}\phi)}{2^{i'}\sin\phi}\in[0,1].\]
If $\sin\phi\ge\Delta$, some $i\le i_0$ has $\uppi/4<2^i\phi\le\uppi/2$, and this term gives $f_1(\sin\phi)\ge1/(\uppi m)$.

\step{Step 3: convergence to $1$.} This step uses the fixed-point quantum search of \cite{Gro}. Let $\op U_1$ be any circuit, with block $\op B_1$ and projector $\op P_0$. Let $\lambda=\e(\pm1/6)$ and $\op Z_\lambda=1+\lambda^2\op P_0$, which is the phase $1+\lambda^2=\lambda$ on the range of $\op P_0$. Expanding the product, we find that $\lambda^{-2}\op U_1\op Z_\lambda\op U_1^*\op Z_\lambda\op U_1$ has the block
\[(\lambda^{-2}+2)\op B_1+\lambda^2\op B_1\op B_1^*\op B_1 .\]
The mean over the two signs, taken with one more qubit, is $f_2(\op B_1)$ with $f_2(t)=(3t-t^3)/2$. This function is increasing on $[0,1]$, with $f_2(0)=0$ and $f_2(1)=1$, and
\[f_2(t)\ge\tfrac54t\ \text{ for }t^2\le\tfrac12,\qquad\tfrac32(1-f_2(t))\le\bigl(\tfrac32(1-t)\bigr)^2 .\]
Hence (a) holds with $\log_{5/4}(\uppi m)+\log_2\log_2(1/\eta)+O(1)$ factors $f_2$. Each factor triples the degree, which gives the bound on $d$ because $\log3/\log\frac54<5$ and $\log_23<2$. The phases are applied with total error $\eta$.

\step{Step 4: the error $\eta'$.} Each factor $f_2$ at most triples the error, so it suffices to bound the error of $S_j$ by $(2j+1)^2\eta'$. Let $\op X=\mat0{\op B}{\op B^*}0$ on $\cH'\oplus\cH$, let $\tilde{\op X}$ be formed with $\tilde{\op B}$, and let $T_i$, $U_i$ be the Chebyshev polynomials of the first and second kind. The blocks of $T_{2j+1}(\op X)$ are $\pm S_j(\op B)$ and its adjoint. On $\cH'\oplus\cH$ the differences $\op Y_i=T_i(\tilde{\op X})-T_i(\op X)$ satisfy
\begin{align*}
\op Y_{i+1}&=2\tilde{\op X}\op Y_i-\op Y_{i-1}+2\op Y_1T_i(\op X),\\
\op Y_i&=U_{i-1}(\tilde{\op X})\op Y_1+2\sum_{0<t<i}U_{i-1-t}(\tilde{\op X})\op Y_1T_t(\op X).
\end{align*}
We have $\norm{\op Y_1}\le\eta'$, and $\abs{T_t}\le1$ and $\abs{U_t}\le t+1$ on $[-1,1]$. Hence $\norm{\op Y_i}\le\bigl(i+2\sum_{0<t<i}(i-t)\bigr)\eta'=i^2\eta'$. This proves (b), and (c) follows from (a) and (b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:svt}]
Apply Lemma~\ref{lem:sign}(c) with $\Delta=b/3$. We have $d=p^{O(1)}$, so $d^2\eta'$ is negligible, and $\mathrm w$ is at most the number of qubits of the given circuit.
\end{proof}
\section{Curves and sums of four squares}\label{sec:S-curves}

We prove Fact~\ref{fact:curves}(b) and Lemmas~\ref{lem:standard} and~\ref{lem:squares}, after a fact and a remark on classical algorithms.\keeplead

\begin{fact}[arithmetic]\label{fact:arith}
\leavevmode\begin{enumerate}[beginpenalty=10000]
\item \textup{\cite{SS}, \cite[Section~8.4]{vzGG}} For $b,d\le2^{\poly}$, integers of $b$ bits are multiplied in time $\softO(b)$, and polynomials of degree $d$ over an extension of small degree of $\F_p$ in time $\softO(d)$.
\item \textup{\cite[Chapter~14]{vzGG}} Over a finite field $K$, a polynomial of degree $d$ is factored, and an irreducible polynomial of degree $d$ is found, in probabilistic time $(d\log\abs K)^{O(1)}$.
\end{enumerate}
\end{fact}

\begin{remark}[checked outputs]\label{rem:checked}
The algorithms of Sections~\ref{sec:S-curves} to~\ref{sec:S-interp} use random bits only to factor polynomials and to find irreducible polynomials, a non-square, roots of unity, sums of four squares and the lists of Proposition~\ref{prop:theta}(d). These results are checked, input maps are evaluated by Las Vegas algorithms, and all other steps are deterministic. Hence the algorithms are Las Vegas on all inputs that satisfy their hypotheses.
\end{remark}

\begin{proof}[Proof of Fact~\ref{fact:curves}\textup{(b)}]
The form has determinant $p^2$ on $\OO$ \cite[Theorem~15.5.5]{Voi}. By (d) the $2$-isogeny graph and the $3$-isogeny graph are connected, which gives an isogeny $\psi_0$ of degree prime to $\ell$. Then $\Hom(E,E')\otimes\Z_\ell=\psi_0(\OO\otimes\Z_\ell)$, and $\psi_0$ scales the form by a unit of $\Z_\ell$.
\end{proof}

The $q^2$-power Frobenius endomorphism of a maximal variety $V$ is multiplication by $q$, so $V(K_r)=V[q^d-1]$ with $d=[K_r:\F_{q^2}]$. This group contains $V[r]$, and $V[8r]$ if $r$ is odd.\keeplead

\begin{definition}[canonical forms and bases]\label{def:standard}
Fix a non-square $u_0\in\F_q$ together with the fields $K_r$.
\begin{enumerate}
\item For $j\in\F_q$ let $(a,b)$ be $(0,1)$ if $j=0$, $(1,0)$ if $j=1728$, and $(3jc,2jc^2)$ with $c=1728-j$ otherwise. Let $E_j$ and $E_j'$ have the coefficients $(a,b)$ and $(u_0^2a,u_0^3b)$. For supersingular $j$, the curve $Z_j$ \emph{in canonical form} is the one of $E_j$, $E_j'$ that is maximal.
\item For a curve $E$, the \emph{canonical basis} of $E[r]$ is the first pair $(P,Q)$ of points of $E[r]\subseteq E(K_r)$ with Weil pairing $e_r(P,Q)=\zeta_r$.
\end{enumerate}
\end{definition}

\begin{proof}[Proof of Lemma~\ref{lem:standard}]
We first show that exactly one of $E_j$, $E_j'$ is maximal. We have $j\in\F_q$ by \cite[Theorem~V.3.1]{Sil}. Let $\Fr_q$ be the Frobenius endomorphism of $E_j$ over $\F_q$. If $j$ is supersingular, $\Fr_q$ and $p$ are both purely inseparable of degree $q$, so $\Fr_q=p\alpha$ with $\alpha\in\Aut E_j$. For $j=0$ and $j=1728$ the map $\Fr$ is an endomorphism of trace $0$, so $\Fr_q=\Fr^2=-p$. Otherwise $\alpha=\pm1$. The quadratic twist $E_j'$ has the opposite sign.

(a) Schoof's algorithm \cite{Sch} gives the trace of $\Fr_q$. The invariant $j$ is supersingular if and only if $p$ divides the trace, and the trace determines the sign.

(b) Find the roots of the division polynomial in $K_r$, and compute the pairing by Miller's algorithm \cite{Mil}.

(c) Apply V\'elu's formulas \cite{Vel} to each subgroup of order $\ell$. They give a quotient map with tangent map $1$. Compose it with the isomorphisms $(\xc,\yc)\mapsto(c^2\xc,c^3\yc)$ onto the curve in canonical form, which have tangent map $c^{-1}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:squares}]
We find a quaternion $b$ with coprime coordinates whose norm is a multiple of $m$, and we take its greatest common divisor with $m$. Let first $m\ge3$ be odd.

\step{Step 1: a primitive multiple.} Choose $b_0,b_1$ modulo $m$ uniformly at random until the integer $t\in[0,m)$ with $t\equiv-b_0^2-b_1^2\pmod m$ is $1$ or a prime with $t\equiv1\pmod4$ and $t\nmid m$. There are $\gg m/\log m$ such $t$ below $m$. Each comes from
\[m\prod_{r\mid m}\Bigl(1-\leg{-1}rr^{-1}\Bigr)\gg\frac m{\log m}\]
pairs $(b_0,b_1)$, where $r$ runs over the primes that divide $m$. So a choice succeeds with probability $\gg(\log m)^{-2}$. Write $t=b_2^2+b_3^2$ by Cornacchia's algorithm. The integers $b_2,b_3$ are coprime, so $b=b_0+b_1\qi+b_2\qj+b_3\qk$ has coprime coordinates, and $m$ divides its norm.

\step{Step 2: the common divisor.} In the ring of Hurwitz quaternions, Euclid's algorithm finds a generator $a$ of the left ideal generated by $m$ and $b$. After multiplication by a unit its coordinates are integers. At a prime that does not divide $m$ the ideal is the whole ring. At a prime $r\mid m$ the ring is $M_2(\Z_r)$, and $b$ has the elementary divisors $1$ and $\nrd b$, the norm of $b$, so $a$ has the elementary divisors $1$ and $m$. Hence $\nrd a=m$, and no prime divides all coordinates of $a$.

\step{Step 3: powers of $2$.} For $2^em$ take $(1+\qi)^ea$, with $a=1$ if $m=1$. No odd prime divides all its coordinates, and $2$ does so only if $4$ divides the norm.
\end{proof}
\section{Theta groups and theta models}\label{sec:S-theta}

We prove Theorem~\ref{thm:ppav} from standard facts on line bundles. Section~\ref{sec:S-lifts} is also used in Sections~\ref{sec:S-list} and~\ref{sec:VS-theta}.

\subsection{Theta groups}\label{sec:S-lifts}

\begin{definition}[theta group {\cite[\S\S1, 2]{Mum66}}]\label{def:lift}
Let $V$ be an abelian variety over $\Fbar$, $C$ a divisor on $V$ and $\cM=\mathcal O_V(C)$, so that $\Hz(\cM)$ is the space of rational functions $F$ with $\dv F+C\ge0$.
\begin{enumerate}
\item For an automorphism $\alpha$ of the variety $V$, an \emph{operator above $\alpha$} is a map $F\mapsto g\cdot(F\circ\alpha)$ on rational functions, where $\dv g=\alpha^*C-C$.
\item A \emph{lift} of a point $S$ to $\cM$ is an operator above the translation by $S$. The lifts of all points form the \emph{theta group} of $\cM$.
\item The line bundle $\cM$ is \emph{symmetric} if there is an operator $\rs$ above $-1$. A lift $\ru$ is then \emph{symmetric} if $\rs\ru\rs^{-1}=\ru^{-1}$.
\end{enumerate}
\end{definition}
The operators above $\alpha$ correspond to the isomorphisms $\alpha^*\cM\cong\cM$. So multiplication by a function transfers these notions to every linearly equivalent divisor. The operators preserve $\Hz(\cM)$, and two of them differ by a scalar. Conjugation by $\rs$ is an involution of the theta group that maps lifts of $S$ to lifts of $-S$.

\begin{lemma}[symmetric lifts of odd order]\label{lem:lifts}
Let $\cM=\mathcal O_V(C)$ be symmetric. A point $S\in V$ of odd order that has a lift has exactly one symmetric lift of odd order. Denote it by $\ru_S:F\mapsto g_S\cdot F(\,\cdot+S)$.
\begin{enumerate}
\item For two such points, $\ru_{S+2S'}=\ru_{S'}\ru_S\ru_{S'}$. The scalar $\ru_S\ru_{S'}\ru_S^{-1}\ru_{S'}^{-1}$ is multiplicative in $S$ and in $S'$, and it is $1$ if $S$ and $S'$ generate a cyclic group. If it is $1$, then $\ru_{S+S'}=\ru_S\ru_{S'}$.
\item Let $\psi:V'\to V$ be an isogeny, and let $S'\in V'$ be a point of odd order whose image $S$ has a lift. Then the function $g_{S'}$ for the divisor $\psi^*C$ is $g_S\circ\psi$. It is $1$ for $S'\in\ker\psi$.
\item If $V$ and $C$ are defined over a finite field, then its Frobenius automorphism, applied to the coefficients, maps $g_S$ to the function of the conjugate point.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $S$ have order $n$ and let $\ru$ be any lift. Then $c=\rs\ru\rs^{-1}\ru$ and $c'=\ru^n$ are scalars, and $c'=(\rs\ru\rs^{-1})^n=c^n/c'$. The lift $\lambda\ru$ is symmetric if and only if $\lambda^2c=1$. In that case its $n$-th power $\lambda^nc'$ is $\pm1$, so its order is odd if and only if $\lambda^nc'=1$. As $n$ is odd, the two equations have exactly one solution,
\[\lambda=c^{(n-1)/2}/c'.\]
The commutator of two lifts is a scalar that depends only on the two points. It is central, hence multiplicative in each point, so it is a root of unity whose order divides the orders of both points. This proves the claims on the commutator in (a), and it follows that $\ru_S$ and $\ru_{S'}$ generate a group of odd order. Each remaining claim compares two symmetric lifts of odd order of the same point, so it follows from uniqueness.
\end{proof}

\begin{lemma}[descent]\label{lem:descent}
Let $\varphi:V\to W$ be an isogeny whose kernel $H$ has order prime to $p$. Let $\cM'=\mathcal O_W(C')$ and $\cM=\mathcal O_V(\varphi^*C')$, and put $\ru_SF=F(\,\cdot+S)$ for $S\in H$.
\begin{enumerate}
\item The $\ru_S$ are lifts to $\cM$, and $\varphi^*\Hz(\cM')$ is the space of their invariants in $\Hz(\cM)$.
\item If $\varphi P$ has a lift to $\cM'$, the lifts of $P$ to $\cM$ act on $\varphi^*\Hz(\cM')$ as the lifts of $\varphi P$. If $\cM'$ is symmetric, the same holds for the operators $\rs'$ above $-1$, and $\rs'\ru_S\rs'^{-1}=\ru_{-S}$.
\item Let $\ru'_S$ be lifts of the points $S\in H$ to $\mathcal O_V(C)$ with a common invariant section $F_0\ne0$. Then $\dv F_0+C=\varphi^*C''$ for a divisor $C''$ on $W$, and the invariant sections form the space $F_0\cdot\varphi^*\Hz(\mathcal O_W(C''))$.
\end{enumerate}
\end{lemma}
\begin{proof}
The map $\varphi$ is an unramified Galois covering with group $H$, so the functions and divisors that are invariant under $H$ are the pullbacks. This gives (a). If $F\mapsto g\cdot(F\circ\alpha')$ is an operator on $W$ and $\alpha'\varphi=\varphi\alpha$, then $F\mapsto(g\circ\varphi)\cdot(F\circ\alpha)$ is an operator above $\alpha$, and $g\circ\varphi$ is invariant under $H$. This gives (b). In (c) the divisor $\dv F_0+C$ is invariant under $H$, and $\ru'_S(F_0F)=F_0\,\ru_SF$.
\end{proof}

\step{Notation.} From now on $V$ is a ppav of dimension $g$, taken over $\Fbar$, and $\Xi$ is a symmetric effective divisor that defines the polarization. Let $\Xi_P$ be the translate of $\Xi$ by a point $P$. We write $\sim$ for linear and $\equiv$ for algebraic equivalence.

\begin{fact}[line bundles]\label{fact:theta}
Let $m\ge1$ be prime to $p$.
\begin{enumerate}
\item \textup{\cite[\S\S16, 17]{MumAV}} $\dim\Hz(\mathcal O_V(m\Xi))=m^g$, and $\mathcal O_V(m\Xi)$ is very ample of degree $m^gg!$ for $m\ge3$.
\item \textup{\cite[\S\S6, 8, 19]{MumAV}} The map $P\mapsto\Xi_P-\Xi$ is an isomorphism from $V$ onto the group of divisors $C\equiv0$ modulo $\sim$. The group of divisors modulo $\equiv$ is torsion-free, $n^*C\equiv n^2C$ for integers $n\ne0$, and $2^*\Xi\sim4\Xi$.
\item \textup{\cite[\S1, Theorem~2]{Mum66}, \cite[\S23]{MumAV}} The lifts of the points of $V[m]$ to $\mathcal O_V(m\Xi)$ act irreducibly on its sections, and the commutator of lifts of $S,S'$ is $e_m(S,S')$, for one of the two sign conventions for the Weil pairing.
\end{enumerate}
\end{fact}
We use the convention of (c) throughout. Miller's algorithm computes this pairing or, for all curves and all $m$, its inverse, in which case we invert its output.

\begin{definition}[decomposable sections]\label{def:decomposable}
A section of $\mathcal O_V(m\Xi)$ is \emph{decomposable} if its divisor has the form $\Xi_{P_1}+\dots+\Xi_{P_m}$.
\end{definition}
Here $P_1+\dots+P_m=0$ by Fact~\ref{fact:theta}(b). For $m$ prime to $p$ the lifts of $V[m]$ permute the decomposable sections, so these span $\Hz(\mathcal O_V(m\Xi))$ by Fact~\ref{fact:theta}(c).

\subsection{Theta models}\label{sec:S-models}

Theta coordinates of level $2$ determine a point only up to sign, and their addition formulas divide by constants that can vanish. This section uses level $4$, and Section~\ref{sec:VS-theta} treats level $2$. Two symmetric divisors that are algebraically equivalent differ by a class of order at most $2$. Hence the very ample line bundle
\begin{equation}\label{eq:tools-LV}
\cL_V=\mathcal O_V(4\Xi)
\end{equation}
does not depend on $\Xi$, and $\psi^*\cL_W\cong\cL_V^n$ for an $n$-isogeny $\psi$. Put
\[\cL=\cL_V,\qquad\Gamma=\Hz(\cL).\]

\begin{definition}[theta models]\label{def:model}
On coordinates $(\vartheta_i)_{i\in(\Z/4)^g}$ consider the substitutions
\[\mathrm t_{a,b}:\ \vartheta_i\mapsto\zeta_4^{\,b\cdot i}\vartheta_{i+a}\quad(a,b\in(\Z/4)^g),\qquad\quad\mathrm s:\ \vartheta_i\mapsto\vartheta_{-i}.\]
A \emph{theta model} of $V$ (Definition~\ref{def:models}), equivalently a symmetric theta structure of level $4$ \cite[\S\S1, 2]{Mum66}, is an embedding $V\to\PP^{4^g-1}$ by a basis of the sections of $\cL_V$ over $\Fbar$ in which the translations by $V[4]$ are the $\mathrm t_{a,b}$ and $-1$ is $\mathrm s$. The image of $0$ is its \emph{theta null point}. Points are written with first nonzero coordinate $1$. Let $G_g$ be the group of projective matrices that normalize the set of the $\mathrm t_{a,b}$ and commute with $\mathrm s$.
\end{definition}
Two properties follow from the definition.
\begin{itemize}
\item The products $\vartheta_i\otimes\vartheta'_{i'}$ of theta models of $V$ and $W$ form a theta model of $V\times W$, the \emph{product theta model}.
\item The group $G_g$ permutes the theta models of $V$ simply transitively.
\end{itemize}

The $\mathrm t_{a,b}$ and the scalars generate the Heisenberg group of level $4$. The substitutions $\mathrm t_{a,b}$ and $\mathrm s$ act on forms of degree $n$ as lifts of the points of $V[4]$ to $\cL^n$ and as an operator above $-1$.\keeplead

\begin{proposition}[computing in a theta model]\label{prop:theta}
Let $V$ be a ppav of dimension $g$, and let $r\ge1$ be a small odd integer.
\begin{enumerate}
\item Theta models of $V$ exist and are defined over $\F_{q^2}$. The group $G_g$ has bounded order, and its elements are defined over $\F_{q^2}$ and listed in polynomial time.
\item The image of $V$ in a theta model is the set of common zeros of quadrics whose coefficients are fixed polynomials in the theta null point. For $1\le n<p$, every section of $\cL_V^n$ is a form of degree $n$ in the $\vartheta_i$.
\item From the theta null point and two points over an extension $K$ of $\F_{q^2}$, their sum is computed by $O(1)$ operations in $K$.
\item From the theta null point, a probabilistic polynomial-time algorithm returns the sorted list of $V[8r]$ or, with probability at most $1/3$, a failure symbol.
\item From the theta null point and the list of $V[8r]$, the following are computed in deterministic polynomial time: the pairing $e_r$ on $V[r]$ and, from generators of a maximal isotropic subgroup $H\subseteq V[r]$, forms of degree $r$ over $\F_{q^2}$ without a common zero on $V$ that define $V\to V/H$ in a theta model of $V/H$.
\end{enumerate}
\end{proposition}
Parts (a) to (c) go back to \cite{Mum66,Mum70,Kem}, see also \cite[Section~3]{LR16}. Other algorithms for (d) and (e) are in \cite[Proposition~6.4]{CPW}, \cite[Theorem~1.1]{CR} and \cite[Lemma~5.7]{RobS}.

\begin{definition}[given ppavs, decomposed representations]\label{def:program}
\leavevmode\begin{enumerate}[beginpenalty=10000]
\item A ppav is \emph{given} if the theta null point of a theta model is known. A curve $E$ is also \emph{given} if its equation is known, and it is then embedded by the basis $(1,\xc,\yc,\xc^2)$ of the sections of $\cL_E$.
\item A \emph{decomposed representation} \cite[Section~3.4]{RobS} of $\psi:V\to W$ is a list of polynomially many morphisms between given ppavs with composite $\psi$, each of which is the projection from a product theta model to a factor, or is written as a tuple of forms over $\F_{q^2}$ of small degree without a common zero on its source.
\end{enumerate}
\end{definition}
A decomposed representation evaluates $\psi$ at points over any extension $K$ of $\F_{q^2}$, and over the dual numbers $K[\epsilon]/(\epsilon^2)$, by polynomially many operations in $K$. So it is an efficient representation: evaluate in the compositum of $\F_{q^2}$ and the field of the point. For curves it gives $\dd\psi$, since $\psi$ maps the tangent vector $(0:0:\epsilon:1)$ at the origin to $(0:0:\dd\psi\cdot\epsilon:1)$.

\begin{lemma}[isomorphisms, quotients and decompositions]\label{lem:models}
Let $U,V,W$ be given ppavs. Let $n$ be prime to $2p$ and a product of polynomially many pairwise coprime small integers $r$, and let $H$ be a maximal isotropic subgroup of $V[n]$. The following are computed in probabilistic polynomial time.
\begin{enumerate}
\item All theta models of $V$ and all isomorphisms $V\to W$, as matrices over $\F_{q^2}$, and $j(V)$ if $\dim V=1$.
\item From generators of the groups $H[r]$: a theta model of $V/H$ and a decomposed representation of $V\to V/H$.
\item All decompositions $U\cong V_1\times V_2$ into two ppavs, each with theta models of $V_1$ and $V_2$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:ppav}]
The properties of theta models follow from Proposition~\ref{prop:theta}(a), (b) and the action of $G_g$. For (a) take the product theta model, where Lemma~\ref{lem:models}(a) gives theta models of the curves. Part (b) is Proposition~\ref{prop:theta}(c) to (e), and (c), (d) are Lemma~\ref{lem:models}(b), (a). Remark~\ref{rem:checked} applies.
\end{proof}

\subsection{Existence and field of definition}

\begin{lemma}[criterion for a theta model]\label{lem:criterion}
Let $a\mapsto\mathrm t'_a$ and $b\mapsto\mathrm t''_b$ be homomorphisms from $(\Z/4)^g$ to the lifts to $\cL$, let $\rs'$ be an operator above $-1$, and let $r$ be odd. Suppose that
\[\mathrm t''_b\mathrm t'_a=\zeta_4^{\,r\,a\cdot b}\,\mathrm t'_a\mathrm t''_b,\qquad\rs'\mathrm t'_a=\mathrm t'_{-a}\rs',\qquad\rs'\mathrm t''_b=\mathrm t''_{-b}\rs'.\]
Then the invariants of the $\mathrm t''_b$ form a line $\Fbar F_0$, and the sections $F_i=\mathrm t'_iF_0$ define a theta model.
\end{lemma}
\begin{proof}
The $\mathrm t'_a$ permute the $4^g$ eigenspaces of the $\mathrm t''_b$ transitively, and $\dim\Gamma=4^g$. So the eigenspaces are lines. We have $\mathrm t'_aF_i=F_{i+a}$ and $\mathrm t''_bF_i=\zeta_4^{\,r\,b\cdot i}F_i$. The $16^g$ products $\mathrm t'_a\mathrm t''_b$ are pairwise not proportional, and only the points of $V[4]$ have lifts to $\cL$ by Fact~\ref{fact:theta}(b). So they lift all points of $V[4]$. Finally $\rs'F_0=cF_0$ for a scalar $c$, and then $\rs'F_i=cF_{-i}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:theta}\textup{(a)}]
\step{Existence.} Let $\rs'$ be above $-1$, and let $\ru$ be a lift of a point $P\in V[4]$. Then $\rs'\ru\rs'^{-1}\ru$ is a scalar, and we scale $\ru$ so that it is $1$. Lemma~\ref{lem:descent} for $\cL\cong2^*\mathcal O_V(\Xi)$ gives lifts $\ru_S$, $S\in V[2]$, with $\ru_S^2=1$ that commute with $\rs'$. Write $\ru^2=c\,\ru_{2P}$. Conjugation by $\rs'$ gives $c=c^{-1}$, so $\ru^4=1$. Take such lifts for a symplectic basis of $V[4]$, and apply Fact~\ref{fact:theta}(c) and Lemma~\ref{lem:criterion}.

\step{The group.} Let $\mathrm t_1,\dots,\mathrm t_{2g}$ be the $\mathrm t_{a,b}$ for the standard basis of $(\Z/4)^{2g}$. An element $\gamma$ of $G_g$ satisfies $\gamma\mathrm t_k=c_k\mathrm t_{a_k,b_k}\gamma$, and $c_k^8=1$ because $\mathrm t_{a,b}^8=1$. For each of the boundedly many choices of the $c_k,a_k,b_k$ these are linear equations over $\F_{q^2}$. By Schur's lemma a nonzero solution is invertible and unique up to a scalar. Keep the solutions that commute with $\mathrm s$ up to a scalar.

\step{The field.} The $q^2$-power Frobenius map fixes $V[8]$ and the eighth roots of unity, because $q\equiv1\pmod8$. It also fixes the class of $\cL$, which depends only on $\lambda_V$, a homomorphism of maximal varieties. So the conjugate of a theta model is a theta model in which each translation has the same matrix. It differs from the given one by an element of $G_g$ that commutes with all $\mathrm t_{a,b}$ up to scalars. By Schur's lemma this element is one of the $\mathrm t_{a,b}$, the matrix $\mathrm t_0$ of the translation by a point $P_0$. We have $2P_0=0$, as the elements of $G_g$ commute with $\mathrm s$ up to scalars, and then the matrices $\mathrm t_0$ and $\mathrm s$ commute.

Let $Q\in V[8]$, and let $\mathrm t$ be the matrix of the translation by $2Q$. The map $R\mapsto2Q-R$ fixes $Q$, so the vector of $Q$ is an eigenvector of $\mathrm t\,\mathrm s$. The eigenvalue is an eighth root of unity, since $(\mathrm t\,\mathrm s)^8=1$. So the conjugate vector, a multiple of $\mathrm t_0Q$, has the same eigenvalue. Hence the scalar $\mathrm t\,\mathrm t_0\mathrm t^{-1}\mathrm t_0^{-1}$ is $1$. This holds for all $\mathrm t$, so $\mathrm t_0=1$.
\end{proof}

\subsection{Addition and equations}

Fix a theta model. For $c,d,a,a'\in\{0,1\}^g$ put
\[\mathrm R^{c,d}_{a,a'}=\sum_{t\in\{0,1\}^g}(-1)^{c\cdot t}\,\vartheta_{d+a+a'+2t}\otimes\vartheta_{a-a'+2t}.\]
These $16^g$ vectors form a basis of $\Gamma\otimes\Gamma$, because a pair of indices $(i,j)$ determines $d,a,a'$ by $i+j=d+2a$ and $i-j=d+2a'$, and then $t$. The $2$-isogeny $\xi:(P,Q)\mapsto(P+Q,P-Q)$ of $V^2$ and the K\"unneth formula give an injective map $\xi^*:\Gamma\otimes\Gamma\to\Hz(\cL^2)\otimes\Hz(\cL^2)$.

\begin{lemma}[addition formula]\label{lem:addition}
There are two bases $(u^{c,d}_a)$ and $(w^{c,d}_a)$ of $\Hz(\cL^2)$ with $\xi^*\mathrm R^{c,d}_{a,a'}=u^{c,d}_a\otimes w^{c,d}_{a'}$. For fixed $c,d$, the $u^{c,d}_a$ have no common zero, and the $w^{c,d}_a$ have no common zero.
\end{lemma}
\begin{proof}
\step{Step 1: the bases.} We have $\xi(P,0)=(P,P)$ and $\xi(0,P)=(P,-P)$. By Lemma~\ref{lem:descent} there are lifts $\tau_{a,b},\tau'_{a,b}$ of the points of $V[4]$ to $\cL^2$ with
\[\xi^*(\mathrm t_{a,b}\otimes\mathrm t_{a,b})=(\tau_{a,b}\otimes1)\,\xi^*,\qquad\xi^*(\mathrm t_{a,b}\otimes\mathrm t_{-a,-b})=(1\otimes\tau'_{a,b})\,\xi^*.\]
For $e\in\{0,1\}^g$ and $b\in(\Z/4)^g$, the operator $\tau_{2e,b}\otimes1$ acts on $\xi^*\mathrm R^{c,d}_{a,a'}$ by $(-1)^{c\cdot e}\zeta_4^{\,b\cdot(d+2a)}$. So the $\tau_{2e,b}$ have $8^g$ distinct systems of eigenvalues on $\Hz(\cL^2)$, which has dimension $8^g$, and each eigenspace is a line. The same holds for the $\tau'_{2e,b}$, with $a'$ in place of $a$. Hence $\xi^*\mathrm R^{c,d}_{0,0}=u\otimes w$. The product of $\mathrm t_{a,0}\otimes\mathrm t_{a,0}$ and $\mathrm t_{a',0}\otimes\mathrm t_{-a',0}$ maps $\mathrm R^{c,d}_{0,0}$ to $\mathrm R^{c,d}_{a,a'}$, so we take $u^{c,d}_a=\tau_{a,0}u$ and $w^{c,d}_a=\tau'_{a,0}w$. They span the $8^g$ eigenspaces.

\step{Step 2: common zeros.} Fix $c,d$. The operators $(-1)^{c\cdot e+d\cdot e'}\tau_{2e,2e'}$, $e,e'\in\{0,1\}^g$, are lifts of the points of $V[2]$, and their invariants are spanned by the $u^{c,d}_a$. By Lemma~\ref{lem:descent}(c) this span is $2^*\Hz(\mathcal O_V(C))$ with $2^*C\sim8\Xi$. By Fact~\ref{fact:theta}(b), $C\equiv2\Xi$, so there is a point $P_0$ with $C\sim\Xi_P+\Xi_{P_0-P}$ for all $P$. These divisors have no common point. The same argument applies to the $w^{c,d}_a$.
\end{proof}

Let $\mathrm R^{c,d}_{a,a'}(P,Q)$ be the value at the coordinate vectors of $P$ and $Q$. Evaluate the lemma at $(P,Q)$, $(0,0)$, $(P,0)$ and $(0,Q)$. This gives the Riemann relations
\begin{equation}\label{eq:tools-riemann}
\mathrm R^{c,d}_{a,a'}(P+Q,P-Q)\,\mathrm R^{c,d}_{b,b'}(0,0)=\mu\,\mathrm R^{c,d}_{a,b'}(P,P)\,\mathrm R^{c,d}_{b,a'}(Q,-Q),
\end{equation}
where all indices lie in $\{0,1\}^g$ and $\mu\ne0$ depends only on $P$ and $Q$. For all $c,d$ there are $b,b'$ with $\mathrm R^{c,d}_{b,b'}(0,0)\ne0$.

\begin{proof}[Proof of Proposition~\ref{prop:theta}\textup{(c)}]
The point $-Q$ is $\mathrm sQ$. The relations \eqref{eq:tools-riemann} give the matrix $\bigl(\vartheta_i(P+Q)\vartheta_j(P-Q)\bigr)_{i,j}$ up to a nonzero scalar. Take its first nonzero column.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:theta}\textup{(b)}]
\step{Step 1: forms of degree $n$.} Restrict Lemma~\ref{lem:addition} to $V\times\{Q\}$. For all $c,d$ there is $a'$ with $w^{c,d}_{a'}(Q)\ne0$, so the products of sections of $\mathcal O_V(4\Xi_{-Q})$ and $\mathcal O_V(4\Xi_Q)$ span $\Hz(\cL^2)$. Translation by $Q$ gives
\[\Hz(\mathcal O_V(7\Xi+\Xi_P))=\Gamma\cdot\Hz(\mathcal O_V(3\Xi+\Xi_P))\qquad\text{for }P=8Q,\]
hence for all $P$. Let $2\le n<p$. A decomposable section of $\cL^n$ is the product of a section of $\mathcal O_V(7\Xi+\Xi_P)$, with $P=P_1+\dots+P_8$, and another section. So it lies in $\Gamma\cdot\Hz(\cL^{n-1})$, and we conclude by induction on $n$.

\step{Step 2: the quadrics.} For $Q=0$ the restriction is the multiplication $\Gamma\otimes\Gamma\to\Hz(\cL^2)$, which maps $\mathrm R^{c,d}_{a,a'}$ to $w^{c,d}_{a'}(0)\,u^{c,d}_a$. So its kernel $I_2$ is spanned by the elements
\begin{equation}\label{eq:tools-quadrics}
\mathrm R^{c,d}_{b,b'}(0,0)\,\mathrm R^{c,d}_{a,a'}-\mathrm R^{c,d}_{b,a'}(0,0)\,\mathrm R^{c,d}_{a,b'}.
\end{equation}
Let $v\ne0$ be a linear form on $\Gamma$ such that $v\otimes v$ vanishes on $I_2$. It remains to show that $v$ is proportional to the evaluation $v_P$ at a point $P$.

\step{Step 3: a divisor attached to $v$.} Let $X\cong V^3$ be the group of the $x=(P_1,\dots,P_4)$ with sum $0$, with the projections $\pi_i:X\to V$. On $V\times X$ take the sum of the pullbacks of $\Xi$ under the maps $(P,x)\mapsto P-P_i$. By the seesaw theorem \cite[\S5]{MumAV} and the K\"unneth formula it is the divisor of an element $\theta\in\Gamma\otimes\Hz(\cN)$ for a line bundle $\cN$ on $X$, and the values $\theta(x)$ are the decomposable sections of $\cL$. They span $\Gamma$, so the linear map $v\mapsto f_v=(v\otimes1)\theta$ is injective. The divisor of $f_{v_P}$ is $\sum_i\pi_i^*\Xi_P$. It suffices to show that the divisor $C$ of $f_v$ has this form.

\step{Step 4: the components of $C$.} Let $X_{ij}\cong V$ be the subgroup on which $P_k=0$ for $k\ne i,j$. For $x\in X$, $y\in X_{12}$ and $y'\in X_{34}$, the products $\theta(x)\theta(x+y+y')$ and $\theta(x+y)\theta(x+y')$ have the same divisor, so they are proportional. Hence $f_v(x)=0$ implies $f_v(x+y)=0$ or $f_v(x+y')=0$, and then $x+X_{12}$ or $x+X_{34}$ lies in the support of $C$. Both conditions on $x$ are closed. So for an irreducible component $C_0$ of $C$, one of the irreducible sets $C_0+X_{12}$, $C_0+X_{34}$ lies in the support and equals $C_0$. Thus $C_0$ is stable under $X_{12}$ or $X_{34}$, and likewise under $X_{13}$ or $X_{24}$, and under $X_{14}$ or $X_{23}$. Three such subgroups generate $X$, which is impossible, or the kernel of some $\pi_i$. So $C=\sum_i\pi_i^*C_i$ with effective divisors $C_i$ on $V$.

\step{Step 5: the divisors $C_i$.} We have $\sum_i\pi_i^*(C_i-\Xi)\sim0$, since $f_v$ and $f_{v_0}$ are sections of $\cN$. Restriction to $X_{ij}$ gives $C_i+(-1)^*C_j\sim2\Xi$ for $i\ne j$. By Fact~\ref{fact:theta}(b), $C_i\equiv\Xi$, so $C_i\sim\Xi_{Q_i}$ for points $Q_i$, and $Q_i-Q_j=0$. By Fact~\ref{fact:theta}(a) for $m=1$, $C_i=\Xi_{Q_1}$.
\end{proof}

\subsection{Torsion points, pairings and quotients}\label{sec:S-torsion}

\begin{proof}[Proof of Proposition~\ref{prop:theta}\textup{(d)}]
Put $k=4^g$, $K=K_r$ and $\abs K=(n+1)^2$, so that $V(K)=V[n]$ and $8r\mid n$. Let $I$ be the ideal generated by the quadrics \eqref{eq:tools-quadrics} in the polynomial ring $\F_{q^2}[\vartheta]$ in the $\vartheta_i$, and let $\delta$ be the number of monomials of degree at most $k$.

\step{Step 1: a finite projection.} Choose linear forms $\lambda_0,\dots,\lambda_g$ over $\F_{q^2}$ uniformly at random. By B\'ezout's theorem the common zeros of $\lambda_0,\dots,\lambda_{j-1}$ on $V$ have at most $4^gg!$ components, and $\lambda_j$ vanishes at a given point with probability at most $q^{-2}$. So with probability $1-O(q^{-2})$ the $\lambda_j$ have no common zero on $V$. Then, by (b), $k$ general linear combinations over $\Fbar$ of the quadrics in $I+(\lambda_0,\dots,\lambda_g)$ have no common zero. They form a regular sequence, whose quotient has the Hilbert series $(1+t)^k$, so this ideal contains all forms of degree $k+1$. By induction on the degree, $\F_{q^2}[\vartheta]/I$ is generated by $\delta$ elements over $\F_{q^2}[\lambda_0,\dots,\lambda_g]$. Apply the Cayley--Hamilton theorem and take the homogeneous parts of degree $\delta$. So $I$ contains forms
\[\vartheta_i^\delta+c_{i,1}(\lambda)\,\vartheta_i^{\delta-1}+\dots+c_{i,\delta}(\lambda),\qquad i\in(\Z/4)^g .\]
Find such forms by linear algebra in degree $\delta$, or return the failure symbol.

\step{Step 2: points.} Choose $z\in K^{g+1}$ uniformly at random. Substitute $z$ for $\lambda$, find the roots in $K$ of the $k$ polynomials, and keep the nonzero tuples of roots at which the quadrics vanish. By (b) they are points of $V(K)$. Multiply them by $n/(8r)$, using (c), and add the results to the list. A point of $V[8r]$ arises from $(n/(8r))^{2g}(\abs K-1)$ coordinate vectors, and at most $\delta^k$ of them have the same value of $\lambda$. So it is found with probability $\gg r^{-2g}$. After $O(r^{2g}\log2r)$ choices, return the sorted list if it has $(8r)^{2g}$ distinct entries, and the failure symbol otherwise. All entries lie in $V[8r]$ for every choice of the random bits.
\end{proof}

\begin{lemma}[interpolation of sections]\label{lem:interpolation}
Let $m\ge3$ be prime to $p$.
\begin{enumerate}
\item For $m'\le m$, a section of $\mathcal O_V(m'\Xi)$ that vanishes on $V[m]$ is zero.
\item Let $V$ be given, let $k,n,r$ be small, $m\ge8n$ small with $V[m]\subseteq V(K_r)$, and let $K$ be $\F_{q^2}$ or $K_r$. Let $f:V\to\PP^k$ be a morphism over $K$ with $f^*\mathcal O(1)\cong\cL^n$. From the values of $f$ on $V[m]$ one computes in polynomial time forms of degree $n$ over $K$ that define $f$ and have no common zero on $V$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The sections of $\mathcal O_V(m\Xi)$ that vanish on $V[m]$ form a subspace that is stable under the lifts of $V[m]$. It is a proper subspace, because $\mathcal O_V(m\Xi)$ is very ample. By Fact~\ref{fact:theta}(c) it is zero. The case $m'\le m$ follows from the inclusion $\mathcal O_V(m'\Xi)\subseteq\mathcal O_V(m\Xi)$.

(b) Let $(\vartheta'_i)$ be the coordinates on $\PP^k$. Solve the linear equations
\[F_i(P)\,\vartheta'_j(f(P))=F_j(P)\,\vartheta'_i(f(P)),\qquad P\in V[m],\]
for forms $F_i$ of degree $n$ over $K$. The isomorphism $f^*\mathcal O(1)\cong\cL^n$ can be chosen over $K$ by Hilbert's Theorem~90, and $n<p$. So the sections $f^*\vartheta'_i$ are forms over $K$ by Proposition~\ref{prop:theta}(b), and they give a solution that is not zero at $0$. Take such a solution in a basis of the space of solutions. Then $F_i\,f^*\vartheta_j'-F_j\,f^*\vartheta'_i$ is a section of $\mathcal O_V(8n\Xi)$ that vanishes on $V[m]$, so it is zero by (a). Hence the quotients $F_i/f^*\vartheta_i'$ define one regular function on $V$. It is a constant, and it is not zero at $0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:theta}\textup{(e)}]
\step{Lifts and pairing.} Take a maximal set of monomials $\omega_j$ of degree $r$ whose values on $V[8r]$ are linearly independent. They form a basis of $\Hz(\cL^r)$ by (b) and Lemma~\ref{lem:interpolation}(a), and the values give the coordinates of every form of degree $r$ in this basis. For $S\in V[r]$, Lemma~\ref{lem:interpolation}(b) for the morphism $P\mapsto(\omega_j(P+S))_j$ gives the matrix of a lift of $S$ to $\cL^r$. The commutator of lifts of $S,S'$ is $e_{4r}(S,S')=e_r(S,S')^4$, which determines $e_r(S,S')$ as $r$ is odd.

\step{Quotient.} Let $\varphi:V\to W$ be the $r$-isogeny with kernel $H$, let $\ru_S$ be as in Lemma~\ref{lem:descent} for $\varphi^*\cL_W\cong\cL^r$, and let $\Gamma'=\varphi^*\Hz(\cL_W)$. A lift of $S\in H$ has the form $\ru=c\,\ru_S$, and $\rs\ru\rs^{-1}=c\,\ru_{-S}$ by Lemma~\ref{lem:descent}. So $\ru F=\rs\ru\rs^{-1}F$ is equivalent to $\ru_{2S}F=F$, and these equations, for lifts of the generators of $H$, define $\Gamma'$. By Lemma~\ref{lem:descent}, the substitutions $\mathrm t_{a,0}$, $\mathrm t_{0,b}$ and $\mathrm s$ act on $\Gamma'$ as operators that satisfy the hypotheses of Lemma~\ref{lem:criterion} for $W$ and $r$. This gives forms $F_i=\mathrm t_{i,0}F_0$ that define $\varphi$ in a theta model of $W$. The $q^2$-power Frobenius map fixes $\mathrm s$ and the $\mathrm t_{0,b}$ and maps lifts of $S\in H$ to lifts of $qS\in H$, so it preserves the line of $F_0$. Hence $F_0$ has coordinates in $\F_{q^2}$ if its first nonzero coordinate is $1$.
\end{proof}

\subsection{Isomorphisms, quotients and decompositions}

\begin{proof}[Proof of Lemma~\ref{lem:models}]
\step{(a) Theta models and isomorphisms.} Apply the elements of $G_g$ to the given theta model of $V$. An isomorphism $V\to W$ pulls the given theta model of $W$ back to a theta model of $V$ with the same theta null point. Conversely, two theta models with the same theta null point have the same image, origin and hyperplane class, so they define an isomorphism of ppavs.

For a curve $E$ given by its equation we first need one theta model. Compute the matrices of the translations by $E[4]$ from their values on $E[8]\subseteq E(\F_{q^2})$; Lemma~\ref{lem:interpolation} holds in any basis of $\Gamma$ over $\F_{q^2}$. Scale them to order dividing $4$ in all ways over $\F_{q^2}$. The map $-1$ has the matrix $\diag(1,1,-1,1)$. For each pair of scaled matrices and each sign, solve linear equations for a matrix that conjugates the pair to $\mathrm t_{1,0},\mathrm t_{0,1}$ and $\pm\diag(1,1,-1,1)$ to $\mathrm s$. Some choice has a nonzero solution, because theta models exist over $\F_{q^2}$, and every nonzero solution is invertible by Schur's lemma.

If $\dim V=1$, the even sections $\vartheta_0,\vartheta_2,\vartheta_1+\vartheta_3$ map $V/\pm1$ onto a conic. The cross-ratio of the images of the four points of $V[2]$ gives $j(V)$. The cross-ratio is $(2a_1/(a_0+a_2))^4$ for the theta null point $(a_i)$.

\step{(b) Quotients.} We divide by one factor $r$ at a time. The group $H[r]$ is maximal isotropic in $V[r]$, and Proposition~\ref{prop:theta}(d), (e) give forms for the quotient $\varphi$ by $H[r]$. Their values at $0$ form the new theta null point. For another factor $r'$, the map $\varphi$ is injective on $V[r']$ and $e_{r'}(\varphi P,\varphi Q)=e_{r'}(P,Q)^r$, so $\varphi(H[r'])$ is maximal isotropic. Its generators stay in $K_{r'}$, because the forms are defined over $\F_{q^2}$.

\step{(c) Decompositions.} The decompositions correspond to certain automorphisms of $U$, which are listed in (a). A decomposition gives the automorphism $\sigma=(1,-1)$, which satisfies $\sigma^2=1$ and is trivial on $U[2]$. Conversely, for such a $\sigma$ the map $(1+\sigma)/2$ is a self-adjoint idempotent, and its image and kernel are the factors. We have $V_1[4]=(1+\sigma)U[8]$.

Find a theta model of $U$ in which the translations by $V_1[4]$ are the matrices $\mathrm t_{a,b}\otimes1$. A product theta model has this property, and we show that every such theta model is a product. Two of them differ by an element of $G_{\dim U}$ that preserves the set of the $\mathrm t_{a,b}\otimes1$. It also preserves the set of the $1\otimes\mathrm t_{a',b'}$, which are the translations whose matrices commute with the former. It normalizes the full matrix algebra spanned by the $\mathrm t_{a,b}\otimes1$, so it is a tensor product of two matrices by the Skolem--Noether theorem, and these lie in $G_{\dim V_1}$ and $G_{\dim V_2}$. Hence the theta null point is the tensor product of theta null points of the factors.
\end{proof}
\section{Isogeny interpolation}\label{sec:S-interp}

We prove Theorem~\ref{thm:interp} and Fact~\ref{fact:ppav}(d), in the language of Definition~\ref{def:program}. The deduction is at the end of Section~\ref{sec:S-pushout}. Section~\ref{sec:S-saturation} proves Lemma~\ref{lem:saturation}.

\subsection{The interpolation algorithm}

An isogeny of curves that vanishes on the $m$-torsion is divisible by $m$, so its degree is at least $m^2$. For ppavs the square root of the degree is replaced by the \emph{operator norm}
\[\norm\psi=\bigl(\text{largest root of the minimal polynomial of }\psi^\dagger\psi\bigr)^{1/2}.\]

\begin{lemma}[properties of the operator norm]\label{lem:norm}
Let $\psi,\psi':V\to W$ and $\varphi:W\to W'$ be homomorphisms of ppavs.
\begin{enumerate}
\item $\norm{\psi+\psi'}\le\norm\psi+\norm{\psi'}$, $\norm{\varphi\psi}\le\norm\varphi\norm\psi$ and $\norm{\psi^\dagger}=\norm\psi$.
\item $\norm\psi\ge1$ for $\psi\ne0$.
\item If $\psi$ vanishes on $V[m]$ for some $m>\norm\psi$ prime to $p$, then $\psi=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
View all maps as endomorphisms of the product $U$ of the ppavs involved. For the trace form on $\End(U)\otimes\R$, left multiplication by $\psi^\dagger$ is the transpose of left multiplication by $\psi$. Hence $\norm\psi$ is the operator norm of left multiplication by $\psi$, which gives (a). Left multiplication by $\psi^\dagger\psi$ preserves the lattice $\End(U)$, so the product of its nonzero eigenvalues is an integer, and the largest eigenvalue is at least $1$. In (c), $\psi/m$ is a homomorphism of operator norm below $1$.
\end{proof}

Informally, the algorithm is as follows. Let $\psi:E\to E'$ have degree $n$, and let $\alpha\in M_4(\Z)$ satisfy $\alpha^\top\alpha=N^2-n$. The endomorphism $\Phi=\mat{\alpha^\top}{-\psi^\dagger}\psi\alpha$ of $U=E^4\times E'^4$ is an $N^2$-isogeny. The kernel of $\Phi$ lies in $U[N^2]$, while $\Phi$ is known only on $U[N]$. This determines two $N$-isogenies $\varphi_1,\varphi_2$ from $U$, and $\Phi=\varphi_2^\dagger\iota\varphi_1$ for an isomorphism $\iota$:
\[\begin{tikzcd}[column sep=large]
U\arrow[r,"\varphi_1"']\arrow[rrr,bend left=22,start anchor=north east,end anchor=north west,"\Phi"]&U_1\arrow[r,"\iota"']&U_2\arrow[r,"\varphi_2^\dagger"']&U.
\end{tikzcd}\]
For a smooth level $N$, a homomorphism $V[N]\to W[N]$ is written as its values on the groups $V[r]$, $r\mid N$, or for curves as a matrix. Quaternions with integer coordinates act on $\Z^4$ by left multiplication, with conjugation as transposition, and hence on the fourth power of a ppav.

\begin{algorithm}[isogeny interpolation]\label{alg:interpolator}
\emph{Input:} given ppavs $V,W$ of the same dimension, a smooth level $N$, an integer $n$ with $0\le n<N^2/4$, and a homomorphism $\beta:V[N]\to W[N]$. \emph{Output:} a decomposed representation, a rejection, or the failure symbol of a subroutine (Remark~\ref{rem:checked}). Put $U=V^4\times W^4$.
\begin{enumerate}[label=\arabic*.]
\item Compute the adjoint $\beta^\dagger$ for the pairings $e_r$, $r\mid N$. Reject unless $\beta^\dagger\beta=n$ and $\beta\beta^\dagger=n$.
\item Find a quaternion $a$ of norm $N^2-n$ with $\gcd(a_0,\dots,a_3,N)=1$ (Lemma~\ref{lem:squares}). Put $\Phi_\beta=\mat{\bar a}{-\beta^\dagger}\beta a$, where $\beta$ and $\beta^\dagger$ act diagonally, $H_1=\Phi_\beta^\dagger(U[N])$ and $H_2=\Phi_\beta(U[N])$.
\item Compute the quotients $\varphi_i:U\to U_i$ by $H_i$, the quotient $\varphi_3:U_2\to U_3$ by $\varphi_2(U[N])$, and all isomorphisms $\iota:U_1\to U_2$ and $\iota':U_3\to U$ (Lemma~\ref{lem:models}).
\item Take a smooth level $N_1>2N^2$. For each pair $\iota,\iota'$ let $\psi_1$ be the entry of $\iota'\varphi_3\iota\varphi_1$ from the first factor $V$ to the first factor $W$. Return its decomposed representation if $\psi_1$ induces $\beta$ and $e_r(\psi_1P,\psi_1Q)=e_r(P,Q)^n$ for all primes $r\mid N_1$ and all $P,Q\in V[r]$. Reject if there is no such pair.
\end{enumerate}
\end{algorithm}

\begin{definition}[interpolation algorithm]\label{def:interpolator}
The \emph{interpolation algorithm} is Algorithm~\ref{alg:interpolator}, run for $(V,W,\beta)$ and for $(W,V,\beta^\dagger)$. It \emph{accepts} $(n,\beta)$ if it returns decomposed representations. To \emph{interpolate} $(n,\beta)$, or a map $\psi$ of polarized degree $n$ that induces $\beta$, is to apply this algorithm to $(n,\beta)$.
\end{definition}

\begin{proposition}[correctness of the interpolation algorithm]\label{prop:interpolator}
Let $V,W$ be given ppavs of the same dimension, let $N$ be a smooth level, let $n$ be an integer with $0\le n<N^2/4$, and let $\beta:V[N]\to W[N]$ be a homomorphism.
\begin{enumerate}
\item At most one homomorphism $\psi:V\to W$ with $\norm\psi<N/2$ induces $\beta$.
\item The interpolation algorithm runs in polynomial time and returns the failure symbol with probability at most $1/3$.
\item Suppose that the interpolation algorithm does not return the failure symbol. Then it accepts $(n,\beta)$ if and only if some $\psi:V\to W$ of polarized degree $n$ induces $\beta$, and in that case it returns decomposed representations of $\psi$ and $\psi^\dagger$.
\end{enumerate}
\end{proposition}

\begin{remark}
For curves see \cite[Section~6.4]{Rob} and \cite[Theorem~5.1]{RobS}, and for ppavs with $n<N$ prime to $pN$ see \cite[Theorem~7.1]{CPW}. The condition on $a$ in Step~2 of the algorithm replaces the coprimality: if $a$ and $\beta$ both vanish modulo a prime $r\mid N$, then $H_1$ is not maximal isotropic.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:interpolator}]
Part (a) is Lemma~\ref{lem:norm}(c) for the difference of two such maps. Part (b) follows from Lemmas~\ref{lem:squares} and~\ref{lem:models} and the first claim below, after each subroutine is repeated a polynomial number of times. By symmetry it suffices to prove (c) for $(V,W,\beta)$.

\step{Claim 1: the groups $H_i$ are maximal isotropic.} The level $N$ is odd and prime to the greatest common divisor of the coordinates of $a$. Hence there is a quaternion $c$ with $\bar ac+\bar ca=a\bar c+c\bar a\equiv1\pmod N$. Put $\Phi_0=\diag(\bar c,c)$. On $U[N]$ we have
\begin{gather*}
\Phi_\beta\Phi_\beta^\dagger=\Phi_\beta^\dagger\Phi_\beta=N^2=0,\\
\Phi_\beta^\dagger\Phi_0+\Phi_0^\dagger\Phi_\beta=\Phi_\beta\Phi_0^\dagger+\Phi_0\Phi_\beta^\dagger=1.
\end{gather*}
Lemma~\ref{lem:K} applies to $\Phi_\beta$ and to $\Phi_\beta^\dagger$. Finally $\varphi_2(U[N])$ is the kernel of $\varphi_2^\dagger$, so $\varphi_2^\dagger=\iota'\varphi_3$ for some $\iota'$.

\step{Claim 2: if $\psi$ exists, a map is returned.} The map $\beta$ is not rejected in Step~1 of the algorithm, by Fact~\ref{fact:ppav}(b) and~(c). Let $\Phi$ be the matrix $\Phi_\beta$ with $\psi$ in place of $\beta$. It is an $N^2$-isogeny that vanishes on $H_1$, so $\Phi=\Phi'\varphi_1$ with an $N$-isogeny $\Phi'$. The kernel $\Phi'(U_1[N])$ of $\Phi'^\dagger$ contains $H_2$ and has the same order. Hence $\Phi'=\varphi_2^\dagger\iota$ for some $\iota$, and $\Phi$ is one of the maps in Step~4 of the algorithm. Its entry $\psi_1=\psi$ satisfies both conditions.

\step{Claim 3: a returned map has polarized degree $n$.} An entry $\psi_1$ of an $N^2$-isogeny has $\norm{\psi_1}\le N$, so $\psi_1^\dagger\psi_1-n$ has operator norm at most $N^2+n<N_1$. The condition on the pairings says that this map vanishes on $V[N_1]$, so it is zero by Lemma~\ref{lem:norm}(c). By (a), $\psi_1$ is the only map of polarized degree $n$ that induces $\beta$.
\end{proof}

\subsection{Evaluable maps}

Values on torsion points are compatible with sums, composites and division by integers, which leads to the following notion.\keeplead

\begin{definition}[evaluable maps]\label{def:evaluable}
A homomorphism $\psi:V\to W$ of given ppavs is \emph{evaluable} if the following are known: a polynomial bound on $\log\norm\psi$, an integer $m_0\ge1$ with $\log m_0=\poly$, and data of polynomial length from which a Las Vegas algorithm computes the values of $\psi$ on $V[r]$, for every small prime $r\nmid2m_0p$, in time polynomial in $r$ and $\log p$.
\end{definition}
Integer matrices of polynomial length and $\Fr$ are evaluable. So are maps with a decomposed representation: a factor that is written by forms of degree $d$ is the sum of a constant and a map of polarized degree $d$, so $\norm\psi^2$ is at most the product of the degrees. So are maps with an efficient representation and a known bound $2^{\poly}$ on the operator norm.

\begin{corollary}[arithmetic of evaluable maps]\label{cor:evaluable}
Let $m\ge1$ be an integer with $\log m=\poly$.
\begin{enumerate}
\item Sums, composites, adjoints and matrix entries of evaluable maps are evaluable. If $\psi$ is evaluable and $\psi/m$ is a homomorphism, then $\psi/m$ is evaluable.
\item Equality of evaluable maps is decided in probabilistic polynomial time.
\item Let $\psi:V\to W$ be evaluable and have a polarized degree, and let $\dim V=\dim W$. A decomposed representation of $\psi$ is computed, and divisibility of $\psi$ by $m$ is decided, in probabilistic polynomial time.
\item For evaluable maps $\psi,\psi':E\to E'$ of curves that are given by their equations, $\deg\psi$, $\ip\psi{\psi'}$ and $\dd\psi$ are computed in probabilistic polynomial time.
\end{enumerate}
\end{corollary}
\begin{proof}
Take smooth levels $N$ of sufficient size that are prime to $m$ and to the integers $m_0$, and compute the maps on $N$-torsion. Adjoints are computed from the pairings, integers are determined by their classes modulo $N$, and equality is decided by Lemma~\ref{lem:norm}(c). For a map of polarized degree $n$ that induces $\beta$, interpolate $(n,\beta)$ to obtain a decomposed representation, and $(n/m^2,\beta/m)$ to decide divisibility. The representation gives $\dd\psi$.
\end{proof}

\subsection{Splitting and pushforward}\label{sec:S-pushout}

The interpolation algorithm requires both the source and the target. By the next lemma we can compute a theta model of a ppav $V$ from a map of $V$ into a given ppav, if the polarized degree of this map is a smooth level or its square.\keeplead

\begin{lemma}[splitting off a factor]\label{lem:split}
Let $\iota:V\to U$ have polarized degree $N$ prime to $p$.
\begin{enumerate}
\item Let $H\subset U[N]$ be maximal isotropic with $H\supseteq\iota(V[N])$, and let $\varphi:U\to U/H$ be the quotient. Then $U/H\cong V\times V'$ for a ppav $V'$, and the first component of $\varphi$ is $\iota^\dagger$.
\item Let $N$ be a smooth level or the square of a smooth level, let $U$ and $V_0$ be given, and let $\psi_0:V_0\to V$ be an $n_0$-isogeny with $n_0$ prime to $N$. Suppose that $\iota\psi_0$ is evaluable and that its values on $V_0[r]$ are known for the prime powers $r\parallel N$. Then a theta model of $V$ and a decomposed representation of $\iota^\dagger$ are computed in probabilistic polynomial time, and $\psi_0$ is evaluable.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The map $\varphi\iota$ vanishes on $V[N]$, so $\iota_1=\varphi\iota/N$ is a homomorphism, of polarized degree $1$. Hence $\iota_1\iota_1^\dagger$ is a self-adjoint idempotent, and $V$ is a factor of $U/H$. The first component of $\varphi$ is $\iota_1^\dagger\varphi=\iota^\dagger\varphi^\dagger\varphi/N=\iota^\dagger$.

(b) The group $\iota(V[N])=\iota\psi_0(V_0[N])$ is known, and it is isotropic because $e_N(\iota P,\iota Q)=e_N(P,NQ)=1$. An isotropic group and a point of its annihilator generate an isotropic group. So a search in the lists of the groups $U[r]$ (Theorem~\ref{thm:ppav}(b)) extends $\iota(V[N])$ to $H$, and we apply Lemma~\ref{lem:models}(b) and~(c). Among the decompositions $U/H\cong V_1\times V_2$ with $\dim V_1=\dim V_0$, the decomposition of (a) is the one in which the second component of $\varphi\iota\psi_0$ is zero. Finally $\psi_0=\iota^\dagger(\iota\psi_0)/N$.
\end{proof}

\begin{corollary}[splitting and pushforward]\label{cor:pushout}
Let $n_1,n_2\ge1$ be coprime integers.
\begin{enumerate}
\item An $n_1n_2$-isogeny $\psi:V\to W$ factors as $\psi=\psi_2\psi_1$ with $n_i$-isogenies $\psi_1:V\to V_1$ and $\psi_2:V_1\to W$, uniquely up to an isomorphism of $V_1$, and $\ker\psi_1=(\ker\psi)[n_1]$ as group schemes.
\item For $n_i$-isogenies $\psi_i:V\to V_i$ there are an $n_2$-isogeny $\psi_2':V_1\to W$ and an $n_1$-isogeny $\psi_1':V_2\to W$ with $\psi_2'\psi_1=\psi_1'\psi_2$, uniquely up to an isomorphism of $W$, and $\ker\psi_2'\psi_1=\ker\psi_1+\ker\psi_2$.
\item If $\psi$ in \textup{(a)} is evaluable, or $\psi_1,\psi_2$ in \textup{(b)} are evaluable, then, given $n_1$ and $n_2$, a theta model of $V_1$ (respectively $W$) and decomposed representations of $\psi_1,\psi_2$ (respectively $\psi'_1,\psi'_2$) are computed in probabilistic polynomial time.
\item If $\dim V=1$, the pairs $\psi_1,\psi_2$ in \textup{(a)} (respectively $\psi'_1,\psi'_2$ in \textup{(b)}) for which $V_1$ (respectively $W$) is a curve $Z$ in canonical form make up one orbit of $\Aut Z$. Under the hypothesis of \textup{(c)}, for curves that are given by their equations, the sorted list of their matrices at a given smooth level is computed in probabilistic polynomial time.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $\psi_1$ be the quotient by the group scheme $(\ker\psi)[n_1]$, and write $\psi=\psi_2\psi_1$. The kernel of $\psi_i$ is annihilated by $n_i$. It remains to define a principal polarization on $V_1$. Put
\[\lambda=\psi_2^*\lambda_W/n_2=n_1(\psi_1^{-1})^*\lambda_V\in\Hom(V_1,V_1^\vee)\otimes\Q .\]
Both $n_2\lambda$ and $n_1\lambda=(n_1\psi_1^{-1})^*\lambda_V$ are pullbacks of polarizations. Hence $\lambda$, an integer combination of them, is integral and comes from a line bundle, which is ample. In the same way $n_1\lambda^{-1}$ and $n_2\lambda^{-1}$ are integral, so $\lambda$ is principal. In any factorization $\ker\psi_1$ is the part of $\ker\psi$ that is annihilated by $n_1$, which gives uniqueness.

(b) The condition is equivalent to $\psi_2\psi_1^\dagger=\psi_1'^\dagger\psi_2'$, so (a) applies to $\psi_2\psi_1^\dagger$, with $n_1$ and $n_2$ exchanged. The kernel of $\psi_2'\psi_1$ contains $\ker\psi_1+\ker\psi_2$ and has the same order.

(c) By the proof of (b) it suffices to treat (a). Take a smooth level $N\ge n_1n_2$ prime to $n_1$ at which $\psi$ is known. Then $N=n_1m_1+n_2m_2$ with integers $m_i\ge0$. Let $a_i\in\Z^4$ be columns of squared length $m_i$ (Lemma~\ref{lem:squares}, or $a_i=0$). The map
\[\iota=(a_1\psi_1^\dagger,a_2\psi_2):V_1\to V^4\times W^4\]
has polarized degree $N$, and $\iota\psi_1=(n_1a_1,a_2\psi)$ is evaluable. Lemma~\ref{lem:split}(b) gives $V_1$ and $\psi_1$, and $\psi_2=\psi\psi_1^\dagger/n_1$. Apply Corollary~\ref{cor:evaluable}(c).

(d) Use the uniqueness in (a) and (b), and Lemma~\ref{lem:models}(a).
\end{proof}

\begin{remark}[dimensions]\label{rem:dimension}
For ppavs of dimension $g$, the interpolation algorithm and the algorithms of Corollaries~\ref{cor:evaluable} and~\ref{cor:pushout} compute with ppavs of dimension at most $8g$. The algorithms of Theorem~\ref{thm:ppav}, Corollary~\ref{cor:evaluable}(a), (b) and Lemma~\ref{lem:split}(b) evaluate their input maps, and otherwise they compute in the dimensions of the ppavs in their statements.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:interp} and Fact~\ref{fact:ppav}\textup{(d)}]
The inputs are evaluable, and decomposed representations are efficient representations. Uniqueness and Theorem~\ref{thm:interp}(a) are contained in Proposition~\ref{prop:interpolator}. Theorem~\ref{thm:interp}(b) is Corollary~\ref{cor:evaluable}, where $M(\psi)$ is read from the values at the canonical bases. Theorem~\ref{thm:interp}(c) and Fact~\ref{fact:ppav}(d) are contained in Corollary~\ref{cor:pushout}. An output of degree $n$ is interpolated once more at the level $\lev(2n+2)$, so that one polynomial in $\log p$ and $\log(2+n)$ bounds its length. Remark~\ref{rem:checked} applies.
\end{proof}

\subsection{Saturation}\label{sec:S-saturation}

We prove Lemma~\ref{lem:saturation}. Let $\OO'\subseteq\OO=\End(A)$ be the group generated by the endomorphisms of the input, and put $\ip M{M'}=\det(M+M')-\det M-\det M'$.\keeplead

\begin{algorithm}[saturation]\label{alg:cm}
\emph{Input:} $m$, $N$ and a list of matrices. \emph{Output:} a basis of $\OO$ or a failure symbol. A step whose input is not of the required form, or that exceeds its time bound, returns the failure symbol.
\begin{enumerate}[label=\arabic*.]
\item Compute a basis of $\OO'$, with its Gram matrix and its matrices at level $N$.
\item Replace $\OO'$ by $p^{-1}\OO'\cap\OO$ until it does not change.
\item Replace $\OO'$ by $m^{-1}\OO'\cap\OO$, applying Theorem~\ref{thm:interp}(a) to the $\beta/m$ of integral degree, where $\beta$ has coordinates in $[0,m)$ in a reduced basis of $\OO'$.
\item Compute a reduced basis of $\OO'$, with degrees $n_i$ and matrices $M_i$. Return the four endomorphisms in (ii) if the following conditions hold, and the failure symbol otherwise.
\begin{enumerate}[label=(\roman*)]
\item $N$ is a smooth level above $16p^2$, and the $n_i$ are integers in $[1,4p^2]$.
\item The algorithm of Theorem~\ref{thm:interp}(a) returns endomorphisms of $A$ for the four pairs $(n_i,M_i)$.
\item The integers of least absolute value in the classes $\ip{M_i}{M_j}$ modulo $N$ form a matrix of determinant $p^2$.
\end{enumerate}
\end{enumerate}
\end{algorithm}

\begin{proof}[Proof of Lemma~\ref{lem:saturation}]
Let the input of Algorithm~\ref{alg:cm} be as in the lemma. Each Las Vegas subroutine is repeated polynomially many times, so that all of them succeed with probability at least $2/3$.

\step{Step 1.} The scalar products of the generators have absolute value below $N/2$, so they are determined by the classes $\ip M{M'}$, and linear algebra over $\Z$ gives a basis of $\OO'$. The degree and the matrix of an element of $\OO'\otimes\Z[1/(mp)]$ are computed from its coordinates, and reduced bases from the Gram matrix.

\step{Step 2.} The ideal $\fP$ of Fact~\ref{fact:curves}(a) satisfies $\ip\fP\OO\subseteq p\Z$ by Proposition~\ref{prop:residues}(d). So $\OO'\cap\fP$ is the radical of $\ip\cdot\cdot$ modulo $p$ on $\OO'$, since an element of the radical has degree divisible by $p$. In the same way, by Proposition~\ref{prop:residues}(a), $\OO'\cap p\OO$ is the radical of $\ip\cdot\cdot/p$ modulo $p$ on $\OO'\cap\fP$. Thus $p^{-1}\OO'\cap\OO$ is computed by linear algebra. Each change divides $\det\OO'$, which is at most $N^4$ by Hadamard's inequality, by at least $p^2$. At the end $\OO/\OO'$ has no element of order $p$, so $m\OO\subseteq\OO'$.

\step{Step 3.} The product of the four degrees of a reduced basis of $\OO'$ is at most $4\det\OO'$ \cite[Proposition~1.6]{LLL}. So each degree is at most $4m^8p^2$, and $4\deg\beta\le2^8m^{10}p^2<N^2$ because $m^5<p$. If an endomorphism $\beta'$ has the degree and the matrix of $\beta/m$, then $m\beta'-\beta$ lies in $N\OO$ and has degree below $N^2$, so it is zero. Hence exactly the classes in $\OO/\OO'$ are accepted.

\step{Step 4.} A reduced basis of $\OO$ has degrees at most $4p^2$ and satisfies the three conditions.

\step{Arbitrary input.} By (i) the algorithm in (ii) runs on a valid input, and it is Las Vegas. Four endomorphisms that it returns have scalar products of absolute value at most $8p^2<N/2$, so the integers in (iii) form their Gram matrix. If its determinant is $p^2$, they generate $\OO$ (Fact~\ref{fact:curves}(b)).
\end{proof}
\section{All isogenies of prime degree}\label{sec:S-list}

We prove Theorem~\ref{thm:list}, as outlined in Section~\ref{sec:prime}. The curve $E$ is maximal. By Lemma~\ref{lem:standard} we may assume that $\ell>T$. Then $\ell$ is odd and prime to the level $N=N_*$, at which all matrices are taken.\keeplead

\begin{definition}[representative]\label{def:rep}
Let $E$ be a curve and $H\subset E$ a group of points of order below $p$. The \emph{representative} $\rep(H)$ is the least of the strings $(j(Z),M(\varphi))$, where $Z$ is the curve in canonical form that is isomorphic to $E/H$ and $\varphi:E\to Z$ runs over the separable isogenies with kernel $H$.
\end{definition}
For $E=A$ this is the string of $\psi_H$ (Definition~\ref{def:kets}) without the degree and $\kappa_Z$. By Theorem~\ref{thm:interp}, distinct subgroups of $E$ have distinct representatives, and $\abs H$ and $\rep(H)$ give an efficient representation of $\varphi$ in polynomial time. So it suffices to compute the representatives of the $\ell+1$ subgroups of order $\ell$, which is done by Lemmas~\ref{lem:subroutines} and~\ref{lem:dual}. All algorithms of this section verify their random choices and repeat Las Vegas subroutines until they succeed, and we bound their expected time.

\subsection{Sigma functions}\label{sec:steps-sigma}

On torsion points we take two identities of the Weierstrass sigma function as a definition.\keeplead

\begin{definition}[sigma function]\label{def:sigma}
A \emph{sigma function} on a cyclic group $G$ of odd order on a curve $E$ is an odd map $\sigma:G\to\Fbar$ that vanishes only at $0$ and satisfies, for $P,P'\in G\setminus\{0\}$,
\begin{equation}\label{eq:steps-sigma}
\sigma(P+P')\,\sigma(P-P')=\sigma(P)^2\sigma(P')^2\bigl(\xc(P')-\xc(P)\bigr),\qquad\sigma(2P)=-2\yc(P)\,\sigma(P)^4.
\end{equation}
\end{definition}
For a generator $P$ of $G$, the identities \eqref{eq:steps-sigma} determine all $\sigma(cP)$ from $\sigma(P)$ and impose one equation on $\sigma(P)$. The following rational expressions occur.

\begin{definition}[values of division polynomials]\label{def:bracket}
Let $P$ be a point of odd order $n>1$ of a curve.
\begin{enumerate}
\item Define $b_c=b_c(P)$, $0<c<n$, and $a_P$ by
\[b_1=1,\quad b_{2c}=-2\yc(cP)\,b_c^4,\quad b_{2c+1}=b_c^2\,b_{c+1}^2\bigl(\xc(cP)-\xc((c+1)P)\bigr),\quad a_P=-\frac{b_{(n-1)/2}}{b_{(n+1)/2}}.\]
\item If $P=P_1+P_2$ with $P_1,P_2\ne0$ of coprime orders, write $P_i=c_iP$ with $0<c_i<n$ and put
\[[P_1,P_2]=\Bigl(a_P^{(c_1^2+c_2^2-1)/n}\,b_{c_1}(P)\,b_{c_2}(P)\Bigr)^{-1}.\]
\end{enumerate}
\end{definition}
All $b_c(P)$ are nonzero, and $(-1)^{c-1}b_c(P)$ is the value at $P$ of the $c$-th division polynomial. In (b) we have $c_1c_2\equiv0$ and $c_1+c_2\equiv1$ modulo $n$, so the exponent is an integer. The $c_i$ depend only on the two orders, and $c_i<n-1$ because $c_i$ is not prime to $n$.

\begin{definition}[straight-line program]\label{def:slp}
A \emph{straight-line program} is a fixed sequence of additions, subtractions, multiplications and divisions, applied to inputs, constants and earlier results. It is \emph{defined} at an input if all its divisions are by nonzero elements.
\end{definition}

\begin{lemma}[multiples of a point]\label{lem:binary}
Let $n$ be odd and $0<c<n-1$. There is a straight-line program of length $O(\log n)$, depending only on $c$, that computes $(cP,b_c(P),(c+1)P,b_{c+1}(P))$ from the equation of a curve and the coordinates of a point $P$. It is defined at all points $P$ of order $n$.
\end{lemma}
\begin{proof}
The tuple for $c'=1$ is obtained by one doubling. The tuple for $c'$ gives the tuple for $2c'$ or $2c'+1$ by one doubling, one addition of $c'P$ and $(c'+1)P$, and the recursion for $b_c$. Use induction on the binary expansion of $c$. All multiples $c''P$ that occur have $0<c''<n$, so the chord and tangent formulas have nonzero denominators.
\end{proof}

We construct sigma functions from the theta group, for any odd order because the orders $\ell^2$ and $\ell r$ occur below. For a finite set $H$ of points, $(H)$ denotes the sum of its elements as a divisor. On a curve, the function $t=-\xc/\yc$ is a local parameter at $0$, with $\xc=t^{-2}+\cdots$, $\yc=-t^{-3}+\cdots$ and $\dd\xc/2\yc=(1+\cdots)\,\dd t$.

\begin{definition}[sigma function of a complement]\label{def:sigmaH}
Let $\varphi:E\to E_\infty$ be an isogeny of curves, of odd degree $n>1$ prime to $p$ and with cyclic kernel $H_\infty$. Put $G=\varphi(E[n])$ and $t'=t\circ\varphi$. For $S\in E[n]$ let $g_S$ be the function of Lemma~\ref{lem:lifts} for the divisor $(H_\infty)$, so that $\dv g_S=(H_\infty-S)-(H_\infty)$. For a complement $H$ of $H_\infty$ in $E[n]$ define $\sigma_H:G\to\Fbar$ by
\[\sigma_H(\varphi S)=(t'g_S)(0),\qquad S\in H .\]
\end{definition}
The divisor $(H_\infty-S)-(H_\infty)$ is principal because $nS=0$, so $S$ has a lift. The map $\varphi$ restricts to a bijection $H\to G$. Every cyclic group of order $n$ on a curve $E_\infty$ occurs as $G$, for the dual of $E_\infty\to E_\infty/G$.

\begin{lemma}[existence and number of sigma functions]\label{lem:sigma}
Let $\varphi$, $n$, $G$ and $H$ be as in Definition~\ref{def:sigmaH}.
\begin{enumerate}
\item $\sigma_H$ is a sigma function on $G$, and $g_S(S')=\sigma_H(\varphi S+\varphi S')/\sigma_H(\varphi S')$ for $S,S'\in H$, $S'\ne0$.
\item If $P$ generates $G$, then $\sigma\mapsto\sigma(P)$ is a bijection from the sigma functions on $G$ to the $n$-th roots of $a_P$, and $\sigma(cP)=\sigma(P)^{c^2}b_c(P)$ for $0<c<n$.
\item If $P_1,P_2\ne0$ have coprime orders and $P_1+P_2$ generates $G$, then $\sigma(P_1+P_2)=\sigma(P_1)\,\sigma(P_2)\,[P_1,P_2]$ for every sigma function $\sigma$ on $G$.
\end{enumerate}
\end{lemma}
By (b), the map $c\mapsto\sigma(cP)$ is an elliptic divisibility sequence of period $n$, and $(P,-\sigma(P))$ is a canonical cubical point of $n$-torsion \cite[Sections~4.9.3 and~6.2.2]{RobC}.
\begin{proof}
(a) Write $\sigma,\xc,\yc$ for $\sigma_H\circ\varphi$, $\xc\circ\varphi$, $\yc\circ\varphi$, and let $S,S'\in H\setminus\{0\}$. The function $g_S$ has a simple pole at $0$, so $\sigma(S)\ne0$. With $\rs F=F\circ(-1)$, the relations $\ru_{-S}=\rs\ru_S\rs^{-1}$ and $\ru_{S+S'}=\ru_{S'}\ru_S$ of Lemma~\ref{lem:lifts} read
\[g_{-S}(R)=g_S(-R),\qquad g_{S+S'}(R)=g_{S'}(R)\,g_S(R+S').\]
By the first, $\sigma$ is odd. Multiplying the second by $t'$ and putting $R=0$, we get $\sigma(S+S')=\sigma(S')\,g_S(S')$. Next,
\[g_S\,g_{-S}=\sigma(S)^2\bigl(\xc(S)-\xc\bigr),\]
since both sides have the same divisor and the leading term $-\sigma(S)^2t'^{-2}$ at $0$. The value at $S'$ is the first identity of \eqref{eq:steps-sigma}. For the second, evaluate at $S+R$ and compare the terms of first order in $t'(R)$. On the left, $g_S(S)=\sigma(2S)/\sigma(S)$ and $g_{-S}(S+R)=1/g_S(R)=t'/\sigma(S)+\cdots$. On the right, $\xc(S+R)=\xc(S)+2\yc(S)t'+\cdots$, because $\dd\xc/2\yc$ is invariant under translations.

(b) The formula follows from \eqref{eq:steps-sigma} by induction on $c$. Applied to both sides of $\sigma(\frac{n+1}2P)=-\sigma(\frac{n-1}2P)$, it gives $\sigma(P)^n=a_P$. A sigma function exists by (a), and its product with $cP\mapsto\lambda^{c^2}$ is again one if $\lambda^n=1$. So every root occurs.

(c) Put $P=P_1+P_2$. By (b), $\sigma(P_1)\sigma(P_2)/\sigma(P)=\sigma(P)^{c_1^2+c_2^2-1}b_{c_1}b_{c_2}$ and $\sigma(P)^n=a_P$.
\end{proof}

\subsection{The sum formula}\label{sec:steps-sum}

For $n=\ell$ the complements of $H_\infty$ are the subgroups of order $\ell$ of $E$ other than $H_\infty$.\keeplead

\begin{proposition}[sum formula]\label{prop:sum}
Let $\varphi$, $G$ and $H$ be as in Definition~\ref{def:sigmaH}, with $n=\ell$ an odd prime. Let $\zeta\in\Fbar$ be a primitive $\ell$-th root of unity, and put $F_H=\sum_{S\in H}g_S$.
\begin{enumerate}
\item Let $S_0\in E[\ell]\setminus H_\infty$ and $P=\varphi S_0$. There is a generator $Q$ of $H_\infty$ such that the groups $H_j=\langle S_0+jQ\rangle$, $j\in\Z/\ell$, satisfy $\sigma_{H_j}(iP)=\zeta^{ji^2}\sigma_{H_0}(iP)$. Every sigma function $\sigma$ on $G$ equals $\sigma_H$ for exactly one $H$, and satisfies $\sigma(P)^q=\sigma(-pP)$.
\item Let $R\in E$ have odd order greater than $1$ and prime to $\ell$. Then $g_S(R)=\sigma_H(\varphi S)\,[\varphi S,\varphi R]$ for $S\in H\setminus\{0\}$, and $F_H(R)=1+\sum_{P\in G\setminus\{0\}}\sigma_H(P)\,[P,\varphi R]$.
\item The function $F=F_H$ has the divisor $(H)-(H_\infty)$. There are an equation $\yc'^2=\xc'^3+a'\xc'+b'$ of $E/H$ over $\F_q$ and an isogeny $\psi$ onto it with kernel $H$ such that, for $R,R'\notin E[\ell]$,
\begin{align*}
\xc'(\psi R)-\xc'(\psi R')&=\bigl(\xc(\varphi R)-\xc(\varphi R')\bigr)\,\frac{F(R+R')\,F(R-R')}{F(R)^2F(R')^2},&\yc'(\psi R)&=\yc(\varphi R)\,\frac{F(2R)}{F(R)^4},
\end{align*}
wherever the right sides are defined.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) For $Q\in H_\infty$ we have $g_Q=1$. So Lemma~\ref{lem:lifts}(a) gives $g_{S+2Q}=g_S(\,\cdot+Q)=\chi_S(Q)\,g_S$, where the scalar $\chi_S(Q)$ is the commutator of $\ru_Q$ and $\ru_S$ and is multiplicative in $S$ and $Q$. If $\chi_S=1$, then $g_S$ is the pullback of a function on $E_\infty$ with divisor $(-\varphi S)-(0)$, so $S\in H_\infty$. Hence $\chi_{S_0}(Q')=\zeta$ for some $Q'\in H_\infty$. With $Q=2Q'$ we get
\[g_{i(S_0+jQ)}=\chi_{iS_0}(ijQ')\,g_{iS_0}=\zeta^{ji^2}g_{iS_0}.\]
The $\sigma_{H_j}$ are distinct, and there are $\ell$ sigma functions on $G$ by Lemma~\ref{lem:sigma}(b). The last claim follows from Lemma~\ref{lem:lifts}(c), since $H$ is stable under Frobenius.

(b) We apply Lemma~\ref{lem:sigma}(a) to a cyclic group that contains both $\varphi S$ and $\varphi R$. Let $n'$ be the order of $R$ and $\psi:E'\to E$ the dual of $E\to E/\langle R\rangle$. The kernel of $\varphi\psi$ is cyclic of order $\ell n'$. Take $R'\in E'[n']$ with $\psi R'=R$, and for $S\in H$ let $S'\in E'[\ell]$ be its preimage. These points generate a complement $H'$ of $\ker\varphi\psi$. By Lemma~\ref{lem:lifts}(b), $g_{S'}=g_S\circ\psi$, so $\sigma_{H'}$ extends $\sigma_H$, and
\[g_S(R)=g_{S'}(R')=\sigma_{H'}(\varphi S+\varphi R)/\sigma_{H'}(\varphi R).\]
The claim follows from Lemma~\ref{lem:sigma}(c).

(c) The functions $g_S$, $S\in H$, are eigenvectors of $H_\infty$ for the distinct characters $\chi_S$, so $F\ne0$. The function $F=\sum_{S\in H}\ru_S1$ is even and fixed by the $\ru_S$, $S\in H$. So the effective divisor $\dv F+(H_\infty)$, of degree $\ell$, is stable under $H$ and under $-1$. Hence it is a coset $(R_0+H)$ with $R_0\in E[2]$. The points of the principal divisor $\dv F$ have sum $0$, so $R_0=\ell R_0=0$.

By Lemma~\ref{lem:lifts}(c), $F$ is defined over $\F_q$, and $\lambda=F(0)$ lies in $\F_q^\times$. Scale the equation of $E/H$ so that $-(\xc'/\yc')\circ\psi=\lambda t'+\cdots$. As functions of $R$, both sides of the first formula have the divisor $(H+R')+(H-R')-2(H)$ and the leading term $(\lambda t')^{-2}$ at $0$. Both sides of the second have the divisor $2^*(H)-4(H)$ and the leading term $-(\lambda t')^{-3}$.
\end{proof}
Over $\C$, $F_H$ is the quotient of the sigma functions of $E/H$ and $E_\infty$, suitably normalized, and (c) is the quotient of the identities \eqref{eq:steps-sigma} for the two curves. The proposition gives formulas for the isogenies $E_\infty\to E/H$ of degree $\ell^2$, as \cite{LR} does in theta coordinates. Compare also the radical isogenies of \cite{CDV,Dec}.

\subsection{Arithmetic modulo \texorpdfstring{$X^\ell-1$}{X\^{}l - 1}}\label{sec:steps-ring}

\begin{convention}\label{def:ring}
The following notation holds in the remaining statements of Section~\ref{sec:S-list}.
\begin{enumerate}
\item $\ell$ is a prime with $T<\ell<p$, $d$ is the order of $q$ modulo $\ell$, and $\epsilon=\pm1$ is the sign with $(-p)^d\equiv\epsilon\pmod\ell$.
\item $\cR=\F_q[X]/(X^\ell-1)$ and $\cR_{K'}=K'[X]/(X^\ell-1)$, where $K'$ is $\F_q$ or one of the fields $K_r$, with $q'$ elements.
\item $\be_1\in\cR$ is an idempotent with $\be_1(1)=0$ such that $K=\be_1\cR$ is a field, and $\zeta\in\Fbar$ is a primitive $\ell$-th root of unity with $\be_1(\zeta)=1$. We identify $K$ with $\F_q(\zeta)=\F_{q^d}$ by $a\mapsto a(\zeta)$. The \emph{values} of $a\in\cR_{K'}$ are the $a(\zeta^i)$, $i\in\Z/\ell$.
\item $\Delta\in K$ is $1$ if $\epsilon=1$ and a non-square if $\epsilon=-1$, so that $\sqrt\Delta^{\,q^d}=\epsilon\sqrt\Delta$. The algorithms in the lemmas after Lemma~\ref{lem:ring} are given $\be_1$ and $\Delta$.
\item The equation of a curve is written $\yc^2=f(\xc)$.
\end{enumerate}
\end{convention}
The integer $d$ divides $(\ell-1)/2$ because $q$ is a square. The ring $\cR$ is the product of $\F_q$ and of $(\ell-1)/d$ copies of $\F_{q^d}$, one for each orbit of multiplication by $q$ on $\F_\ell^\times$, and $K$ is one of these copies.

The ring $\cR_{K'}$ is a product of subfields of $\F_{q'^d}$, and an element is determined by its values. A product takes time $\softO(\ell)$ by Fact~\ref{fact:arith}. So does a substitution $X\mapsto X^c$ with $\ell\nmid c$, which amounts to sorting the coefficients by their new exponents. For $a\in\cR_{K'}$ we have $a^{q'^i}=a(X^{q'^i})$ and
\begin{equation}\label{eq:steps-coefficient}
\sum_{i\bmod\ell}\zeta^{ij}a(\zeta^i)=\ell\cdot(\text{coefficient of $X^{-j}$ in $a$}).
\end{equation}
Inverses, quadratic characters, roots and torsion points are obtained from exponents of the size of $q^d$. All exponents that occur are built from integers $\lfloor m^i/n\rfloor$ with $m=q'$ or $m=-p$, to which the next lemma applies.

\begin{lemma}[multiplication by a cofactor]\label{lem:cofactor}
Let $m\ne0$, $n\ge2$ and $i\ge0$ be integers, and let $R$ be an element of a commutative group, or of a commutative monoid if $m>0$, written additively. Then $\lfloor m^i/n\rfloor R$ is computed by $O(\log\abs m+\log n\log(i+2))$ additions or negations and $O(\log(i+2))$ multiplications by powers of $m$.
\end{lemma}
\begin{proof}
Write $m^i=nb_i+c_i$ with $0\le c_i<n$, so that $b_i=\lfloor m^i/n\rfloor$. From $m^{i+j}=nm^ib_j+c_j(nb_i+c_i)$ we get
\[b_{i+j}=m^ib_j+c_jb_i+\lfloor c_ic_j/n\rfloor .\]
Hence $b_{i+j}R$ is obtained from $b_iR$, $b_jR$ and $R$ by one multiplication by $m^i$ and two multiplications by integers less than $n$. Compute $b_1R$ directly, and apply the cases $j=i$ and $j=1$ along the binary expansion of the exponent.
\end{proof}
For the multiplicative monoid of $\cR_{K'}$, it follows that a power $a^{\lfloor q'^i/n\rfloor}$ with $i\le d$ and $\log n=\poly$ is computed in time $\softO(\ell)$.\keeplead

\begin{lemma}[inverses and a primitive idempotent]\label{lem:ring}
The following are computed in expected time $\softO(\ell)$.
\begin{enumerate}
\item Given $a\in\cR_{K'}$: the element whose values are $1/a(\zeta^i)$ where $a(\zeta^i)\ne0$, and $0$ elsewhere.
\item A pair $(\be_1,\Delta)$ with the properties in Convention~\ref{def:ring}\textup{(c)} and~\textup{(d)}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The element is $a^{q'^d-2}$. It equals $b^{(q'-1)q'}a^{q'-2}$ with $b=a^{\lfloor q'^{d-1}/(q'-1)\rfloor}$, because $b^{q'-1}=a^{q'^{d-1}-1}$.

(b) Start from the idempotent $\be=1-\ell^{-1}\sum_iX^i$, which vanishes only at $1$. Choose $a\in\cR$ uniformly at random and put $b=a^{\lfloor q^d/2\rfloor}$. The components of $b$ in the factors of $\be\cR$ are independent and lie in $\{0,\pm1\}$, and $\be(b^2+b)/2$ is the idempotent of the factors in which the component is $1$. Replace $\be$ by this idempotent unless it is zero. Two given factors both remain only if both components are $1$ or none is, which has probability less than $2/3$. So one factor remains after $O(\log\ell)$ repetitions on average. By \eqref{eq:steps-coefficient}, the constant coefficient of $\ell\be$ is the number of values of $\be$ that equal $1$, modulo $p>\ell$. We stop when it is $d$. If $\epsilon=-1$, choose $\Delta\in\be_1\cR$ uniformly at random until $\Delta^{\lfloor q^d/2\rfloor}=-\be_1$, which characterizes the non-squares.
\end{proof}

Let $E$ be a curve and put $n_0=(-p)^d-\epsilon$. Since $(-p)^d$ is the $q^d$-power Frobenius map,
\begin{equation}\label{eq:steps-points}
E[n_0]=\{0\}\cup\{(a,b\sqrt\Delta)\in E:\ a,b\in K\}.
\end{equation}
If $n\in\{\ell,\ell^2\}$ divides $q^d-1=n_0(n_0+2\epsilon)$, then $2n$ divides $n_0$, because $2\ell\mid n_0$ and $\ell\nmid n_0+2\epsilon$. So a point of order $n$ is written as a pair $(a,b)\in K^2$.

\begin{lemma}[roots and torsion points]\label{lem:roots}
The following are computed in expected time $\softO(\ell)$.
\begin{enumerate}
\item Given a square in $K^\times$: a square root.
\item If $\ell^2\nmid q^d-1$, given an $\ell$-th power in $K^\times$: an $\ell$-th root.
\item Given a curve $E$ and $n\in\{\ell,\ell^2\}$ with $n\mid q^d-1$: a uniformly random point of order $n$ of $E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Following \cite{DoS}, we reduce to a square root in $\F_q$. Let $a=b^2\ne0$, choose $c\in K$ uniformly at random, and put $v_i=\sum_{j<i}c^{q^j}a^{\lfloor q^j/2\rfloor}$. Then
\[v_ib=\sum_{j<i}(cb)^{q^j},\qquad v_{i+j}=v_i+a^{\lfloor q^i/2\rfloor}v_j^{q^i}.\]
By the second formula, $v_d$ is computed in time $\softO(\ell)$. By the first, $\lambda=v_db$ is the trace of $cb$, which is uniform in $\F_q$. The constant coefficient of $v_d^2a=\lambda^2\be_1$ is $\lambda^2d/\ell$. If $\lambda\ne0$, a square root in $\F_q$ gives $\pm\lambda$, and $b=\lambda/v_d$.

(b) Write $(q^d-1)/\ell=\ell b_1+b_0$ with $0<b_0<\ell$, so that $b_1=\lfloor q^d/\ell^2\rfloor$. Take $0<c<\ell$ with $cb_0\equiv-1\pmod\ell$. An $\ell$-th power $a$ satisfies $a^{\ell b_1+b_0}=1$, so $(a^{b_1})^c\,a^{(1+cb_0)/\ell}$ is an $\ell$-th root of $a$.

(c) A sum of two points of \eqref{eq:steps-points} takes $O(1)$ operations in $K$, and multiplication by $(-p)^i$ is the map
\[(a,b\sqrt\Delta)\ \mapsto\ \bigl(a^{q^i},\ b^{q^i}\Delta^{\lfloor q^i/2\rfloor}\sqrt\Delta\bigr).\]
Choose $a\in K$ uniformly at random until $f(a)/\Delta$ is a nonzero square, which has probability $(n_0^2-4)/(2q^d)>1/4$, and let $b$ be a square root with a random sign. This point is uniform in $E[n_0]\setminus E[2]$. Multiply it by $n_0/n=\lfloor(-p)^d/n\rfloor+(1-\epsilon)/2$, using Lemma~\ref{lem:cofactor}. This multiplication maps $E[n_0]$ onto $E[n]$ and $E[2]$ to $0$, so all nonzero points of $E[n]$ are equally likely. Repeat until the result has order $n$.
\end{proof}

A sigma function on a group of order $\ell$ is given by an $\ell$-th root, and Lemma~\ref{lem:roots}(b) applies only if $\ell^2\nmid q^d-1$. If $\ell^2\mid q^d-1$, the root is a rational expression in a point of order $\ell^2$. We therefore put
\begin{equation}\label{eq:steps-order}
n=\begin{cases}\ell^2&\text{if }\ell^2\mid q^d-1,\\\ell&\text{otherwise,}\end{cases}\qquad P=(n/\ell)\tilde P\quad\text{for }\tilde P\in E[n],
\end{equation}
and likewise $P_i=(n/\ell)\tilde P_i$.

\begin{lemma}[computation of a sigma function]\label{lem:scale}
Let $E$ be a curve and $\tilde P\in E$ a point of order $n$, with $n$ and $P$ as in \eqref{eq:steps-order}. For every sigma function $\sigma$ on $\langle P\rangle$ the quotient $\sigma(P)/\yc(P)$ lies in $K$, and one such quotient is computed from $E$ and $\tilde P$ in expected time $\softO(\ell)$.
\end{lemma}
\begin{proof}
The $q^d$-th power of the quotient is $\sigma(\epsilon P)/\yc(\epsilon P)$ by Proposition~\ref{prop:sum}(a), and $\sigma$ and $\yc$ are odd. This proves the first claim. For the second we use Lemmas~\ref{lem:binary} and~\ref{lem:sigma}(b) over $K(\sqrt\Delta)$, where an operation takes $O(1)$ operations in $K$.
\begin{itemize}
\item If $n=\ell$, every $\ell$-th root of $a_P/\yc(P)^\ell$ is such a quotient, and Lemma~\ref{lem:roots}(b) gives one.
\item If $n=\ell^2$, restrict a sigma function on $\langle\tilde P\rangle$ to $\langle P\rangle$. Its value at $P=\ell\tilde P$ is $a_{\tilde P}\,b_\ell(\tilde P)$.\qedhere
\end{itemize}
\end{proof}

\subsection{Sums over the multiples of a point}\label{sec:steps-multiples}

\begin{lemma}[sums over all multiples of a point]\label{lem:multiples}
Let $P$ be a point of order $\ell$ of a curve and $\sigma$ a sigma function on $\langle P\rangle$, given by the elements $\xc(P)$, $\yc(P)/\sqrt\Delta$ and $\sigma(P)/\yc(P)$ of $K$.
Let a straight-line program of polynomial length, with constants in $K'$, be defined at the inputs $(\xc(iP),\yc(iP),\sigma(iP))$ for all $i\in\F_\ell^\times$, with outputs $h(i)$. Then the $\ell$ sums $\sum_{i\ne0}\zeta^{ji^2}h(i)$, $j\in\Z/\ell$, lie in $K'$ and are computed in expected time $\softO(\ell)$.
\end{lemma}
\begin{proof}
Raising to the power $q$ maps $\zeta^{i^2}$ to $\zeta^{(pi)^2}$, and the values of $\xc,\yc,\sigma$ at $iP$ to their values at $-piP$. Let $\cT\subset\F_\ell^\times$ be stable under multiplication by $-1$ and by $p$. It follows that there is a triple $\bv_\cT=(\be,\bx,\bs)\in\cR^3$ with the values
\[\bv_\cT(\zeta^{i^2})=\bigl(1,\ \xc(iP),\ \sigma(iP)/\yc(iP)\bigr)\quad\text{for }i\in\cT,\qquad\bv_\cT(\zeta^{i'})=0\quad\text{if }i'\notin\{i^2:i\in\cT\}.\]

\step{Step 1: evaluation at all $i\in\cT$, given $\bv_\cT$.} The algebra $\be\cR_{K'}[\by]/(\by^2-f(\bx))$ has the unit $\be$, and its homomorphisms over $K'$ to $\Fbar$ are the maps $X\mapsto\zeta^{i^2}$, $\by\mapsto\yc(iP)$ for $i\in\cT$. Evaluate the straight-line program at $(\bx,\by,\bs\by)$ in this algebra. The inverse of $\mathbf h_0+\mathbf h_1\by$ is $(\mathbf h_0-\mathbf h_1\by)/(\mathbf h_0^2-\mathbf h_1^2f(\bx))$, which is computed by Lemma~\ref{lem:ring}(a). The output $\mathbf h_0+\mathbf h_1\by$ has the image $h(i)$ under the $i$-th homomorphism, so $2\mathbf h_0(\zeta^{i^2})=h(i)+h(-i)$. By \eqref{eq:steps-coefficient},
\begin{equation}\label{eq:steps-sum}
\sum_{i\in\cT}\zeta^{ji^2}h(i)=2\ell\cdot(\text{coefficient of $X^{-j}$ in $\mathbf h_0$})\qquad\text{for all }j\in\Z/\ell.
\end{equation}

\step{Step 2: from $\bv_\cT$ to $\bv_{c\cT}$, for $0<c<\ell-1$.} By Lemmas~\ref{lem:binary} and~\ref{lem:sigma}(b), a straight-line program, with the coefficients of $f$ as constants, computes $\xc(ciP)$ and $\sigma(ciP)/\yc(ciP)$ from the $i$-th input. Step~1 gives the triple with these values at $\zeta^{i^2}$, and the substitution $X\mapsto X^{1/c^2}$ maps it to $\bv_{c\cT}$.

\step{Step 3: the case $\cT=\F_\ell^\times$.} The group $\cT_1$ generated by $-1$ and $p$ has order $2d$, and $\bv_{\cT_1}=(1,\xc(P),\sigma(P)/\yc(P))\in K^3$. Let $\gamma$ generate $\F_\ell^\times$; it is found by listing the powers of random elements. Put $\cT_j=\bigcup_{i<j}\gamma^i\cT_1$. For $j,j'\ge1$ with $j+j'\le(\ell-1)/2d$ we have $\gamma^j\ne-1$, and $\cT_{j+j'}$ is the disjoint union of $\cT_j$ and $\gamma^j\cT_{j'}$. Hence
\[\bv_{\cT_{j+j'}}=\bv_{\cT_j}+\bv_{\gamma^j\cT_{j'}},\]
and $O(\log\ell)$ applications of Step~2 give the triple for $\cT_{(\ell-1)/2d}=\F_\ell^\times$. With \eqref{eq:steps-sum} this proves the lemma.
\end{proof}

\subsection{The algorithm}\label{sec:steps-proof}

\begin{lemma}[representatives from a torsion point]\label{lem:subroutines}
Let $\tilde P$ be a point of order $n$ of a curve $E_\infty$, with $n$ and $P$ as in \eqref{eq:steps-order}. The following are computed in expected time $\softO(\ell)$.
\begin{enumerate}
\item Given $\tilde P$: the string $\rep(\langle P\rangle)$.
\item Given $\tilde P$ and $M(\varphi)$, where $\varphi:E\to E_\infty$ is an isogeny of curves of degree $\ell$ with $\varphi(E[\ell])=\langle P\rangle$: the sequence $\rep(H_0),\dots,\rep(H_{\ell-1})$, where $H_j=\langle S_0+jQ\rangle$ for some generator $Q$ of $\ker\varphi$ and some $S_0\in E[\ell]\setminus\ker\varphi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take $\sigma$ from Lemma~\ref{lem:scale}. For each prime $r\mid N$ let $(R_1,R_2)$ be the canonical basis of $E_\infty[r]$, put $R_3=R_1+R_2$, and let $K'=K_r$, which contains the coordinates of these points.

\step{Three points in case \textup{(a)}.} V\'elu's isogeny \cite{Vel} from $E_\infty$ onto an equation $\yc'^2=\xc'^3+a'\xc'+b'$ of $E_\infty/\langle P\rangle$ maps $R$ to the point
\[\Bigl(\xc(R)+\sum_{i\ne0}\bigl(\xc(R+iP)-\xc(iP)\bigr),\ \ \yc(R)+\sum_{i\ne0}\yc(R+iP)\Bigr).\]
Lemma~\ref{lem:multiples} with $j=0$ gives the images of $R_1,R_2,R_3$.

\step{Three points in case \textup{(b)}.} Let $H_0$ be the subgroup with $\sigma=\sigma_{H_0}$, let $S_0\in H_0$ be the preimage of $P$, and take $Q$ from Proposition~\ref{prop:sum}(a). For $R\in E_\infty[r]\setminus\{0\}$ with preimage $R'\in E[r]$, parts (a) and (b) of that proposition give
\[F_{H_j}(R')=1+\sum_{i\ne0}\zeta^{ji^2}\sigma(iP)\,[iP,R].\]
The point $iP+R$ has order $\ell r$, so by Lemma~\ref{lem:binary} a straight-line program with constants in $K'$ computes $[iP,R]$ from the coordinates of $iP$. Lemma~\ref{lem:multiples} gives the values $F_{H_j}(R')$ for all $j$, and they are nonzero. Proposition~\ref{prop:sum}(c) then gives the $\yc$-coordinates of the images of $R'_1,R_2',R_3'$ on $E/H_j$ and the differences of their $\xc$-coordinates.

\step{Representatives.} Three points with distinct $\xc$-coordinates satisfy exactly one equation $\yc'^2=f_1(\xc')$ with $f_1$ monic and cubic, and a translation of $\xc'$ removes the term of degree $2$. This gives the images of $R_1,R_2$, or of $R'_1,R'_2$ in case (b), and the equation of the target, which has coefficients in $\F_q$ and does not depend on $r$. For each target, collect these data for all primes $r\mid N$. By Lemma~\ref{lem:standard} and the Chinese remainder theorem, the matrices of the images in the canonical bases, multiplied on the right by $M(\varphi)$ in case (b), and the representatives are computed in polynomial time for each target.
\end{proof}

\begin{lemma}[a generator of the dual kernel]\label{lem:dual}
Let $E$ be a curve. The representative $(j(E_\infty),M(\varphi))$ of some subgroup of order $\ell$ of $E$, with $\varphi:E\to E_\infty$, and a point $\tilde P\in E_\infty$ of order $n$ with $\varphi(E[\ell])=\langle P\rangle$ are computed in expected time $\softO(\ell)$, where $n$ and $P$ are as in \eqref{eq:steps-order}.
\end{lemma}
\begin{proof}
Choose $\tilde P_0\in E$ of order $n$ by Lemma~\ref{lem:roots}(c). Compute $\rep(\langle P_0\rangle)$ by Lemma~\ref{lem:subroutines}(a) and a decomposed representation of $\varphi$ by Proposition~\ref{prop:interpolator}. Choose $\tilde P_1\in E$ of order $n$ in the same way and put $\tilde P=\varphi\tilde P_1$, until $P=\varphi P_1$ is nonzero. This has probability $\ell/(\ell+1)$.

The representation is evaluated by polynomially many operations in a field that contains the coordinates of $\tilde P_1$ and $\F_{q^2}=\F_q(\sqrt\delta)$, $\delta\in\F_q$. If $d$ is even, then $\epsilon\equiv q^{d/2}\equiv-1\pmod\ell$ and $\delta$ is a square in $K$. If $d$ is odd, $\delta$ is not a square in $K$. So there are two cases.
\begin{itemize}
\item If $\epsilon=1$, we take the field $K(\sqrt\delta)$.
\item If $\epsilon=-1$, we take the field $K(\sqrt\Delta)$, where Lemma~\ref{lem:roots}(a) for $\delta$ or $\delta/\Delta$ gives $\sqrt\delta$.
\end{itemize}
In both cases an operation takes $O(1)$ operations in $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:list}]
Compute $(\be_1,\Delta)$ by Lemma~\ref{lem:ring}(b), and apply Lemmas~\ref{lem:dual} and~\ref{lem:subroutines}(b).
\end{proof}

\begin{remark}[computation on curves only]\label{rem:dimension-one}
The point $\tilde P$ can be found without the interpolation algorithm. Lemma~\ref{lem:subroutines}(b) for $\tilde P_0$ and $\varphi^\dagger$ gives the representatives of subgroups $H'_j=\langle S_0+jQ\rangle$ of $E_\infty$, where $Q$ generates $\ker\varphi^\dagger$. Take random points $\tilde P_1,\tilde P_2\in E_\infty$ of order $n$ and $\tilde P_3=\tilde P_1+\tilde P_2$. With probability $1-O(1/\ell)$, part (a) gives indices with $\langle P_i\rangle=H'_{j_i}$ and $j_1\ne j_2$. Writing $P_i=\lambda_i(S_0+j_iQ)$, we find $(j_3-j_1)\lambda_1+(j_3-j_2)\lambda_2=0$, so $\tilde P=(j_3-j_1)\tilde P_1+(j_3-j_2)\tilde P_2$ has the required property.
\end{remark}
\section{Theta functions of level 2}\label{sec:VS-theta}

Let $p$ be as in Definition~\ref{def:level}(b). Theorem~\ref{thm:V-level2} and Lemma~\ref{lem:V-string} are the precise form of Theorem~\ref{thm:V-present}. We prove them, and Proposition~\ref{cor:V-encoding} for moduli. Section~\ref{sec:V-tate} recalls the theory of affine theta coordinates \cite{Mum66,Mum67,Tata3,LR16}. We include proofs, because we need one normalization at all primes $r\ne p$ with its fields of definition. The following parts add the shift by $\xi$ (Section~\ref{sec:V-arrays}), the comparison of bases of Tate modules by affine coordinates (Section~\ref{sec:V-frames}), and a way to join the two chains of \cite[Section~4.3]{DLRW} that is correct on all inputs (Section~\ref{sec:V-interp}). The notation is that of Section~\ref{sec:S-lifts}.

\subsection{Statements}\label{sec:V-statements}

Let $\mathbf T_r$ be the $r$-adic Tate module of a ppav $V$, and $\bar x\in V$ the image of $x\in\mathbf T_r\otimes\Q$. The letter $\nu$ denotes a small power of an odd prime $r\nmid p-1$, and $N_1\le2^{\poly}$ a product of coprime numbers $\nu$. Each $x$ has affine theta coordinates, which depend on $x$ and not only on $\bar x$; they form a cubical point above $\bar x$. Informally, the strings of Definitions~\ref{def:V-array} and~\ref{def:V-frame} are the following.
\begin{itemize}
\item The \emph{base array} consists of the coordinates of $i\xi$, $0\le i\le3$, and the \emph{array} of $x$ of those of $x+i\xi$, $\abs i\le2$. An \emph{unnormalized array} has unknown factors $\alpha\alpha'^{\,i}$, and it refers only to $\bar x$.
\item The \emph{cubical net} of order $n=\nu$ or $2^k$ of a basis $(b_i)$ of $\mathbf T_r$ consists of its matrix for the Weil pairing and the arrays of the $b_i/n$ and $(b_i+b_{i'})/n$. Together with the basis modulo $\nu$ or $4$, it determines the basis modulo $\nu^2$ or $2^{2k-1}$.
\end{itemize}

\begin{definition}[encodings; compare {\cite[Definition~3.1]{CPW}}]\label{def:V-presented}
A ppav is \emph{encoded} by its base array and the cubical net of order $2^k$ of a symplectic basis of $\mathbf T_2$, to which matrices modulo powers of $2$ refer. Here $k=f$ unless $k$ is named. In the inputs and outputs of algorithms, a \emph{point} is an element of $2^{-f}\mathbf T_2$ or $\nu^{-1}\mathbf T_r$, encoded by its array, or of $V[p']$, encoded by an unnormalized array.
\end{definition}

\begin{theorem}[computing in level $2$]\label{thm:V-level2}
Let ppavs have dimension at most $8$, let ppavs and points be encoded, and let the points $\xi$ of the inputs be uniformly distributed and independent of each other and of the other data. Probabilistic polynomial-time algorithms compute the following, except with probability $\poly/p$.
\begin{enumerate}
\item \textup{Curves and points.}
\begin{enumerate}[label=\textup{(\roman*)}]
\item From the equation of a curve: cubical nets of symplectic bases, the \emph{canonical bases} of the orders $2^f$ and $\nu$, whose classes modulo $2^{2f-1}$ and $\nu^2$ depend only on the equation; unnormalized arrays from coordinates; the matrices of $\Fr$ and of isogenies of small degree.
\item From a curve: an isomorphism onto a curve in canonical form, by its matrix modulo $2^{2k-1}$ and by the coordinates of images, from unnormalized arrays.
\item Products and Frobenius conjugates of ppavs, and values of $\Fr$.
\item Unnormalized arrays of sums, and integer combinations of points $x_i$ from the $x_i$ and $x_i+x_{i'}$.
\end{enumerate}
\item \textup{Quotients.} Let $0\le j\le2k-3$, and let $H\subset V[2^jN_1^2]$ be maximal isotropic. Let $H[2^j]$ be $H_0$ or, for even $j$, $H_0+(H_0^\perp\cap V[2^{j/2}])$, with $H_0$ free over $\Z/2^j$. For $\nu\parallel N_1$ let $x_i\in\nu^{-1}\mathbf T_r$ be such that the $\overline{x_i/\nu}$ and their annihilator in $V[\nu]$ generate $H[\nu^2]$. From coordinates of $H_0$ and the points $x_i$, $x_i+x_{i'}$: the quotient $\varphi:V\to V/H$, its matrix modulo $2^{2k-1}$, and its values at points of order prime to $N_1$.
\item \textup{Factors.} From $V=V_1\times V_2$ and $V_1[4]$: the factors, the matrix of the identity modulo $2^{2k-1}$, unnormalized arrays of $x_1,x_2$ from that of $(x_1,x_2)$, and $x_1$ from $(x_1,x_2)$ and the point $x_2$ of the computed factor. From $V$ alone: the groups $E[4]$ for all curves $E$ that are factors of $V$.
\item \textup{Interpolation.} Let $\Phi:U\to\tilde U$ be a $4^jN_1^2$-isogeny, where $2\le j\le2k-3$ and $(\ker\Phi)[4^j]$ is free over $\Z/4^j$. From its matrix modulo $2^{j+2}$ and points $x_i$, $x_i+x_{i'}$ as in \textup{(b)} for $\ker\Phi$: its matrix modulo $2^{2k-1}$ and its values at points of order prime to $N_1$.
\item \textup{Interpolation on curves.} From the equations of curves $E,E'$, a modulus $N$, $0\le n<N^2/16$ and $M\in M_2(\Z/N)$: whether some $\psi:E\to E'$ has degree $n$ and matrix $M$, and then $\dd\psi$, the matrices of $\psi$ modulo $2^{2f-1}$ and $\nu^2$, and its values on $E[p']$.
\end{enumerate}
The ppavs, bases and matrices that are computed do not depend on the points $\xi$. The points $\xi$ of the outputs are uniformly distributed and independent of each other, and in \textup{(d)} the values are encoded for $2\xi$, where $\xi$ is the auxiliary point of $\tilde U$.
\end{theorem}
The canonical basis of $E[2^jN_1^2]$ is that of order $2^f$ at $2$ and that of order $\nu\parallel N_1$ at $r$.

\begin{lemma}[unique encoding of an isogeny]\label{lem:V-string}
Let $\Phi:V'\to W$ be a $p$-isogeny from a product of curves with equations, $(e_i,e'_i)$ the canonical basis of $\mathbf T_2(V')$, $k=\lceil f/2\rceil+1$ and $\xi_1,\dots,\xi_4\in V'[p']$. The unique encoding $\desc(\Phi)$ of Definition~\ref{def:V-string} has the following properties, with algorithms as in Theorem~\ref{thm:V-level2}.
\begin{enumerate}
\item It depends only on $\ker\Phi$ and the $\xi_i$.
\item It is computed from $W$, the matrix of $\Phi$ modulo $4^k$, the points $\Phi\xi_i$, and the cubical nets of the orders $\nu\parallel c_0$ of the images of the canonical bases.
\item If $\xi_i$ is uniformly distributed, it gives these cubical nets and the encoding of $W$ with this $k$ and the basis $(\Phi e_i,\Phi e'_i/p)$, for $\xi=2\Phi\xi_i$.
\end{enumerate}
\end{lemma}

\subsection{Algebraic theta functions}\label{sec:V-tate}

For a ppav $V$ of dimension $g$ put $\mathbf T=\varprojlim_{p\nmid n}V[n]=\prod_r\mathbf T_r$ and $\mathbf V=\mathbf T\otimes\Q$, the prime-to-$p$ Tate module and the rational Tate module. In this section $x,y,z,u$ are elements of $\mathbf V$, and $\bar x$ is the image of $x$ in $\mathbf V/\mathbf T=V(\Fbar)$. Let $e_\infty$ be the Weil pairing on $\mathbf V$, the alternating bilinear map with $e_\infty(x,z)=e_n(\bar x,\overline{z/n})$ for $x\in\frac1n\mathbf T$ and $z\in\mathbf T$ (Fact~\ref{fact:ppav}(b)). Components at different primes are orthogonal. Let $\cM_V=\mathcal O_V(2\Xi)$ be the totally symmetric line bundle of level $2$. As for \eqref{eq:tools-LV}, it is defined over $\F_q$, and $\psi^*\cM_W\cong\cM_V^n$ for an $n$-isogeny $\psi:V\to W$. We fix a rigidification, that is, a basis over $\F_q$ of the fiber of $\cM_V$ at $0$, which fixes these isomorphisms. On functions $\vartheta:\mathbf V\to\Fbar$ define the Heisenberg operators
\[(\ru^{(n)}_y\vartheta)(x)=e_\infty(x,y)^n\,\vartheta(x+y),\qquad\ru_y=\ru^{(1)}_y,\qquad\text{so that}\qquad\ru_y\ru_z=e_\infty(y,z)\,\ru_{y+z}.\]

\begin{proposition}[theta functions]\label{prop:V-theta}
For all ppavs $V$ and $n\ge1$ prime to $p$ there are linear maps $F\mapsto\vartheta_F$ from $\Hz(\cM_V^n)$ to the functions on $\mathbf V$, compatible with products of sections and of ppavs, with the following properties.
\begin{enumerate}
\item For each $x$, the map $F\mapsto\vartheta_F(x)$ is the value at $\bar x$ in a basis of the fiber of $\cM_V^n$.
\item $\vartheta_{\psi^*F}=\vartheta_F\circ\psi$ for isogenies $\psi$ whose polarized degree is prime to $p$.
\item For $y\in\frac1{2n}\mathbf T$ the operator $\ru_y^{(n)}$ acts on the $\vartheta_F$ as a lift of $\bar y$, and as the identity if $y\in\mathbf T$.
\item $\vartheta_F(x)^p=\vartheta_{F^{(p)}}(\Fr x)$ for the conjugate section $F^{(p)}$ on $V^{(p)}$. If $F$ is defined over $\F_q$, then $\vartheta_F(x)^q=\vartheta_F(-px)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\step{Step 1: lifts.} Let $\cM$ be a power of $\mathcal O_V(\Xi)$, and let $\Hz_\infty$ be the union of the spaces $\Hz(a^*\cM)$, $p\nmid a$, under pullback. If $ay\in\mathbf T$, then $\overline{y/a}\in V[a^2]$ has a lift to $a^*\cM$ by Fact~\ref{fact:theta}(b). By Lemma~\ref{lem:descent}(b), the lifts for the multiples of $a$ extend it. This defines \emph{lifts of $y$} on $\Hz_\infty$, which are unique up to a scalar, and in the same way an operator $\rs$ above $-1$. For a lift $\mathrm l$ of $y/2$, the operator $\mathrm l'=\rs\mathrm l^{-1}\rs^{-1}$ is a lift of $y/2$. The product $U_y=\mathrm l\mathrm l'$ depends only on $y$, and $\rs U_y\rs^{-1}=\mathrm l'^{-1}\mathrm l^{-1}=U_y^{-1}$ because $\rs^2$ is a scalar.

\step{Step 2: the functions.} Put $\vartheta_F(x)=(U_xF)(0)$. This is (a). Pullback, tensor products and conjugation of the coefficients map lifts to lifts and $\rs$ to a multiple of $\rs$, so they respect the $U_y$. This gives the compatibilities, (b) and (d), since the composite of two maps $\Fr$ is $-p$.

\step{Step 3: part \textup{(c)}.} Let $\cM=\cM_V^n$. By Fact~\ref{fact:theta}(c), the commutator of lifts of $x$ and $y$ is $e_{2na^2}(\overline{x/a},\overline{y/a})=e_\infty(x,y)^{2n}$. For lifts $\mathrm l_1,\mathrm l_2$ of $x/2,y/2$ we get
\[U_xU_y=\mathrm l_1\mathrm l'_1\mathrm l_2\mathrm l'_2=e_\infty(x/2,y)^{2n}\,\mathrm l_1\mathrm l_2\mathrm l'_2\mathrm l'_1=e_\infty(x,y)^n\,U_{x+y},\]
so $\vartheta_{U_yF}=\ru^{(n)}_y\vartheta_F$. Let $y\in\mathbf T$. The lift of $y$ that fixes $\Hz(\cM)$ is symmetric by Lemma~\ref{lem:descent}(b), and two symmetric lifts differ by a sign. The sign for $\cM_V^n$ is the $2n$-th power of the sign for $\mathcal O_V(\Xi)$.
\end{proof}
Extend the choices of Convention~\ref{conv:choices} to primitive roots of unity with $\zeta_{r^{i+1}}^r=\zeta_{r^i}$, and define the alternating form $\mathrm b$ on $\mathbf T_r$ by $e_\infty(y/r^i,z)=\zeta_{r^i}^{\mathrm b(y,z)}$. Only $\zeta_{2^{f+1}}\in\F_q$ and the $\zeta_\nu$ are computed. Products and quotients of vectors are entrywise, the $\epsilon_i$ are the unit vectors of $\F_2^g$, and $(\op Hv)_h=\sum_b(-1)^{h\cdot b}v_b$.

\begin{definition}[theta coordinates]\label{def:V-vector}
The \emph{theta coordinates} for a symplectic basis $(e_i,e'_i)$ of $\mathbf T_2$ are a family $\vartheta=(\vartheta_b)_{b\in\F_2^g}\ne0$ of functions $\vartheta_F$, with $F\in\Hz(\cM_V)$ defined over $\F_q$, such that $\ru_{e_i/2}\vartheta_b=(-1)^{b_i}\vartheta_b$ and $\ru_{e'_i/2}\vartheta_b=\vartheta_{b+\epsilon_i}$. Put $\tau_i=e_i/4$ and $\tau_a=\sum a_i\tau_i$, and define the \emph{bracket} $[x,y]=\op H(\vartheta(x)\,\vartheta(y))$.
\end{definition}
The $\vartheta_b$ are the theta coordinates of the symmetric theta structure of level $2$ that is induced by the points $\overline{e_i/4}$, $\overline{e'_i/4}$ \cite{Mum66}. Let $z\in\frac12\mathbf T$ have the component $\frac12\sum(a_ie_i+a'_ie'_i)$ at $2$. Since $e_\infty(e_i/2,e'_i/2)=\zeta_4$,
\begin{equation}\label{eq:V-period}
\vartheta(x+z)=e_\infty(z,x)\,(\ru_z\vartheta)(x),\qquad\ru_z\vartheta_b=\zeta_4^{\,a\cdot a'}(-1)^{a\cdot b}\,\vartheta_{b+a'} .
\end{equation}

\begin{lemma}[theta coordinates and isogenies]\label{lem:V-vector}
Let $(e_i,e'_i)$ be a symplectic basis of $\mathbf T_2$.
\begin{enumerate}
\item The theta coordinates exist, are unique up to a common scalar and depend only on the basis modulo $4$. The $\vartheta_b$ are even, linearly independent and without common zero. For another symplectic basis $(\tilde e_i,\tilde e'_i)$, a nonzero function $\prod_i(1+\ru_{\tilde e_i/2})\vartheta_b$ is the first of its theta coordinates.
\item Let $\varphi:V\to V'$ be the $2$-isogeny that vanishes on the $\overline{e_i/2}$, identify the two spaces $\mathbf V$ by $\varphi$, and let $\op H\vartheta'$ be the theta coordinates for $(e_i/2,e'_i)$, so that $\vartheta'$ are dual theta coordinates on $V'$. There is a constant $c'\ne0$ with
\[[x+y,x-y]=c'\,\vartheta'(x)\,\vartheta'(y),\qquad\vartheta'_h(x+\tau_i)=e_\infty(x,\tau_i)^{-2}\,\vartheta'_{h+\epsilon_i}(x).\]
\item The functions $x\mapsto(\ru_{\tau_a}\sum_b\vartheta_b)(2x)$, $a\in(\Z/4)^g$, define a theta model of $V'$. Its theta null point consists of the entries of the $\op H\vartheta(\tau_a)$, $a\in\{0,1\}^g$, and the translations by $\overline{e_i/8}$ and $\overline{e'_i/4}$ are the substitutions $\mathrm t_{\epsilon_i,0}$ and $\mathrm t_{0,-\epsilon_i}$.
\item Let $n$ be a power of an odd prime $r\ne p$ and $y\in\frac1n\mathbf T_r$. The group generated by $y$ and its annihilator in $\mathbf T$ is the Tate module of a ppav $V_y$ with the same $\mathbf V$ and $e_\infty$, and the theta coordinates for $(e_i,e'_i)$ on $V_y$ are $\sum_{i<n}\ru_{iy}\vartheta$.
\item Let $g=1$. The zeros of $\vartheta_0,\vartheta_1$ are points of order $4$. If $y\in\ell^{-1}\mathbf T_\ell\setminus\mathbf T_\ell$ for an odd prime $\ell$, the products $\prod_{i<\ell}\ru_{iy}\vartheta_b$ are the theta coordinates for $(e_1,e'_1/\ell)$ on $V/\langle\bar y\rangle$.
\end{enumerate}
\end{lemma}
The first identity in (b) is the duplication formula \cite[Theorem~3.1]{LR16}. Parts (d) and~(e) may be compared with \cite{LR} and \cite{CH}.
\begin{proof}
\step{\textup{(a)} The theta coordinates.} On $\Hz(\cM_V)$, which has dimension $2^g$, the operators $\ru_z$, $z\in\frac12\mathbf T$, act irreducibly (Fact~\ref{fact:theta}). They have the square $\ru_{2z}=1$ and depend only on $z$ modulo $2\mathbf T$. The $\ru_{e'_i/2}$ permute the $2^g$ common eigenspaces of the $\ru_{e_i/2}$ transitively, so these are lines. As $\ru_{-pz}=\ru_{-z}=\ru_z$, the lines are defined over $\F_q$, and $x\mapsto-x$ acts as a scalar. The divisors $\Xi_P+\Xi_{-P}$ have no common point. So $\vartheta(x)\ne0$ for all $x$, and $x=0$ shows that the scalar is $1$.

\step{\textup{(b)} Duplication.} On $V'$ the pairing is $e_\infty^2$, and the operators are the $\ru^{(2)}_z$. This gives the second formula, and $\ru^{(2)}_{e_i/2}$, $\ru^{(2)}_{e'_i/2}$ multiply $\vartheta'_h$ by $1$, $(-1)^{h_i}$. Both sides of the first formula are given by sections of $\cM_{V^2}^2$, by pullback under $\pi(x,y)=(x+y,x-y)$ and $\varphi\times\varphi$, and $\ru^{(2)}_{(z,z')}\pi^*=\pi^*(\ru_{z+z'}\otimes\ru_{z-z'})$. The commuting operators $\ru^{(2)}_{(z,0)}$ and $\ru^{(2)}_{(0,z)}$, $z\in\{e_i/2,e'_i/2\}$, lift generators of $V^2[2]$, which is maximal isotropic in $V^2[4]$. So their common eigenspaces are lines. They multiply the entry $h$ of both sides by $1$ and $(-1)^{h_i}$, and both entries are nonzero. The operator $\ru^{(2)}_{(\tau_i,\tau_i)}$ maps the entry $h$ to the entry $h+\epsilon_i$ on both sides, so the constant does not depend on $h$.

\step{\textup{(c)} The theta model of $V'$.} The map $\varphi^\dagger$ is $x\mapsto2x$, and $\varphi^{\dagger*}\cM_V\cong\cL_{V'}$. The lift $\ru^{(4)}_z$ to $\cL_{V'}$ maps $F(2x)$ to $(\ru_{2z}F)(2x)$. Apply Lemma~\ref{lem:criterion} to the lifts of the $\overline{e_i/8}$ and $\overline{e'_i/4}$, with $r=-1$ and $F_0=\sum_b\vartheta_b(2x)$. By \eqref{eq:V-period}, $\vartheta_b(\tau_{a+2h})=(-1)^{h\cdot b}\vartheta_b(\tau_a)$.

\step{\textup{(d)} The variety $V_y$.} The group $\mathbf T'$ is its own annihilator and contains $n\mathbf T$. So $\frac1n\mathbf T'/\mathbf T$ is maximal isotropic in $V[n^2]$, and $x\mapsto nx$ is an $n^2$-isogeny $V\to V_y$. By Lemma~\ref{lem:descent}(a), the theta functions of $V_y$ are the functions $\vartheta_F(x/n)$, $F\in\Hz(\cM_V^{n^2})$, that are fixed by the $\ru_z$, $z\in\mathbf T'$. The sum is fixed, it commutes with the $\ru_z$ for $z\in\frac12\mathbf T_2$, and conjugation over $\F_q$ permutes its terms. The element $z\in\mathbf T$ acts on $\ru_{iy}\vartheta$ by the character $e_\infty(z,iy)^2$, which determines the term, and the number of equal terms is a power of $r$. So the sum is nonzero.

\step{\textup{(e)} Curves.} We have $\vartheta_1(\tau_1)=(\ru_{2\tau_1}\vartheta_1)(-\tau_1)=-\vartheta_1(\tau_1)$. So the two zeros of $\vartheta_1$ are $\pm\bar\tau_1$, and those of $\vartheta_0$ are their translates by $\overline{e'_1/2}$. The operator $\ru^{(\ell)}_y$ permutes the factors, $\ru^{(\ell)}_z$ for $z\in\mathbf T$ multiplies the product by $e_\infty(z,y)^{\ell(\ell-1)}=1$, and $e'_1/\ell\equiv\pm e'_1\pmod4$.
\end{proof}

\begin{corollary}[lists of isogenies]\label{cor:V-list}
Let $g=1$ and $y$ be as in Lemma~\ref{lem:V-vector}\textup{(e)}, let $z\in\mathbf T_\ell$ with $e_\infty(z,y)=\zeta_\ell$, and let $x\in2^{-f}\mathbf T_2$ with $\bar x$ not of order $4$.
\begin{enumerate}
\item The quotients of $V/\langle\bar y\rangle$ by its subgroups of order $\ell$ are $V$ and the $V_{y+jz}$, $0\le j<\ell$, whose theta coordinates have the values $\sum_{i<\ell}\zeta_\ell^{ji^2}\vartheta(x+iy)$ at $x$.
\item Straight-line programs of length $O(f+\log\ell)$, defined at all inputs, compute $\alpha^\ell$ and $\alpha^{i^2}\vartheta(x+iy)$ from $\vartheta(0)$, $\vartheta(x)$, $\alpha\vartheta(y)$ and a multiple of $\vartheta(x+y)$.
\item If $\alpha^\ell=1$, then $\alpha\vartheta(y)=\vartheta(y+jz)$ for some $j$.
\end{enumerate}
\end{corollary}
\begin{proof}
The subgroups of index $\ell$ of $\mathbf T+\Z y$ are $\mathbf T$ and the $\ell\mathbf T+\Z(y+jz)$, and $\vartheta(x+i(y+jz))=\zeta_\ell^{ji^2}\vartheta(x+iy)$ by \eqref{eq:V-period}. This gives (a) and (c). For (b) use $[u+u',u-u']\,[0,0]=[u,u]\,[u',u']$ with differences $u-u'$ of the form $iy$ or $x+iy$. The denominators are nonzero by Lemma~\ref{lem:V-vector}(e) for $V$ and $V'$. If the last input is $\alpha\alpha_1\vartheta(x+y)$, the vector that is computed for $i'x+iy$ has the factor $\alpha^{i^2}\alpha_1^{ii'}$. So the ratios of the vectors for $\frac{\ell+1}2y$ and $\frac{\ell-1}2y$, for $x+\ell y$ and $x$, and for $2^fx+y$ and $y$ are $\alpha^\ell$, $\alpha^{\ell^2}\alpha_1^\ell$ and $\alpha_1^{2^f}$. They determine $\alpha_1$.
\end{proof}

\subsection{Arrays}\label{sec:V-arrays}

\begin{lemma}[zeros at torsion points]\label{lem:V-zeros}
Let $n\ge3$ be prime to $p$, $1\le d<n$, and $C\equiv d\,\Xi$ an effective divisor on $V$. The proportion of the points of $V[n]$ that lie on $C$ is at most $2gd\log n/(n-d)$.
\end{lemma}
\begin{proof}
Let $\eps$ be this proportion and $h=\lfloor(n-1)/d\rfloor\ge(n-d)/d$. The mean number of points of $V[n]$ outside $h$ translates of $C$ by independent random points of $V[n]$ is $n^{2g}(1-\eps)^h$. The sum of the translates and a suitable $\Xi_P$ is linearly equivalent to $(hd+1)\Xi$ by Fact~\ref{fact:theta}(b), so it does not contain $V[n]$ by Lemma~\ref{lem:interpolation}(a). Hence the mean is at least $1$, and $\eps h\le2g\log n$.
\end{proof}

\begin{definition}[arrays, $\xi$-admissible algorithms]\label{def:V-array}
Let $\vartheta$ be theta coordinates, $\xi\in p'^{-1}\prod_{r\mid p'}\mathbf T_r$, and let $\gamma_0,\dots,\gamma_3$ be the scalars for which each $\gamma_i\vartheta(i\xi)$ has first nonzero coordinate $1$.
\begin{enumerate}
\item These four vectors form the \emph{base array}. The \emph{array} $\vartheta[x]$ has the \emph{rows} $\gamma_{\abs i}\vartheta(x+i\xi)$, $\abs i\le2$. In an \emph{unnormalized array} the row $i$ is multiplied by $\alpha\alpha'^{\,i}$, with $\alpha,\alpha'\ne0$.
\item An algorithm is \emph{$\xi$-admissible} if each denominator is nonzero, or vanishes only for $\overline{2^h\xi}\in C$. Here $h\in\Z$, and $C\equiv d\,\Xi$ with $d\le20$ is an effective divisor, on one of the ppavs that occur, which does not depend on $\xi$. If there are several independent points $\xi$, it may depend on the others.
\end{enumerate}
\end{definition}

\begin{lemma}[failure, fields of definition]\label{lem:V-admissible}
\leavevmode\begin{enumerate}
\item If $\bar\xi$ is uniformly distributed in $V[p']$, so are $\overline{2^h\xi}$, the point $\bar\xi$ on $V_y$ for $r\nmid p'$, and the images under isogenies of polarized degree prime to $p'$. The components on a product are uniformly distributed and independent. A $\xi$-admissible algorithm with $t$ divisions then divides by zero with probability $O(t\log p/p)$.
\item We have $\vartheta(x+i\xi)^q=\vartheta(px+i\xi)$ if $x$ has no component at the primes of $p'$. The base array lies in $\F_q$. The array of $x\in2^{-f}\mathbf T_2$ lies in $\F_{q^2}$, with row $0$ in $\F_q$; that of $x\in\nu^{-1}\mathbf T_r$ lies in $K_\nu$, and that of a sum of components at different primes lies in the compositum.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) These maps are bijective on the $p'$-torsion. Apply Lemma~\ref{lem:V-zeros}.

(b) Use Proposition~\ref{prop:V-theta}(d), the parity of $\vartheta$, and \eqref{eq:V-period} for $(p-1)\xi$, $(p+1)x$ or $(q^d-1)x$ in $\mathbf T$.
\end{proof}
From now on $x,y,z$ do not depend on $\xi$. Then row $0$ of an array does not depend on $\xi$. The \emph{ratio} of two proportional vectors is computed at a coordinate where the second is nonzero. For $\abs j\le3$ let $l_j\in\{1,2\}$ be congruent to $j$ modulo $2$, and put
\[\beta_j(x)=\bigl[x+\tfrac{j+l_j}2\xi,\ x+\tfrac{j-l_j}2\xi\bigr]=c'\,\vartheta'\bigl(x+\tfrac j2\xi\bigr)\,\vartheta'\bigl(\tfrac{l_j}2\xi\bigr).\]

\begin{lemma}[Riemann relations; {\cite[Theorem~3.2]{LR16}}]\label{lem:V-riemann}
\leavevmode\begin{enumerate}
\item For $\abs i\le2$, $a+b=i$ and all $u,u',u''$,
\begin{align}
[x+y+i\xi,\,x-y+\xi]\ \beta_{l_{i+1}}(0)&=\beta_{i+1}(x)\,\beta_{i-1}(y),\label{eq:V-add}\\
[x+y+z+i\xi,\,x+a\xi]\,[y+b\xi,\,z]&=[0,\,y+z+b\xi]\,[x+y+i\xi,\,x+z+a\xi],\label{eq:V-three}\\
[u+u'',\,u'-u'']\,[u-u',\,0]&=[u,u']\,[u''+u-u',\,u''].\label{eq:V-shift}
\end{align}
The first two hold for the rows of arrays.
\item Write all arguments as formal sums $\sum n_ix_i$ of the points that occur. The relations remain valid if the value at $\sum n_ix_i$ is multiplied by $\prod_i\alpha_i^{n_i^2}\prod_{i<i'}\alpha_{ii'}^{n_in_{i'}}$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:V-vector}(b), $[u_1+u_2,u_1-u_2]\,[u_3+u_4,u_3-u_4]=c'^2\prod_i\vartheta'(u_i)$ does not change under permutations and changes of sign of the $u_i$, and each relation has this form. The absolute values of the coefficients of $\xi$ on the two sides of \eqref{eq:V-add} and \eqref{eq:V-three} agree up to their order, so the $\gamma_i$ cancel. For a quadratic form $Q$, the sum of its values at the four arguments is $2\sum_iQ(u_i)$ on both sides.
\end{proof}

Parts (a) and (b) of the next lemma are the differential, three-way and compatible additions of \cite[Sections 2, 3]{LR16}, without the hypothesis that the even theta constants are nonzero.\keeplead

\begin{lemma}[operations on arrays]\label{lem:V-array}
Given the base array, $\xi$-admissible polynomial-time algorithms compute the following.
\begin{enumerate}
\item $\vartheta[x+y]$ from the arrays of $x,y,x-y$, and $\vartheta[x+y+z]$ from those of $x,y,z$ and their pairwise sums.
\item A multiple of $\vartheta[x+y]$ from $\vartheta[x]$ and $\vartheta[y]$.
\item An unnormalized array with the same row $0$ from multiples of the rows $-1,0,1$; a multiple of row $0$ from multiples of the rows $-1,1,2$; the vectors $\gamma_3\vartheta(x\pm3\xi)$ and the array for $2\xi$ from $\vartheta[x]$.
\item A multiple of $\vartheta'(\frac{u+u'}2)$ from $\vartheta(u),\vartheta(u+\tau_i)$ and $\vartheta(u'),\vartheta(u'+\tau_i)$, each family up to one scalar, if $e_\infty(u+u',\tau_i)=1$ for all $i$ and $u\pm u'$ have the form $x+l\xi$ with $l\in\{\pm1,\pm2\}$.
\item Given the $\vartheta[\tau_i]$: the base array of $V'$ for $\xi/2$, the array of $\varphi x$ from $\vartheta[x]$, and the array of $\varphi^\dagger x$ from that of $x$ on $V'$ for $\xi/2$ or for $\xi$.
\item Given $\vartheta[y]$ with $y\in\nu^{-1}\mathbf T_r$: on $V_y$ the base array, the array of $z\in\mathbf T_r$ from $e_\infty(z,y)$, and the array of $x$ from $\vartheta[x]$, $\vartheta[x+y]$ if $e_\infty(x,y)=1$, and from $\vartheta[x]$ and an integer $n$ prime to $r$ with $n\bar x=0$ if $x$ has no component at $r$.
\item The algorithms for $x+y$ in \textup{(a)}, \textup{(b)} and those with the input $\vartheta[x]$ in \textup{(c)}, \textup{(e)} and the last case of \textup{(f)} map unnormalized arrays to unnormalized arrays. The latter preserve the property $\alpha=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
A relation is solved for one vector by a division by the other bracket on its side, the map $\op H^{-1}$ and a division by the other vector of its bracket. Except in (b), the denominators below are entries of rows $i\ne0$, for which $d=2$, or of brackets $c'\vartheta'(x_1+\frac{h_1}2\xi)\,\vartheta'(x_2+\frac{h_2}2\xi)$ with $h_1h_2\ne0$, for which $d=2h_1^2+2h_2^2\le20$ on $V'$.

\step{\textup{(a)} Differential and three-way additions.} Use \eqref{eq:V-add}, and \eqref{eq:V-three} with $(a,b)=(1,-1)$, $\pm(-1,2)$, $\pm(1,1)$.

\step{\textup{(b)} Compatible addition.} Put $A_i=\vartheta(x+y+i\xi)$, $B=\vartheta(x-y+\xi)$ and $b'=b+\epsilon_1$. Formula \eqref{eq:V-add} gives the products $\pi_{i,b}=A_{i,b}B_b$. The theta coordinates for the basis with $(e'_1,-e_1)$ in place of $(e_1,e'_1)$ are the $\vartheta_b\pm\vartheta_{b'}$. For them, \eqref{eq:V-add} gives the left side of
\[(A_{i,b}+A_{i,b'})(B_b+B_{b'})-\pi_{i,b}-\pi_{i,b'}=\pi_{i,b}\,\frac{B_{b'}}{B_b}+\pi_{i,b'}\,\frac{B_b}{B_{b'}}\qquad(i=1,2).\]
The determinant of this linear system is $B_bB_{b'}(A_{1,b}A_{2,b'}-A_{1,b'}A_{2,b})$, for which $d=2+2+(2+8)$. Suppose that the last factor vanishes identically in $\bar\xi\in V$. Then $F(P)=(\vartheta_b/\vartheta_{b'})(\overline{x+y}+P)$ satisfies $F(2P)=F(P)$, so its polar divisor satisfies $4C\equiv C$. Hence $C=0$ and $F$ is constant, which contradicts Lemma~\ref{lem:V-vector}(a). The quotients $B_{b+\epsilon_j}/B_b$ for all $j$ give a multiple of $B$, and we divide the $\pi_i$, $\abs i\le2$, by it.

\step{\textup{(c)} Further rows.} We have $[x+\xi,x-\xi]\,[0,0]=[x,x]\,[\xi,\xi]$. Some entry $h$ of $[x,x]=\op H(\vartheta(x)^2)=c'\vartheta'(x)\vartheta'(0)$ is nonzero, so the right side is nonzero if $\vartheta'_h(\xi)\ne0$. Scale the row $-1$ so that the relation holds. Formula \eqref{eq:V-shift} for $u''=\xi$ reads
\[[x+2\xi,x-\xi]\,[\xi,0]=[x+\xi,x]\,[2\xi,\xi],\qquad[x+3\xi,x-\xi]\,[2\xi,0]=[x+2\xi,x]\,[3\xi,\xi].\]
The first relation gives row $2$ or row $0$, the second gives $\gamma_3\vartheta(x+3\xi)$, and we may replace $\xi$ by $-\xi$. The cases $(u,u',u'')=(3\xi,2\xi,\xi)$ and $(4\xi,3\xi,2\xi)$ give multiples of $\vartheta(4\xi)$ and $\vartheta(6\xi)$, hence the base array for $2\xi$. The rows $-2,0,2$ for $\xi$ are the rows $-1,0,1$ for $2\xi$.

\step{\textup{(d)} Halving.} By Lemma~\ref{lem:V-vector}(b), the entry $h$ of $[u+\tau_i,u'+\tau_i]/[u,u']$ is the quotient of the entries $h+\epsilon_i$ and $h$ of $\vartheta'(\frac{u+u'}2)$.

\step{\textup{(e)} The variety $V'$.} Part (d) for $(u,u')=(l\xi,0)$ gives multiples $v_l$ of $\vartheta'(\frac l2\xi)$, $l=1,2$. The rows on $V'$ are the $\op H(\beta_j(x)/v_{l_j})$. For the adjoint $x\mapsto2x$ use
\[[2x+i\xi,\,l\xi]=c'\,\vartheta'\bigl(x+\tfrac{i+l}2\xi\bigr)\,\vartheta'\bigl(x+\tfrac{i-l}2\xi\bigr),\]
with $l=1$ and part (c) for $\xi/2$, and with $l=l_i$ for $\xi$. In all cases the rows are obtained up to scalars that do not depend on $x$, and the case $x=0$ determines them.

\step{\textup{(f)} The variety $V_y$.} By Lemma~\ref{lem:V-vector}(d) and \eqref{eq:V-period}, the arrays are $\sum_{i<\nu}e_\infty(z,y)^{2i}\vartheta[iy]$ and $\sum_{i<\nu}\vartheta[x+iy]$, with scalars as in (e). The terms are computed by (a), and by (c) for the last vector of the base array. In the last case (b) gives $\alpha_1\vartheta[x+y]$, and the array that (a) computes for $i'x+iy$ has the factor $\alpha_1^{ii'}$. The ratio of the rows $0$ for $x+\nu y$ and $x$ is $\alpha_1^\nu$, and that for $nx+y$ and $y$, divided by that for $nx$ and $0$, is $\alpha_1^n$. These determine $\alpha_1$.

\step{\textup{(g)} Unnormalized arrays.} Use Lemma~\ref{lem:V-riemann}(b), where \eqref{eq:V-add} contains only one row of $x-y$. In (e) the scalar $\alpha$ is replaced by $\alpha^2$.
\end{proof}

\subsection{Cubical nets and chains}\label{sec:V-frames}

In this subsection $\nu$ may also be $2^k$ with $2\le k\le f$. Put $\nu'=\nu/\gcd(\nu,2)$.\keeplead

\begin{definition}[cubical net; compare {\cite[Section~4.2.5]{RobC}}]\label{def:V-frame}
The \emph{cubical net of order $\nu$} of a basis $(b_i)$ of $\mathbf T_r$ is given by the Gram matrix $J=(\mathrm b(b_i,b_{i'}))$ modulo $\nu^2$, the arrays of the points $x_i=b_i/\nu$ and $x_i+x_{i'}$, which we call its \emph{generators}, and, for $r=2$, the $b_i$ modulo $4$ in the basis that defines $\vartheta$. In an encoding, $\vartheta$ are the theta coordinates for the basis of the cubical net.
\end{definition}

\begin{lemma}[congruent bases]\label{lem:V-S}
Let $(b_i)$ be a basis of $\mathbf T_r$ with the matrix $J$. For every alternating $J'\equiv J\pmod\nu$ some basis $b'_i\equiv b_i\pmod\nu$ has the matrix $J'$. If $b'_i=b_i+\nu z_i$ has the matrix $J$ modulo $\nu^2$, then $S=(\mathrm b(b_i,z_{i'}))$ is symmetric modulo $\nu$, every symmetric $S$ occurs, and for integers $n_i$
\begin{equation}\label{eq:V-S}
\textstyle\vartheta[\sum n_ib'_i/\nu]=\zeta_\nu^{-n^\top Sn}\,\vartheta[\sum n_ib_i/\nu].
\end{equation}
\end{lemma}
\begin{proof}
The matrix of $(b'_i)$ is $J+\nu(S-S^\top)$ modulo $\nu^2$, the $z_i$ and $S$ determine each other, and every alternating matrix has the form $S-S^\top$. Iterate this, and use \eqref{eq:V-period} for $z=\sum n_iz_i$.
\end{proof}

\begin{lemma}[cubical nets]\label{lem:V-frame}
Given the base arrays, $\xi$-admissible polynomial-time algorithms compute the following.
\begin{enumerate}
\item From the arrays of points $x_i$, $x_i+x_{i'}$ and integers $n_i$: the array of $\sum n_ix_i$.
\item From an unnormalized array of $x\in\nu^{-1}\mathbf T_r$: the array $\alpha\vartheta[x]$ for $2\xi$.
\item From unnormalized arrays of the $b_i/\nu$, and the $b_i$ modulo $4$ if $r=2$: the matrix $J$ modulo $\nu$ and, for any alternating lift $J'$, the cubical net for $2\xi$ of a basis $b'_i\equiv b_i\pmod\nu$ with the matrix $J'$. Its rows $0$ depend only on $\vartheta$ up to a scalar, the points $\overline{b_i/\nu}$ and $J'$.
\item From cubical nets of bases $b$ and $b\gamma$ for the same $\vartheta$ and two points $\xi$, and from $\gamma$ modulo $4$ if $r=2$ and modulo $\nu$ otherwise: $\gamma$ modulo $\nu\nu'$.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{\textup{(a)} Integer combinations.} The array of $-x$ has the rows of $\vartheta[x]$ in reverse order, so we may take $n_i\ge0$. Keep the arrays of $y$ and of all $y+x_i$. By Lemma~\ref{lem:V-array}(a), replace $y$ by $2y$, where $2y+x_i$ is the sum of $y+x_i$ and $y$, or by $y+x_{i'}$, where $y+x_{i'}+x_i$ is a sum of three points.

\step{\textup{(b)} The factor $\alpha'$.} The row $i$ that \eqref{eq:V-add} gives for $nx$ has the factor $\alpha^{n^2}\alpha'^{\,ni}$. Compare the rows $0,1$ for $\nu x$ with the base array, and those for $ax$, where $a\equiv p\pmod\nu$ and $0<a<\nu$, with the $q$-th powers of those for $x$ (Lemma~\ref{lem:V-admissible}(b)). The quotients of the two ratios are $\alpha'^{\,\nu}$ and $\alpha'^{\,a-q}$. The number $\gcd(\nu,q-a)=\gcd(\nu,p-1)$ divides $2$, because $p'$ is odd and prime to $r$. So $\alpha'^2$ is known, and it is removed from the rows $\pm2$.

\step{\textup{(c)} Construction of a cubical net.} Part (b) and Lemma~\ref{lem:V-array}(b) give $\alpha_i\vartheta[x_i]$ and $\alpha_i\alpha_{i'}\alpha_{ii'}\vartheta[x_i+x_{i'}]$. We scale these arrays so that their rows $0$ have first nonzero coordinate $1$, and put $\alpha_{ii}=\alpha_i^2$. For $z=\nu'x_{i'}\in\frac12\mathbf T$ the matrix of $\ru_z$ is known. So \eqref{eq:V-period} at $x=0$ and $x=x_i$ gives
\[\alpha_{i'}^{\nu'^2}\qquad\text{and}\qquad\mathrm n_{ii'}=\alpha_{ii'}^{\nu'}\,\zeta_{\nu^2/\nu'}^{-J_{ii'}} .\]
The quotients $\mathrm n_{i'i}/\mathrm n_{ii'}=\zeta_{\nu^2/\nu'}^{2J_{ii'}}$ give $J$ modulo $\nu$. By Lemma~\ref{lem:V-S} we may assume $J=J'$. Then $\alpha_{ii'}^{\nu'}$ is known, and so is $\alpha_i^\nu$, from $\alpha_i^{2\nu'}$ and $\alpha_i^{\nu'^2}$. The numbers $\alpha_i,\alpha_{ii'}$ lie in $\F_q$ or $K_\nu$ by Lemma~\ref{lem:V-admissible}(b). Divide by the root with the least string for odd $\nu$, and by the iterated square root, chosen in the same way, for $\nu=2^k$, which exists because $-1$ is a $2^f$-th power in $\F_q$. The remaining factors have the form $\zeta_\nu^{-S_{ii}}$ and $\zeta_\nu^{-2S_{ii'}}$, so the arrays are those of a basis $b'$ by \eqref{eq:V-S}.

\step{\textup{(d)} Comparison of cubical nets.} Let $\gamma$ be known modulo $\nu$. Take a lift $\gamma_0$ such that $b\gamma_0$ and $b\gamma$ have the same matrix, and compute the cubical net of $b\gamma_0$ by (a). By \eqref{eq:V-S}, the discrete logarithms to the base $\zeta_\nu$ of the ratios of the rows $0$ give $S_{ii}$ and $2S_{ii'}$ modulo $\nu$, hence $\gamma$ modulo $\nu\nu'$. For $r=2$ the cubical nets of lower orders are obtained by doubling, and the order $2^i$ gives $\gamma$ modulo $2^{2i-1}$. So we take the orders $2^2,2^3,2^5,2^9,\dots,\nu$ in turn.
\end{proof}

\begin{proposition}[chains of $2$-isogenies]\label{prop:V-chain}
Let $V$ be encoded with the basis $(e_i,e'_i)$, let $j<k$, and let $\varphi:V\to V_j$ be the $2^j$-isogeny that vanishes on the $\overline{e_i/2^j}$. There are $\xi$-admissible algorithms that compute, with the stated numbers of operations on vectors,
\begin{enumerate}
\item the base array of $V_j$ for $(e_i/2^j,e'_i)$ and $\xi/2^j$ with $O(gk\log k)$ operations, and then values of $\varphi$ and $\varphi^\dagger$ with $O(j)$ operations,
\item the cubical net for $\xi/2^{j-1}$ of a symplectic basis $(\hat e_i/2^j,e'_i)$, where $\hat e_i\in e_i+2^{2k-1}\sum\Z_2e'_{i'}$, with $O(g^2k\log k+g^3)$ operations and $O(g^2)$ roots and discrete logarithms.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $V_s$ have the basis $(e_i/2^s,e'_i)$. The step from $V_s$ to $V_{s+1}$ is Lemma~\ref{lem:V-array}(e), and it requires the arrays of the $e_i/2^{s+2}$. They are obtained from those of the $e_i/2^k$ by $s$ evaluations and $k-2-s\ge0$ doublings, along a balanced strategy \cite[Section~4]{DJP}.

\step{\textup{(b)} Step 1: halving.} On $V_s$ let $u$ run over the points $(e_i/2^k+l\xi)/2^s$, $l=\pm1,\pm2$. For $y=0$, $y=e'_{i'}/2^k$ and the points $y$ of (a) we keep the vectors $\vartheta(y+u)$, up to a scalar that depends only on $u$. For $s=0$ they are rows of the arrays of the cubical net. The formulas
\[[2y+u,u']\,[u-u',0]=[y+u,y+u']\,[y+u-u',y],\qquad[y+u,y]=c'\,\vartheta'(y+u/2)\,\vartheta'(u/2)\]
double $y$, with $(l,l')=\pm(1,-1)$, $\pm(2,1)$, and pass to $V_{s+1}$. The first is \eqref{eq:V-shift}, and a multiple of $\vartheta'(u/2)$ comes from Lemma~\ref{lem:V-array}(d) for $(u,0)$, since the $e_i$ are orthogonal.

\step{Step 2: the cubical net.} On $V_j$ put $x_i=e_i/2^{k+j}$. Lemma~\ref{lem:V-array}(c) gives unnormalized arrays of $x_i$ and $x_i+e'_{i'}/2^k$ with the same $\alpha,\alpha'$. Treat the $x_i$ and their sums as in the proof of Lemma~\ref{lem:V-frame}(c), and scale $x_i+e'_{i'}/2^k$ like $x_i$. The arrays of the $e'_i/2^k$ and their sums come from (a). By \eqref{eq:V-S} this is the cubical net for $\hat e_i=e_i+2^{k+j}\sum S_{ii'}e'_{i'}$ with a symmetric $S$.

\step{Step 3: correction.} The map $\varphi^\dagger$ sends $\hat e_i/2^{k+j}$ to $\hat e_i/2^k$. By \eqref{eq:V-S} on $V$, a comparison with the cubical net of $V$ gives $2^jS_{ii}$ and $2^{j+1}S_{ii'}$ modulo $2^k$. So $S$ is known modulo $2^{k-1-j}$, and we divide by the factors in \eqref{eq:V-S} for a symmetric lift.
\end{proof}

\subsection{Interpolation and factors}\label{sec:V-interp}

The targets of two chains are compared in level $4$, where the theta null point determines the ppav.\keeplead

\begin{proposition}[interpolation]\label{prop:V-interp}
Let $U,\tilde U$ be encoded with the bases $(e_i,e'_i)$, $(\tilde e_i,\tilde e'_i)$ and independent points $\xi$, and let $2\le j\le2k-3$. A $\xi$-admissible polynomial-time algorithm rejects, or it computes values and the matrix modulo $2^{2k-1}$ of a $4^j$-isogeny $\Phi':U\to\tilde U$. If a $4^j$-isogeny $\Phi$ has $\Phi e_i\equiv0$ and $\Phi e'_i\equiv\tilde e'_i\pmod{2^{j+2}}$, it does not reject, and $\Phi'=\Phi$.
\end{proposition}
\begin{proof}
\step{Step 1: two chains.} By two applications of Proposition~\ref{prop:V-chain} each, with lengths below $k$, which change the $e_i$ and $\tilde e'_i$ modulo $2^{2k-1}$, we compute the $2^j$-isogenies $\varphi_1:U\to U_1$ and $\varphi_2:\tilde U\to U_2$ that lead to the bases $(e_i/2^j,e'_i)$ and $(\tilde e_i,\tilde e'_i/2^j)$. Let $U'_1,U'_2$ be the varieties $V'$ of Lemma~\ref{lem:V-vector}(b) for these bases. Then the last step of $\varphi_2$ is the adjoint of $U_2\to U'_2$. We take cubical nets on $U_1$ and $U'_2$.

\step{Step 2: the comparison.} Reject unless the rows $0$ of the $\tau_a$, $a\in\{0,1\}^g$, on $U_1$ and $U_2$ agree up to factors $\zeta_4^{-a^\top Sa}$ with one symmetric $S$, which is read from $a=\epsilon_i$ and $\epsilon_i+\epsilon_{i'}$. Add $4\sum S_{ii'}e'_{i'}$ to $e_i/2^j$. By \eqref{eq:V-S} the rows now agree, so the theta models of Lemma~\ref{lem:V-vector}(c) have the same theta null point. By Theorem~\ref{thm:ppav} they have the same image. This defines an isomorphism $U'_1\to U'_2$ that maps one basis to the other modulo $4$. It induces $\iota':U_1\to U_2$, which identifies the functions $\ru_{\tau_a}\vartheta_b$ up to one scalar. Put $\Phi'=\varphi_2^\dagger\iota'\varphi_1$.

\step{Step 3: the case of $\Phi$.} On $\mathbf T_2$ the map $\Phi$ has rank $g$ modulo $2$ and polarized degree $4^j$, so its elementary divisors are $1$ and $4^j$. Hence there is a symplectic basis $(e^\circ_i,e'_i)$ with $e^\circ_i\equiv e_i\pmod{2^{j+2}}$ and $\Phi e^\circ_i\in4^j\mathbf T_2$. The bases $(\Phi e^\circ_i/4^j,\Phi e'_i)$ and $(\tilde e_i,\tilde e'_i)$ are symplectic, so their first $g$ vectors agree modulo $2^{j+2}$ and the $\tilde e'_i$. As $2\le j\le2k-3$, the map $\iota=\Phi/2^j$ sends one basis of Step~1 to the other modulo $4$. So it is an isomorphism $U_1\to U_2$ with $\Phi=\varphi_2^\dagger\iota\varphi_1$. By \eqref{eq:V-S} for $\nu=4$ the algorithm does not reject. For $z\in\mathbf T$ the function $\ru_{\tau_a+z}\vartheta$ is a multiple of $\ru_{\tau_a}\vartheta$, which is fixed by the value at $0$. So $\iota$ identifies the two theta models, and $\iota'=\iota$.

\step{Step 4: values.} Identify $U_1,U_2$ and $U'_1,U'_2$, and let $\xi_1,\xi_2$ be the two points on $U_1$. The base arrays on $U'_1$ are those for $\xi_1/2$ and for $\xi_2$, because the last step of $\varphi_2$ is $x\mapsto2x$. Lemma~\ref{lem:V-array}(d) for $(u,u')=(\xi_1,\pm2\xi_2)$ gives multiples of $\vartheta'(\xi_2\pm\xi_1/2)$, and (c) gives an unnormalized array of $\xi_2$ for $\xi_1/2$. From the array of $x$ for $\xi_1/2$, part (b) gives multiples of the values at $x\pm\xi_2$, and (c) gives an unnormalized array for $\xi_2$ with the same row $0$. Apply the adjoints of the first $j-1$ steps of $\varphi_2$ and Lemma~\ref{lem:V-frame}(b). For the matrix, compute the cubical net on $U'_1$ from that on $U_1$ by Proposition~\ref{prop:V-chain}(b), and apply Lemma~\ref{lem:V-frame}(d).
\end{proof}

\begin{lemma}[product theta structures]\label{lem:V-factor}
The $2\times2^{g-1}$ matrix $(\vartheta_{b_1,b'}(x))$ has rank $1$ for all $x$ if and only if $V$ has a curve $E$ as a factor and $E[2]$ is generated by $\overline{e_1/2}$ and $\overline{e'_1/2}$. Then $\vartheta$ is the tensor product of the theta coordinates for the projections of $(e_1,e'_1)$ and $(e_i,e'_i)_{i\ge2}$.
\end{lemma}
\begin{proof}
Let the rank be $1$. Then $\vartheta$ defines a map $V\to\PP^1\times\PP^{2^{g-1}-1}$, so $\cM_V=\cM_1\otimes\cM_2$ with globally generated line bundles. The map $V\to\PP^1$ is not constant. By the rigidity lemma \cite[\S4]{MumAV} it is invariant under the differences of points of a component of a fiber, so it is the composite of a homomorphism $\pi:V\to E$ and a map of degree $d\ge2$. For $\pi\pi^\dagger=n$ we get $2n=\deg\pi^{\dagger*}\cM_V\ge\deg\pi^{\dagger*}\cM_1=dn^2$, so $n=1$ and $d=2$. The translations by $\overline{e_i/2},\overline{e'_i/2}$, $i\ge2$, fix the map, so these points lie in $\ker\pi$. Conversely, let $V=E\times V''$ as stated. The other component of each basis vector lies in $2\mathbf T_2$, so it does not change the operators in Definition~\ref{def:V-vector}, and the projections are symplectic modulo $4$.
\end{proof}

\subsection{Proofs of the statements}

\begin{proof}[Proof of Theorem~\ref{thm:V-level2}]
All algorithms are $\xi$-admissible, and Lemma~\ref{lem:V-admissible}(a) bounds the probability of a division by zero, which is detected. Only the last task of (c) can give a wrong output. Las Vegas subroutines are repeated, and all choices are made from rows $0$ and from data that do not depend on $\xi$. An encoding is changed to another basis by Lemmas~\ref{lem:V-frame}(a) and~\ref{lem:V-vector}(a). If $\xi$ is replaced by $2\xi$, all arrays are converted by Lemma~\ref{lem:V-array}(c).

\step{\textup{(a)(i)} Canonical bases.} Let $\bar\xi$ be the double of a random point of $E[p-1]$. Take the basis of $E[\nu]$ of Lemma~\ref{lem:standard}. For $E[2^f]$ replace the points of that of $E[4]$ by their halves with the least strings, $f-2$ times, and multiply the second point by the unit that gives the pairing $\zeta_{2^f}$. The even function $\vartheta_1/\vartheta_0$ has degree $2$. So it is the fractional linear function of $\xc$ with the values $0,1,\infty$ at $\overline{e_1/4}$, $\overline{e'_1/4}$, $\overline{e_1/4+e'_1/2}$, by \eqref{eq:V-period}. Its values at $P$, $P\pm\bar\xi$ and Lemma~\ref{lem:V-array}(c) give an unnormalized array, and Lemma~\ref{lem:V-frame}(c), (d) gives the cubical nets and the claim on the classes. Another choice of the roots of unity that are not computed multiplies the canonical bases of all curves by one unit $\equiv1$ modulo the order, so the matrices do not depend on it. For $\Fr$ use (iii) and Lemma~\ref{lem:V-frame}(d). An isogeny of small degree is evaluated on $E[2^j]$ for a small $2^j$, and (e) applies.

\step{\textup{(a)(ii)} to \textup{(iv)} Canonical forms, products and sums.} The four values of $\vartheta_1/\vartheta_0$ on $V[2]$ give $j(V)$ and a fractional linear map to the $\xc$-coordinate of the curve in canonical form. The numbers $\xc(P),\xc(P+Q)$ and a point $Q\notin V[2]$ determine $P$. Fix the $\yc$-coordinate of $\bar\tau_1$ and take $Q=\bar\tau_1$, $P=\bar\xi$, and then $Q=\bar\xi$. This gives the images of points and the matrix modulo $4$, and we apply Lemma~\ref{lem:V-frame}(d). Arrays on a product are tensor products of arrays. By Proposition~\ref{prop:V-theta}(d), the $p$-th powers of the rows are the rows of $\Fr x$ for $\Fr\xi$, in the theta coordinates for $(\Fr e_i,\Fr e'_i/p)$. Part (iv) is contained in Lemmas~\ref{lem:V-array}(g) and~\ref{lem:V-frame}(a).

\step{\textup{(b)} Quotients.} At $r$ the Tate module of the target of $\varphi/N_1$ is generated by the $x_i$ and their annihilator in $\mathbf T_r$, and $e_\infty(x_i,x_{i'})=1$ because $H$ is isotropic. So it is reached by passing from $V$ to $V_y$ for $y=x_1,x_2,\dots$ in turn. Lemma~\ref{lem:V-array}(f) gives the arrays on each of these varieties, and the sums $x_i+x_{i'}+y$ come from part (a) of that lemma. At $2$ take a symplectic basis such that the first $e_i/2^j$ generate $H_0$. If $H[2^j]=H_0$, apply Proposition~\ref{prop:V-chain} twice, with lengths below $k$. Otherwise $H[2^j]$ is generated by $H_0$ and the other $e_i/2^{j/2}$, $e'_i/2^{j/2}$. So both chains have length $j/2$, and these pairs $(e_i,e'_i)$ are replaced by $(e'_i,-e_i)$ between them. On $\mathbf V$ the map $\varphi$ is multiplication by $N_1$, which gives its matrix and, by Lemma~\ref{lem:V-array}(a), its values.

\step{\textup{(c)} Factors.} In a basis that is adapted to $V_1[4]$ and its annihilator, all rows are tensor products. Lemma~\ref{lem:V-array}(c) gives unnormalized arrays of the components. If row $0$ of $x_2$ is known, so is that of $x_1$, and Lemma~\ref{lem:V-frame}(b) gives its array. Among the components of the basis of the cubical net choose bases of the two Tate modules, apply Lemma~\ref{lem:V-frame}(c), pass to symplectic bases, and compare the product of the new cubical nets with the cubical net of $V$ by part (d). For the last task run over all hyperbolic planes in $V[2]$, and compute the rank in Lemma~\ref{lem:V-factor} at $x=\xi$. The minors are sections of $\cM_V^2$, so the rank at $\xi$ is the largest rank except with probability $O(\log p/p)$. By the method of (a)(ii), the first tensor factors of the $\vartheta[b_i/4]$ give the projection to $E$ modulo $4$. Its adjoint gives $E[4]$.

\step{\textup{(d)} Interpolation.} Apply (b) to $(\ker\Phi)[N_1^2]$. For Proposition~\ref{prop:V-interp} complete bases of the kernel and of the image of $\Phi$ modulo $2^{j+2}$, which are free and maximal isotropic, to symplectic bases.

\step{\textup{(e)}, the endomorphism.} Let $n\ge1$, $\det M\equiv n$ and $N=4N'$ with $N'=2^jN_1^2$. Every $\psi\ne0$ is $2^i\psi'$ with $2\nmid\psi'$. For each $i$ with $4^i\mid n$ there are at most $16^4$ candidates for the matrix of $\psi'$ at the modulus $\lcm(16,N/\gcd(N,2^i))$. So we may assume $M\not\equiv0\pmod2$. Take a quaternion $a$ of norm $N'^2-n$ by Lemma~\ref{lem:squares}, and $U,\Phi_\beta,H_1,H_2$ as in Algorithm~\ref{alg:interpolator} for the map $\beta$ with matrix $M$. We have $N\mid N'^2$, and there are a quaternion $c$ and $\beta_0:E[N]\to E'[N]$ with $\bar ac+\bar ca+\ip\beta{\beta_0}\equiv1\pmod N$. Lemma~\ref{lem:K} applies to $\Phi_\beta$ and $\mat{\bar c}{-\beta_0^\dagger}{\beta_0}c$, and to their adjoints, on $U[N]$ and on $U[r]$ for $r\mid N$. So the $H_i$ are maximal isotropic and free of rank $8$.

On two copies of $U$ pass to the varieties $V_y$ of (b) for bases of $H_1[N_1^2]$ and $H_2[N_1^2]$, and apply Proposition~\ref{prop:V-interp} for $\Phi_\beta/N_1^2$. Each $\bar y$ has order $\nu$, and $(V_y)_z=V$ for $z\in\mathbf T_r$ with $e_\infty(z,y)=\zeta_\nu$, so Lemma~\ref{lem:V-array}(f) inverts these steps. We obtain a rejection, or an $N'^2$-isogeny $\Phi'$ of $U$ that maps $U[N_1^2]$ into $H_2$. If $\psi$ exists, then $\Phi'=\mat{\bar a}{-\psi^\dagger}\psi a$.

\step{\textup{(e)}, the decision.} Let $\psi_1:E\to E'$ be the fifth entry of the first column of $\Phi'$. Accept if this column agrees with that of $\Phi_\beta$ modulo $2^{j+2}$ and, except for $\psi_1$, with the same integers modulo primes $r\nmid N(p-1)$ whose product is at least $N_1^2$. The differences of the other entries have operator norm at most $2N'$ and are divisible by an integer $\ge4N'$, so they vanish by Lemma~\ref{lem:norm}(c). Hence $\deg\psi_1=n$. On $U[N_1^2]$ we have $\Phi_\beta^\dagger\Phi'=0$, which gives $a_i(\psi_1-\beta)=0$ for the coordinates $a_i$ of $a$. So $\psi_1$ has the matrix $M$.

\step{\textup{(e)}, the outputs.} For $r\nmid N$ the image of the cubical net of order $\nu$ of $U$ is a cubical net, and Lemma~\ref{lem:V-frame}(d) gives the matrix modulo $\nu^2$. A second execution, at a modulus whose odd part is prime to $N$, covers $r\mid N$. The unnormalized arrays are the points of a torsor under $\mathbb G_m^2$ over the variety, by Lemma~\ref{lem:V-array}(c). The formulas define morphisms on open subsets of these torsors, which induce the isogenies on points. For the step from $V$ to $V_y$ this holds on the \'etale covering $\mathbf V/(\mathbf T\cap\mathbf T')$ of both, whose sheets correspond to the values of $\alpha_1$ in Lemma~\ref{lem:V-array}(f). So they apply over the dual numbers $K[\epsilon]/(\epsilon^2)$ to the tangent vector at $0$ that is dual to $\dd\xc/\yc$. Then $\alpha_1$ is determined by $\alpha_1^\nu$ and its value modulo $\epsilon$. On $E'$ the row $1$ gives $\xc(\bar\xi)+\epsilon\,\yc(\bar\xi)\,\dd\psi$.
\end{proof}

\begin{definition}[unique encoding of an isogeny]\label{def:V-string}
In the notation of Lemma~\ref{lem:V-string}, let $\vartheta$ be the theta coordinates for $(\Phi e_i,\Phi e'_i/p)$, and let $x$ run over the generators of the cubical net of order $2^k$ of this basis and of the cubical nets of order $\nu\parallel c_0$ of the images of the canonical bases. The \emph{unique encoding} $\desc(\Phi)$ consists of the rows $0$ of the $\vartheta[x]$, and of the multiples of $\vartheta(h\Phi\xi_i)$, $0\le h\le3$, and $\vartheta(x\pm\Phi\xi_i)$ with first nonzero coordinate $1$.
\end{definition}
\begin{proof}[Proof of Lemma~\ref{lem:V-string}]
(a) Two $p$-isogenies with the same kernel differ by an isomorphism, which respects theta functions. By \eqref{eq:V-S} a cubical net of order $\nu$ depends only on the basis modulo $\nu^2$, and $4^k$ divides $2^{2f-1}$.

(b) Change the encoding of $W$ to the basis $(\Phi e_i,\Phi e'_i/p)$ at the order $2^k$, and take the rows $0$ of sums of points with unnormalized arrays.

(c) The map $\Phi$ is bijective on the $p'$-torsion. Lemma~\ref{lem:V-array}(c) gives unnormalized arrays with $\alpha=1$ for $\Phi\xi_i$, and Lemma~\ref{lem:V-frame}(b) gives the arrays.
\end{proof}

\begin{proof}[Proof of \textup{(Interpolation)} in Proposition~\ref{cor:V-encoding} for a modulus]
Uniqueness follows from Lemma~\ref{lem:norm}. It remains to compute an efficient representation of $\psi$ from its degree and its matrix at a modulus, and this matrix from an efficient representation. The following algorithms are Las Vegas, because a division by zero is detected. The algorithm of Theorem~\ref{thm:V-level2}(e) decides whether $\psi$ exists and gives the matrix at a smooth level prime to $p-1$, and Theorem~\ref{thm:interp}(a) applies. Conversely, Lemma~\ref{lem:V-frame}(a), (d) expresses the canonical basis modulo $\nu^2$ in the basis of $E[\nu^2]$. So values of $\psi$ give its matrix at a modulus $16N_1^2>4\sqrt{\deg\psi}$, and (e) gives it at all moduli. The dimension is bounded by Remark~\ref{rem:dimension}.
\end{proof}

\begin{remark}[splitting and pushforward in level $2$]\label{rem:V-split}
Parts (b), (c) of Theorem~\ref{thm:V-level2} also solve the task of Theorem~\ref{thm:interp}(c). Remove the powers of $2$ by isogenies of degree $2$, and take the map $\iota$ of the proof of Corollary~\ref{cor:pushout}(c) for an odd $m_1$ and a modulus $N\ge2n_1n_2$ prime to $n_1$. It is injective on the $2$-torsion. Moreover, a modulus above $4p^4$ may take the place of $N_*$ in Definitions~\ref{def:kets} and~\ref{def:operators} and in Proposition~\ref{cor:V-encoding}, whose proof uses only (Interpolation) at this level.
\end{remark}

\begin{remark}[error without repetition]\label{rem:V-once}
Let a circuit contain $t'$ reversible computations whose inputs and correct outputs do not depend on the random bits that define the points $\xi$, and let each be wrong with probability at most $\eps$ on every input. Then the wrong terms of a fixed unit vector have mean squared norm at most $\eps$. By a hybrid argument, which replaces the computations one at a time, we see that the mean error of the circuit is at most $2t'\sqrt\eps$, which is $p^{-1/2+o(1)}$ if $t'$ and $p\eps$ are $p^{o(1)}$.
\end{remark}
\section[The quotient and admissible map at moduli]{The quotient and the admissible map at moduli}\label{sec:VS-moduli}

We complete the proof of Proposition~\ref{prop:V-W} at moduli, in the notation of Sections~\ref{sec:V-ring} and~\ref{sec:VS-theta}. In this section, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli.

\step{The parameters \textup{(Definition~\ref{def:W}(b))}.}
The order $\fo$ has class number one, so the odd primes that are squares modulo $D'$ are norms from $\fo$. An element $a$ with $0<\abs a^2<p/4$ has $a_+a_-\ne0$, so it excludes one pair $\pm\kappa_0$. There are $(\uppi/(8\sqrt{D'})+o(1))\,p<0.23\,p$ such pairs $\pm a$. Hence more than half of the $\kappa_0\in\F_p^\times$ satisfy the condition, and lattice reduction identifies them.

\subsection{The pushforward}\label{sec:VS-step}
\begin{definition}[interpolation data]\label{def:V-known}
Let $N_1$ be odd and $\xi_i\in V'[p']$. \emph{Interpolation data for $\Phi'_s$ at $N_1$ and $(\xi_i)$} consist of
\begin{enumerate}
\item an encoding of $W_s$ for a uniformly distributed point $\xi$ that is independent of the other data,
\item the matrices of $\Phi'_s$ on $\mathbf T_2(\tilde A)$ modulo $2^{f+3}$ and on $\mathbf T_2(\tilde Z^{(p)})$ modulo $2^{2f-2}$,
\item the images of the $\xi_i$ and of the cubical nets of the canonical bases, of the orders $\nu\parallel c_0$ on $V'$ and of the orders $\nu\parallel N_1$ on $\tilde Z^{(p)}$.
\end{enumerate}
\end{definition}
Interpolation data for $\Phi'_1=\varphi'\Omega/2$ at every $N_1$ and $(\xi_i)$ are computed by Theorem~\ref{thm:V-level2}(a), (b), and part~(e) gives the points $B^\dagger\xi_i$ below. Interpolation data for $\Phi'_s$ give $\desc(\Phi'_s)$ by Lemma~\ref{lem:V-string}(b).

\begin{lemma}[computing the pushforward]\label{lem:V-quotient}
In Lemma~\ref{lem:V-step} let $R=2^iR_1$ with $i\le f-5$ and odd $R_1$ prime to $c_0N_1$, let $R^2$ be a modulus, and let $\abs{\delta_1}^2$ be odd. Interpolation data for $\Phi'_s$ at $R_1N_1$ and $(B^\dagger\xi_i)$, one quotient of $U$ and the matrix of $\psi_*$ at a modulus above $4\sqrt n$ give interpolation data for $\Phi'_*$ at $N_1$ and $(\xi_i)$, in polynomial time and except with probability $\poly/p$.
\end{lemma}
\begin{proof}
Theorem~\ref{thm:V-level2}(e), (a) gives the matrices of $B^\dagger$ modulo $2^{2f-1}$ and $\nu^2$.

\step{The quotient.} By the first formula in \eqref{eq:V-iota}, the isotropic group $\iota(W_*[R^2])$ is the sum of $H_0=\iota\Phi'_*(\tilde Z_*^{(p)}[R^2])$ and $\Phi'_s(\tilde A[R])$. So it lies in $H=H_0+(H_0^\perp\cap U[R])$, and $H^\perp=H_0^\perp\cap(H_0+U[R])=H$. The $2$-part of $H_0$ is free because $\abs{\delta_1}^2$ is odd. For $\nu\parallel R_1$, the images under $\iota\Phi'_*$ of the generators of the cubical net of $\tilde Z_*^{(p)}$ are integer combinations of known points on each factor of $U$. So Theorem~\ref{thm:V-level2}(a), (b) gives the quotient $\varphi$ by $H$. It is a map onto $W_*\times V''$ with first component $\iota^\dagger$, and $\varphi\iota/R^2$ is the inclusion of $W_*$ (Lemma~\ref{lem:split}(a)).

\step{The prime $2$.} The module $\mathbf T'=\Phi'_s\mathbf T_2(\tilde A)$ is the annihilator of $\Phi'_s\mathbf T_2(\tilde Z^{(p)})$, so it is known modulo $2^{2f-2}$. The module $\mathbf T_2(W_*)$ is the sum of $\varphi\mathbf T'/R$ and $\varphi\iota\Phi'_*\mathbf T_2(\tilde Z_*^{(p)})/R^2$. This gives $W_*[4]$, since $2f-2-2i\ge2$, and Theorem~\ref{thm:V-level2}(c) gives $W_*$ and the matrix of $\iota^\dagger$ modulo $2^{2f-1}$. By the second formula in \eqref{eq:V-iota}, $\Phi'_*$ is $\iota^\dagger(0,\bar\delta_1^{-1}\,\cdot\,,0)$ on $\mathbf T_2(\tilde Z_*^{(p)})$ and $\iota^\dagger\Phi'_s/R$ on $\mathbf T_2(\tilde A)$. After the projection onto $\mathbf T'$, the values of $\Phi'_s$ on $\mathbf T_2(\tilde A)$ are known modulo $2^{f+3}\mathbf T'+2^{2f-2}\mathbf T_2(W_s)$. The map $\iota^\dagger/R$ sends this module into $2^{f+3}\mathbf T_2(W_*)$, because $2f-2-i\ge f+3$.

\step{Points of odd order.} For the $\xi_i$ and the generators $x$ of the cubical nets of orders $\nu\parallel c_0$ or $\nu\parallel N_1$, evaluate $\varphi$ at $\iota\Phi'_*x/R^2$. The value is $(\Phi'_*x,0)$, so Theorem~\ref{thm:V-level2}(c) gives the array of $\Phi'_*x$.
\end{proof}

\subsection{The admissible map}
\begin{definition}[encoding of an admissible map]\label{def:V-embedding}
An admissible map $\iota:A\to U$ is \emph{encoded} by an encoding of $U$ for a point $\xi$ as in Definition~\ref{def:V-known}, the matrices of the orientation modulo $2^9$ and of $\iota$ modulo $2^8$, and unnormalized arrays of the values of $\iota$ at the canonical bases for a smooth level above $2^{10}\iota^\dagger\iota+2^6p^4$ that is prime to $p'$.
\end{definition}
In Section~\ref{sec:V-E0}, the $2$-isogenies are evaluated on unnormalized arrays by Lemma~\ref{lem:V-array}(g). The degrees of the $\varphi_i$ and of the $u_i^\dagger u_k$ are at most $2^8\iota^\dagger\iota$ and $16p^4$, so they are below a quarter of the level.

\begin{lemma}[descent at even integers]\label{lem:V-descent}
Lemma~\ref{lem:cm-quotient} holds for every integer $N=2^jN'$ prime to $p$, with odd $N'$, such that $J(V[2^j])$ is maximal isotropic in $V[2^j]$.
\end{lemma}
\begin{proof}
The proof uses that $N$ is a smooth level only to apply Lemma~\ref{lem:K} to $J$ and $J'/(2p)$. Apply it on $V[N']$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:V-W}\textup{(b)} at moduli]
\step{Step 1: values of $\Phi'_s$.} The endomorphism $\mat{p'}{-\Phi_s'^\dagger}{\Phi'_s}{p'}$ of $V'\times W_s$ has polarized degree $p'^2+p=4^{f-1}c_0^2$. Its kernel consists of the points $(p'P,-\Phi'_sP)$, so it is free, and $\desc(\Phi'_s)$ contains the data of Theorem~\ref{thm:V-level2}(d) for $j=f-1$. The value at $(x,0)$ is $(p'x,\Phi'_sx)$. So part (c) of that theorem gives the images under $\Phi'_s$ of the cubical nets of $V'$ whose orders are prime to $c_0$, and part (a) gives the encoding of $W_s$ with $k=f$. We use $\xi_1,\xi_2$ for the first factor of $W_s^2$ and $\xi_3,\xi_4$ for the second.

\step{Step 2: the norm equation.} Take a modulus $N\ge33\sqrt{n'p^3}$ prime to $c_0D'$ such that $2^{10}N$ is a modulus, and put $t=\kappa_Zs^{p+1}$. The number $s/\dd\psi'$ has trace $0$, so $n't=-(n's/\dd\psi')^2$ is a product of two non-squares in $\F_p^\times$. Fix $b_-$ with $n'tb_-^2=N^2$. The $b\in2\sqrt{-D'}\,\fo$ with this $b_-$, $b_+=tb_-$ and $n'\abs b^2\equiv N^2\pmod{p^2}$ form a coset of $2p\sqrt{-D'}\,\Lambda$, where $\Lambda=\{a\in\fo:a_+=ta_-\}$. Indeed, the addition of $2p\sqrt{-D'}\,a$ changes $\abs b^2$ by $2p(\sqrt{-D'})_+b_-(a_+-ta_-)$ modulo $p^2$.

The lattice $\Lambda$ has covolume $p\sqrt{D'}$. By the choice of $\kappa_0$, both vectors of a reduced basis have $\abs a^2\le16D'p/3$, so some $b$ has $\abs b^2\le64D'^2p^3/3<33^2p^3$. The integer $(N^2-n'\abs b^2)/p^2$ is even, because moduli are even, and congruent to $(N/p)^2$ modulo $D'$. Apply Lemma~\ref{lem:V-forms}(b) to it, and multiply $N$ and $b$ by $\epsilon$.

\step{Step 3: the relations.} The map $J_b$ commutes with $\fo$ and anticommutes with $\sigma$. So $J=J(a,b,\alpha)$ and $J'=J(a',0,\alpha')$ satisfy $JJ'+J'J=2(J'J)_{11}=2aa'-\bar\alpha\alpha'-\alpha\bar\alpha'$ and $J'_{11}=0$. As $D'\nmid x$, there are integers with $xx'+D'yy'+D'uu'=1$. Then \eqref{eq:cm-relations} holds for $J=J(pu\sqrt{-D'},b,p\alpha)$, $\alpha=x+y\sqrt{-D'}$, and $J'=J(u'\sqrt{-D'},0,x'+y'\sqrt{-D'})$.

\step{Step 4: descent.} Let $2^j\parallel N$, $W=W_s^2$ and $J_W=\Phi'_sJ\Phi_s'^{-1}$. The block $p\alpha\sigma$ is invertible on $V'[2^j]$, so the isotropic group $J(V'^2[2^j])$ is free and maximal. So Lemmas~\ref{lem:V-J} and~\ref{lem:V-descent} apply. Theorem~\ref{thm:V-level2}(e), (a), (b) gives the matrices of $J$ and the quotient $\varphi:W\to U$. The map $(\varphi,\varphi J_W/N)$ from $\mathbf T_2(W)^2$ onto $\mathbf T_2(U)$ is known modulo $2^{2f-1-j}$, and its product with $J_U$ is $(\varphi J_W/N,-\varphi)$. So $J_U$ is known modulo $2^{2f-1-j}$, where $j\le2f-13$. The admissible map $\iota$ is the restriction of $\varphi\,(\Phi'_s,0)$ to $A$, of polarized degree $pN$. Take a smooth level that is prime to $c_0p'N$.
\end{proof}
\section{Modular forms}\label{sec:S-forms}
This section contains the proofs that Section~\ref{sec:hecke} defers, those of Lemmas~\ref{lem:kernel-rules} and~\ref{lem:kernel-cusp}(a),~(b), and the results on $\cH$ that Sections~\ref{sec:V-stage}, \ref{sec:V-round} and~\ref{sec:V-explicit} use.

\subsection{Relations between the operators on curves}\label{sec:S-forms-rules}
\begin{proof}[Proof of Lemma~\ref{lem:kernel-rules}]
We prove the parts in reverse order.

\step{Part \textup{(c)}.} We have $(m_1,m')\gamma_1^{-1}=(m_1,m'-m_1)$, and replacing $m'$ by $m'+m_1$ in the sum gives the factor $\e(\det(m_1,m_2)/N)$. We have $(m_1,m')\gamma_2^{-1}=(-m',m_1)$. So for $M'=(-m',m'')$ the coefficient of $\ket{Z,M'}$ in $\op F_{\mathrm c}^*\varrho(\gamma_2)\op F_{\mathrm c}\ket{Z,M}$ is $N^{-2}\e(-(\det(-m',m_2)+\det(m_1,m''))/N)$, and the sum of the two determinants is $\ip M{M'}$. Finally, both $\varrho(\diag(a,d))\op F_{\mathrm c}$ and $\op F_{\mathrm c}\,\varrho(\diag(a,d^{-1}))$ take $\ket{Z,(m_1,m_2)}$ to $\op F_{\mathrm c}\ket{Z,(a^{-1}m_1,dm_2)}$, because $\det(m',m_2)=\det(d^{-1}m',dm_2)$.

\step{Part \textup{(b)}.} The first formula follows from $M(\varphi)^{-1}=n^{-1}M(\varphi^\dagger)$. For $\varphi:Z\to Z'$ of degree $n$, replace $m'$ by $n^{-1}\varphi m'$ in the sum $\op F_{\mathrm c}\ket{Z',(\varphi m_1,\varphi m_2)}$. We have $\det(n^{-1}\varphi m',\varphi m_2)=\det(m',m_2)$ and $(\varphi m_1,n^{-1}\varphi m')=\varphi(m_1,m')\,\delta_n^{-1}$, which gives the second formula. By (c), $\op F_{\mathrm c}\op B_n=\op F_{\mathrm c}\varrho(\delta_n)\op C_n=\varrho(\delta_n)^{-1}\op F_{\mathrm c}\op C_n=\op C_n\op F_{\mathrm c}$.

\step{Part \textup{(a)}: the products.} In $\op C_\ell\op C_n$, a pair of isogenies $\psi_1,\varphi$ through a curve $Z$ has the coefficient of $\varphi\psi_1$ in $\op C_{\ell n}$, divided by $\abs{\Aut Z}$. So an isogeny $\psi$ of degree $\ell n$ occurs once for each factorization $\psi=\varphi\psi_1$ with $\deg\varphi=\ell$, up to automorphisms of $Z$. These factorizations correspond to the subgroups of order $\ell$ of $\ker\psi^\dagger$. There are $\ell+1$ of them if $\psi$ is divisible by $\ell$, and one otherwise. For $p$ in place of $\ell$ there is one factorization on either side, because every isogeny of degree divisible by $p$ factors through $\Fr$ (Proposition~\ref{prop:residues}(a)). An isogeny of degree $p^2$ is $p$ times an isomorphism, so $\op C_p^*\op C_p=\varrho(p)\op C_{p^2}=\op C_1$, which is the identity on $\cV$.

\step{Part \textup{(a)}: the vector $f_0$.} The vector $f_0$ is a multiple of $\sum_Z\abs{\Aut Z}^{-1/2}\sum_{\det M=1}\ket{Z,M}$. Up to automorphisms of the source, $\ell+1$ isogenies of degree $\ell$ and one of degree $p$ have a given curve as their target. This gives the last two formulas.
\end{proof}

\subsection{Fourier expansions and Hecke operators}\label{sec:S-forms-expansion}
In Sections~\ref{sec:S-forms-expansion} and~\ref{sec:S-forms-norm} we use the notation of Section~\ref{sec:S-forms-induced}.\keeplead

\begin{lemma}[Fourier expansion]\label{lem:S-expansion}\leavevmode
\begin{enumerate}
\item A holomorphic function $\tilde F:\HH\to\cX$ that satisfies the transformation law in \eqref{eq:S-law} has an expansion $\sum_{n\in\Z}\hat F(n)\,\e(n\tau/(pN))$, and $\norm F<\infty$ if and only if $\hat F(n)=0$ for $n\le0$. In this case the coordinates of $\tilde F$ are cusp forms of weight $2$ for $\Gamma(pN)$. The space $\cH^{\mathrm{hol}}$ has finite dimension.
\item For $F\in\cH^{\mathrm{hol}}$ and $v_0\ge1$, the integral of $\norm{\tilde F}^2\dd u\,\dd v$ over the part $v>v_0$ of $\cF$ is at most $e^{-4\uppi(v_0-1)/(pN)}\norm F^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\tilde F(\tau+1)=\varrho(\gamma_1)\tilde F(\tau)$ and $\varrho(\gamma_1)^{pN}=1$. So $\tilde F$ has the period $pN$, which gives the expansion, and $\norm{\tilde F}$ has the period $1$. By Parseval's formula,
\[\mu(v)=\int_0^1\norm{\tilde F(u+\ii v)}^2\dd u=\sum_n\norm{\hat F(n)}^2e^{-4\uppi nv/(pN)}.\]
This function is integrable on $v>1$ if and only if $\hat F(n)=0$ for $n\le0$, and the part $v\le1$ of $\cF$ is compact. In that case $\mu(v+v_0-1)\le e^{-4\uppi(v_0-1)/(pN)}\mu(v)$, which gives (b). The group $\Gamma(pN)$ acts trivially on $\cX$, and by the transformation law the expansion at a cusp $\gamma\infty$ is the image under $\varrho(\gamma)$ of the expansion at $\infty$. So the coordinates are cusp forms, and these form a space of finite dimension.
\end{proof}

\begin{lemma}[Hecke operators on lattices in $\C$]\label{lem:kernel-hecke}
Let $\ell\nmid pN$ be a prime. Then $\op T_\ell$ is an operator on $\cH$ of norm at most $\ell+1$, and $\op T_\ell^*=\varrho(\ell)\op T_\ell$. It commutes with right translations and with the operators on $\cY$ that commute with $\varrho$. It preserves $\cH^{\mathrm{hol}}$, where it is the operator of Definition~\ref{def:forms}\textup{(c)} and satisfies \eqref{eq:kernel-hecke}.
\end{lemma}
\begin{proof}
The term of $\delta$ depends only on the coset $\Gamma\delta$, and $\delta\mapsto\delta\gamma$ permutes the cosets. So $\op T_\ell F(\gamma x)=\varrho(\gamma)\op T_\ell F(x)$. The commutation relations follow from the definition.

\step{Norm and adjoint.} Fix $\delta\in\Delta_\ell$. Then $\Delta_\ell=\Gamma\delta\Gamma$, and the cosets are the $\Gamma\delta\gamma$ with $\gamma\in\Gamma_\delta\backslash\Gamma$, where $\Gamma_\delta=\Gamma\cap\delta^{-1}\Gamma\delta$ has index $\ell+1$. Unfolding the sum gives
\[\braket{F'}{\op T_\ell F}=\int_{\Gamma_\delta\backslash{\SL_2(\R)}}\braket{\varrho(\delta)F'(x)}{F(\delta x)}\,\dd x.\]
Put $\delta'=\ell\delta^{-1}\in\Delta_\ell$. The substitution $x\mapsto\ell^{-1/2}\delta x$ maps this quotient to $\Gamma_{\delta'}\backslash{\SL_2(\R)}$ and preserves the measure. So the two factors have the squared norms $(\ell+1)\norm{F'}^2$ and $(\ell+1)\norm F^2$, and the Cauchy--Schwarz inequality gives the bound. Since $\varrho(\delta)=\varrho(\ell)\varrho(\delta')^{-1}$, the substitution also shows that the integral equals $\braket{\varrho(\ell)\op T_\ell F'}F$.

\step{Coefficients.} In weight $2$, $\op T_\ell$ maps $\tilde F(\tau)$ to $\sum_\delta\ell\,(c\tau+d)^{-2}\varrho(\delta)^{-1}\tilde F(\delta\tau)$, which is holomorphic if $\tilde F$ is. The matrices $\mat1{jN}0\ell$, $0\le j<\ell$, and $\diag(\ell,1)$ represent the cosets and fix $\xi_0$. The former are congruent to $\delta_\ell$ modulo $N$, and the mean of $\tilde F_{\xi_0}((\tau+jN)/\ell)$ over $j$ is $\sum_na_F(\ell n)\,\e(n\tau/N)$. The latter equals $\ell\delta_\ell^{-1}$. Hence
\[a_{\op T_\ell F}(n)=\varrho(\delta_\ell)^{-1}a_F(\ell n)+\ell\,\varrho(\ell)^{-1}\varrho(\delta_\ell)\,a_F(n/\ell),\]
and we apply $\varrho(\delta_n)^{-1}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:kernel-cusp}(a),~(b)]
Write the function in (a) as $\tilde F_{\xi_0}$. The points $\xi\ne\xi_0$ are the $\xi_0\gamma$ with $\gamma=\gamma_2^{}\gamma_1^j$, and $\varrho(\gamma)\tilde F_{\xi_0\gamma}(\tau)$ is the value of $\tau^{-2}\tilde F_{\xi_0}(-1/\tau)$ at $\tau+j$. So (a) is Lemma~\ref{lem:S-expansion}(a), and (b) is contained in Lemma~\ref{lem:kernel-hecke}.
\end{proof}

\subsection{The Petersson norm by unfolding}\label{sec:S-forms-norm}
Let $\op P^\times$ be the projector of $\cY$ onto the sum of the spaces $\cY_d$, $d\in(\Z/N)^\times$.\keeplead

\begin{lemma}[Petersson norm by Rankin--Selberg unfolding]\label{lem:kernel-norm}
Let $N$ and $\varrho$ be as in Definition~\ref{def:forms}, and let the mean of $\varrho(\gamma)^*\op P^\times\varrho(\gamma)$ over $\gamma\in\SL_2(\Z/N)$ be a scalar $\varsigma$. Every $F\in\cH^{\mathrm{hol}}$ satisfies
\[\varsigma\norm F^2=\frac{(p+1)N^2}{48\uppi}\ \lim_{s\to1^+}\ (s-1)\sum_{n\ge1,\ \gcd(n,N)=1}\norm{b_F(n)}^2n^{-1-s}.\]
\end{lemma}
\begin{proof}
Put $\op P'=\op P^\times\otimes\proj{\xi_0}$, so that $\op P'\tilde F$ is the sum of the terms of $\tilde F_{\xi_0}$ whose index is prime to $N$. Let $s>1$.

\step{Unfolding.} We compute the integral of $v^s\norm{\op P'\tilde F}^2\dd u\,\dd v$ over $\Gamma_\infty\backslash\HH$ in two ways. On the strip $0\le u<1$, Parseval's formula gives the right side below. On the other hand, the sets $\gamma\cF$ with $\gamma\in\Gamma_\infty\backslash\Gamma$ tile $\Gamma_\infty\backslash\HH$, the measure $\dd u\,\dd v/v^2$ is invariant, and the value of $v\norm{\op P'\tilde F}$ at $\gamma\tau$ is $v\norm{\op P'\varrho(\gamma)\tilde F(\tau)}$ by \eqref{eq:S-law}. Hence
\begin{equation}\label{eq:kernel-unfold}
\int_\cF\sum_{\gamma\in\Gamma_\infty\backslash\Gamma}(\im\gamma\tau)^s\norm{\op P'\varrho(\gamma)\tilde F(\tau)}^2\dd u\,\dd v=\sum_n\norm{b_F(n)}^2\Bigl(\frac N{4\uppi n}\Bigr)^{1+s}\int_0^\infty t^se^{-t}\dd t.
\end{equation}

\step{The limit $s\to1^+$.} Upper triangular matrices modulo $N$ normalize the group generated by $\gamma_1$, so they permute the spaces $\cY_d$, $d\in(\Z/N)^\times$. Hence $\op P'$ commutes with $\varrho(\Gamma_0(pN))$, and $\norm{\op P'\varrho(\gamma)\tilde F(\tau)}$ depends only on the coset $\Gamma_0(pN)\gamma$. The sum of $(\im\gamma\tau)^s$ over one coset is a value of the Eisenstein series of $\Gamma_0(pN)$ at the cusp $\infty$. This series has a simple pole at $s=1$, whose residue is the inverse of the area $[\Gamma:\Gamma_0(pN)]\,\uppi/3$ \cite[Proposition~6.13]{Iwa}. Hence $s-1$ times the integrand tends to $3/\uppi$ times the mean of $\norm{\op P'\varrho(\gamma)\tilde F(\tau)}^2$ over the image $\SL_2(\Z/N)\times\SL_2(\F_p)$ of $\Gamma$. The mean of the conjugates of $\proj{\xi_0}$ is the scalar $1/(p+1)$. So the limit is $3\varsigma\norm{\tilde F(\tau)}^2/(\uppi(p+1))$. Multiply \eqref{eq:kernel-unfold} by $s-1$ and apply dominated convergence. It applies because $(s-1)\sum_\gamma(\im\gamma\tau)^s\ll v^2$ on $\cF$ for $1<s\le2$, and $v^2\norm{\tilde F}^2$ is integrable by Lemma~\ref{lem:S-expansion}(b).
\end{proof}
\section{Sums over primes}\label{sec:S-forms-primes}

Part~(a) of Heuristic~\ref{h:primes} is a theorem, and we prove part~(b) under \GRH. In this section newforms have weight $2$ and are written as in Section~\ref{sec:hecke-eichler}, and $\cond(g)$ is the conductor of $g$.\keeplead

\begin{restatedheuristic}{h:primes}{sums over primes}
Let $Y\ge2$ and $\mathfrak n\ge1$, and let $\ell\le Y$ run over the primes that do not divide $\mathfrak n$. The following formulas hold with absolute implied constants.
\begin{enumerate}
\item For every Dirichlet character $\chi$ modulo $\mathfrak n$, with $\epsilon_\chi=1$ if $\chi$ is principal and $\epsilon_\chi=0$ otherwise,
\[\sum_\ell\chi(\ell)\log\ell=\epsilon_\chi Y+O\bigl(\sqrt Y\log Y\log(Y\mathfrak n)\bigr).\]
\item For every newform $g=\sum_n\sqrt n\,\lambda_g(n)\,\e(n\tau)$ of weight $2$ whose conductor divides $\mathfrak n$,
\[\sum_\ell\abs{\lambda_g(\ell)}^2\log\ell=Y+O\bigl(\sqrt Y\log Y\log(Y\mathfrak n)\bigr).\]
\end{enumerate}
\end{restatedheuristic}
Part~(a) is known (Fact~\ref{fact:dirichlet}). Under \GRH, we prove the formula in~(b) for a pair of newforms $g,g'$ (Lemma~\ref{lem:primesums}), since Section~\ref{sec:VS-trace} uses the case $g\ne g'$.

\begin{fact}[prime number theorem for Dirichlet $L$-functions; {\cite[Theorem~5.15]{IK}, \cite{GRHLean}}]\label{fact:dirichlet}
Heuristic~\ref{h:primes}\textup{(a)} holds.
\end{fact}
The theorem of \cite{IK} applies to the primitive character that induces $\chi$. It assumes the Riemann hypothesis for the $L$-function of this character, which is proved in \cite{GRHLean}. The higher prime powers contribute $O(\sqrt Y)$, and the primes that divide $\mathfrak n$ at most $\log\mathfrak n$.

\begin{lemma}[prime number theorem for Rankin--Selberg $L$-functions; {\cite[Section~5.12, Theorem~5.15]{IK}, \cite{BH}}]\label{lem:primesums}
Assume \GRH. Let $g,g'$ be newforms of conductors dividing $\mathfrak n$, and let $Y\ge2$. Let $[g=g']$ be $1$ if $g=g'$ and $0$ otherwise. Then, with an absolute implied constant,
\[\sum_{\ell\le Y,\ \ell\nmid\mathfrak n}\lambda_g(\ell)\overline{\lambda_{g'}(\ell)}\log\ell=[g=g']\,Y+O\bigl(\sqrt Y\,\log Y\,\log(Y\mathfrak n)\bigr).\]
\end{lemma}
For $\mathfrak n\le p^{O(1)}$ the estimate separates two newforms by the primes of any size $Y\ge T$. For conductor $p$ compare \cite[Theorem~3.6]{MDJ}. The proof of Theorem~\ref{thm:V-moment-filter} applies the estimate to twists, in order to restrict to the primes that are squares modulo a level. We deduce the lemma from the next fact.

\begin{fact}[Rankin--Selberg $L$-functions; {\cite[Section~5.12]{IK}, \cite[Section~8]{JPSS}, \cite{BH}}]\label{fact:rankin}
Let $g,g'$ be newforms. Let $L(s,g\times\bar g')$ have the local factors of \textup{\cite{JPSS}}, written as $\prod_{j=1}^4(1-\alpha_j(\ell)\ell^{-s})^{-1}$, and let $\mathfrak f$ be its conductor.
\begin{enumerate}
\item $\mathfrak f\le(\cond(g)\cond(g'))^2$, and $\sum_j\alpha_j(\ell)=\lambda_g(\ell)\overline{\lambda_{g'}(\ell)}$ for primes $\ell\nmid\cond(g)\cond(g')$.
\item If the components at $\ell$ of the automorphic representations of $g$ and $g'$ are tempered, then $\abs{\alpha_j(\ell)}\le1$, with equality if $\ell\nmid\mathfrak f$.
\item Assume \GRH, and suppose that $\abs{\alpha_j(\ell)}\le1$ for all $j$ and all primes $\ell$, with equality if $\ell\nmid\mathfrak f$. Then, for $Y\ge2$ and with an absolute implied constant,
\[\sum_{\ell\le Y}\bigl(\alpha_1(\ell)+\dots+\alpha_4(\ell)\bigr)\log\ell=[g=g']\,Y+O\bigl(\sqrt Y\,\log Y\,\log(Y\mathfrak f)\bigr).\]
\end{enumerate}
\end{fact}
The equality in (b) holds because $\ell\nmid\mathfrak f$ occurs only for two principal series such that the four quotients of their inducing characters are unramified. Part (c) is \cite[Theorem~5.15]{IK} for $L(s,g\times\bar g')$, which has degree $4$, a gamma factor that does not depend on $g$ and $g'$, and a pole of order $[g=g']$ at $s=1$. The higher prime powers in that theorem contribute $O(\sqrt Y)$.

\begin{proof}[Proof of Lemma~\ref{lem:primesums}]
We first show that all local components are tempered. A component that is square-integrable modulo the center is tempered. Any other component is an irreducible principal series that is unitary. So it is induced from unitary characters, or it becomes unramified after a twist by a Dirichlet character, and then Deligne's bound (Fact~\ref{fact:kernel-newforms}(b)) applies to the twisted newform. Hence Fact~\ref{fact:rankin}(c) applies, with $\mathfrak f\le\mathfrak n^4$. The primes that divide $\mathfrak n$ contribute at most $4\log\mathfrak n$.
\end{proof}

\begin{proof}[Proof of Heuristic~\ref{h:primes}, part~(b) under \GRH]
Part (a) is Fact~\ref{fact:dirichlet}; part~(b) is the case $g=g'$ of Lemma~\ref{lem:primesums}.
\end{proof}
\section{Fractions in random intervals}\label{sec:VS-fractions}

Heuristic~\ref{h:fractions} concerns the set $\mathcal Q$ of Algorithm~\ref{alg:V-fractions}. It follows from a bound for finite sets of prime denominators (Lemma~\ref{lem:V-variance}).\keeplead

\begin{restatedheuristic}{h:fractions}{fractions in random intervals}
Let $N$ be a level, $K\ge C_0/2$ and $\delta>0$, and let $\mathcal Q$ be the set of the fractions whose denominator is a prime $c\nmid Np$ with $\abs{c-K}\le\eta K/2$. For uniformly distributed $\alpha\in[0,1)$, the variance of $\abs{\mathcal Q\cap[\alpha,\alpha+\delta)}$ is at most $1+2\eta$ times its mean $\delta\abs{\mathcal Q/\Z}$.
\end{restatedheuristic}

\begin{lemma}[fractions in a random interval]\label{lem:V-variance}
Let $\mathcal C$ be a finite set of primes above an integer $K_0\ge1$, let $\delta>0$, let $\alpha$ be uniformly distributed in $[0,1)$, and let $X$ be the number of rational numbers in $[\alpha,\alpha+\delta)$ whose denominator lies in $\mathcal C$. Then $\mathbb EX=\delta\sum_{c\in\mathcal C}(c-1)$ and $\operatorname{Var}X\le(1+2\abs{\mathcal C}/K_0)\,\mathbb EX$.
\end{lemma}
\begin{proof}
Let $h_k$ be the number of elements of $k^{-1}\Z$ in the interval minus $k\delta$, so that $X-\mathbb EX=\sum_c(h_c-h_1)$. The function $h_k+k\delta$ takes two consecutive integer values, so $\mathbb Eh_k^2\le k\delta$. The Fourier coefficients of $h_k/k$ are those of $h_1$ at the multiples of $k$ and vanish elsewhere. Hence $\mathbb Eh_kh_{k'}=\mathbb Eh_{kk'}^2/(kk')\in[0,\delta]$ for coprime $k,k'$. It follows that
\[\mathbb E(h_c-h_1)^2=(1-2/c)\,\mathbb Eh_c^2+\mathbb Eh_1^2\le(c-1)\delta,\qquad\mathbb E(h_c-h_1)(h_{c'}-h_1)\le2\delta\quad(c\ne c'),\]
so $\operatorname{Var}X\le\mathbb EX+2\delta\abs{\mathcal C}^2$, and $\mathbb EX\ge\delta K_0\abs{\mathcal C}$.
\end{proof}

\begin{proof}[Proof of Heuristic~\ref{h:fractions}]
Apply Lemma~\ref{lem:V-variance} to the set $\mathcal C$ of the denominators, which exceed $K_0=\lfloor3K/4\rfloor$. They are odd and lie in an interval of length $\eta K$, and $K\ge\eta^{-8}/2$, since $C_0=T^2=\eta^{-8}$ (Definition~\ref{def:V-modulus}). So $\abs{\mathcal C}\le\eta K/2+1\le\eta K_0$.
\end{proof}
\section{Equidistribution of isogenies}\label{sec:VS-equi}

We prove Heuristic~\ref{h:interp}, in the notation of Sections~\ref{sec:isog}, \ref{sec:V-last} and~\ref{sec:hecke-theta}, with $\OO=\End(A)$. We recall the main objects.
\begin{itemize}
\item $Z$ runs over the curves in canonical form. The lattice $L_Z=\Hom(A,Z)$ has rank $4$, the quadratic form $\deg$ and its polar form $\ip\cdot\cdot$. The sublattices $L_Z^\circ$ and $L_s$ are given by $\dd\psi=0$ and $\dd\psi\in\F_ps$, where $s\in\F_q^\times$. A curve has $\sigma^*(n)$ kernels of isogenies of degree $n$.
\item The residue class $x(\psi)=(M(\psi),\dd\psi)\in M_2(\Z/N)\times\F_q$ is the class of $\psi$ modulo $NL_Z^\circ$, and $\op F_{\kappa_Z}$ is the Fourier transform \eqref{eq:poisson} of the group of these classes. The operator $\Res_N$ maps $\ket\psi$ to $\ket{Z,\kappa_Z,x(\psi)}$ if $\deg\psi\le TNp$. On matrices, $\varrho(\gamma)$ is the right multiplication by $\gamma^{-1}$, and $\op F_{\mathrm c}$ is the Fourier transform of the second column.
\item For $4Tp^2\le w\le p^7$, the Gaussian state $\Theta_w$ has the coefficient $c_w\abs{\Aut Z}^{-1/2}e^{-2\uppi\deg\psi/w}$ at $\ket\psi$, $\psi\in L_Z$, where $c_w^{-2}\nearly w^2(p-1)/(96p)$.
\end{itemize}

\begin{restatedheuristic}{h:interp}{second moment, interpolation}
Let $t_*\in[1,\sqrt T]$ be an integer, $N$ a level with $16T^2p<N\le p^2$, and $w=Np/t_*$. Let $\Res$ be the restriction of $\Res_N$ to the degrees up to $t_*^2Np$, and put $\op F=\Res^*\op F'\Res$ with the operator $\op F'$ of Lemma~\ref{lem:fourier}. Let $g:\Z\to[-1,1]$ vanish outside $[1,Np]$, and let $\abs{\sum_{n\le x}g(n)\sigma^*(n)}\le\eta_2w^2$ for all $x$. Then $\norm{\op Fg(\deg)\Theta_w}\ll t_*\eta_2+p^{-1/3}$.
\end{restatedheuristic}

\begin{theorem}[second moment, interpolation]\label{thm:V-moment-interp}
Heuristic~\ref{h:interp} holds.
\end{theorem}
For $\psi,\psi'\in L_Z$ of degree up to $t_*^2Np$ we have $\bra{\psi'}\op F\ket\psi=\e\bigl(-\ip\psi{\psi'}/(Np)\bigr)/(N^2p)$. In outline, the squared norm is an integral of exponential sums over the lattices $L_Z$ at points of $L_Z\otimes\R$ near $0$ (Lemma~\ref{lem:V-cusp}). These sums are values of Hecke operators on functions of a curve and a direction. The constant function has the eigenvalues $\sigma^*(n)$ and gives the first term, and the Ramanujan bound gives the second (Lemma~\ref{lem:V-ramanujan}).
The case $c>1$ of Lemma~\ref{lem:V-ramanujan} and row~(ii) of Lemma~\ref{lem:V-cusp} are used only in Section~\ref{sec:V-law}.

\begin{definition}[cosets and spheres]\label{def:V-cosets}
Let $c$ be $1$ or a positive multiple of $p$. Put $L_Z^\R=L_Z\otimes\R$, with the norm $\abs\cdot^2=2\deg$, and let $S_Z$ be the sphere $\deg\be=1$ of \emph{directions}, with its invariant probability measure. Put $\Lambda_Z=L_Z$ if $c=1$ and $\Lambda_Z=(c/p)L_Z^\circ$ otherwise.
\begin{enumerate}
\item $\mathcal Z_c=\bigoplus_Z\ell^2(L_Z/\Lambda_Z)\otimes L^2(S_Z)$ and $\one_\chi=\sum_{Z,x}\abs{\Aut Z}^{-1/2}\bar\chi(\deg x)\ket{Z,x}\otimes1$ for a function $\chi$ on $\Z/c$, with $\one=\one_1$. An isogeny $\varphi:Z\to Z'$ of degree $n$ maps $\ket{Z,x}\otimes g$ to $\ket{Z',\varphi x}\otimes g(\varphi^\dagger\,\cdot\,/\sqrt n)$, and $\op C_n$ is given by Definition~\ref{def:pairs}(b).
\item $\hat b_x(\bv)=\sum_{\psi\in x}b(\psi)\,\e(\ip\psi\bv)$ for a summable function $b$ on $x\subseteq L_Z$ and $\bv\in L_Z^\R$.
\end{enumerate}
\end{definition}
For $c>1$ we have $\Lambda_Z=cL_Z^\#$, with the dual lattice $L_Z^\#$, by Proposition~\ref{prop:residues}(d), so the degree modulo $c$ is a function on $L_Z/\Lambda_Z$. We have $\op C_{nn'}=\op C_n\op C_{n'}$ for coprime $n,n'$. Write $\trd\be=\ip1\be$ on $S_A$, so that $\ip\psi\be=\trd(\psi^\dagger\be)$ on $S_Z$. If $b$ is a function of the degree with $b(0)=0$, then for $r\ge0$
\begin{equation}\label{eq:V-hecke}
\sum_{Z,x}\abs{\Aut Z}^{-1/2}\ket{Z,x}\otimes\hat b_x(r\,\cdot\,)=\abs{\Aut A}^{1/2}\sum_{n\ge1}b(n)\,\op C_n\bigl(\ket{A,1}\otimes\e(r\sqrt n\trd)\bigr).
\end{equation}
The mean $J^\circ(t)$ of $\e(t\trd)$ over $S_A$ is $J_1(4\uppi t)/(2\uppi t)$. With the Bessel functions $J_1,J_2$,
\begin{equation}\label{eq:V-bessel}
\abs{J^\circ(t)}\le1,\qquad tJ^{\circ\prime}(t)=-2J_2(4\uppi t)\ll\min(t,t^{-1/2}).
\end{equation}

\begin{lemma}[Ramanujan bound]\label{lem:V-ramanujan}
Let $c$ be $1$ or a positive multiple of $p$. The space $\op C_1\mathcal Z_c$ has an orthonormal basis of joint eigenvectors of the $\op C_n$, $\gcd(n,c)=1$. On each of them the eigenvalues have absolute value at most $\sigma_0(n)\sqrt n$, or they are $\chi(n)\sigma^*(n)$ for a character $\chi$ modulo $c$. In the span of the classes $x$ of degree prime to $c$, the eigenspace for $\chi\sigma^*$ is the line of $\one_\chi$.
\end{lemma}
For functions that are constant on the spheres this is in \cite[Theorem~3.10]{PW}. The other functions lead to modular forms of higher weight.
\begin{proof}
The formulas of Lemma~\ref{lem:kernel-rules}(a) and $\op C_n^*=\varrho(n)\op C_n$ hold with the map $\ket{Z,nx}\mapsto\ket{Z,x}$ in place of $\varrho(n)$. So these $\op C_n$ are normal and commute, and $\op C_p$ is unitary if $c=1$.

\step{Automorphic forms.} Let $x'$ run over the generators of the right $\OO$-module $L_Z/cL_Z$, put $B=\OO\otimes\Q$, and let $U$ be the group of the units of $\OO\otimes\hat\Z$ that are $1$ modulo $c$, the principal congruence subgroup. The triples $(Z,x',\be)$ up to isomorphism form the set $B^\times\backslash(B\otimes\A)^\times/\R_{>0}U$. The maps $x'\mapsto x'\beta+\Lambda_Z$, $\beta\in\OO$, commute with isogenies and have fibers of one size. Their images are equal or disjoint and cover $L_Z/\Lambda_Z$, and the image for $\beta=1$ consists of the classes of degree prime to $c$. So $\op C_1\mathcal Z_c$ is an orthogonal sum of spaces of automorphic forms with unitary central characters.

\step{Eigenvalues.} An automorphic representation of dimension $1$ is spanned by a character of the reduced norm $\nrd$, which is trivial on $\nrd U=(1+c\hat\Z)\cap\hat\Z^\times$. The others have the eigenvalues $n^{-j/2}a_g(n)$, $\gcd(n,pc)=1$, for a newform $g$ of weight $j+2\ge2$ \cite[Theorem~14.4]{JL}, and $\abs{a_g(n)}\le\sigma_0(n)n^{(j+1)/2}$ \cite[Th\'eor\`eme~8.2]{Del}.
\end{proof}

\begin{lemma}[theta series at a cusp]\label{lem:V-cusp}
Let $N$ be prime to $p$, and let $L$, $N_0$, $\bar\psi$, $L'$, $\gamma$, $\op U$ and $\Lambda$ be given by one row of the following table, where $\gamma=\mat a*cd$ and $L^\#$ is the dual lattice of $L$.
\begin{center}\keepnext\small\upshape
\begin{tabular}{@{}cccccccc@{}}\toprule
&$L$&$N_0$&$\bar\psi$&$L'$&$\gamma$&$\op U$&$\Lambda$\\\midrule
(i)&$L_Z$&$Np$&$x(\psi)$&$NL_Z^\circ$&$\gamma_2$&$-\op F_{\kappa_Z}$&$L_Z$\\
(ii)&$L_s$&$N$&$M(\psi)$&$NL_s$&in $\Gamma_0(p^2)$&$\op F_{\mathrm c}^*\varrho(\gamma)\op F_{\mathrm c}^{}$&$cL_s^\#$\\\bottomrule
\end{tabular}
\end{center}
\begin{enumerate}
\item The theta series with characteristics $\theta(\tau;\by,\by')=\sum_{\psi\in L}\e\bigl((\tau\deg(\psi+\by')-\ip{\psi+\by'/2}\by)/N_0\bigr)\ket{\bar\psi}$ satisfies $\theta(\gamma\tau;a\by,c\by)=(c\tau+d)^2\,\op U\,\theta(\tau;\by,0)$ for $\by\in L_Z^\R$.
\item Let $N,c,w,w'\in[1,p^{O(1)}]$, let $\deg\ge\sqrt T(w+w')$ on $L'\setminus\{0\}$, let $\abs{b(\psi)}\le p^{O(1)}e^{-2\uppi\deg\psi/w}$ on $L$, and put $u=\sum_{\psi\in L}b(\psi)\,\e(a\deg\psi/(cN_0))\ket{\bar\psi}$. Then
\[\sum_{\psi\in L}e^{-4\uppi w'\deg\psi/(cN_0)^2}\,\abs{\braket{\bar\psi}{\op U^*u}}^2\ \nearly\ \vol(L_Z^\R/\Lambda)\sum_{x\in L/\Lambda}\ \int e^{-4\uppi w'\deg\bv}\,\abs{\hat b_x(\bv)}^2\,\dd\bv .\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In row (i) the transformation law holds for all $\gamma\in\SL_2(\Z)$, with the Weil representation $\omega$ \cite[Theorem~4.1]{Bor}, which Theorem~\ref{thm:theta} writes out in two cases. For row (ii) apply it to $p\tau$, $p\by$ and $\gamma'=\delta_p^{-1}\gamma\delta_p^{}$, and sum the components $\dd\psi\in\F_ps$. The representation $\omega$ is a tensor product. Its factor on $M_2(\Z/N)$ is $\gamma'\mapsto\op F_{\mathrm c}^*\varrho(\delta_p^{}\gamma'\delta_p^{-1})\op F_{\mathrm c}^{}$, by the formulas of Lemma~\ref{lem:kernel-rules}(c), which hold for every $N$, for $\gamma'=\gamma_1,\gamma_2$. Its factor on $\F_q$ maps a matrix that is diagonal modulo $p$ to a homothety with ratio in $\F_p^\times$ \cite[Proposition~4.1.3]{Bum}. In row~(i) we have $\op U=\omega(\gamma_2)$ by \eqref{eq:poisson}, while in Section~\ref{sec:V-fractions} the letter $\op U$ denotes $-\omega(\gamma)$ in the case of $L_Z$.

(b) Put $v=w'/(c^2N_0)$ and
\[\phi(\by)=\theta(-d/c+\ii v;-\by/c,0)=\sum_{\psi\in L}e^{-2\uppi w'\deg\psi/(cN_0)^2}\,\e\bigl((\ip\psi\by-d\deg\psi)/(cN_0)\bigr)\ket{\bar\psi}.\]
By the orthogonality of characters, the left side is the mean of $\abs{\braket{\op U\phi(\by)}u}^2$ over $\by\in L_Z^\R/cN_0L^\#$.

\step{Step 1: the transformation law.} We have $\gamma(-d/c+\ii v)=a/c+\ii N_0/w'$ and $\deg(\psi-\by)+\ip{\psi-\by/2}\by=\deg\psi$. So $-(cv)^2\op U\phi(\by)$ is the sum of the $\e(a\deg\psi/(cN_0))\,e^{-2\uppi\deg(\psi-\by)/w'}\ket{\bar\psi}$. Since $\bar\psi$ is the class of $\psi$ modulo $L'$,
\[-(cv)^2\braket{\op U\phi(\by)}u=\sum_{\beta\in L'}\e\Bigl(-\frac{a\deg\beta}{cN_0}\Bigr)I_\beta(\by-\beta),\qquad I_\beta(\by)=\sum_{\psi\in L}b(\psi)\,\e\Bigl(-\frac{a\ip\psi\beta}{cN_0}\Bigr)e^{-2\uppi\deg(\psi-\by)/w'}.\]

\step{Step 2: different terms.} From $\deg\psi/(2w)+\deg(\psi-\by)/w'\ge\deg\by/(2w+w')$ we get $\abs{I_\beta(\by)}\le p^{O(1)}e^{-2\uppi\deg\by/(2w+w')}$. We have $\deg(\by-\beta)+\deg(\by-\beta')\ge\frac12\deg(\beta-\beta')$, so the products of different terms are negligible in total.

\step{Step 3: squares.} The function $I_\beta$ depends only on $\beta$ modulo $cN_0L^\#\subseteq L'$, so the squares contribute $\sum_\beta\int_{L_Z^\R}\abs{I_\beta}^2$ to the integral, over $\beta\in L'/cN_0L^\#$. The form $a\ip\psi\beta/(cN_0)$ is a perfect pairing of this group with $L/\Lambda$, which $c$ annihilates. By Parseval's formula on $L/\Lambda$ and on $L_Z^\R$, this sum is $[L:\Lambda]\,w'^4$ times the sum of the integrals in the lemma. Divide by $(cv)^4\vol(L_Z^\R/cN_0L^\#)=w'^4/\vol(L_Z^\R/L)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V-moment-interp}]
Let $\Phi(r)$ be the squared norm of \eqref{eq:V-hecke} for $c=1$ and $b(n)=g(n)e^{-2\uppi n/w}$. By \eqref{eq:V-bessel}, $J^\circ$ has bounded variation on $[0,\infty)$. By Lemma~\ref{lem:V-ramanujan}, Fact~\ref{fact:curves}(c) and partial summation,
\[\Phi(r)\le\frac{24}{p-1}\Bigl\lvert\,\sum_nb(n)\sigma^*(n)J^\circ(r\sqrt n)\Bigr\rvert^2+6\Bigl(\sum_n\abs{b(n)}\sigma_0(n)\sqrt n\Bigr)^2\ll\frac{\eta_2^2w^4}p+w^3(\log p)^2 .\]
Here $24/(p-1)=\norm\one^{-2}$ and $6\ge\abs{\Aut A}$. Apply Lemma~\ref{lem:V-cusp}(b), row (i), to each $Z$, with $w'=w/(2\uppi t_*)$, and use $\op F^*\ket\psi=\op F\ket{-\psi}$. The degrees on $NL_Z^\circ\setminus\{0\}$ are at least $N^2p$. The weight on the left is at least $e^{-2}$ for degrees up to $t_*^2Np$, and the weight on the right has the integral $(2w')^{-2}$. So the squared norm is $\ll c_w^2\,p\,w'^{-2}\sup\Phi\ll t_*^2\eta_2^2+t_*^3(\log p)^2/N$, up to a negligible term.
\end{proof}
\section{The second moment of the filter}\label{sec:VS-trace}

We prove Heuristic~\ref{h:filter} under \GRH, in the notation of Sections~\ref{sec:hecke} and~\ref{sec:V-stage}. So $N$ is a level with $16\le N<p$ that is $T$-rough or a power of two, and $Q=pN$. We recall the main objects.
\begin{itemize}
\item \emph{Eigenvectors.} The Brandt module $\cW$ is spanned by the orbit vectors $\kket{Z,M}$ with $M\in\SL_2(\Z/N)$, and $\dim\cW=(p-1)\abs{\SL_2(\Z/N)}/24$. For $n$ prime to $N$, the Brandt operator $\op B_n$ is the Hecke operator $\op C_n$ of Definition~\ref{def:pairs} followed by $M\mapsto M\delta_n^{-1}$. Let $(f_i)_{i\ge0}$ be an orthonormal basis of $\cW$ as in Lemma~\ref{lem:V-two}(a), with $\op B_nf_i=\sqrt n\,\lambda_i(n)f_i$. Let $i\ge1$. The newform $g_i$ has the character $\chi_i$, and $\lambda_{g_i}(n)=\lambda_i(n)$ for $n$ prime to $Q$. The vector $f_i'=\op F_{\mathrm c}f_i$ generates an irreducible representation $\varrho_i$ of $\GL_2(\Z/N)$ under right multiplication (Definition~\ref{def:kernel-curves}), and $\hat\theta_i$ is the unit vector along the theta series $\theta_{f_i}\in S_2(\varrho_i)$.
\item \emph{Functions.} Let $\varrho$ be a unitary representation of $\GL_2(\Z/N)$ on a space $\cY$ of finite dimension, with $\varrho(-1)=1$. An integer matrix $\delta$ of determinant prime to $Q$ acts on $\cX=\cY\otimes\ell^2(\PP^1(\F_p))$ by $\varrho(\delta)(y\otimes\ket\xi)=\varrho(\delta)y\otimes\ket{\xi\delta^{-1}}$. The Hilbert space $\cH=\cH(\varrho)$ consists of the functions $F$ from $G=\GL_2(\R)^+$ to $\cX$ that are invariant under positive scalars, satisfy $F(\gamma x)=\varrho(\gamma)F(x)$ for $\gamma\in\Gamma$, and are square-integrable on $\Gamma\backslash{\SL_2(\R)}$ for the measure $\dd x$ of \eqref{eq:kernel-iwasawa}, see Definition~\ref{def:kernel-space}. A function $F$ of weight $2$ is given by a function $\tilde F$ on $\HH$, and the $F$ with holomorphic $\tilde F$ form the subspace $\cH^{\mathrm{hol}}=S_2(\varrho)$.
\item \emph{Hecke operators.} For a prime $\ell\nmid Q$, let $\Delta_\ell$ be the set of the integer matrices of determinant $\ell$. Then $\op T_\ell F(x)=\sum_{\delta\in\Gamma\backslash\Delta_\ell}\varrho(\delta)^{-1}F(\delta x)$ and $\tilde{\op T}_\ell=\op T_\ell/\sqrt\ell$. On $\cH(\varrho_i)$ the operators $\op X_\ell=\chi_i(\ell)^{-1/2}\tilde{\op T}_\ell$ are self-adjoint and commute, and $\op X_\ell\hat\theta_i=x_{i\ell}\hat\theta_i$.
\item \emph{Degrees.} Let $n$ run over the set $\cN_1$ of the integers in $[\nu_0Q,Q]$ that are prime to $Q$, for a fixed $\nu_0\in(0,\frac14]$. The projector $\op Q_n$ maps $\cX$ onto the eigenspace $\cX_n$ of $\varrho(\gamma_1)$ for $\e(n/Q)$. The isometry $\op V_n:\cX_n\to\cH$ maps $b$ to the function of weight $2$ that is $\beta_nb$ on $\cF$. Here $\beta_n$ is a positive multiple of $\mathsf g_0(v)\,\e(n\tau/Q)$, for a fixed smooth function $\mathsf g_0\ge0$ with compact support in $(1,\infty)$. For $h:\cN_1\to[0,1]$,
\[\op P_h=\sum_nh(n)\op V_n^{}\op V_n^*,\qquad\mu_i=\braket{\hat\theta_i}{\op P_h\hat\theta_i},\qquad e_i=(\op P_h-\mu_i)\hat\theta_i ,\]
and $\op P_h=\op Vh\op V^*$ on the spaces $\cH(\varrho_i)$, with the operator $\op V$ of Definition~\ref{def:V-V}(b).
\item \emph{The filter.} For even $d$ and numbers $\tilde x_\ell\in[-2,2]$,
\[\op G=\prod_{\ell\le z_0,\ \ell\nmid2N}F_d\biggl(\frac{\sqrt\ell\,(\op X_\ell-\tilde x_\ell)}{\ell+1+\sqrt\ell\abs{\tilde x_\ell}}\biggr),\qquad F_d(\sin\phi)=\frac{\sin((d+1)\phi)}{(d+1)\sin\phi}.\]
\end{itemize}
We say that \emph{almost all $i$} have a property if it fails for a proportion $O(\eta^2)$ of the $i\ge1$ (Definition~\ref{def:V-almost}).

\begin{restatedheuristic}{h:filter}{second moment, filter}
Let $N$ be a level with $p^{1/\log\log p}\le N<p$ that is $T$-rough or a power of two, let $c>0$ and $h:\cN_1\to[0,1]$. Let $C_1$ be large in terms of $c$, and let $\op G$ be the filter of Definition~\ref{def:V-filter} with $z_0=C_1\ru(\log\log p)^2$ and $d\ge C_1\sqrt{z_0}$. For almost all $i$, the vector $e_i$ of Definition~\ref{def:V-V}\textup{(c)} satisfies $\norm{\op Ge_i}^2\le1/\Lc c$ for all values of the $\tilde x_\ell$ with $\abs{\tilde x_\ell-x_{i\ell}}\le1/C_1$.
\end{restatedheuristic}
We omit the exceptional indices (Definition~\ref{def:V-exceptional}), whose proportion is $O(\eta^3)$, and bound the mean of $\norm{\op Ge_i}^2$ over the others (Proposition~\ref{cor:V-filter}). In outline, the argument is as follows.
\begin{itemize}
\item \emph{A majorant.} The operator $\op G^2$ is at most a polynomial of bounded degree in each $\op X_\ell$ and $x_{i\ell}$ (Section~\ref{sec:V-majorant}).
\item \emph{Commutators.} Commutators with the Casimir operator and with Hecke operators for primes that are squares modulo $N$ remove the component along $\hat\theta_i$. The first bounds the component along Maass forms and Eisenstein series (Fact~\ref{fact:kernel-spectrum}), and the others bound the component along the newforms that are not twists of $g_i$ (Lemma~\ref{lem:primesums}, Theorem~\ref{thm:V-moment-filter}). These primes are at most $N^{o(1)}$ and occur only in the proof.
\item \emph{Traces.} The mean over $i$ is bounded by a trace (Lemma~\ref{lem:V-totrace}). The integral kernel of such a commutator is an incomplete Eisenstein series of mean zero on each Hecke correspondence $\tau=\delta\tau'$, $\delta\in\GL_2(\Q)^+$. So for every $h$ the trace of its square is at most three times the diagonal term, in which the eigenvalues of two eigenvectors behave as independent random variables (Proposition~\ref{prop:V-trace}). Hence each prime $\ell\le z_0$ lowers the mean by a constant factor.
\item \emph{Twists.} The squares modulo $N$ do not separate $g_i$ from its twists by real characters modulo $N$. For the indices that are not exceptional, only characters modulo $\gcd(8,N)$ occur (Lemma~\ref{lem:V-exceptional}(b)), and half of the primes $\ell\le z_0$ separate these twists.
\end{itemize}

\subsection{Exceptional indices}
The proofs of Lemma~\ref{lem:V-totrace} and Theorem~\ref{thm:V-moment-filter} require that few indices have the newform $g_i$ and that few twists of $g_i$ occur in $S_2(\varrho_i)$. Definition~\ref{def:V-exceptional} has one condition for each of these properties.

An element $F\ne0$ of $S_2(\varrho)$ is an \emph{eigenvector for} a newform $g$ if $\op T_\ell F=\sqrt\ell\,\lambda_g(\ell)F$ for the primes $\ell\nmid Q$. For a real character $\epsilon$ modulo $N$, the twist $g\otimes\epsilon$ is the newform with the values $\epsilon(\ell)\lambda_g(\ell)$ at these primes.

\begin{lemma}[twists]\label{lem:V-twist}
Let $i\ge1$, and let $\epsilon$ be a real character modulo $N$. An eigenvector for $g_i\otimes\epsilon$ in $S_2(\varrho_i)$ is a multiple of $\op U\theta_{f_i}$ for a unitary isomorphism $\op U:\varrho_i\to\varrho_i\otimes\epsilon(\det)$.
\end{lemma}
\begin{proof}
Let $F$ be the eigenvector, and put $\varrho_i'=\varrho_i\otimes\epsilon(\det)$. Then $S_2(\varrho_i')=S_2(\varrho_i)$, the scalar matrices act as in $\varrho_i$, and $\op T_\ell$ is multiplied by $\epsilon(\ell)$. So $F$ is an eigenvector for $g_i$ in $S_2(\varrho_i')$. By Steps 2 and~5 of the proof of Proposition~\ref{prop:kernel-eichler}, the coefficients $b(n)$ of $(\theta_{f_i},F)$ lie on one line in the plane $(\varrho_i\oplus\varrho_i')_1$, the eigenspace of $\gamma_1$ for $\e(1/N)$ (Definition~\ref{def:forms}). By the proof of Lemma~\ref{lem:kernel-cusp}(c), the values are orthogonal to the representation generated by the orthogonal line, which is therefore proper. Its orthogonal complement is irreducible and contains the values, so it is the graph of an isomorphism $\varrho_i\to\varrho_i'$, which is a multiple of a unitary one by Schur's lemma.
\end{proof}

\begin{definition}[exceptional index]\label{def:V-exceptional}
The index $i$ is \emph{exceptional} if $i=0$, or if $N$ has an odd prime factor $r$ such that $r^2\nmid\cond(g_i)$ or $\varrho_i\cong\varrho_i\otimes\leg\det r$, with the Legendre symbol. The mean over the indices that are not exceptional is $\mathbb E_i$.
\end{definition}
For a power of two, $\mathbb E_i$ is the mean over $i\ge1$.

\begin{lemma}[exceptional indices]\label{lem:V-exceptional}
The proportion of the exceptional indices is $O(\eta^3)$. The other indices $i$ have the following properties.
\begin{enumerate}
\item At most $1+2\log_2N$ indices have the newform $g_i$, and only $i$ if $N$ is odd.
\item If $S_2(\varrho_i)$ contains an eigenvector for the twist of $g_i$ by a real character $\epsilon$ modulo $N$, then the conductor of $\epsilon$ divides $\gcd(8,N)$.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove (a) and~(b), and then we bound the proportion by the dimensions of two subspaces for each odd prime that divides $N$.

(a) Let $d$ run over $(\Z/N)^\times$. Each coset $M\{\delta_d\}$ in $\GL_2(\Z/N)$ contains one matrix of determinant $1$, and $f\mapsto\sum_d\varrho(\delta_d)f$ intertwines $\op B_n$ with $\op C_n$. So, after conjugation by $\delta_N$, the space $\cW$ consists of the quaternionic automorphic forms for the group of the matrices $\mat a*c*$ with $N\mid a-1$, $N^2\mid c$ at the primes that divide $N$, and the $\op B_n$ are its Hecke operators. A newform $g=g_j$ has $p\mid\cond(g)$ by Step~3 of the proof of Proposition~\ref{prop:kernel-eichler}, and its character is defined modulo $N$. So by \cite[\S16]{JL} it occurs in $\cW$ as often as in the cusp forms for $\Gamma_0(pN^2)$ with its character, that is, $\sigma_0(pN^2/\cond(g))$ times (Fact~\ref{fact:kernel-newforms}(a)), where $\sigma_0$ counts the divisors as in Section~\ref{sec:V-last}. For $g=g_i$ the number $pN^2/\cond(g)$ is a power of two that divides $N^2$.

(b) The real characters modulo a power of two have conductors dividing $8$. Let $N$ be odd. By Lemma~\ref{lem:V-twist} we have $\varrho_i\cong\varrho_i\otimes\epsilon(\det)$. Comparing tensor factors, we get $\varrho_i\cong\varrho_i\otimes\leg\det r$ for each prime $r$ that divides the conductor of $\epsilon$. So there is no such prime.

\step{The proportion.} The index $0$ has the proportion $O(1/p)$. Let $r>T$ be one of the at most $\log p$ odd primes that divide $N$, and let $m\le6\dim\cW$ be the number of pairs $(Z,M)$ with $\det M=1$. It suffices to show that each of the two conditions at $r$ holds for at most $2m/r$ indices.
\begin{itemize}
\item \emph{The conductor.} The forms for the larger group given by $N\mid a-1$, $N^2/r\mid c$ are the vectors in $\cW$ that are fixed by $\varrho\mat10{N/r}1$, so they form a space of dimension at most $m/r$. As in (a), a newform $g=g_j$ with $r^2\nmid\cond(g)$ occurs there $\sigma_0(pN^2/(r\cond(g)))\ge\frac12\sigma_0(pN^2/\cond(g))$ times.
\item \emph{The twist.} For each $Z$, the span of the $\ket{Z,M}$ is the tensor product of the representations $\ell^2(M_2(\F_{r'}))$ of $\GL_2(\F_{r'})$ over the primes $r'\mid N$. The eigenspace of $\varrho(\gamma_1)$ for $\e(1/N)$ is a tensor product of eigenspaces for primitive $r'$-th roots of unity, each with one basis vector for each of the $r'^3-r'=\abs{\SL_2(\F_{r'})}$ orbits of $\gamma_1$ of length $r'$. For $r'=r$, exactly $r^2-1$ of these orbits consist of singular matrices. By the character table \cite[\S5.2]{FH}, exactly $r-1$ irreducible representations of $\GL_2(\F_r)$ are isomorphic to their twist by $\leg\det r$, each occurs at most $r+1$ times in $\ell^2(\GL_2(\F_r))$, and its eigenspace is a line. So the $f_i'$ with $\varrho_i\cong\varrho_i\otimes\leg\det r$ lie in a space of dimension at most $2(r^2-1)m/(r^3-r)$.\qedhere
\end{itemize}
\end{proof}

\subsection{Means and traces}
\begin{proposition}[second moment, filter]\label{cor:V-filter}
Assume \GRH. Let $c>0$, $N\ge p^{1/\log\log p}$ and $h:\cN_1\to[0,1]$. Let $C_1$ be large in terms of $c$, $z_0=C_1\ru(\log\log p)^2$, $d\ge C_1\sqrt{z_0}$, and let the $\tilde x_\ell$ depend on $i$, with $\abs{\tilde x_\ell-x_{i\ell}}\le1/C_1$. Then $\mathbb E_i\norm{\op Ge_i}^2\le1/\Lc c$.
\end{proposition}

\begin{proof}[Proof of Heuristic~\ref{h:filter} under \GRH]
For each $i$ take the values of the $\tilde x_\ell$ for which $\norm{\op Ge_i}$ is largest. By Markov's inequality, $\norm{\op Ge_i}^2$ exceeds $\eta^{-2}$ times its mean for a proportion of at most $\eta^2$ of the indices that are not exceptional. Apply Proposition~\ref{cor:V-filter} and Lemma~\ref{lem:V-exceptional}, and use $\eta^{-2}=\Lc0$.
\end{proof}
The rest of this section proves Proposition~\ref{cor:V-filter}, for a fixed function $h:\cN_1\to[0,1]$. We first bound means over $i$ by traces on $\cH(\varrho)$ for the regular representation $\varrho$ of $\GL_2(\Z/N)/\{\pm1\}$.\keeplead

\begin{lemma}[from means to traces]\label{lem:V-totrace}
Let $G_N=\GL_2(\Z/N)/\{\pm1\}$, and let $\Tr'$ be $\abs{G_N}^{-1}$ times the trace on $\cH(\ell^2(G_N))$. Let an operator $\op Y$ be given on all $\cH(\varrho)$, compatibly with sums and isomorphisms. Then $\mathbb E_i\norm{\op Y\hat\theta_i}^2\ll p^{-1}\log N\,\Tr'(\op Y^*\op Y)$.
\end{lemma}
\begin{proof}
Let $i$ run over the indices that are not exceptional. By Lemma~\ref{lem:V-exceptional}, their number exceeds $\frac12\dim\cW$, and at most $1+2\log_2N$ of them have the same newform. The images in $\cH(\varrho')$ of the $\hat\theta_i$ with $\varrho_i\cong\varrho'$ are orthogonal for different newforms, so the sum of $\norm{\op Y\hat\theta_i}^2$ over these $i$ is $O(\log N)$ times the trace of $\op Y^*\op Y$ on $\cH(\varrho')$. The representation $\ell^2(G_N)$ contains $\varrho'$ at least $\phi(N)$ times, and $\abs{G_N}/(\phi(N)\dim\cW)=12/(p-1)$.
\end{proof}

\subsection{Spectral decomposition}\label{sec:S-forms-gap}
The next fact separates $\cH^{\mathrm{hol}}$ from the other functions of weight $2$ by the spectrum of the Casimir operator (Section~\ref{sec:V-commutator}). Weights refer to the rotations $\mathrm k_t$ of \eqref{eq:kernel-iwasawa}. For $s\in\C$ let $I(s)$ be the principal series representation on the smooth functions $F$ on $\SL_2(\R)$ with $F\bigl(\mat ab0{1/a}x\bigr)=\abs a^{2s}F(x)$.

\begin{fact}[Bargmann, Selberg]\label{fact:kernel-spectrum}
Let $\mathfrak n\ge1$. Under right translation, $L^2(\Gamma(\mathfrak n)\backslash{\SL_2(\R)})$ is a direct integral of irreducible unitary representations of $\SL_2(\R)$. Almost every constituent with a nonzero vector of weight $2$ is
\begin{enumerate}
\item the discrete series representation of lowest weight $2$, or
\item a completion of $I(s)$ with $s(1-s)\ge3/16$.
\end{enumerate}
The vectors of weight $2$ in the part of type \textup{(a)} are the functions $F$ of weight $2$ with $\tilde F$ holomorphic.
\end{fact}
The decomposition is \cite[Theorem~F.5.3]{BHV}, the classification with $s(1-s)>0$ is \cite[Theorem~2.6.7]{Bum}, and the last statement is in \cite[\S2]{Gel}: the lowering operator annihilates a vector of lowest weight, and this is the Cauchy--Riemann equation for $\tilde F$. In (b), $s(1-s)$ is the eigenvalue of the Laplacian on the vector fixed by the $\mathrm k_t$, and the Laplacian on $L^2(\Gamma(\mathfrak n)\backslash\HH)$ has no spectrum in $(0,3/16)$ \cite{Sel}, \cite[Theorem~4.4.1]{Lub}. Type (b) corresponds to Maass forms and Eisenstein series.
The coordinates of the elements of $\cH$ are invariant under $\Gamma(pN)$, so the fact applies to $\cH$.

\subsection{The trace of a commutator}\label{sec:V-commutator}
The operator $\op P_h$ is a Poincar\'e series in two variables, on which Hecke operators act by triangular matrices. We compare its squared norm with the diagonal term, which is a mean in the following random model.\keeplead

\begin{definition}[Sato--Tate model]\label{def:V-model}\leavevmode
\begin{enumerate}
\item $\lambda,\lambda'$ are independent random multiplicative functions on the integers prime to $N$ with $\lambda(\ell^j)=\sin((j+1)\phi_\ell)/\sin\phi_\ell$, where the $\phi_\ell\in[0,\uppi]$ are independent with the Sato--Tate density $\frac2\uppi\sin^2\!\phi$. The expectation is $\mathbb E^{\rm ST}$.
\item Let $\Phi$ be a real polynomial in variables $X_\ell,X'_\ell$, $\ell\nmid Q$, and $\Phi(\lambda,\lambda')=\sum\Phi_{a,a'}\lambda(a)\lambda'(a')$ its value at the $\lambda(\ell),\lambda'(\ell)$. Its \emph{length} is the largest $a$ or $a'$ that occurs. It has \emph{definite parity} if it is even or odd in each pair $(X_\ell,X'_\ell)$.
\item For irreducible $\varrho$ define $\op X_\ell$ on $\cH(\varrho)$ as in Section~\ref{sec:V-filter}, with $\varrho(\ell)^{-1}$ in place of $\chi_i(\ell)$, and let $\Phi[\op Y]$ be the image of an operator $\op Y$ under the value of $\Phi$ at the left and the right multiplications by the $\op X_\ell$.
\end{enumerate}
\end{definition}
The function $\lambda$ satisfies the Hecke relations for the trivial character, and $\mathbb E^{\rm ST}\lambda(a)\lambda(b)=[a=b]$. The Casimir operator $\op\Delta$ commutes with the $\op T_\ell$ and acts on $v\tilde F$ as $-v^2(\partial_u^2+\partial_v^2)+2\ii v\partial_u$ \cite[Section~2.1]{Bum}. In weight $2$ it is $0$ on $\cH^{\mathrm{hol}}$ and at least $3/16$ on the complement (Fact~\ref{fact:kernel-spectrum}). Let $\mathsf b_n,\mathsf b_n'\in L^2(0,\infty)$ be the real functions $n^{-1/2}\beta_n(\ii v/n)$ and $n^{-1/2}(\op\Delta\beta_n)(\ii v/n)$, and put
\[\Xi_0=\Bigl\|\sum_nh(n)\lambda(n)\lambda'(n)\,\mathsf b_n\otimes\mathsf b_n\Bigr\|^2,\qquad\Xi_1=\Bigl\|\sum_nh(n)\lambda(n)\lambda'(n)\,(\mathsf b_n'\otimes\mathsf b_n-\mathsf b_n\otimes\mathsf b_n')\Bigr\|^2.\]

\begin{proposition}[trace of a commutator]\label{prop:V-trace}
There is a constant $C$, which depends only on $\mathsf g_0$, with the following property. Let $\Phi$ have definite parity and length at most $X$, where $2\le X\le N^{1/C}$, and put $\op Y=\Phi[\op P_h]$.
\begin{enumerate}
\item If $\Phi$ is even in each pair $(X_\ell,X'_\ell)$, then $N\Tr'\op Y=\sum_nh(n)\,\mathbb E^{\rm ST}\Phi(\lambda,\lambda)\lambda(n)^2$.
\item Let $\op D=\op X_\ell\op Y-\op Y\op X_\ell$ and $\Xi=(\lambda(\ell)-\lambda'(\ell))^2\,\Xi_0$ for a prime $\ell\le X$ that is a square in $(\Z/N)^\times$, or let $\op D=\op\Delta\op Y-\op Y\op\Delta$ and $\Xi=\Xi_1$. Then $N\Tr'(\op D^*\op D)\le3\,\mathbb E^{\rm ST}\Phi^2\,\Xi$.
\end{enumerate}
\end{proposition}
For a power of two the condition on $\ell$ reads $\ell\equiv1\pmod8$. We call $\mathbb E^{\rm ST}\Phi^2\,\Xi$ the \emph{diagonal term}. On the Hecke correspondences $\tau=\delta\tau'$, $\delta\in\GL_2(\Q)^+$, the integral kernel of $\op D$ is an incomplete Eisenstein series of mean zero, to which the next statement applies. Let $v(x)$ be the imaginary part of $x\ii$.

\begin{fact}[second moment of an incomplete Eisenstein series]\label{fact:V-rogers}
Let $\mathfrak n\ge1$, and let $\mathbb M$ be the mean over $\Gamma(\mathfrak n)\backslash{\SL_2(\R)}$. For $\gamma\in\Gamma_\infty\backslash\Gamma$ let $\mathsf f_\gamma$ be a bounded measurable function on $\SL_2(\R)$ that depends only on $\Gamma_\infty\gamma\Gamma(\mathfrak n)$, is invariant under left multiplication by the real matrices $\pm\mat1*01$, and vanishes unless $v(x)$ lies in a compact subset of $(0,\infty)$. Then
\[\mathbb M\,\Bigl|\sum_\gamma\mathsf f_\gamma(\gamma x)\Bigr|^2\le\Bigl|\mathbb M\sum_\gamma\mathsf f_\gamma(\gamma x)\Bigr|^2+2\,\mathbb M\sum_\gamma\abs{\mathsf f_\gamma(\gamma x)}^2 .\]
\end{fact}
For $\mathfrak n=1$ this follows from the second moment formula of \cite{KY} for the Siegel transform, and bounds of this type go back to \cite{Ran,AM,KM}. In general, decompose by the weight, and let $\hat{\mathsf f}(t)$ be the vector of the Mellin transforms at the cusps, normalized so that the last mean is $\frac1{2\uppi}\int_\R\norm{\hat{\mathsf f}(t)}^2\dd t$. The sum is orthogonal to the cusp forms, and the residual spectrum of a congruence group consists of the constants. By unfolding, its scalar products with the Eisenstein series at $\frac12+\ii t$ form the vector $\hat{\mathsf f}(t)+\mathbf S(t)\hat{\mathsf f}(-t)$ with a unitary matrix $\mathbf S(t)$, a value of the scattering matrix, and the spectral measure is $\dd t/(4\uppi)$. See \cite[Theorems 6.6, 7.3, 11.3]{Iwa} for weight $0$. In weight $\pm2j$ the scattering matrix has the further factor $\prod_{0\le i<j}(i+1-s)/(i+s)$, which has absolute value $1$ on the line and vanishes at $s=1$ \cite[\S\S4, 5]{GJ}.

The integral kernel of $\Phi[\op P_h]$ is indexed by a matrix modulo $Q$, which acts on the values, and a rational matrix $\delta$, which gives the Hecke correspondence.\keeplead

\begin{definition}[$Q$-pairs]\label{def:V-pairs}
A \emph{$Q$-pair} consists of $\mathsf u\in\GL_2(\Z/Q)$ and a rational matrix $\delta$ of positive determinant, up to a common sign. The group $\Gamma\times\Gamma$ acts on $Q$-pairs by $(\gamma\mathsf u\gamma'^{-1},\gamma\delta\gamma'^{-1})$. A $Q$-pair is \emph{triangular} if $\delta=\mathsf d\gamma_1^s$ and $\mathsf u=\mathsf d\gamma_1^t$ with $s\in\Q$, $t\in\Z/Q$ and $\mathsf d=\diag(\alpha,d)$, where $\alpha,d>0$ are units at the primes that divide $Q$. Let $\beta_{n,m}$ be the function of weight $2$ on $G$ that is given by $\sqrt{m/n}\,\beta_n(m\tau/n)$.
\end{definition}

\begin{lemma}[integral kernels]\label{lem:V-kernel}
Let $\Phi$ have definite parity, and let the rational number $r>0$ be a unit at the primes that divide $Q$ such that $raa'$ is a square whenever $\Phi_{a,a'}\ne0$. On triangular $Q$-pairs with $\det\delta=r$ put, with $m,m'\ge1$ prime to $N$,
\[\varphi(x,x';\mathsf u,\delta)=\frac1Q\sum_{n,\ m\alpha=m'd}h(n)\,\mathbb E^{\rm ST}\bigl[\Phi\lambda(n)\lambda(m)\lambda'(n)\lambda'(m')\bigr]\,\e(-m't/Q)\,\beta_{n,m}(x)\overline{\beta_{n,m'}(x')},\]
and put $\varphi=0$ on the other $Q$-pairs.
\begin{enumerate}
\item $\varphi$ is invariant under $\Gamma_\infty\times\Gamma_\infty$, and under $(x,x')\mapsto(\delta y\delta^{-1}x,yx')$ for real $y=\mat1*01$.
\item Let $\delta_\circ$ run over the upper triangular cosets in $\Gamma_\infty\backslash\Delta_\ell$, and put $\delta_\circ^*=\ell\delta_\circ^{-1}$. On all $Q$-pairs, the functions for $X_\ell\Phi$ and $X'_\ell\Phi$, with $r/\ell$ in place of $r$, are $\ell^{-1/2}\sum\varphi(\delta_\circ x,x';\delta_\circ\mathsf u,\delta_\circ\delta)$ and $\ell^{-1/2}\sum\varphi(x,\delta_\circ x';\mathsf u\delta_\circ^*,\delta\delta_\circ^*)$.
\item Up to a central unitary factor, which depends only on $r$ and is $1$ for $r=1$,
\[\Phi[\op P_h]F(x)=\sum_{\gamma\in\Gamma_\infty\backslash\Gamma}\int_{\Gamma_\infty\backslash\SL_2(\R)}\sum_{\mathsf d,t}\varphi(\gamma x,x';\mathsf u,\mathsf d)\,\varrho(\gamma^{-1}\mathsf u)F(x')\,\dd x'.\]
\item The integral $\norm\varphi^2$ of $\sum_{\mathsf d,t}\abs\varphi^2$ over $(\Gamma_\infty\backslash{\SL_2(\R)})^2$ is $Q^{-1}\mathbb E^{\rm ST}\Phi^2\,\Xi_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The function $\beta_{n,m}$ has the frequency $\e(mu/Q)$, and $m\alpha=m'd$.

(b) Take $\delta_\circ=\diag(\ell,1)$ and $\mat1{jQ}0\ell$, $0\le j<\ell$. The first sum replaces $\beta_{n,m}$ by $\beta_{n,m\ell}+[\ell\mid m]\beta_{n,m/\ell}$, as in $\lambda(\ell)\lambda(m)=\lambda(m\ell)+[\ell\mid m]\lambda(m/\ell)$, and the second does the same for $m'$.

(c) For $\Phi=1$ and $r=1$ use $\op Q_n=Q^{-1}\sum_t\e(-nt/Q)\varrho(\gamma_1^t)$. The sums in (b) describe the left and the right multiplication by $\tilde{\op T}_\ell$, because the $\delta_\circ\gamma$ represent $\Gamma_\infty\backslash\Delta_\ell$. Replacing $r$ by $r\ell^2$ multiplies the $Q$-pairs by $\ell$ and the right side by $\varrho(\ell)$.

(d) Terms with different $(m,m')$ are orthogonal, and $\braket{\beta_{n,m}}{\beta_{n',m}}=\braket{\mathsf b_n}{\mathsf b_{n'}}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:V-trace}]
The normalized trace of $\varrho(g)$ on $\ell^2(G_N)\otimes\ell^2(\PP^1(\F_p))$ is $0$ unless $g\equiv\pm1\pmod N$. In that case it is the number of fixed points, which for $\det g=1$ is
\begin{equation}\label{eq:V-fix}
p\,[g\equiv\pm1\bmod p]+1+\Bigl(\frac{\Tr(g)^2-4}p\Bigr).
\end{equation}
The term $1$ never contributes, since $p\nmid m'$ and we sum over $t$ modulo $p$. On the support of $\varphi$, the numbers $v(x)^{\pm1}$, $v(x')^{\pm1}$ and the numerators and denominators of $\alpha,d$ are $X^{O(1)}$, if $r$ is the product of the primes at which $\Phi$ is odd, or its quotient by $\ell$. If $v(x),v(\gamma x)\ge1/X_1$, then the lower left entry $c\ge0$ of $\pm\gamma$ is at most $X_1$, and there are $O(X_1)$ such $\gamma$ \cite[Lemma~2.10]{Iwa}.

(a) We may move the factors $\op X_\ell$ to the left. Put $x'=x$ in Lemma~\ref{lem:V-kernel}(c). Then $\gamma\equiv\pm\mathsf u\pmod N$ gives $c=0$ and $\mathsf d=1$, so $m=m'=n$.

(b) Let $\varphi_0$ be the function for $\op Y$, and $\varphi$ the difference of its images under the left and the right operator, so that $Q\norm\varphi^2=\mathbb E^{\rm ST}\Phi^2\Xi$. The operator $\op\Delta$ is real and symmetric and commutes with left translations, so it replaces one $\beta_n$ by $\op\Delta\beta_n$ in Lemma~\ref{lem:V-kernel}(a), (c), (d).

The trace is a sum over $(\Gamma_\infty\backslash\Gamma)^2$, in which the identity gives $p\norm\varphi^2$. The other terms form a sum over orbits of $Q$-pairs (Step~1), and on each orbit they are the cross terms of an Eisenstein series (Step~2). Each value of $\varphi$ occurs for at most one $Q$-pair (Step~3), and the means vanish (Step~4).

\step{Step 1: from traces to $Q$-pairs.} $\Tr'(\op D^*\op D)$ is the integral over $(\Gamma_\infty\backslash{\SL_2(\R)})^2$ of the sum of
\[\varphi(x,x';\mathsf u,\mathsf d)\,\overline{\varphi(\gamma x,\gamma'x';\mathsf u_1,\mathsf d_1)}\]
times the normalized trace at $g=\gamma'^{-1}\mathsf u_1^{-1}\gamma\mathsf u$, over $\gamma,\gamma'\in\Gamma_\infty\backslash\Gamma$ and $\mathsf d,t,\mathsf d_1,t_1$. The lower left entries of $\gamma\mathsf u\equiv\pm\mathsf u_1\gamma'$ give $c\alpha\equiv\pm d_1c'\pmod N$, hence $c\alpha=d_1c'$. If $c=0$, then $\mathsf d=\mathsf d_1$, and these terms add up to $p\norm\varphi^2$. Let $c>0$, so that the sign is $+$. There are unique rational numbers $s,s_1$ with $\gamma\mathsf d\gamma_1^s\gamma'^{-1}=\mathsf d_1\gamma_1^{s_1}$. They are integral at $p$, and $\Tr g\equiv2-y\pmod p$ for $y=c'^2(s_1-t_1)(t-s)$. The matrix of the $(y(y-4)/p)$, indexed by $t,t_1$ modulo $p$, has norm at most $\sqrt p$, since its singular values are $0$ or absolute values of Jacobi sums. Modulo $N$, $t$ and $t_1$ determine each other.

By Schur's test, the last term of \eqref{eq:V-fix} contributes at most $X^{O(1)}\sqrt p\norm\varphi^2\le p\norm\varphi^2$. The first term requires $t\equiv s$ and $t_1\equiv s_1\pmod p$, so $g\equiv1\pmod Q$. It contributes $p\Sigma$, where
\[\Sigma=\int\ \sum_{(\mathsf u,\delta)}\ \sum_{(\gamma,\gamma')\ne(1,1)}\varphi(x,x';\mathsf u,\delta)\,\overline{\varphi(\gamma x,\gamma'x';\gamma\mathsf u\gamma'^{-1},\gamma\delta\gamma'^{-1})}\,\dd x\,\dd x'.\]
Indeed, a nonzero term has $c,c'>0$ and $c\alpha=d_1c'$, so it occurs once. We show that $\Sigma\le\norm\varphi^2$.

\step{Step 2: Eisenstein series.} Fix a $Q$-pair $(\mathsf u,\delta)$ and $g\in\SL_2(\R)/\{\pm1\}$. For each $\gamma'$ there is one $\gamma$ such that $\delta'=\gamma\delta\gamma'^{-1}$ is upper triangular, and we put $\mathsf f_{\gamma'}(x')=\varphi(\delta'x'g,x';\gamma\mathsf u\gamma'^{-1},\delta')$. The $\gamma'$ of the stabilizer form a congruence subgroup $\Gamma'$, so Fact~\ref{fact:V-rogers} applies by Lemma~\ref{lem:V-kernel}(a). The mean $\mathsf k(\mathsf u,\delta;g)$ of $\sum\mathsf f_{\gamma'}(\gamma'x')$ depends only on $g$ and the orbit. By folding, $\Sigma$ is the sum over the orbits of the integrals of $\abs{\sum\mathsf f_{\gamma'}}^2-\sum\abs{\mathsf f_{\gamma'}}^2$ over $g$ and $x'\in\Gamma'\backslash{\SL_2(\R)}$.

Let $\mathfrak D$ be the set of the $(\mathsf u,\delta;g)$ for which two terms $\mathsf f_{\gamma'}(\gamma'x')$ are nonzero at some $x'$, so that the integrand vanishes outside $\mathfrak D$. If $\mathsf k=0$ on $\mathfrak D$, then $\Sigma$ is at most the integral of the sum of $\abs{\varphi(x,x';\mathsf u,\delta)}^2$ over the $Q$-pairs with $(\mathsf u,\delta;g)\in\mathfrak D$, where $x=\delta x'g$ up to a scalar.

\step{Step 3: for given $x,x',\mathsf d,t$ in the support, at most one $s$ occurs.} An element of $\mathfrak D$ has a nonzero term of $\Sigma$ in its orbit, with the same $g$. The lower rows give $c\alpha s\equiv c\alpha t\pmod Q$. Let $e\le X^{O(1)}$ be the product of $c$ and the denominators of $\alpha,d,d_1$. Then $e\delta$ is integral and $e\delta\equiv e\mathsf u\pmod Q$, and this holds on the whole orbit. The points $x\ii$ and $\delta x'\ii$ are within $X^{O(1)}$ of the cusp $\gamma^{-1}\infty=\delta\gamma'^{-1}\infty$, so $g$ has entries $X^{O(1)}$. If $s$ and $\tilde s$ occur, with $e$ and $\tilde e$, then $e\tilde e\alpha(s-\tilde s)$ is a multiple of $Q$. Its absolute value is $X^{O(1)}$ by the bounds on $g$ and $v(x)$.

\step{Step 4: $\mathsf k=0$ on $\mathfrak D$.} Let $\mathsf k_0$ be the mean for $\varphi_0$. It is also the mean over $x=\delta x'g$. So $\op\Delta$ in $x$ and in $x'$ both act on $\mathsf k_0$ as the Casimir operator in $g$, which is invariant under $g\mapsto g^{-1}$. In the other case the cosets $\Gamma_\infty\delta_\circ\gamma$ are also the $\Gamma_\infty\gamma\delta_\circ$, so Lemma~\ref{lem:V-kernel}(b) gives
\[\sqrt\ell\,\mathsf k(\mathsf u,\delta;g)=\sum_{\delta_\circ\in\Gamma\backslash\Delta_\ell}\bigl(\mathsf k_0(\delta_\circ\mathsf u,\delta_\circ\delta;g)-\mathsf k_0(\mathsf u\delta_\circ^*,\delta\delta_\circ^*;g)\bigr).\]
By strong approximation, the orbit of a $Q$-pair is determined by $\det\delta$ and its orbits under the groups $\SL_2(\Z_{\ell'})^2$. For $\ell'\nmid Q$ these are given by the elementary divisors of $\delta$, and by transposition they occur equally often in the two sums. At $p$ we have $\delta\equiv\mathsf u$, since $e<p$, and this is one orbit. For $\ell'\mid N$, the prime $\ell$ is a square in $\Z_{\ell'}^\times$ by Hensel's lemma, so all $\delta_\circ,\delta_\circ^*$ lie in $\sqrt\ell\,\SL_2(\Z_{\ell'})$.
\end{proof}

\subsection{The second moment}\label{sec:V-majorant}
On $\cH(\varrho_i)$ let $\Phi_i$ be the value of $\Phi$ at the $\op X_\ell$ and the $x_{i\ell}$, so that $\Phi[\op Y]\hat\theta_i=\Phi_i\op Y\hat\theta_i$. A sum $\Phi$ of squares of polynomials of length at most $X$ is a \emph{majorant of length $X$} of a filter $\op G$ if $\op G^2\le\Phi_i$ for the indices $i$ in question. In the next theorem the first term comes from the commutators and the second from the twists. For odd $N$ the sum over $\epsilon$ is empty.

\begin{theorem}[second moment, sums of squares]\label{thm:V-moment-filter}
Assume \GRH. Let $4^{\omega(N)}T/2\le X\le N^{1/(4C)}$, where $\omega(N)$ is the number of primes that divide $N$ and $C$ is the constant of Proposition~\ref{prop:V-trace}. Let $\Phi$ be a sum of squares of polynomials of definite parity and length at most $X$, and let $\epsilon$ run over the non-principal characters modulo $\gcd(8,N)$. Then
\[\mathbb E_i\braket{e_i}{\Phi_ie_i}\ll\frac{\log N}Q\Bigl(\mathbb E^{\rm ST}\Phi(\lambda,\lambda')(\Xi_0+\Xi_1)+\sum_\epsilon\sum_nh(n)\,\mathbb E^{\rm ST}\Phi(\epsilon\lambda,\lambda)\lambda(n)^2\Bigr).\]
\end{theorem}
\begin{proof}
Let $i$ not be exceptional, let $\Phi=(\Phi^\circ)^2$ with $\Phi^\circ$ of definite parity, and $\op Y=\Phi^\circ[\op P_h]$. We have to bound the component $\Phi^\circ_ie_i$ of $\op Y\hat\theta_i$ orthogonal to $\hat\theta_i$.

\step{Maass forms and Eisenstein series.} The part orthogonal to $\cH^{\mathrm{hol}}$ has norm at most $\frac{16}3\norm{(\op\Delta\op Y-\op Y\op\Delta)\hat\theta_i}$, since $\op\Delta\hat\theta_i=0$. By Proposition~\ref{prop:kernel-eichler}(b) and Lemma~\ref{lem:V-two}, the rest is a sum of orthogonal eigenvectors in $S_2(\varrho_i)$ for newforms $g\ne g_i$.

\step{Newforms that are not twists.} Let $g$ not be a twist $g_i\otimes\epsilon$. By Lemma~\ref{lem:V-exceptional}(b), it is not a twist of $g_i$ by any real character $\epsilon'$ modulo $N$. The number $k$ of the $\epsilon'$ is at most $2^{\omega(N)+1}$, and their mean is the indicator function of the squares in $(\Z/N)^\times$. Put $y=4^{\omega(N)}T/2$, which is $p^{o(1)}$ because $\omega(N)\le1+\log N/\log T$, and let $\ell$ run over the primes in $\cP_y$ that are such squares. The twists of $g$ and $g_i$ have conductors dividing $pN^2$, by Step~2 of the proof of Proposition~\ref{prop:kernel-eichler} for $\varrho_i\otimes\epsilon'(\det)$. Lemma~\ref{lem:primesums} for these twists and Fact~\ref{fact:dirichlet} for the $\epsilon'$ give
\[\sum_\ell\abs{\lambda_g(\ell)-\lambda_i(\ell)}^2\log\ell\ge\frac yk,\qquad\sum_\ell\log\ell=\frac y{2k},\]
up to errors $O(\sqrt y\log y\log p)$, which are $o(y/k)$ because $y/k\ge\sqrt{yT/8}$. Hence the mean of $\abs{\lambda_g(\ell)-\lambda_i(\ell)}^2$ is at least $1$. So this part has squared norm at most the mean of $\norm{(\op X_\ell\op Y-\op Y\op X_\ell)\hat\theta_i}^2$.

\step{Twists.} For $g=g_i\otimes\epsilon$, the eigenvalue of $\Phi^\circ_i$ is that of $\op Y_\epsilon=\Phi^\circ(\epsilon(\ell')\op X_{\ell'},\op X_{\ell'})$ on $\hat\theta_i$, where $\ell'$ runs over the primes that occur in $\Phi$. So this part has norm at most $\norm{\op P_h^{1/2}\op Y_\epsilon\hat\theta_i}$.

\step{The means.} Apply Lemma~\ref{lem:V-totrace} and Proposition~\ref{prop:V-trace}, part~(b) to the commutators and part~(a) to the twists, and use $\abs{\lambda(\ell)-\lambda'(\ell)}\le4$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cor:V-filter}]
Let $j$ be a large absolute constant, $\Phi^{(\ell)}=j^{-1/2}+2(1-(X_\ell-X'_\ell)^2/16)^{2j}$ and $\Phi=\prod_{2<\ell\le z_0}\Phi^{(\ell)}$, a sum of squares of polynomials of definite parity and length $e^{O(jz_0)}=N^{o(1)}$. These $\ell$ do not divide $N$, since $z_0<T$, and $4^{\omega(N)}T=N^{o(1)}$, so Theorem~\ref{thm:V-moment-filter} applies. We have $\Phi^{(\ell)}\ge1$ for $\abs{X_\ell-X'_\ell}\le j^{-1/2}$. For the other points $X_\ell$ of the spectrum and $X'_\ell=x_{i\ell}$, the argument of $F_d$ has absolute value at least $(36jz_0)^{-1/2}$, and $\abs{F_d(x)}\le1/\abs{dx}$. So $\op G^2\le\Phi_i$ if $C_1$ is large in terms of $j$.

Write $n=n_0b$ with the largest odd $z_0$-smooth divisor $b$, and use $\abs{\lambda(b)}\le\sigma_0(b)$. In $\mathbb E^{\rm ST}\Phi\Xi_0$ and $\mathbb E^{\rm ST}\Phi\Xi_1$ only pairs $n_0b$, $n_0b'$ occur, for at most $Q/\sqrt{bb'}$ values of $n_0$. So the terms of Theorem~\ref{thm:V-moment-filter} are $O(\log N)$ times the products over $2<\ell\le z_0$ of
\[\mathbb E^{\rm ST}\Phi^{(\ell)}(\lambda,\lambda')\Bigl(\sum_k(k+1)^2\ell^{-k/2}\Bigr)^2\qquad\text{and}\qquad\mathbb E^{\rm ST}\Phi^{(\ell)}(\epsilon\lambda,\lambda)\sum_k(k+1)^2\ell^{-k}.\]
These numbers are $O(j^{-1/2})$, except that the second is $O(1)$ if $\epsilon(\ell)=1$. There are $\gg C_1\sqrt{\log p\log\log p}$ primes $\ell\le z_0$, and a proportion $\frac12+o(1)$ of them has $\epsilon(\ell)=-1$.
\end{proof}

The following two remarks are used only in Sections~\ref{sec:V-counted} and~\ref{sec:V-explicit}.\keeplead

\begin{remark}[the components along twists]\label{rem:V-twist}
Let $F\in S_2(\varrho_i)$ be a unit eigenvector for $g_i\otimes\epsilon\ne g_i$. By Lemma~\ref{lem:V-twist}, $F=\op U\hat\theta_i$ for a unitary isomorphism $\op U:\varrho_i\to\varrho_i\otimes\epsilon(\det)$. It commutes with $\op P_h$, so
\[\abs{\braket F{\op P_h\hat\theta_i}}\le\mu_i .\]
Hence the part of $\braket{e_i}{\Phi_ie_i}$ for $\epsilon$ is at most $\mu_i^2$ times the value of $\Phi$ at the $\epsilon(\ell)x_{i\ell}$ and the $x_{i\ell}$.

In the notation of \eqref{eq:V-Vtheta} and up to a phase, $\braket F{\op P_h\hat\theta_i}=\abs{\mathrm z_i}^2\sum h\mathsf w\epsilon\abs{\tilde\lambda_i}^2$. Under \GRH{} this is $p^{-\Omega(1)}$ for the weights of Lemma~\ref{lem:V-inner}, since the twisted series has no pole.
\end{remark}

\begin{remark}[lower bound for the length]\label{rem:V-range}
Step~1 of the proof of Proposition~\ref{prop:V-trace} requires $C\ge2$, so Theorem~\ref{thm:V-moment-filter} has $X\le N^{1/8}$. Let $\Phi$ be a sum of squares of polynomials of length at most $X$ with $\Phi(\lambda,\lambda)\ge1$. By the Cauchy--Schwarz inequality in the first variable, $\mathbb E^{\rm ST}[\Phi\mid\lambda']\ge1/\sum_{a\le X}\lambda'(a)^2$, so $\mathbb E^{\rm ST}\Phi\ge1/X$.
\end{remark}
\section{Discretization}\label{sec:V-round}

We prove Heuristic~\ref{h:round}, in the notation of Sections~\ref{sec:VS-trace} and~\ref{sec:V-flat}. Let $r_*\ge z_0^3$ be an integer, $\ell\le z_0$ a prime that does not divide $2N$, and $l_0=C_2z_0^2$ with a large integer $C_2$. We recall the objects of Section~\ref{sec:V-flat}.
\begin{itemize}
\item \emph{Functions.} $\cH[\cK]$ is the part of weight $2$ of $\cH$ for $\cX\otimes\cK$, where $\Gamma/\{\pm1\}$ permutes a finite orthonormal basis of $\cK$, and $F\in\cH[\cK]$ is written as the function $\phi=v\tilde F$ on $\HH$. For $\cK_\ell=\ell^2(\Gamma\backslash\Delta_\ell)$, $g^*=\ell g^{-1}$ and the unitary automorphy factor $\upsilon$ of weight $2$, the unitary operator $\op I_\ell$ on $\cH[\cK_\ell]$ is given by
\[(\op I_\ell\phi)_{\Gamma g}(\tau)=\upsilon(g,\tau)^{-1}\varrho(g)^{-1}\phi_{\Gamma g^*}(g\tau).\]
Its block for the uniform superposition in $\cK_\ell$ is $\op T_\ell/(\ell+1)$. The argument of $F_d$ in Definition~\ref{def:V-filter} is the block of a product $\op U_\ell$ of the controlled operator $\chi_i(\ell)^{-1/2}\op I_\ell$ and of gates on one further qubit. The factor of $\op G$ at $\ell$ is a mean of blocks of products of at most $d$ operators $\op U_\ell^{\pm1}$ and of reflections that commute with $\Gamma$.
\item \emph{Binary forms.} A positive definite $\bx=\mat{x_1}{x_2}{x_2}{x_3}$ has $r=\sqrt{\det\bx}$ and $\tau(\bx)=(x_2+\ii r)/x_3$. The group $G$ acts by $g\cdot\bx=g\bx g^\top/\det g$, with $\tau(g\cdot\bx)=g\tau(\bx)$, and the cone $\hat\cF$ given by $2\abs{x_2}<x_3<x_1$ lies over the interior of $\cF$. The cell of a binary form $\bx\in\Z^3$ is the cube of side $1$ around it. The form is interior if its cell lies in $\hat\cF$, and deep if all points within $5l_0$ do, in the maximum norm.
\item \emph{Discretized operators.} The function $\phi^\uparrow(\bx)$ is $\phi(\tau(\bx))$ times a smooth function of $r$ with support in $[r_*,2r_*]$, and its norm on $\hat\cF$ is $\norm F$. The coefficients of $\op SF$ are its integrals over the cells of the interior forms. In $\op I_\ell^\flat$ the maps $\bx\mapsto\delta\cdot\bx$, for representatives $\delta$ of $\Gamma\backslash\Delta_\ell$ and deep $\bx$, are replaced by bijections $\mathsf b_\delta$ of $\Z^3$ with $\abs{\delta^{-1}\cdot\mathsf b_\delta(\bx)-\bx}\le\ell^2$, and $\op X^\flat=\op G^\flat\op V^\flat h^{1/2}$ has $\op I_\ell^\flat$, $\op I_\ell^{\flat*}$ and $\op V^\flat$ in place of $\op I_\ell$, $\op I_\ell^{-1}$ and $\op V$ (Definition~\ref{def:V-round}).
\end{itemize}

\begin{restatedheuristic}{h:round}{discretization}
Let $N$ be a level with $p^{1/\log\log p}\le N<p$ that is $T$-rough or a power of two, and let $h:\cN_1\to[0,1]$, $d\le\poly$ and $z_0\le(\log p)^{2/3}$. Put $\op X=\op G\op Vh^{1/2}$, let $\op S$ and $\op X^\flat$ be the operators of Definition~\ref{def:V-round} for $r_*=p$, and let each $\tilde x_\ell$ run over a fixed set of polynomial size. Almost all $i$ satisfy, for all these values of the $\tilde x_\ell$,
\[\norm{(\op X^\flat-\op S\op X)h^{1/2}\op V^*\hat\theta_i}^2+\norm{(\op X^{\flat*}\op S-\op X^*)\hat\theta_i}^2+1-\norm{\op S\hat\theta_i}^2\le p^{-1/2}.\]
\end{restatedheuristic}

As in Section~\ref{sec:VS-trace}, we bound means over the indices that are not exceptional.\keeplead

\begin{theorem}[discretization in the mean]\label{thm:V-round}
Let $d\le\poly$, $z_0\le(\log p)^{2/3}$ and $h:\cN_1\to[0,1]$. Put $\op X=\op G\op Vh^{1/2}$, let $\op S$ and $\op X^\flat$ be the operators of Definition~\ref{def:V-round} for $r_*=p$, and let each $\tilde x_\ell$ depend on $i$ and lie in a fixed set of polynomial size.
The means $\mathbb E_i$ of the following three numbers are at most $p^{-1+o(1)}$:
\[\norm{(\op X^\flat-\op S\op X)h^{1/2}\op V^*\hat\theta_i}^2,\qquad\norm{(\op X^{\flat*}\op S-\op X^*)\hat\theta_i}^2,\qquad1-\norm{\op S\hat\theta_i}^2 .\]
\end{theorem}

\begin{proof}[Proof of Heuristic~\ref{h:round}]
For each $i$ take the values of the $\tilde x_\ell$ for which the sum of the three numbers is largest. The third number is non-negative by Lemma~\ref{lem:V-flat}(a). By Theorem~\ref{thm:V-round} and Markov's inequality, the sum exceeds $p^{-1/2}$ for a proportion of at most $p^{-1/2+o(1)}$ of the indices that are not exceptional. Apply Lemma~\ref{lem:V-exceptional}.
\end{proof}
Theorem~\ref{thm:V-round} is the case $r_*=p$ of a bound that is explicit in $r_*$ (Proposition~\ref{prop:V-round}). In outline, we replace the factors $\op I_\ell^{\pm1}$ of the filter one at a time. By Poincar\'e's inequality, the error of one factor is bounded by a weighted Sobolev norm (Lemma~\ref{lem:V-onefactor}), whose weight $\mathsf r$ is $1$ near the boundary of $\cF$ and $O(z_0^2v/r_*)$ elsewhere. The mean of the squared norm over $i$ is bounded by a trace (Lemmas~\ref{lem:V-totrace} and~\ref{lem:V-localtrace}). Lemma~\ref{lem:V-localtrace} applies to the partial products, composed with $\op P_h$ or with the projector onto $\cH^{\mathrm{hol}}$, because the operators $\op I_\ell$ commute with the Casimir operator $\op\Delta$ of Section~\ref{sec:V-commutator}.

\begin{definition}[weighted Sobolev norm]\label{def:V-weight}
Put $\eps_1=C_2^2z_0^2/r_*$, and suppose in the rest of this section that it is less than a suitable constant. On $\cF$ let $\mathsf r=1$ where $\abs u\ge\frac12-\eps_1v$ or $\abs\tau\le1+\eps_1$, and $\mathsf r=\eps_1v$ elsewhere. Put $\abs\phi_1^2=\norm\phi^2+\norm{v\partial_u\phi}^2+\norm{v\partial_v\phi}^2$, and let $\norm F_{\mathsf r}^2$ be the integral of $\mathsf r^2\abs\phi_1^2\,\dd u\,\dd v/v^2$ over the part $v\le4z_0r_*$ of $\cF$.
\end{definition}

\begin{lemma}[geometry of the cone]\label{lem:V-cone}\leavevmode
\begin{enumerate}
\item A point with $r_*\le r\le2r_*$ within $7l_0$ of the boundary of $\hat\cF$ is equivalent under $\Gamma$ to a point with $\mathsf r=1$. In a cell, the points with $r\le2r_*$ have $v\le4r_*$.
\item If $g\in\Delta_\ell$ maps a point of $\cF$ into $\cF$, then the preimage of a cell under $g$ has volume $1$ and diameter $O(\ell)$.
\item On $\hat\cF$ the gradients of $\log r$, $\log v$ and $u$ are $O(v/r)$. The numbers $r$ and $v$ change by bounded factors in the cell of an interior form, and by factors of at most $\frac32$ within $2l_0$ of a deep form.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $x_3\le100l_0$, then $v\ge1/(2\eps_1)$. Otherwise $u=x_2/x_3$ and $\abs\tau^2=x_1/x_3$ satisfy the equations and inequalities of a boundary point up to $O(l_0/x_3)=O(l_0v/r_*)$. In a cell we have $x_3\ge\frac12$.

(b) It suffices to show that the entries of $g=\mat abcd$ are $O(\ell)$, which is clear for $c=0$. For $c\ne0$ we have $c,d=O(\abs{c\tau+d})$, $c,a=O(\abs{cg\tau-a})$ and $\abs{c\tau+d}\,\abs{cg\tau-a}=\ell$, and $b=(ad-\ell)/c$.

(c) On $\hat\cF$ we have $r^2\ge\frac34x_1x_3$, so $x_1/r^2\ll1/x_3=v/r$. A deep form has $x_3\ge15l_0$ and $x_1\ge25l_0$.
\end{proof}

The proof of Lemma~\ref{lem:V-onefactor}(a) bounds the imaginary part of a point after its reduction to $\cF$.\keeplead

\begin{definition}[invariant height]\label{def:height}
With the Euclidean norm on $\R^2$, the \emph{invariant height} of $x\in G$ is
\begin{equation}\label{eq:circuits-height}
\hgt(x)=\max_{\gamma\in\Gamma}\im(\gamma x\ii)=\det x\,\big/\min\{\abs{ax}^2:0\ne a\in\Z^2\}.
\end{equation}
\end{definition}

\begin{lemma}[properties of the invariant height]\label{lem:height}
Let $x\in G$ and $x\ii=u+\ii v$.
\begin{enumerate}
\item $\hgt(x)=v$ if $x\ii\in\cF$.
\item $\hgt(\delta x)/\hgt(x)\in[1/n,n]$ for $\delta\in M_2(\Z)$ with $\det\delta=n\ge1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $\im(\gamma\tau)=v/\abs{c\tau+d}^2$. Here $\abs{c\tau+d}\ge1$ on $\cF$.

(b) Use the second formula in \eqref{eq:circuits-height} and the inclusions $n\Z^2\subset\Z^2\delta\subset\Z^2$.
\end{proof}

\begin{lemma}[error of one discretized operator]\label{lem:V-onefactor}\leavevmode
\begin{enumerate}
\item For $F'=\op I_\ell F$, the squared norms of $\op I_\ell^\flat\op SF-\op SF'$ and $\op I_\ell^{\flat*}\op SF'-\op SF$ are $O(\norm F_{\mathsf r}^2+\norm{F'}_{\mathsf r}^2)$.
\item $\norm F^2-\norm{\op SF}^2$ is $O(\norm F_{\mathsf r}^2)$ plus the squared norm of $F$ on the part $v>r_*$ of $\cF$.
\item $\op V^\flat-\op S\op V$ and $\op V^{\flat*}\op S-\op V^*$ have norm $O(\eps_1^{1/2})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $\bx$, $\delta$, $\bx'=\gamma\cdot\mathsf b_\delta(\bx)$ and $g=\gamma\delta$ as in Definition~\ref{def:V-round}(b), and let $\cA$ be the preimage of the cell of $\bx'$ under $g$. For deep $\bx$ it lies within $l_0$ of $\bx$. Let $\mathsf c$ and $\mathsf c'$ be the integrals of $\phi'^\uparrow_{\Gamma\delta}$ over the cell of $\bx$ and of $\upsilon(g,\tau(\bx))^{-1}\upsilon(g,\tau(\cdot))\,\phi'^\uparrow_{\Gamma\delta}$ over $\cA$. They vanish if $r(\bx)>3r_*$, and for interior $\bx'$ they are coefficients of $\op SF'$ and $\op I^\flat_\ell\op SF$.
\begin{itemize}
\item Tile $\R^3$ by cubes of side $l_0$, and triple those that contain a deep form. Only tripled cubes with $r_*/3\le r\le5r_*$ contribute. There the gradients of $\phi'^\uparrow$ and $\upsilon$ are $O(v/r_*)$ times $r_*^{-3/2}\abs{\phi'}_1$ and $1$. For given $\delta$, a point lies in $O(1)$ sets $\cA$, since $g$ maps it to $\abs u\le2$, $v\ge\frac12$. Compare $\mathsf c$ and $\mathsf c'$ with the mean over the tripled cube. Poincar\'e's inequality gives $\sum\norm{\mathsf c-\mathsf c'}^2\ll\norm{F'}_{\mathsf r}^2$.
\item For the other coefficients of $\op SF'$, either $\bx$ is not deep, or the cell of $\bx'$ meets the boundary and $\norm{\mathsf c}\le\norm{\mathsf c-\mathsf c'}+\norm{\mathsf c'}$. Apply Lemma~\ref{lem:V-cone}(a) to these cells.
\item For the other nonzero coefficients of $\op SF$, let $g^*$ map $\bx'$ into the closure of $\hat\cF$, write $g=\gamma\delta$, and define $\cA$ from $\bx'$ and $g$ as above. Then $\mathsf b_\delta^{-1}(\gamma^{-1}\cdot\bx')$ is not deep. So $\cA$ lies within $7l_0$ of the boundary, at invariant heights up to $4\ell r_*$ (Lemma~\ref{lem:height}). The sets $\cA\times\{\Gamma\delta\}$ are disjoint modulo $\Gamma$.
\end{itemize}

(b) Apply Poincar\'e's inequality on the cells of the deep forms, and Lemma~\ref{lem:V-cone}(a) to the other points of $\hat\cF$.

(c) The functions $\abs{v\beta_n}_1$ are $O(e^{-\nu_0v})$, so $\norm{\op Vb}_{\mathsf r}^2\ll\eps_1\norm b^2$. By (b), $(1-\op S^*\op S)\op V$ has norm $O(\eps_1^{1/2})$. By Lemma~\ref{lem:V-cone}(c) and the mean value theorem, the values of $(v\beta_n)^\uparrow$ at the interior forms differ from the integrals over the cells by numbers whose squares have the sum $O(r_*^{-2})$. The spaces $\cX_n$ are orthogonal, which gives the first bound, and $\op V^{\flat*}\op S-\op V^*=(\op V^\flat-\op S\op V)^*\op S-\op V^*(1-\op S^*\op S)$.
\end{proof}

\begin{lemma}[pre-trace bound]\label{lem:V-localtrace}
Let $\op Y$ map a Hilbert space to $\cH(\ell^2(G_N))[\cK]$, let $\op Y$ and $\op\Delta^2\op Y$ have norm $O(1)$, and let $F$ run over an orthonormal basis. Then
\[\abs{G_N}^{-1}\sum_F\abs{\op YF}_1^2(\tau)\ll\dim\cK\,(p+v/N)\quad\text{for }\tau\in\cF,\qquad\abs{G_N}^{-1}\sum_F\norm{\op YF}_{\mathsf r}^2\ll\dim\cK\;pz_0^2\Bigl(\frac{\log r_*}{r_*}+\frac1Q\Bigr).\]
\end{lemma}
\begin{proof}
Let $\phi_a$ be the coordinate of $\phi$ at a basis vector $a$ with stabilizer $\Gamma_a$, and $\mathbb D$ the hyperbolic unit disc around $\tau$. Since $\op\Delta$ is elliptic and invariant under $\mat**0*$, we have $\abs{\phi_a}_1^2(\tau)\ll\int_{\mathbb D}(\abs{\phi_a}^2+\abs{\op\Delta^2\phi_a}^2)\dd u\,\dd v/v^2$ \cite[Theorems 6.5, 6.33]{Fol}. The norm of $\phi_a$ on $\Gamma_a\backslash\HH$ is at most that of $\phi$ on $\cF$. The sum of the squares of a linear form over a basis is its squared norm. So the first sum over $F$ is $O(1)$ times the number of $(a,\gamma)$ with $\gamma\in\Gamma_a$ and $\gamma\mathbb D\cap\mathbb D\ne\emptyset$. Here $\gamma$ is one of $O(1)$ matrices or $\pm\gamma_1^{Nj}$ with $Nj=O(v)$, which fixes one point of $\PP^1(\F_p)$ if $p\nmid j$. For the second bound use $\int\mathsf r^2\dd u\ll\min(1,\eps_1v)$ for $v\ge2$.
\end{proof}

\begin{proposition}[discretization, explicit bound]\label{prop:V-round}
Let $d\ge2$ and $z_0<p$, let $r_*/z_0^2$ exceed a suitable constant, and let the family $(\tilde x_\ell)$ depend on $i$ and lie in a fixed set of size $D_1$. The three means in Theorem~\ref{thm:V-round} are $O\bigl(D_1d^2z_0^5(r_*^{-1}\log r_*+Q^{-1}\log p)\log N\bigr)$.
\end{proposition}
\begin{proof}
It suffices to treat $D_1=1$. By Lemma~\ref{lem:V-onefactor}(c) we have to bound $(\op G^\flat\op S-\op S\op G)\op P_h\hat\theta_i$ and $(\op G^{\flat*}\op S-\op S\op G)\hat\theta_i$. Replace the $dz_0$ or fewer factors one at a time. The intermediate states without discretization are $\op Y\hat\theta_i$, where $\op Y$ is the product of $\op P_h$ or the projector onto $\cH^{\mathrm{hol}}$, the blocks for some primes and some factors for one prime $\ell$. Here $\chi_i(\ell)^{-1/2}$ is a function of $\varrho(\ell)$, $\dim\cK=2(\ell+1)$ and $\norm{\op\Delta^2\op V}=O(1)$. Apply Lemmas~\ref{lem:V-onefactor}, \ref{lem:V-localtrace} and~\ref{lem:V-totrace}. For the squared norm of $\hat\theta_i$ on $v>r_*$, integrate the first bound of Lemma~\ref{lem:V-localtrace} up to $v=p^3$, which gives $O(p/r_*+N^{-1}\log p)$, and use Lemma~\ref{lem:S-expansion}(b) above $p^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:V-round}]
Apply Proposition~\ref{prop:V-round} with $D_1=(\log p)^{O(z_0)}=p^{o(1)}$. For $d=0$ we have $\op G=\op G^\flat=1$, Lemma~\ref{lem:V-onefactor}(c) bounds the first two numbers, and the third does not depend on $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:heuristics}]
Parts (a) and~(b) hold by the proofs of Heuristics~\ref{h:primes} to~\ref{h:round} in Sections~\ref{sec:S-forms-primes} to~\ref{sec:V-round} (Table~\ref{tab:II-inputs}). Part~(c) follows from them and Theorems~\ref{thm:A} and~\ref{thm:V}.
\end{proof}

The following remark is used only in Sections~\ref{sec:V-counted} and~\ref{sec:V-explicit}.\keeplead

\begin{remark}[separation of variables]\label{rem:V-schur}
Let each $\tilde x_\ell$ lie in a fixed set of size $D_0$, and let the factor of $\op G$ at $\ell$ be $\sum_ma_m(\op X_\ell)b_m(\tilde x_\ell)$ with $\sum_m\abs{a_m}^2\le S_\ell$ on $\abs x\le(\ell+1)/\sqrt\ell$ and $\sum_m\abs{b_m}^2\le1\le S_\ell$. Expand the blocks in $\op Y=\sum b_{\mathbf m}\op Y_{\mathbf m}$. Then $\norm{\op Y\hat\theta_i}_{\mathsf r}^2\le\sum\norm{\op Y_{\mathbf m}\hat\theta_i}_{\mathsf r}^2$, and Lemma~\ref{lem:V-localtrace} for the row of the $\op Y_{\mathbf m}$ gives $D_0\prod S_\ell$ in place of $D_1$ in Proposition~\ref{prop:V-round}.
\end{remark}
\section{Runs with early aborts}\label{sec:V-nested}

We prove Lemma~\ref{lem:V-nest} and Proposition~\ref{prop:V-nested}, and we bound the error of one run with early aborts (Theorem~\ref{thm:V-run}). The moments of the eigenvalues are those of a random model (Lemma~\ref{lem:V-moments}). We apply this to the outer maps (Lemma~\ref{lem:V-K}) and to the early-abort tests (Lemma~\ref{lem:V-inner}), and we construct the circuits for distributions that are given by step functions (Lemma~\ref{lem:V-circuits}). In this section, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. We use the notation of Section~\ref{sec:V-stage}, $N$ is a power of two, and $\mathbb E_i$ is the mean over $i\ge1$, as in Section~\ref{sec:VS-trace} for a power of two. A \emph{part} of $n$ is its largest divisor with prime factors in a given union of $O(1)$ intervals, such as the $z$-smooth part, for $[1,z]$, and the $z$-rough part, for $(z,\infty)$. A \emph{bound for a part} $b$ is a condition $b\le B$ or $b\ge B$.

\subsection{Moments of the eigenvalues}
\begin{definition}[Sato--Tate and Plancherel models]\label{def:V-plancherel}
Let $\lambda$ be a random multiplicative function on the odd integers with $\lambda(\ell^j)=\sin((j+1)\phi_\ell)/\sin\phi_\ell$, where the $\phi_\ell\in[0,\uppi]$ are independent. Let $\mathbb E^{\rm ST}$ be the expectation for the Sato--Tate densities $\frac2\uppi\sin^2\!\phi_\ell$. Let $\mathbb E^{\rm Pl}$ be the expectation for these densities multiplied by $\sum_j\ell^{-j}\lambda(\ell^{2j})$, and for an independent number $\varsigma$ with the distribution of $\varsigma_i$, $i\ge1$. Put $\tilde\lambda(n)=\lambda(n)\sqrt{n/\sigma_1(n)}$.
\end{definition}
The function $\lambda$ satisfies the Hecke relations for the trivial character, and $\mathbb E^{\rm ST}\lambda(a)\lambda(b)=[a=b]$. For $\mathbb E^{\rm Pl}$, the distribution of $\lambda(\ell)$ is the $\ell$-adic Plancherel measure, which is the Kesten--McKay law of the $(\ell+1)$-regular tree up to scaling. In this section \emph{model} means Plancherel model, and $\mathbb E^{\rm ST}$ is the expectation of Definition~\ref{def:V-model} for one function $\lambda$, since $N$ is a power of two. We have $\mathbb E^{\rm Pl}\lambda(a^2)=1/a$, so $\tilde\lambda(n)^2$ has mean $1$, $\tilde\lambda(\ell)^4$ has mean $(2\ell+1)/(\ell+1)$, and $\tilde\lambda(n)^2\tilde\lambda(n')^2$ has mean at most $\sigma_0(\gcd(n,n'))^2$. The next lemma is an effective form of the equidistribution theorem of \cite{Ser97,CDF}, compare \cite{MuS,LW}. It follows from Eichler's trace formula for Brandt matrices.

\begin{lemma}[moments]\label{lem:V-moments}
Let $n_1,\dots,n_j$ be prime to $Q$, with product $n$, and let $\abs g\le1$. Then
\[\textstyle\mathbb E_ig(\varsigma_i)\prod_t\abs{\tilde\lambda_i(n_t)}^2=\mathbb E^{\rm Pl}g(\varsigma)\prod_t\tilde\lambda(n_t)^2+O\bigl(\prod_t\sigma_1(n_t)\log^2(2n)/(pN^3)\bigr).\]
\end{lemma}
\begin{proof}
\step{Reduction to one trace.} By Lemma~\ref{lem:kernel-rules}(a), (b), $\prod_t\abs{\lambda_i(n_t)}^2=\sum_{a\mid n}c_a\overline{\chi_i(a)}\lambda_i(a^2)$ for all $i\ge0$ and in the model, with $c_a\ge0$. The case $i=0$ gives $\sum c_a\sigma_1(a^2)/a=\prod\sigma_1(n_t)^2/n_t$. The number $a\overline{\chi_i(a)}\lambda_i(a^2)$ is the eigenvalue of $\varrho(a)\op C_{a^2}$ on $f_i$, and it is $\sigma_1(a^2)$ for $i=0$. So it suffices to show that $\op Q:f_i\mapsto g(\varsigma_i)f_i$ satisfies
\[\Tr(\op Q\varrho(a)\op C_{a^2})=\Tr\op Q+O(a^2\log^2(2a))\qquad\text{on }\cW .\]

\step{The trace as a count.} By Lemmas~\ref{lem:V-two} and~\ref{lem:kernel-rules}(c), $\op Q$ is a polynomial in the sign $(-1)^{\det M}$, its conjugate by the Fourier transform, and right multiplications by matrices that are congruent to $1$ modulo $N/2$. So it preserves $M$ modulo $N/2$. The diagonal entry at $\kket{Z,M}$ is the sum of $\bra{Z,M}\op Q\ket{Z,a^{-1}\beta M}$ over the $\beta\in\End(Z)$ of degree $a^2$. The terms $\beta=a$ give $\Tr\op Q$. The other nonzero terms have absolute value at most $1$ and $\beta=a+\frac N2\beta'$ with $\beta'\notin\Z$. From $\deg\beta=a^2$ we get $\ip1{\beta'}=-tN/2$ and $\deg\beta'=ta$, with an integer $1\le t<16a/N^2$. With the weights $\abs{\Aut Z}^{-1}$, the number of pairs $(Z,\beta')$ for one $t$ is at most the Hurwitz class number of $4ta-t^2N^2/4\le(4a/N)^2$ \cite[\S1]{Gross}, which is $O((a/N)\log^2(2a))$. There are fewer than $N^3$ matrices $M$.
\end{proof}

\begin{remark}[explicit form]\label{rem:V-moments}
For $g=1$ the proof holds with $N$ in place of $N/2$, with $t<4a/N^2$ and discriminants $-b$, $b\le(2a/N)^2$. By the class number formula for orders, the Hurwitz class number is at most $\uppi^{-1}\sqrt b\,(2+\log b)\sum_{e^2\mid b}e^{-1}$. So the error is at most $2^7s(1+\log n)\prod_t\sigma_1(n_t)/(pN^3)$, where $s$ is the maximum of $\sigma_1(e)/e$ for $e\le n$.
\end{remark}

\subsection{Multiplication by primes}
\begin{definition}[sequential distribution, circuit $\op K$]\label{def:V-seq}
Let $k_2\ge3$ be odd, $\phi_0=\uppi/(2k_2)$, $10\phi_0^{-2}\le z_1\le\poly$, $y\ge z_1$ and $Y<N^2/16$.
\begin{enumerate}
\item Let $\cD$ be a distribution of integers $n=ma\ell_1\cdots\ell_k\le Q$ prime to $Q$, where $a$ and $m\le Y$ are the $z_1$-smooth part and the $y$-rough part of $n$, $n/a$ is squarefree, and $\ell_1\ge\dots\ge\ell_k$ are primes or $1$. It is \emph{sequential} if $m$ and $a$ are independent and $\cD(a=1)>0$. Let $\cD_0$ be the distribution of $m$, and $\cD_j(\ell)$, $\cD_j^+(\ell)$ the conditional probabilities of $\ell_j=\ell$ and of $\ell\mid n$, given $m,a,\ell_1,\dots,\ell_{j-1}$. With an independent copy $m'$ of $m$ put $\hat S_i=\mathbb E_{\cD}\abs{\tilde\lambda_i(a)}^2$ and
\[\eps_{\cD}=\sum_j\mathbb E_{\cD}\sum_{\ell>1}\cD_j(\ell)\cD_j^+(\ell)+\mathbb E_{\cD}\sigma_0(\gcd(m,m'))-1+k\phi_0^4+\frac{ky^4T}{N^2}+\frac{Y^2T}{pN^3}+\frac1{z_1}.\]
\item For odd $k'$, the circuit of Lemma~\ref{lem:V-estimate}(a) for $S_{(k'-1)/2}(\op Y)$, a block encoding of $\op Y$ followed by $(k'-1)/2$ Grover iterations, replaces the singular values $\sin\phi$ by $\sin(k'\phi)$.
\item Put $\op K=\op K_k\cdots\op K_0$, where $\op K_0$ appends the unit vector along $\sum\cD(a)^{1/2}\tilde\lambda_i(a)\ket a$, and $\op K_j$ is the circuit for $S_{(k_2-1)/2}(\op Y)$, where $\op Y$ is the product of $\sum\cD_j(\ell)^{1/2}\ket\ell\bra0$, of $S_{(k_1-1)/2}(\op B_\ell/(\ell+1))$ and of a number $r_\ell\le1$. Here $k_1$ is the least odd integer for which
\[r_\ell^2\,\frac{k_1^2}{\ell+1}\Bigl(1-\frac{(k_1^2-1)(2\ell+1)}{3(\ell+1)^2}\Bigr)=\sin^2\!\phi_0\]
has such a solution $r_\ell$, and $\ell=1$ has the factor $\sin\phi_0$.
\end{enumerate}
\end{definition}
The first term of $\eps_{\cD}$ is bounded by comparison with a product distribution.

\begin{lemma}[product distributions]\label{lem:V-product}
Under a distribution $\cD^\times$, let the primes in $(z_1,y]$ divide $n$ with probabilities $\pi_\ell$, independently of each other and of $ma$, and let $n'$ be their product.
\begin{enumerate}
\item If $\cD\le C\cD^\times$, the first sum in $\eps_{\cD}$ is at most $2C(k\sum\pi_\ell^2)^{1/2}$. For $C=1$ it equals $\sum\pi_\ell^2$.
\item Let $y=\Lc{c}$, $y^{\log\log p}\le w\le Q$ and $\pi_\ell/(1-\pi_\ell)=(\ell+1)\ell^{-1-\alpha}$, where $\sum\pi_\ell\log\ell=\log w$. Then $1\le y^{1-\alpha}\ll\log p$, and $\cD^\times(t/2<n'\le\frac34t)\ge(\log p)^{-O(1)}$ for $w/y^3\le t\le wy^3$, with an exponent that does not depend on $z_1\le\poly$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The tuples $(m,a,\ell_1,\dots,\ell_{j-1})$ whose probability under $\cD$ is below $x$ times that under $\cD^\times$ contribute at most $kx$. The others have $\cD_j^+(\ell)\le C\pi_\ell/x$, and $\sum_j\mathbb E_{\cD}\cD_j(\ell)\le C\pi_\ell$.

(b) The mean of $\log n'$ is at most $2\log y$ for $\alpha\ge1$, and it is $\gg y^{1-\alpha}$ for $\alpha\ge0$. A fixed proportion of it comes from the primes above $\sqrt y$, so the variance is $\asymp\log w\log y$. By the Berry--Esseen theorem \cite[XVI.5]{Fel}, $ty^{-2r}\le n'\le ty^{-r}$ has probability $\gg1/\log p$ for an absolute integer $r$. Multiply each such $n'$ by $3r$ further primes in $(x,(3/2)^{1/(3r)}x]$, where $x^{3r}=t/(2n')$. This multiplies the probability by at least the product of the $1/\ell$, and each product arises at most $(\log Q)^{3r}$ times.
\end{proof}

\begin{lemma}[multiplication by primes]\label{lem:V-K}
For sequential $\cD$, the means over $i$ of $\norm{\hat S_i^{1/2}\op K(u_i[\cD_0]\otimes\ket0)-u_i[\cD]\otimes\ket0}^2$ and of $(\norm{u_i[\cD_0]}^2-1)^2$ are $O(\eps_{\cD})$.
\end{lemma}
\begin{proof}
The second bound follows from Lemma~\ref{lem:V-moments}, since $m$ is squarefree. For the first we apply Jensen's inequality to the measure with the weights $\cD(n)\abs{\tilde\lambda_i(n)}^2$. Put $x_\ell=\abs{\tilde\lambda_i(\ell)}^2\le4$, so that $\op B_\ell/(\ell+1)$ has the singular value $\sqrt{x_\ell/(\ell+1)}$ on $f_i$.

\step{Step 1: the blocks.} The block of $\op K_j$ appends $\mathsf a(s_j)\sum\cD_j(\ell)^{1/2}o_\ell\tilde\lambda_i(\ell)\ket\ell$, with real numbers $o_\ell$, $o_1=x_1=1$ and
\[s_j=\sum_\ell\cD_j(\ell)\,o_\ell^2x_\ell,\qquad\mathsf a(s)=s^{-1/2}\sin\bigl(k_2\arcsin(s^{1/2}\sin\phi_0)\bigr).\]
We have $k_1\le2\phi_0\sqrt{\ell+1}$ because $\ell>10\phi_0^{-2}$, and $\sin^2(k_1\phi)=k_1^2\sin^2\!\phi\,(1-\frac13(k_1^2-1)\sin^2\!\phi+O(k_1^4\sin^4\!\phi))$. So $o_\ell\asymp1$ and $o_\ell^2=1+g_\ell+O(\phi_0^4)$, where $g_\ell=O(\phi_0^2)$ is a polynomial of degree $1$ in $x_\ell$, and $\mathbb E^{\rm Pl}x_\ell g_\ell=0$ by the choice of $r_\ell$. Let $\mathsf a'(s)=\mathsf a(s)$ for $s\le2$ and $\mathsf a'(s)=s^{-1/2}$ for $s>2$. On $[0,2]$, $\log\mathsf a$ has a bounded second derivative, and the value $0$ and the derivative $-\frac12$ at $1$. Hence
\[\log\mathsf a'(s)\ge-\tfrac12(s-1)-O((s-1)^2),\qquad\log o_\ell\ge\tfrac12g_\ell-O(\phi_0^4).\]

\step{Step 2: moments.} Let $\mathbb E^*$ be $\mathbb E_i\mathbb E_{\cD}$ with the weight $\abs{\tilde\lambda_i(n)}^2$, and put $g'_\ell=x_\ell(1+g_\ell)-1$, so that $s_j-1=\sum\cD_j(\ell)g'_\ell+O(\phi_0^4)$. In the model, $\tilde\lambda(n)^2g_{\ell_j}$ has mean $0$, and the means of $\tilde\lambda(n)^2g'_\ell$ and of $\tilde\lambda(n)^2g'_\ell g'_{\ell'}$, $\ell\ne\ell'$, are bounded and vanish unless $\ell\mid n$. Also $\cD_j\le\cD_j^+$. By Lemma~\ref{lem:V-moments}, with errors $O(y^4T/N^2)$, the number $\mathbb E^*1-1$ and the sums over $j$ of $\abs{\mathbb E^*g_{\ell_j}}$, $\abs{\mathbb E^*(s_j-1)}$ and $\mathbb E^*(s_j-1)^2$ are $O(\eps_{\cD})$.

\step{Step 3: Jensen's inequality.} Put $u_i=u_i[\cD]$, let $v_i$ be the image of $\hat S_i^{1/2}u_i[\cD_0]$ under the block of $\op K$, and let $v_i'$ be the vector with $\mathsf a'$ in place of $\mathsf a$. Since $s\mathsf a'(s)^2\le1$, we have $\norm{v_i'}^2\le\hat S_i\norm{u_i[\cD_0]}^2$, and this number has mean $1+O(\eps_{\cD})$ because $m$ and $a$ are independent. So $\mathbb E_i\norm{v_i'-u_i}^2\ll\eps_{\cD}$ follows from
\[\mathbb E_i\braket{u_i}{v_i'}=\mathbb E^*\prod_jo_{\ell_j}\mathsf a'(s_j)\ge\mathbb E^*1\cdot\exp\Bigl(\sum_j\mathbb E^*\log\bigl(o_{\ell_j}\mathsf a'(s_j)\bigr)\Big/\mathbb E^*1\Bigr)\ge1-O(\eps_{\cD}).\]

\step{Step 4: comparison.} Let $\op Q$ project onto the strings with $s_j>2$ for some $j$, so that $\mathbb E_i\norm{\op Qu_i}^2\le\sum_j\mathbb E^*(s_j-1)^2$. Since $\abs{\mathsf a}\le\mathsf a'$, we have $\braket{u_i}{v_i}\ge\braket{u_i}{v_i'}-2\norm{\op Qu_i}\norm{\op Qv_i'}$, and $\norm{\op Qv_i'}\le\norm{\op Qu_i}+\norm{v_i'-u_i}$. The squared norm in the lemma is $\hat S_i\norm{u_i[\cD_0]}^2+\norm{u_i}^2-2\braket{u_i}{v_i}$.
\end{proof}

\subsection{Early-abort tests}
The early-abort tests restrict only the smooth part of the degree. Lemma~\ref{lem:V-moments} applies to this part, and the sum over the cofactor is evaluated with the Rankin--Selberg $L$-function.\keeplead

\begin{lemma}[tests on the smooth part]\label{lem:V-inner}
Assume \GRH. Let $z_1\le y'\le\poly$, let $\mathcal B$ be a set of odd $y'$-smooth integers, and let $h$ be the indicator function of the $n\in\cN_1$ whose $y'$-smooth part lies in $\mathcal B$. Let $\mathbb P^\circ$ and $\hat{\mathbb P}_i$ be the distributions of odd $y'$-smooth integers $b$ with the weights $1/b$ and $\abs{\lambda_i(a)}^2/b$, where $a$ is the $z_1$-smooth part of $b$. Then
\[\mathbb E_i\Bigl(\mu_i-12\varsigma_i\,\hat{\mathbb P}_i(\mathcal B)\int_{\nu_0}^1\mathsf w_0\Bigr)^2\ll\sum_{d\ge1}\bigl(z_1^{-1}+[d\text{ is not $z_1$-smooth}]\bigr)\,\mathbb P^\circ(\mathcal B\cap d\Z)^2+p^{-\Omega(1)}.\]
\end{lemma}
The sum is $O(1/z_1)$, since $\mathbb P^\circ(d\Z)\le1/d$.
\begin{proof}
Let $\mathbb P_i$ be $\hat{\mathbb P}_i$ for $z_1=y'$, and fix $\alpha\in(0,\frac13]$ with $y'^{2\alpha}\le\log p$, so that $\sum_{\ell\le y'}\ell^{\alpha-1}=o(\log p)$.

\step{Step 1: the cofactor.} By \eqref{eq:V-Vtheta}, $\mu_i=\abs{\mathrm z_i}^2\sum h(n)\mathsf w_0(n/Q)\abs{\lambda_i(n)}^2$, and $Q\abs{\mathrm z_i}^2\ll\log p$ by Lemma~\ref{lem:primesums}. The sum of $\abs{\lambda_i(n)}^2n^{-s}$ over the $n$ prime to $Q$ with $y'$-smooth part in $\mathcal B$ is $\sum_{b\in\mathcal B}\abs{\lambda_i(b)}^2b^{-s}$ times $L(s,g_i\times\bar g_i)/\zeta(2s)$ without the Euler factors at $p$ and at the primes up to $y'$. It has the residue $12\varsigma_i(1-1/p)\mathbb P_i(\mathcal B)/(Q\abs{\mathrm z_i}^2)$ at $s=1$, and it is $p^{o(1)}$ for $\re s\ge1-\alpha$ and $\alpha\le\abs{s-1}\le2p$ \cite[Theorem~5.19]{IK}. Perron's formula, truncated at the height $p$, and partial summation give $\mu_i=12\varsigma_i\mathbb P_i(\mathcal B)\int\mathsf w_0+O(p^{-\alpha/2})$ for all $i\ge1$.

\step{Step 2: the smooth part.} We have $\hat{\mathbb P}_i(b)=\mathbb P^\circ(b)\abs{\lambda_i(a)}^2\prod_{\ell\le z_1}\bigl(1+\ell^{-1}-\abs{\tilde\lambda_i(\ell)}^2\ell^{-1}\bigr)$. Expand the products in the $\abs{\tilde\lambda_i(e)}^2/e$. The terms with $be>Q^{1/3}$ add up to $O(p^{-\alpha/4})$ by Rankin's method, so Lemma~\ref{lem:V-moments} replaces $\mathbb E_i$ by $\mathbb E^{\rm Pl}$. In the model, the factor of the product at $\ell$ is $1+(\ell^{-1}-\lambda(\ell^2))/(\ell+1)$, the quotient of the densities of $\mathbb E^{\rm ST}$ and $\mathbb E^{\rm Pl}$. By the Hecke relations, the factors at $\ell$ of $\mathbb P_i(b)/\mathbb P^\circ(b)$ have mean $1$, and their product for $b$ and $b'$ has mean at most $(1+\ell^{-2})(j+1)$ if $\ell^j\parallel\gcd(b,b')$. Let $\gcd(b,b')=d_1d_2$, with the $z_1$-smooth part $d_1$. Then
\[\mathbb E^{\rm Pl}\bigl(\mathbb P_i(\mathcal B)-\hat{\mathbb P}_i(\mathcal B)\bigr)^2\ll\sum_{b,b'\in\mathcal B}\mathbb P^\circ(b)\mathbb P^\circ(b')\,\sigma_0(d_1)\bigl(e^{2/z_1}\sigma_0(d_2)-1\bigr).\qedhere\]
\end{proof}

\subsection{Circuits for the distributions}
The quantum sample $\sum\cD(n)^{1/2}\ket n$ of a distribution $\cD$ is prepared from its partial sums \cite{GR}. For distributions of smooth integers, dynamic programming over the primes gives a \emph{table} of these sums, which is exact if the logarithms are rounded factor by factor.

\begin{definition}[step functions]\label{def:V-step}
Fix an integer $T_1$ with $T^2\le T_1\le\poly$ and $O(1)$ parts, the first of which is $n$. Let $\mathbf l(n)$ be the vector of the integers $\lfloor T_1\log_2b\rfloor$ for these parts $b$ of $n$.
\begin{enumerate}
\item A \emph{step function} has the form $\Upsilon(n)=\Upsilon[\mathbf l(n)]$, where the rational number $\Upsilon[\bs]\ge0$ is computed in polynomial time from the integer vector $\bs$ and a string of polynomial length.
\item It is \emph{log-Lipschitz} if $0<\Upsilon[\bs]\le1$, $\Upsilon[\bs']=(1+O(\eta^2))\Upsilon[\bs]$ for $\abs{\bs'-\bs}=1$, and $\Upsilon[\bs]\le2^{-T}$ for $s_1>T_1\log_2Q-1$. Its \emph{effective support} is the set of the $n$ with $\Upsilon(n)>2^{-T}$.
\end{enumerate}
\end{definition}
The effective support lies in $[1,Q]$. Here and in the next lemma $Q\le p^8$ may be arbitrary. The name refers to the Lipschitz condition for $\log\Upsilon$. A log-Lipschitz function can decrease from $1$ to $2^{-T}$ in $T/\eta^2=T^{3/2}$ steps, while a part changes by a factor $1+O(T^{3/2}/T_1)$. So it can approximate the indicator function of a set that is defined by bounds for parts.

\begin{lemma}[conditional distributions]\label{lem:V-conditional}
Let $\Upsilon$ be log-Lipschitz and $y\le Q$. Let $\sigma$ be multiplicative with $0\le\sigma(n)\le n^{O(1)}$, and let the $\sigma(\ell^e)$ be rational, computed in polynomial time, and $0$ for $\ell>y$. There are a step function $\bar\Upsilon$, whose string is computed in time $\softO(y)$, and for each $n_0$ with $\bar\Upsilon(n_0)>0$ a distribution $\cD^{n_0}\le\sigma/\bar\Upsilon(n_0)$ of integers $n'$ with $n_0n'$ in the effective support of $\Upsilon$, such that the following holds.
\begin{enumerate}
\item Up to a negligible term, $\bar\Upsilon(n_0)$ is $1+O(\eta)$ times the sum of $\sigma(n')\Upsilon(n_0n')$ over $n'\le Q/n_0$. If $\bar\Upsilon(n_0)\ge p^{-O(1)}$, then
\[\sum_{n'\le Q/n_0}\Bigl(\cD^{n_0}(n')^{1/2}-\bigl(\sigma(n')\Upsilon(n_0n')/\bar\Upsilon(n_0)\bigr)^{1/2}\Bigr)^2=O(\eta^2).\]
\item Write $n'=n_1n_2\cdots$ with powers of decreasing primes, followed by ones. For $j\le\poly$, the operator $\sum\cD^{n_0}(n_j\mid n_1,\dots,n_{j-1})^{1/2}\ket{n_0,\dots,n_j}\bra{n_0,\dots,n_{j-1}}$, over the tuples of positive probability, has cost $y$. This also holds if $\sigma$ depends on a further register.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{The recursion.} Let $\sigma^\flat$ be multiplicative, where $\sigma^\flat(\ell^e)$ is $\sigma(\ell^e)$ rounded down to a multiple of $4^{-T}$. Let $\Upsilon_2[\bs]$ be $\Upsilon[\bs]$, rounded in the same way, if $\Upsilon[\bs]\ge2^{1-T}$, and $0$ otherwise. Put $\bs_j=\sum_{i\le j}\mathbf l(n_i)$, $\Upsilon_{x+1}=\Upsilon_x$ for composite $x$, and
\[\Upsilon_{\ell+1}[\bs]=\sum_{e\ge0}\sigma^\flat(\ell^e)\,\Upsilon_\ell[\bs+\mathbf l(\ell^e)],\qquad\bar\Upsilon=\Upsilon_{\lfloor y\rfloor+1},\qquad\cD^{n_0}(n')=\sigma^\flat(n')\,\Upsilon_2[\bs_\infty]/\bar\Upsilon(n_0).\]
Then $\Upsilon_x[\bs_0]$ is the sum of $\sigma^\flat(n')\Upsilon_2[\bs_\infty]$ over the $n'$ with prime factors below $x$, so $\cD^{n_0}$ is a distribution. A prime power adds at least $T_1$ to $s_1$, the other coordinates lie in $[0,s_1]$, and $\Upsilon_2[\bs]=0$ for $s_1>T_1\log_2Q$. So only products of at most $\log_2Q$ prime powers and polynomially many $\bs$ occur, and the $\Upsilon_x[\bs]$ are dyadic rationals of polynomial length.

\step{\textup{(a)}} For at most $\log_2Q$ factors, the coordinates of $\mathbf l(n_0n')-\bs_\infty$ lie in $[0,\log_2Q]$, so $\Upsilon(n_0n')=(1+O(\eta))\Upsilon[\bs_\infty]$. This gives the claim on the effective support. The terms with $\Upsilon_2[\bs_\infty]=0$ have $\Upsilon(n_0n')\le2^{2-T}$, and $\sigma(n')-\sigma^\flat(n')\le4^{-T}Q^{O(1)}$. Both contributions are negligible.

\step{\textup{(b)}} Let $\mathbf n=(n_0,\dots,n_{j-1})$. The value $n_j=\ell^e$ is possible if $j=1$ or $\ell$ is less than a prime factor of $n_{j-1}$. The probabilities of $n_j=1$ and of these values are proportional to $\Upsilon_2[\bs_j]$ and $\sigma^\flat(\ell^e)\Upsilon_\ell[\bs_j]$, hence to integers $b(\mathbf n,n_j)$. The recursion and the factorization of $n_0$ list them in time $\softO(y)$. Let $\op W_1$ append to $\mathbf n$ the uniform superposition of the pairs $(n_j,i)$ with $i<b(\mathbf n,n_j)$, and let $\op W_2$ append to $(\mathbf n,n_j)$ the uniform superposition of these $i$. Both have cost $y$ by Lemma~\ref{lem:classical}(b), and $\op W_2^*\op W_1^{}$ is the operator of the lemma.
\end{proof}

\begin{definition}[distribution from step functions]\label{def:V-table}
Let $y<p$ and $\log Q/\log z_1\le k\le\poly$, let $\Upsilon'$ be a step function that vanishes above $Y$, and let $\Upsilon'',\Upsilon$ be log-Lipschitz. They define the sequential distribution $\cD$ in which $m$ has the distribution $\cD_0=\sigma_1\Upsilon'/\Sigma'$, $a$ has the distribution $\sigma_1\Upsilon''/\Sigma''$ on the effective support of $\Upsilon''$, and $\ell_1\cdots\ell_k$ has the conditional distribution $\cD^{ma}$ for $\Upsilon$ and the restriction of $\sigma_1$ to the products of distinct primes in $(z_1,y]$. Here $m$ and $a$ run over the integers that Definition~\ref{def:V-seq} admits. We require that $\Upsilon''(1)$ and the numbers $\bar\Upsilon(ma)$ are at least $p^{-O(1)}$ and that $\mathbb E_{\cD}\sigma_0(a)^2\le\poly$.
\end{definition}

\begin{lemma}[circuits of one run]\label{lem:V-circuits}
Let $\cD$ be as in Definition~\ref{def:V-table}.
\begin{enumerate}
\item $\op K_k\cdots\op K_1$ has cost $y^{3/2}$ in space $y$. If $\hat S_i\ge c_*\ge1/\poly$, then circuits of polynomial cost, controlled by the registers of Lemma~\ref{lem:V-registers} for some $\eps\ge1/\poly$, apply $\op K_0$ with error $O(\eta)$ and compute $\hat S_i$ up to a factor $1+O(\eta)$. They compute $\hat{\mathbb P}_i(\mathcal B)$ up to such a factor if this number is at least $1/\poly$ and $\mathcal B$ is defined by $O(1)$ bounds for parts.
\item Let the effective support of $\Upsilon$ lie in $[\nu_0Q,Q]$, let $c'>0$, $\mu_*=c'\Sigma'\Sigma''/Q$, and let $h^+$ be a step function, for a larger set of parts, with
\[h^+(n)=(1+O(\eta))\,c'\,\frac{n}{\mathsf w_0(n/Q)}\cdot\frac{\Upsilon'(m)\Upsilon''(a)\Upsilon(n)}{\bar\Upsilon(ma)}\qquad\text{if }n\in\cN_1\text{ and }\bar\Upsilon(ma)>0 .\]
Put $h=\min(1,h^+)$ if $n/a$ is squarefree, $\Upsilon'(m)>0$ and $a,n$ lie in the effective supports, and $h=0$ otherwise. Then $\sum_n\bigl((h\mathsf w/(\mu_*Q))^{1/2}-\cD^{1/2}\bigr)^2\ll\eta^2+\cD(h^+>1)$.
\item Let $a=1$, and let $z_1\in[2,y]$ and $Y\le Q\le p^8$ be arbitrary. A circuit of cost $y$ maps $\Psi[\cD_0]$ to $\Psi[\cD_1]$ with error $O(\eta)$. Here $\cD_1(n)=\sigma_1(n)\Upsilon'(m)\Upsilon(n)/(\bar\Upsilon(m)\Sigma_1)$ for the squarefree $n$ in the effective support of $\Upsilon$ with $a=1$ and $\cD_0(m)>0$, and $\Sigma_1=(1+O(\eta))\Sigma'$.
\item Let $\Upsilon'$ be the restriction of a log-Lipschitz function to its effective support, $\Sigma'\ge p^{-O(1)}$, and let $y\ge T_1^4$ and the endpoints of the intervals above $y$ be powers of two. Then $\Sigma'$ is computed up to a factor $1+O(\eta)$ in polynomial time.
\end{enumerate}
\end{lemma}
The circuit of (c), for the primes in an interval $(y,y_1]$, maps the output of one run to an input of the next, since $\cD_1$ has the form of $\cD_0$. The distribution of $m$ enters a run only through $h$. So a distribution that is not proportional to $\sigma_1\bar\Upsilon$ only lowers $\mu_*$.
\begin{proof}
\step{\textup{(a)} The circuits $\op K_j$.} We have $k_1=O(\sqrt y)$ and $k,k_2\le\poly$. Apply Lemma~\ref{lem:V-estimate}(a) to the operator of Lemma~\ref{lem:V-brandt}(a), multiply by that of Lemma~\ref{lem:V-conditional}(b), restricted to the spans of the tuples, and apply Lemma~\ref{lem:V-estimate}(a) again. The factors $r_\ell$ and the case $\ell=1$ take a rotation and a control.

\step{The circuit $\op K_0$.} By the Hecke relations, $\lambda_i(\ell^e)=\chi_i(\ell)^{e/2}U_e(x_{i\ell}/2)$ with the Chebyshev polynomials $U_e$, and $\abs{U_e}\le e+1$, $\abs{U_e'}\le2e^3$ on $[-1,1]$. Let $\lambda^\flat$ have $\tilde x_\ell$ in place of $x_{i\ell}$. Then $\abs{\lambda^\flat(a)-\lambda_i(a)}\le\eps\sigma_0(a)\log_2^3Q$ for $a\le Q$. So the vector $\sum_a(a\Upsilon''(a)/\Sigma'')^{1/2}\lambda_i(a)\ket a$, of squared norm $\hat S_i$, changes by at most $\eta c_*^{1/2}$ for some $\eps\ge1/\poly$. Apply Lemma~\ref{lem:V-conditional} to $\Upsilon''$, $n_0=1$ and $\sigma(a)=a\abs{\lambda^\flat(a)}^2$ on the odd $z_1$-smooth integers, multiply the $n_j$, and apply the phase of $\lambda^\flat(a)$. The quotient of the numbers $\bar\Upsilon''(1)$ for this $\sigma$ and for $\sigma_1$ approximates $\hat S_i$.

\step{The numbers $\hat{\mathbb P}_i(\mathcal B)$.} Take half-integers $B$ as bounds. Apply Lemma~\ref{lem:V-conditional}(a) to $\sigma(b)=\abs{\lambda^\flat(a)}^2/b$ and to two log-Lipschitz functions, which are within $2^{-T}$ of the indicator functions of $\mathcal B$ and of all $b$ outside a set $\mathcal B'$. This is the set where $b>Q/2$ or a part differs from its bound by less than $\delta B$, with $\delta=O(T^{3/2}/T_1)$. At most $4\delta B$ integers lie in this range, and $b^{1/\log y'}$ and $\sigma_0(a)^4$ have mean at most $\poly$ under $\mathbb P^\circ$. So $\mathbb P^\circ(\mathcal B')=O(\delta)$, the sum of $\sigma_0(a)^2/b$ over $\mathcal B'$ is at most $\delta^{1/2}\poly$, and $\lambda^\flat$ changes the sums by at most $\eps\poly$. These polynomials do not depend on $T_1$ and $\eps$.

\step{\textup{(b)}} We have $h^+\mathsf w/(\mu_*Q)=(1+O(\eta))\,\cD_0(m)\,\cD(a)\,\sigma_1(n')\Upsilon(n)/\bar\Upsilon(ma)$ for $n=man'$. Average Lemma~\ref{lem:V-conditional}(a) over $m$ and $a$.

\step{\textup{(c)}} Append $\ell_1,\dots,\ell_k$ to the degree $m$ by Lemma~\ref{lem:V-conditional}(b), and apply the map of Proposition~\ref{cor:V-encoding}(f) to the $\ell_j$ and then $\Add$ for the tuples $(m,\ell_1,\dots,\ell_k)$ that Definition~\ref{def:V-seq}(a) admits, by part~(d) of that proposition. This gives $\Psi[\cD]$, and $\norm{\Psi[\cD]-\Psi[\cD_1]}^2=\sum_n(\cD^{1/2}-\cD_1^{1/2})^2$.

\step{\textup{(d)}} Write $\Sigma'$ as the sum over $r\le\log_2Q$ of $1/r!$ times a sum over tuples of $r$ distinct primes $\ell_i\ne p$, and replace $\Upsilon'(m)$ by $\Upsilon'_2[\sum\mathbf l(\ell_i)]$ as above. The vector $\mathbf l(\ell)$ is constant on the intervals $[2^{j/T_1},2^{(j+1)/T_1})$. By Fact~\ref{fact:dirichlet}, each of them contains more than $T_1$ primes, and the sum of their $\ell+1$ is $(1+O(\eta^2))\int t\,\dd t/\log t$. So we may omit the conditions on the $\ell_i$, and compute $r$-fold convolutions on polynomially many vectors.
\end{proof}

\begin{remark}[sizes of the circuits]\label{rem:V-sized}
Let $x<y$, and let the part of $n$ on the primes in $(x,y]$ be at most $x^j$ on the effective support of $\Upsilon$. Then $\ell_j\le x$, so $\op K_j,\dots,\op K_k$ have cost $x^{3/2}+y$. Such bounds are contained in $h$, so they lower $\mu_*$ and add no error.
\end{remark}

\subsection{Nested amplitude amplification}
\begin{proof}[Proof of Lemma~\ref{lem:V-nest}]
For $\proj v$ in place of $\Pi$, each $\op A_j\op A_{j-1}^*$ is a power of a Grover iteration, so $\op P_j\op A_jv=\sin(c_j\phi_j)\op P_jv/\sqrt{\mu^{(j)}}$ by induction. The intermediate states are combinations of the orthogonal vectors $(\op P_j-\op P_{j+1})v$, with $\op P_0=1$ and $\op P_{J+1}=0$, which $\Pi-\proj v$ maps to $e^{(j)}-e^{(j+1)}$, $e^{(0)}=e^{(J+1)}=0$. Each of the $(t-1)/2$ reflections $2\proj v-1$ raises the coefficients by at most $2$, so they are at most $t$. In the second case these vectors have squared norms at least $\mu^{(j)}/2$, so $\Pi-\proj v$ has squared Hilbert--Schmidt norm at most $6\sum\norm{e^{(j)}}^2/\mu^{(j)}$ on their span. Replace the reflections one at a time.
\end{proof}

\begin{definition}[early-abort data]\label{def:V-nested}
Fix $J$, $c>0$, $c_*\in[1/\poly,1]$ and $z_1\le y'\le\poly$. \emph{Early-abort data} consist of a sequential distribution $\cD$, weights $h_1\ge\dots\ge h_J$ on $\cN_1$ and odd integers $c_1,\dots,c_{J-1},c^*\in[3,p]$. The filter is that of Heuristic~\ref{h:filter} with $5c$ in place of $c$, and the registers have a precision that gives $b_i=1-O(\eta)$.
\begin{enumerate}
\item For $j<J$, $h_j$ is the indicator function of a test $b\in\mathcal B_j$ on the $y'$-smooth part, where $\mathcal B_j$ is defined by $O(1)$ bounds for parts and $\mathbb P^\circ(\mathcal B_j)\ge1/\poly$. Put $\hat S_i^{(j)}=\hat{\mathbb P}_i(\mathcal B_j)/\mathbb P^\circ(\mathcal B_j)$ and $\hat\mu_i^{(j)}=12\varsigma_i\hat{\mathbb P}_i(\mathcal B_j)\int_{\nu_0}^1\mathsf w_0$, and let $\eps_{\mathcal B_j}\mathbb P^\circ(\mathcal B_j)^2$ be the bound of Lemma~\ref{lem:V-inner}.
\item The distribution $\cD$, the weight $h_J=h$ and $\mu_*\ge1/\Lc c$ are as in Lemma~\ref{lem:V-circuits}\textup{(b)}, with $\cD(h^+>1)\le\eta^2$, and $\mu_*$ is known up to a factor $1+O(\eta)$. Put $\hat S_i^{(J)}=\hat S_i$, and let $\hat\mu_i^{(J)}=\hat\mu_i$ be $24\varsigma_i\mu_*\hat S_i$ times the product in \eqref{eq:V-Vtheta} over $\ell\le z_1$.
\item The index $i$ is \emph{regular} if all $\hat S_i^{(j)}$ are at least $c_*$ and the angles $\hat\phi_{ij}$ of Lemma~\ref{lem:V-nest} for the $\hat\mu_i^{(j)}$ exist, with $c_j\hat\phi_{ij}\le2$ for $j<J$ and $\uppi/(2c^*)\le\hat\phi_{iJ}\le\eta$. The odd integer $c_J\le c^*$ is computed from the registers by Lemma~\ref{lem:V-circuits}\textup{(a)}, with $c_J\hat\phi_{iJ}=\uppi/2+O(\eta)$ for regular $i$.
\item The \emph{error term} of the data is $(\eta^2+\eps_{\cD}+\sum_j\eps_{\mathcal B_j})/c_*^2$. The data are \emph{tame} if $a\le p^{o(1)}$, and $\cD(d\mid a)$ and $\mathbb P^\circ(\mathcal B_j\cap d\Z)/\mathbb P^\circ(\mathcal B_j)$ are $O(d^{-2/3})$.
\end{enumerate}
\end{definition}

\begin{theorem}[one run with early aborts]\label{thm:V-run}
Assume \GRH. Let $N$ be a power of two with $p^{1/\log\log p}\le N<p$, and let early-abort data for $\cD$ and for $\cD'$ be given, with error terms at most $\eps$.
\begin{enumerate}
\item For a random curve, the circuit of Theorem~\ref{cor:V-prime}, with $\op K$ of Definition~\ref{def:V-seq} and with $\op A_J^*$ in the amplifications, maps $\Psi[\cD_0]$ to $\Psi[\cD_0']$. The mean of its squared error is $O(\eps)$ plus $O(1)$ times the proportion of the $i$ that are not regular. The operator $\op A_J$ has at most $t_j=c_j\cdots c_{J-1}c^*/2$ factors $1-2\op P_j$, which evaluate $h_j$, and at most $t_1$ factors $2\Pi-1$, which apply the circuit for $\op G^\flat\op V^\flat$ and its inverse.
\item If the data are tame, then $\mathbb E_ig=\mathbb E^{\rm Pl}g+o(1)$, uniformly for the functions $g$ of $\varsigma_i$, $\hat\mu_i/\mu_*$ and the $\hat S_i^{(j)}$ with values and Lipschitz constant at most $1$.
\end{enumerate}
\end{theorem}
By (b), the proportion in (a) is at most $o(1)$ plus the probability in the model that a condition of regularity fails after its bound is tightened by a fixed factor $1+\delta$, if $c_*$ is fixed.
\begin{proof}
\step{Part (a), the numbers $\mu_i$.} For $h=h_j$, the mean of $[\hat S_i^{(j)}\ge c_*]\min(1,(\mu_i/\hat\mu_i^{(j)}-1)^2)$ is $O(\eps)$. For $j<J$ this is Lemma~\ref{lem:V-inner}. Let $j=J$. By \eqref{eq:V-Vtheta} and Lemmas~\ref{lem:V-circuits}(b) and~\ref{lem:V-moments}, $h^{1/2}\op V^*\hat\theta_i=\mathrm z_i\sqrt{\mu_*Q}\,u_i'$ with $\mathbb E_i\norm{u_i'-u_i[\cD]}^2\ll\eta^2$. So $\mu_i/\hat\mu_i$ is $\norm{u_i'}^2/\hat S_i$ times the product in \eqref{eq:V-Vtheta} over $\ell>z_1$. Lemma~\ref{lem:V-K} applies to the first factor. The sum of $(x_\ell-1)/\ell$ has mean square $O(1/z_1)$ over $z_1<\ell\le z_1T$ by Lemma~\ref{lem:V-moments}, and it is $O(z_1^{-1/2})$ over $\ell>z_1T$ by Lemma~\ref{lem:primesums} and Fact~\ref{fact:dirichlet}.

\step{Part (a), the projectors.} Let $\op U$ be the circuit with block $\op G^\flat\op V^\flat$, $\Pi=\op U^*\proj0\op U$ and $v$ the unit vector along $\op U^*(\op S\hat\theta_i\otimes\ket0)$. On one more ancilla, which is part of $\ket0$ in $\Pi$ and $v$, let $\ket{h_n}$ be a rotation of $\ket0$ with $\braket0{h_n}^2=h_J(n)$, which we also apply to the output of $\op K$. Put $\op P_j=h_j\otimes\proj0\otimes1$ for $j<J$ and $\op P_J=\sum_{h_J(n)>0}\proj n\otimes\proj0\otimes\proj{h_n}$. Up to this rotation and the norm of $\op S\hat\theta_i$, we have $\op P_jv=\op X^{\flat*}\op S\hat\theta_i$ and $\op Ue^{(j)}=(\op X^\flat\op X^{\flat*}-\mu^{(j)})\op S\hat\theta_i$ for $h=h_j$. By Proposition~\ref{cor:V-filter}, Lemma~\ref{lem:V-flat} and Theorem~\ref{thm:V-round}, the vectors $e^{(j)}$ and $\op P_jv-b_ih_j^{1/2}\op V^*\hat\theta_i$ have mean squared norm $O(1/\Lc{5c})$.

\step{Part (a), the angles.} Let $i$ be regular. We have $\sin(c_j\phi)\asymp c_j\sin\phi$ for $0<c_j\phi\le\frac52$, and there $\log\sin(c_j\phi)$ is a Lipschitz function of $\log\sin\phi$. So $t\ll\hat\mu_i^{-1/2}\le\Lc{c/2}$, and $1-\sin(c_J\phi_J)\ll\eta^2+\sum_j(\mu^{(j)}/\hat\mu_i^{(j)}-1)^2$. By the first bound of Lemma~\ref{lem:V-nest} and Lemma~\ref{lem:V-error}(d), $\op A_J^*$ maps the unit vector along $\op P_Jv$ to $v$, which is the same for $\cD'$. Lemmas~\ref{lem:V-K} and~\ref{lem:V-circuits}(a) give the outer maps. The registers are written before $\op K_0$, and $c_J$ controls the two reflections of each of the $(c^*-1)/2$ factors of $\op A_J\op A_{J-1}^*$, as in Lemma~\ref{lem:V-estimate}(a). For $c_J=c^*$, the operator $\op A_J$ has $(t-1)/2$ factors $2\Pi-1$ and $\frac12(c_j-1)c_{j+1}\cdots c_J$ factors $1-2\op P_j$.

\step{Part (b).} Replace $\abs{\tilde\lambda_i(\ell^j)}$ by $1$ in $\hat S_i$ and $\hat\mu_i$ for the primes above a fixed $z_2$, and $z_1$ by $\min(z_1,z_2)$ in $\hat{\mathbb P}_i$. In the model, the mean square of the change of $\hat S_i$ is at most the sum of $\sigma_0(d^2)\,\cD(\lcm(d,\ell)\mid a)^2$ over $d\ge1$ and $\ell>z_2$, since $\sigma_0(n)^2=\sum_{d\mid n}\sigma_0(d^2)$. By Lemmas~\ref{lem:V-moments} and~\ref{lem:V-inner}, and the last formula in the proof of the latter, the changes of the $\hat S_i^{(j)}$ and of the logarithm of the product have mean square $O(z_2^{-1/3})+o(1)$, also in the model. The new numbers are Lipschitz functions of the $x_\ell$, $\ell\le z_2$, uniformly in $p$ by the bounds $O(d^{-2/3})$, and the joint distribution of $\varsigma_i$ and these $x_\ell$ tends to that of the model, because the moments converge.
\end{proof}

\subsection{Smooth degrees}
Let $\Psi^*(x)$ be the number of squarefree integers up to $x$ that are $y$-smooth and $z_1$-rough.\keeplead
\begin{corollary}[smooth degrees]\label{cor:V-smooth}
Let $C,c''>0$, and suppose the following.
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Sizes)] $z_1$ is a large power of $\log p$ in terms of $C$, $k_2\asymp\log p$, $y=\Lc{c''}$, $N\ge p^{1/\log\log p}$, $Y<N^2/16$ and $Yy^{\log\log p}\le\sqrt{pN^3}$.
\item[(Input)] The distribution $\cD_0=\sigma_1\Upsilon'/\Sigma'$ is supported on $(Y/y,Y]$, with $\cD_0(d\mid m)\le(\log p)^Cd^{-2/3}$ and $\Psi^*(Q/m)/(Q\cD_0(m))\ge\mu_0$ for a known $\mu_0\ge1/\Lc c$, and $\Sigma'$ is known up to a factor $1+O(\eta)$.
\item[(Tests)] $\mathcal B_1\supseteq\dots\supseteq\mathcal B_{J-1}$ are given by $O(1)$ lower bounds for parts on primes in $(z_1,y']$, such that the \emph{doubled bounds}, with $2B$ for each bound $B$, hold with probability at least $(\log p)^{-C}$ under $\mathbb P^\circ$.
\item[(Iterations)] The $c_j\ge3$ are odd, and $c_1\cdots c_j\,\mathbb P^\circ(\mathcal B_j)^{1/2}\le1$.
\end{description}
Then there are early-abort data with error term $O(\eta)$ for which all $i$ are regular, $c_1\cdots c_{J-1}c^*\le\mu_*^{-1/2}\log p$ and $\mu_*\ge\mu_0/\poly$.
\end{corollary}
\begin{proof}
In Definition~\ref{def:V-table} take $k=\lceil\log Q\rceil$, $\Upsilon''(a)\asymp a^{-2}$ for $a\le y/2$ and $\Upsilon(n)\asymp1$ for $Q/2\le n\le\frac34Q$ under the doubled bounds, both falling to $2^{-T}$ for $a>y$ and outside the support of $h_{J-1}$. Let $\alpha$ be as in Lemma~\ref{lem:V-product}(b) for $w=Q/Y$ and the primes in $(y',y]$, extend $\cD^\times$ to $(z_1,y]$ by the same formula, and let $\mathsf z=\prod(1-\pi_\ell)^{-1}$.

\step{A lower bound for $\bar\Upsilon$.} For $\ell\le y'$ the odds $\pi_\ell/(1-\pi_\ell)$ lie in $[1/\ell,3/\ell]$. The bounds define an increasing event, and squares of primes above $z_1$ have probability $O(1/z_1)$ under $\mathbb P^\circ$. So under $\cD^\times$ the doubled bounds have probability $\gg(\log p)^{-C}$, and the $y'$-smooth part exceeds $y$ with probability $o((\log p)^{-C})$. Lemma~\ref{lem:V-conditional}(a), and Lemma~\ref{lem:V-product}(b) for $t=Q/(mab)$ with the $y'$-smooth part $b$, give $\bar\Upsilon(ma)\ge\mathsf z\,(Q/ma)^{1+\alpha}(\log p)^{-C-O(1)}$.

\step{The error term and $\mu_*$.} Since $\cD^{ma}\le\sigma_1/\bar\Upsilon(ma)$ and $\cD^\times(n')=\sigma_1(n')n'^{-1-\alpha}/\mathsf z$, we get $\cD\le(\log p)^{C+O(1)}\cD^\times$, and Lemma~\ref{lem:V-product}(a) applies with $\sum\pi_\ell^2\ll z_1^{-1/3}$. The other terms of $\eps_{\cD}$ and the $\eps_{\mathcal B_j}\ll(\log p)^{2C}/z_1$ are $O(\eta^2)$. By $\Psi^*(x)\le\mathsf zx^\alpha$, $\Upsilon''(a)\ll a^{-2}$ and $\sigma_1(m)\ge m$, we have $h^+\le1$ for some $\mu_*\ge\mu_0/\poly$, and we may take $\mu_*\le\eta^{C+3}$.

\step{Regularity.} For $j<J$ we have $\hat S_i^{(j)}=1$ and $\hat\mu_i^{(j)}\le\mathbb P^\circ(\mathcal B_j)$, so $c_j\hat\phi_{ij}\le\uppi/2$. Finally $\cD(a=1)\le\hat S_i\le\mathbb E_{\cD}\sigma_0(a)^2$, so $\hat S_i$ and $\hat\mu_i/\mu_*$ are $(\log\log p)^{O(1)}$. Take $c_*=\cD(a=1)$, and for $c^*$ the largest odd integer that the statement allows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:V-nested}]
Let $N\le8\sqrt p$, $Y$ and $c$ be as in Theorem~\ref{cor:V-prime}, let $y=\Lc c$, and let $\cD_0$ be the distribution of the degree in $\Psi_Y$. For $Y>1$ its support is given by the condition that the part of $m\le Y$ on $\cP_Y$ exceeds $1$, we have $Y>2y$ and $\cD_0(m)\ll(\log Y)/Y$, and $\Sigma'=(1+O(\eta))\operatorname{li}^*(Y)$. We have $Y^2\le N^4\le8\sqrt pN^3$, and $\mu_0\ge1/\Lc{1/(2c)}$ as in Lemma~\ref{lem:exponents}(b). So Corollary~\ref{cor:V-smooth} applies to $Y$ and $Y'$, with $c''=c$ and $1/(2c)$ in place of $c$, and Theorem~\ref{cor:V-prime} holds for runs with early aborts, with the error $O(\sqrt\eta)$. This suffices for $O(\log\log\log p)$ runs.
\end{proof}

\subsection{Larger degrees}
\begin{lemma}[interpolation by quantum search]\label{lem:V-search}
Let $k$ be a power of two such that $kN$ is a modulus, let $\cD$ be a distribution of integers $n\le Y<(kN)^2/16$ prime to $Q$, and write $\Psi[\cD]=\sum_\psi a_\psi\ket\psi$. Put $u=\sum_\psi a_\psi\ket{\deg\psi}\ket{Z,M(\psi)}$, with the matrices at the modulus $N$. For a random curve, $\mathbb E\norm u^2-1\ll YT/(pN^3)$, and a circuit of cost $k^{3/2}$ in polynomial space maps $\Psi[\cD]$ to the unit vector along $u$ and back with root mean square error $O\bigl((k^3YT/(pN^3))^{1/2}\bigr)$.
\end{lemma}
\begin{proof}
Let $c(\psi)$ be the number of $\psi'\ne\psi$ with the same degree, target and matrix modulo $N$. They have $a_{\psi'}=a_\psi$, so $\norm u^2-1=\sum\abs{a_\psi}^2c(\psi)$. The right side of \eqref{eq:V-uniform} represents $u$ for all degrees, and $\mathbb E^{\rm Pl}\tilde\lambda(n)^2=1$. So Lemma~\ref{lem:V-moments} gives the first bound, and the term $i=0$ is of the same order.

A matrix modulo $N$ of odd determinant $n$ has $k^3$ lifts modulo $kN$ of determinant $n$, since three suitable entries determine the fourth. The matrix of $\psi$ at $kN$ is a lift of its matrix at $N$, because both refer to the canonical bases of order $2^f$. Let $\op X$ be the product of $\Mat_{kN}^*$ and the isometry that maps $\ket n\ket{Z,M}$ to the uniform superposition of these lifts. Put $v=\Psi[\cD]$ and $a=k^{-3/2}$. Then $\op X^*v=au$ and $\op Xu-av=a\sum a_\psi c(\psi)\ket\psi$. The $\psi'$ have distinct lifts, so $c(\psi)<k^3$, and Theorem~\ref{thm:V-extension} applies with $\eta_1^2=k^3(\norm u^2-1)$.
\end{proof}

\begin{remark}[runs with a search]
Theorem~\ref{thm:V-run} and Corollary~\ref{cor:V-smooth} hold for $k^3\le Y<(kN)^2/16$, with the circuit of Lemma~\ref{lem:V-search} in place of $\Mat_N$. Indeed, the bound $Y<N^2/16$ in Definition~\ref{def:V-seq} is used only for $\Mat_N$ and for the term $i=0$ in \eqref{eq:V-uniform}, which is $O(YT/(pN^3))$, and we have $\eps_{\cD}\ge Y^2T/(pN^3)$.
\end{remark}
\section{An explicit second moment}\label{sec:V-explicit}

In this section, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. Table~\ref{tab:V-par} gives the level $N$ and a number $\mu$, about the mean of $\mu_i$ in the first amplification, for each run in the circuit of Estimate~\ref{est:V}. In these runs a majorant $\Phi$ with $\Phi(\lambda,\lambda)\ge1$ and $\mathbb E^{\rm ST}\Phi\le\mu$ has length at least $1/\mu>N^{1/8}$, which is outside the range of Theorem~\ref{thm:V-moment-filter} (Remark~\ref{rem:V-range}). This section treats a modification of the runs in Step~2 of Algorithm~\ref{alg:V}. It differs from the runs of Sections~\ref{sec:V-stage} and~\ref{sec:V-opt-nested} in two respects.
\begin{itemize}
\item The states contain the tangent map. Then the congruences in the proof of Proposition~\ref{prop:V-trace} hold modulo $Q$ and not only modulo $N$, and the bound for the trace holds as long as the numbers $\lcm(a,a')$ are below $p$ (Proposition~\ref{prop:V-range}).
\item The filter uses superpositions of primes. It divides the diagonal term by a power of the length of its majorant, while a majorant that is a product over the primes gains at most the number of divisors of an integer up to its length (Remark~\ref{rem:V-limit}).
\end{itemize}
Theorem~\ref{thm:V-explicit} bounds the second moment by the diagonal term with explicit constants, under \GRH. The length of the majorant of a sufficient filter at the primes of Estimate~\ref{est:V} is computed from the model of Section~\ref{sec:V-numerical}, under a hypothesis (Divisors) on the degrees, and it lies in the range of the theorem (Section~\ref{sec:V-explicit-primes}).

\step{Notation, the level and the cutoff function.} We use the notation of Sections~\ref{sec:VS-trace} and~\ref{sec:V-round}, the numbers $\varsigma_i$, $\mathrm z_i$ and the function $\mathsf w_0$ of Section~\ref{sec:V-stage}, the operator $\Mat_N$ of Definition~\ref{def:operators}, and an inverse $\bar N$ of $N$ modulo $p$. Throughout this section $N$ is a power of two, and $\mathsf g_0$ has support in $[1,v_1]$ and a bounded fourth derivative, which suffices for Sections~\ref{sec:V-stage}, \ref{sec:VS-trace} and~\ref{sec:V-round}.

\subsection{The tangent map}
\begin{definition}[level structure at $p$]\label{def:V-tangent}\leavevmode
\begin{enumerate}
\item $\varrho_p$ is the Weil representation for the norm form of $\F_q$, induced from $\SL_2(\F_p)$ to $\GL_2(\F_p)$, that is, the representation on the span of the $\ket{s,\kappa}$, $s\in\F_q$, $\kappa\in\F_p^\times$, in which $\gamma_1$ multiplies by $\e(\bar N\kappa s^{p+1}/p)$, $\delta_n$ maps $\kappa$ to $n\kappa$, and $\gamma_2$ maps $\ket{s,\kappa}$ to $-p^{-1}\sum_{s'}\e(-\bar N\kappa\Tr(ss'^p)/p)\ket{s',\kappa}$ \cite[Section~4.1]{Bum}. It commutes with the maps $[a]:(s,\kappa)\mapsto(as,\kappa a^{-p-1})$, $a\in\F_q^\times$.
\item An isogeny $\varphi:Z\to Z'$ of degree prime to $p$ maps $(Z,M,s,\kappa)$ to $(Z',\varphi M,[\dd\varphi](s,\kappa))$. This defines $\kket{Z,M,s,\kappa}$, $\cV^+$ and $\op C_n$, and $\varrho^+=\varrho\otimes\varrho_p$ is a representation of $\GL_2(\Z/Q)$ on $\cV^+$.
\item The space $\cW^+$ is spanned by the vectors with $\det M=1$ and $\kappa s^{p+1}=1$, and $\cW^{+0}$ is the complement of the vectors that are fixed by the $[a]$ with $a^{p+1}=1$. The operator $\op B_n$ is $\op C_n$ followed by $M\mapsto M\delta_n^{-1}$, the operator $\Mat_N$ also writes $s=\dd\psi$, and in this section $f'=\varrho(\delta_{1/p})\op F_{\mathrm c}f$.
\item Definition~\ref{def:forms} is read with $Q$ and $\Gamma$ in place of $N$ and $\Gamma_0(p)$, and $\op V$ maps $\ket nf$ to $\op V_n\varrho^+(\delta_n)f'$. Let $\Tr''$ be the normalized trace for the regular representation of $\GL_2(\Z/Q)/\{\pm1\}$.
\end{enumerate}
\end{definition}

\begin{proposition}[level structure at $p$]\label{prop:V-tangent}
In the notation of Definition~\ref{def:V-tangent}, let $(f_i)$ run over a basis of $\cW^{+0}$, and let $\dd\psi$ be multiplied by a random $s_0\in\F_q^\times$.
\begin{enumerate}
\item Lemmas~\ref{lem:V-two} and~\ref{lem:V-twist} and Remark~\ref{rem:V-twist} hold for $n$ prime to $Q$, with conductors dividing $Q^2$ and $\dim\varrho_i=(p-1)N/(2\varsigma_i)$.
\item Formula \eqref{eq:V-uniform} holds with $\mathbb E\,a_i\overline{a_j}=[i=j]/\dim\cW^+$, and the complement of $\cW^{+0}$ contributes $O(1/p)$. Formula \eqref{eq:V-Vtheta} holds under \GRH{} up to a factor $1+O(1/p)$, Proposition~\ref{cor:V-filter} and the statements of Section~\ref{sec:V-nested} hold under their hypotheses, and Remark~\ref{rem:V-moments} holds with $p^2N^3/2$ in place of $pN^3$.
\item For $\op Y$ as in Lemma~\ref{lem:V-totrace}, $\mathbb E_i\norm{\op Y\hat\theta_i}^2\le24(1+3/p)(1+2\log_2N)\Tr''(\op Y^*\op Y)$.
\item Lemmas~\ref{lem:V-brandt} and~\ref{lem:V-registers} hold. The isometry $x\mapsto\abs{\GL_2(\F_p)}^{-1/2}\sum_g\ket g\otimes\varrho_p(g)x$ is efficient, and it intertwines $\varrho_p(\delta)$ with $\ket g\mapsto\ket{g\delta^{-1}}$.
\end{enumerate}
\end{proposition}
By (d), a use of $\op T_\ell$ permutes a matrix modulo $Q$, and Sections~\ref{sec:V-flat} and~\ref{sec:V-round} apply.
\begin{proof}
(a) For a character $\chi\ne\chi^p$ of $\F_q^\times$, the part of $\varrho_p$ on which $[a]=\chi(a)$ is an irreducible cuspidal representation of dimension $p-1$, and $\gamma_1$ has the simple eigenvalues $\e(j/p)$, $p\nmid j$. The scalar $\ell$ acts as $[\ell]^{-1}$, and $\dd(\varphi^\dagger)=\deg\varphi/\dd\varphi$. This gives Lemma~\ref{lem:kernel-rules}. By Theorem~\ref{thm:theta}, the series
\[\sum_{\psi\in\Hom(E,Z)}\e(\tau\deg\psi/Q)\,\op F_{\mathrm c}\ket{Z,M(\psi)M_1\delta_p^{-1}}\otimes[s_0]\ket{\dd\psi,\kappa(E,Z)}\]
transforms under $\Gamma$ by $\varrho^+$. Its projection onto these $\chi$ has no terms with $\dd\psi=0$, so it is a cusp form, with $b(n)=\op C_nf'$ by \eqref{eq:state-kappa}. In the proof of Proposition~\ref{prop:kernel-eichler}, Step~3 is not needed.

(b) The space $\cW^{+0}$ has the proportion $p/(p+1)$ of the dimension. In Lemma~\ref{lem:V-moments}, the trace is that on $\cW^+$ minus $p-1$ times that on $\cW$, and on $\cW^+$ only the $t$ with $p\mid t$ occur. The proof of Lemma~\ref{lem:kernel-norm}, with $Q$ in place of $N$ and without the factor $\proj{\xi_0}$, gives $\varsigma_i\norm{\theta_{f_i}}^2=Q^2/(48\uppi)$ times the residue, and $\abs{\mathrm z_i}^2=Q/(4\uppi\norm{\theta_{f_i}}^2)$. Proposition~\ref{prop:V-trace} holds with $Q\Tr''$ in place of $N\Tr'$, since only the first term of \eqref{eq:V-fix} occurs.

(c) A newform occurs for $\chi$ and $\chi^p$, hence for at most $2(1+2\log_2N)$ indices as in Lemma~\ref{lem:V-exceptional}(a), and $\abs{\GL_2(\F_p)}=p(p-1)(q-1)$.

(d) The proofs apply to the vectors $\ket{Z,M,s}$, since tangent maps are computed from efficient representations. The character $\chi_i$ is defined modulo $Q$, and its values use the discrete logarithms in $\F_p^\times$ of the primes up to $z$, which are computed once \cite{Shor}. The Bruhat decomposition writes $\varrho_p(g)$ as a product of two phases, a permutation and a Fourier transform.
\end{proof}

\subsection{The range of the trace bound}
\begin{proposition}[explicit range]\label{prop:V-range}
Let $\Phi$ have definite parity, define $\op D$ and $\Xi$ as in Proposition~\ref{prop:V-trace}\textup{(b)}, and let $X_1<\min(p,Q/4)$ be a bound for $\lcm(a,a')$ over the terms $\lambda(a)\lambda'(a')$ of $\Phi$, $X_\ell\Phi$ and $X_\ell'\Phi$, or of $\Phi$ in the case of $\op\Delta$. Then
\[Q\Tr''(\op D^*\op D)\le(2+500\,l_1X_1/Q)\,\mathbb E^{\rm ST}\Phi^2\Xi,\qquad l_1=\log(3+24v_1X_1^3/Q).\]
\end{proposition}
In place of Step~3 of the proof of Proposition~\ref{prop:V-trace} we use a dissection of Farey type. In the proof below, Step~2 attaches a number $\mathsf n$ to each term such that, for given $x,x',\mathsf d,t$ (Definition~\ref{def:V-pairs}), at most one $s$ has $\mathsf n<Q/4$, and by Step~3 only the part with $\mathsf n<Q/4$ occurs in cross terms. Fact~\ref{fact:V-rogers} applies to this part, whose mean is opposite to that of the part with $\mathsf n\ge Q/4$, and Steps 4 to~6 bound the latter mean.
\begin{proof}
Steps 2 and~4 of the proof of Proposition~\ref{prop:V-trace} are unchanged, with $p\nmid\mathfrak m$ below in place of $e<p$. Write $\alpha/d=e/e'$ in lowest terms, define $e_1,e_1'$ in the same way for $\mathsf d_1$, let $d_\gamma$ be the lower right entry of $\gamma$, and put $\tilde\tau=e'x\ii$, $\tilde\tau'=e(x'\ii+s)$, with imaginary parts $v_-\le v_+$ and $u_0=\re(\tilde\tau-\tilde\tau')$.

\step{Step 1: supports.} A term has $m/n=a_1/a_2$, $m'/n=a_1'/a_2'$ with $a_1a_2=a$, $a_1'a_2'=a'$, and $e/e'=(a'/a)(a_2/a_2')^2=(a/a')(a_1'/a_1)^2$. From $a_2^2/a\le v(x)\le v_1a/a_1^2$ we get $v(x)\ge e/X_1$, and in all $ee'/X_1\le v_-\le v_+\le v_1X_1$. Let $\alpha/d_1=(ee_1/(e'e_1'))^{1/2}=b/b'$ in lowest terms. Then $cb,c'b'\le X_1<Q/2$, so $cb\equiv\pm c'b'\pmod Q$ is an equality. For $c=0$ we have $t=t_1$, and different $\mathsf d$ have different frequencies $(m,m')$. Hence $\Tr''(\op D^*\op D)=\norm\varphi^2+\Sigma$.

\step{Step 2: a lattice.} Write $es=t_0+Q\mathsf s/\mathsf q$ with an integer $t_0\equiv et\pmod Q$ and coprime $\mathsf s$, $\mathsf q\ge1$. Put
\[\mathsf n=\max\bigl(\mathsf q^2v_+,\mathsf q^2u_0^2/(4v_+)\bigr),\qquad\mathfrak m=ee'\mathsf q^2,\qquad\abs g^2=(u_0^2+v_+^2+v_-^2)/(v_+v_-).\]
Then $\mathsf n\le \mathsf q^2\abs g^2v_-\le6\mathsf n$, the number $\mathfrak m$ depends only on the orbit, and $\abs g^2$ is the sum of the squares of the entries of $g$. For given $x,x',\mathsf d,t$, the $(\mathsf q,\mathsf qu_0)$ are the primitive vectors of a lattice of covolume $Q$, up to sign. So at most one $s$ has $\mathsf n<Q/4$, and at most $8y/Q$ have $\mathsf n\le y$ if $y\ge Q/4$, because consecutive vectors span triangles of area at least $Q/2$ in a box of area $8y$.

\step{Step 3: cross terms.} In a nonzero term of $\Sigma$ we have $es=ed_{\gamma'}/c'-e'd_\gamma/c$ and $cs\equiv ct\pmod Q$, and comparing orders at each prime gives $\mathsf q\le c\sqrt{e_1/e'}=c'\sqrt{e_1'/e}$. By $v(\gamma x)\ge e_1/X_1$, the points $\tilde\tau,\tilde\tau'$ lie in a disc of diameter $X_1/\mathsf q^2$ that touches the real line. So $\mathsf n\le X_1$ and $\mathsf q<p$. Hence $p\nmid\mathfrak m$ and $\mathfrak m\abs g^2\le6X_1^2$ on $\mathfrak D$.

\step{Step 4: two parts.} Let $\mathsf f^0_{\gamma'}$, $\mathsf f^1_{\gamma'}$ be the parts with $\mathsf n<Q/4$ and $\mathsf n\ge Q/4$. Only the first occur in cross terms, and their means are opposite. Apply Fact~\ref{fact:V-rogers} to the $\mathsf f^0_{\gamma'}$, whose squares add up to at most $\norm\varphi^2$. With the range $Q/4\le\mathsf n\le6v_1X_1^3$ in the first factor,
\[\Bigl|\mathbb M\sum\mathsf f^1_{\gamma'}\Bigr|^2\le\mathbb M\sum\mathsf n\cdot\mathbb M\sum\abs{\mathsf f^1_{\gamma'}}^2/\mathsf n .\]

\step{Step 5: the first factor.} A cusp has the width $ee'$ in $\tilde\tau'$. For a fixed angle, $\mathsf n$ is $\im\tilde\tau'$ times at most $\mathsf q^2\abs g^2\min(1,\im\tilde\tau/\im\tilde\tau')$, and the last factor, a truncated Poisson kernel, has mean at most $2/\abs g$.

A cusp is determined by $e,e',\mathsf q$ and $\mathsf s$ modulo $\mathsf q$, and the number of these data and the index of $\Gamma'$ are products of local factors. For the odd part $\mathfrak m'$ of $\mathfrak m$ these data are the cusps of $\Gamma_0(\mathfrak m')$, whose number is at most $\mathfrak m'^{-1/2}$ times the index. For the part $\mathsf q_2=2^k$ of $\mathsf q$ there are at most $\max(1,\mathsf q_2/2)$ values of $\mathsf s$, and $\Gamma'$ has a local index of at least $\frac32\mathsf q_2\cdot\frac18\mathsf q_2$ if $k\ge1$, since a conjugate is given by $\mathsf q_2\mid c$ and $d-a\equiv(s-t)c\pmod{\mathsf q_2}$, where $N\mid(s-t)c$. So $\mathbb M\sum\mathsf n\le\frac3\uppi\cdot\frac83\cdot2\sqrt{\mathfrak m}\,\abs g\,l_1$.

\step{Step 6: the sum over $s$.} We have $\sqrt{\mathfrak m}\abs g/\mathsf n\le(6ee'/(v_-\mathsf n))^{1/2}$, and the sum of $\mathsf n^{-1/2}$ over $Q/4\le\mathsf n\le y=6X_1^2v_-/(ee')$ is at most $16\sqrt y/Q$ by Step~2. The product of these bounds is $(16/\uppi)\cdot96\,l_1X_1/Q$.
\end{proof}

\subsection{A filter from amplifiers}
\begin{definition}[amplifier filter]\label{def:V-J}
Let $\cP_1,\dots,\cP_k$ be disjoint sets of odd primes, $\bar\ell_j$ the mean of $(\ell+1)^2/\ell$ over $\cP_j$, and $d_j$ the odd integer nearest to $\frac\uppi2\bar\ell_j^{1/2}$.
\begin{enumerate}
\item $\op J_j=S_{(d_j-1)/2}\bigl((\bar\ell_j\abs{\cP_j})^{-1/2}\sum\ket\ell\tilde{\op T}_\ell\bigr)$ in the notation of Lemma~\ref{lem:V-estimate}, and $\op J=\op J_1\cdots\op J_k$.
\item $\hat\varphi_i$ is the unit vector along $\bigotimes_j\sum\lambda_i(\ell)\ket\ell$, and $\op G_iF=\op J^*(F\otimes\hat\varphi_i)$.
\item $\Phi^{(j)}$ and $s_{ij}$ are the means of $X_\ell X'_\ell$ and $x_{i\ell}^2$ over $\cP_j$.
\end{enumerate}
\end{definition}
The value of $\Phi^{(j)}$ at $X'_\ell=x_{i\ell}$ is an amplifier for $g_i$ in the sense of \cite{DFI}. We have $\op J\hat\theta_i=b_i\hat\theta_i\otimes\hat\varphi_i$ with $b_i=\prod\sin(d_j\arcsin\sqrt{s_{ij}/\bar\ell_j})$. The vector $\hat\varphi_i$ is written once in a run. For $\op X=\op J^*(\op Vh^{1/2}\otimes1)$, the hypothesis (Second moment) of Theorem~\ref{thm:V-extension} holds with $\eta_1=\norm{\op G_ie_i}/(b_i\mu_i)$, and $\norm{e^{(j)}}=b_i\norm{\op G_ie_i}$ in Lemma~\ref{lem:V-nest}. By $\abs{\sin d\phi}\le\min(1,d\abs{\sin\phi})$, we have
\begin{equation}\label{eq:V-majorant}
\op G_i^2\le\prod_{j\in I}d_j^2(\Phi^{(j)}_i)^2/(\bar\ell_js_{ij})\qquad\text{for every set $I$ of indices.}
\end{equation}
Proposition~\ref{prop:V-round} holds for $\op J$ with $\sum d_j$ in place of $dz_0$ and $D_1=\max\abs{\cP_j}$, by Remark~\ref{rem:V-schur} and $\op J_j^*\op J_j\le1$.

\begin{lemma}[separation of Hecke eigenvalues]\label{lem:V-gap}
Assume \GRH. Let $2^{20}\le z=e^{y_0}<p$, let $\ell$ run over the primes up to $z$ with $\ell\equiv1\pmod8$, and let
\[\mathsf c(y)=\frac{2\sinh\frac{y_0-y}2+(y_0-y)\cosh\frac y2}{2\sinh\frac{y_0}2+y_0},\qquad w_\ell=\frac{\mathsf c(\log\ell)\log\ell}{\sqrt\ell\,\Sigma_z},\qquad\sum w_\ell=1.\]
Put $r=(3\log Q+7)/\Sigma_z$ and $s_i=\sum w_\ell x_{i\ell}^2$. If $g$ is as in Proposition~\ref{prop:kernel-eichler}\textup{(b)} and not a twist $g_i\otimes\epsilon$, and $s_i\ge r$, then $\sum w_\ell\abs{\lambda_g(\ell)-\lambda_i(\ell)}^2\ge(s_i-r)^2/s_i$.
\end{lemma}
\begin{proof}
The function $\mathsf c(\abs y)$ is the convolution square of a multiple of $\cosh(y/2)$ on $[-y_0/2,y_0/2]$, so its Fourier transform is non-negative. Apply the explicit formula \cite[Theorem~5.12]{IK}, by approximation, to the four entire functions $L(s,(g\otimes\epsilon)\times\bar g_i)$, of conductors at most $Q^6$ \cite{BH}. The sum over the zeros is non-negative. The gamma factors contribute at most $-7$, since $\mathsf c(y)\ge e^{-y/2}$ for $y\le y_0-1$, and the powers of $2$ at most $7$. Add the four inequalities and divide by $8$. The higher powers of odd primes contribute at most $7$. So the real number $r_0=\sum w_\ell\lambda_g(\ell)\overline{\lambda_i(\ell)}$ is at most $r$, and $\sum w_\ell\abs{\lambda_g(\ell)}^2\ge r_0^2/s_i$.
\end{proof}
Here $\Sigma_z\approx\sqrt z/8$. For the next theorem put
\[\Phi=\prod_{j\le k}\Phi^{(j)},\qquad\Phi^-=\prod_{j<k}\Phi^{(j)},\qquad D_k=\prod_{j\le k}d_j^2/\bar\ell_j,\qquad\mathsf m_k=\prod_{j\le k}\max\cP_j .\]
Let $\epsilon$ run over the non-principal characters modulo $8$, let $e_i''$ be the projection of $e_i$ onto the eigenvectors for the twists $g_i\otimes\epsilon$, and let $\epsilon_j$ be the mean of $\epsilon(\ell)(1+1/\ell)$ over $\cP_j$.

\begin{theorem}[explicit second moment]\label{thm:V-explicit}
Assume \GRH. Let $h:\cN_1\to[0,1]$, let $z$, $r$ and $s_i$ be as in Lemma~\ref{lem:V-gap}, and suppose that
\[\mathsf m_k,\,z\mathsf m_{k-1}<p<2^{1000},\qquad N\ge2^{30},\qquad v_1\le2^{10}\le\min\cP_j,\qquad r\le\tfrac12 .\]
For $s_*>0$ let $I_0$ be the set of the $i$ with $s_i\ge0.98$ and $\prod_{j\le k}s_{ij},\prod_{j<k}s_{ij}\ge s_*$. Then
\begin{align*}
\mathbb E_i[i\in I_0]\norm{\op G_i(e_i-e_i'')}^2&\le\frac{48.1\,(1+2\log_2N)}{s_*Q}\Bigl(28.5\,D_k\,\mathbb E^{\rm ST}\Phi^2\Xi_1+69\,D_{k-1}\,\mathbb E^{\rm ST}(\Phi^-)^2\Xi_0\Bigr),\\
\mathbb E_i[i\in I_0]\frac{\norm{\op G_ie_i''}^2}{\mu_i^2}&\le\frac{D_k}{s_*}\Bigl(\sum_\epsilon\prod_j\bigl(\epsilon_j^2+1.001/\abs{\cP_j}\bigr)+\frac{2^{32}\mathsf m_k^2}{p^2N^3}\Bigr).
\end{align*}
\end{theorem}
\begin{proof}
Apply \eqref{eq:V-majorant} with all $j$ on the complement of $\cH^{\mathrm{hol}}$ and with the $j<k$ on $\cH^{\mathrm{hol}}$. Follow the proof of Theorem~\ref{thm:V-moment-filter}, with Propositions~\ref{prop:V-tangent} and~\ref{prop:V-range} and Lemma~\ref{lem:V-gap}. The constants come from $24\cdot2$, $(16/3)^2$ and $16\cdot0.98/0.48^2$. For the second bound apply \eqref{eq:V-majorant} with all $j$, Remark~\ref{rem:V-twist}, and Proposition~\ref{prop:V-tangent}(b) to products of $2k$ primes. In the Plancherel model (Definition~\ref{def:V-plancherel}) $x_{i\ell}^2$ has mean and variance $1+1/\ell$.
\end{proof}

\subsection{The primes of SQIsign}\label{sec:V-explicit-primes}
We assume \GRH{} and evaluate Theorem~\ref{thm:V-explicit} at the three primes of Estimate~\ref{est:V}, to which triples of numbers refer. We use the cost model and the notation of Sections~\ref{sec:V-counts} and~\ref{sec:V-counted}, where $b_x=\log_2x$, but $k$ and $b_i$ keep their meaning for the filter $\op J$ (Definition~\ref{def:V-J}). The word \emph{model} has the meaning of Section~\ref{sec:V-numerical}. The numbers $J$, $t$ and the weights $h_1,\dots,h_J$ are those of Lemma~\ref{lem:V-nest} and Definition~\ref{def:V-nested}.

Put $\mathsf k(n)=\norm{\mathsf b_n'\otimes\mathsf b_n-\mathsf b_n\otimes\mathsf b_n'}^2$, and suppose that
\begin{description}[font=\normalfont,leftmargin=2em,labelindent=0.5em]
\item[(Divisors)] $\sum_{n\in b\Z}h\mathsf k\le C_1b^{-\alpha}\sum h\mathsf k$ for the products $b$ of at most two primes from each $\cP_j$, equal or not, and the same holds with $1$ in place of $\mathsf k$.
\end{description}
Then $\mathbb E^{\rm ST}\Phi^2\Xi_1\le C_1\eps_1\sum h\mathsf k$. Here $h$ vanishes above $\nu_1Q$, $[x]$ is the Dirac measure at $x$, and $\eps_1$ is the mass on $[\nu_0/\nu_1,\nu_1/\nu_0]$ of the multiplicative convolution over $j$ of the measures
\[\abs{\cP_j}^{-2}\Bigl(\sum_\ell(1+3\ell^{-\alpha})[1]+\sum_{\ell,\ell'}(\ell\ell')^{-\alpha/2}\sum_{\pm,\pm}[\ell^{\pm1}\ell'^{\pm1}]\Bigr).\]
This follows from the Hecke relations and the Cauchy--Schwarz inequality, and the same holds for $\Phi^-$, $\Xi_0$ and $1$. Also $\mathbb E_i\mu_i\approx14\sum h\mathsf w_0/Q$, since $\varsigma_i$ has mean $7/12$.

\step{Choices.} Let $\nu_0=2^{-10}$, $\nu_1=\frac14$, $v_1=2^9$ and $s_*=\frac14,\frac18,\frac18$. The function $\mathsf g_0$ rises on $[1,1.6]$ by a polynomial of degree $7$ in $v$, and it falls on $[v_1/4,v_1]$ by the same polynomial in $\log v$. This multiplies $\mu$ by $2^{-0.17}$. The $\cP_j$ divide the primes in $(2^{13.5},2^{16}]$ into $k$ increasing intervals with equal sums of $\ell^{-1/2}$. By moments of order up to $18$, the $i\notin I_0$ have a proportion below $2\cdot10^{-3}$.

\step{Values from the model.} We take (Divisors) for each of these weights, with a lower bound $\alpha$ for the saddle point and $C_1=2,4,16$, and the bounds $4500$ and $4.2$ for the quotients of $\sum h\mathsf k$ and $\sum h$ by $\sum h\mathsf w_0$. In Lemma~\ref{lem:V-nest} we have $J=3,4,4$. We choose the early-abort tests for this filter, with $\omega_1\ge0.85,0.6,0.35$ in the first runs, so that $t^2\mu\le7.7,11.9,20.4$. In the later runs $t^2\mu$ exceeds these bounds by a factor below $2$, which the margin $\mu/\mu_-$ below covers. We omit the $i$, of proportion about $10^{-4}$, for which some $\mu_i$ is below $\frac18$ of its mean.

The second bound of Lemma~\ref{lem:V-nest} then has mean square about $2^{-8}$ or less if the first bound of Theorem~\ref{thm:V-explicit} is below $2^{-18.3},2^{-19.2},2^{-20}$ times $\mu\,\mathbb E_i\mu_i$ for each of these weights, and the second is below $2^{-20}\mu$. The first condition has the form $\mu\ge\mu_-$. It holds in the nine runs of Table~\ref{tab:V-par}, and with a larger margin in the second amplifications, where $\alpha\ge0.66,0.73,0.77$. The columns of the following table are these nine runs. In the first of them, the hypotheses of Theorem~\ref{thm:V-explicit} allow $k\le21$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{\qquad}rrr@{\qquad}rrr@{}}\toprule
bits of $p$&\multicolumn3c{326}&\multicolumn3c{505}&\multicolumn3c{669}\\\midrule
$k$&20&20&19&24&23&22&27&26&25\\
$\alpha$&0.705&0.71&0.72&0.76&0.76&0.79&0.79&0.79&0.82\\
$\log_2(1/\mu_-)$&73.1&72.2&67.2&95.2&88.8&84.8&108.9&102.5&98.1\\
$-\log_2$ of the second bound&121&121&118&141&136&133&153&149&145\\
$\log_2z$&27.4&28.1&28.9&28.6&29.2&30.1&29.4&30.0&30.9\\
$\log_2(z\mathsf m_{k-1})$&310&311&297&371&357&343&417&402&388\\\bottomrule
\end{tabular}
\end{center}

\step{Gate count.} The filter has $\sum d_j\approx282k$ uses of $\op T_\ell$. Section~\ref{sec:V-iteration} applies with $b=15.5$, $n_1=6.75$, $n_2=68$, $4b+10$ for $\mathsf b^{\pm1}$, no control, two rows modulo $p$ and $b_\upsilon'=b_\upsilon+4$. So a use takes about
\[780\,b_{r_*}+380\,b_p+240\,b_N+5b_\upsilon'^2+500\,b_\upsilon'+60000\]
Toffoli gates. Proposition~\ref{prop:V-round} with $282k$ factors, $z_0=2^{16}$, $D_1=\max\abs{\cP_j}<2^9$ and the value $2^{12}\norm{\op\Delta^2\op V}^2\approx2^{39}$ for the implied constant gives the bound $2^{-20}\mu^2$ for $r_*\approx2^{155}\mu^{-2}$. The isometry of Proposition~\ref{prop:V-tangent}(d) adds $170\,b_p^2$ to each of $\op V$ and $\op V^*$. With $\omega=2^{0.3},2^{0.5},2^{0.85}$ in the first runs, the iterations take $2^{3.1}$, $2^{2.8}$, $2^{2.6}$ times as many gates. V\'elu's formulas give normalized isogenies, $\dd\varphi=1$, so a use of $\op B_\ell$ changes by less than $1\%$.

A register of $\hat\varphi_i$ is written by one step of the fixed-point quantum search of \cite{Gro} for the circuit $\op K_j$ of Definition~\ref{def:V-seq}, with $3d_j$ uses of $\op B_\ell$, $16$ lists and a squared error of about $4\cdot10^{-4}$. We take the error terms of Theorem~\ref{thm:V-run}, with the mean $0.94$ of $b_i^2$, and add the squares of the errors of this section, which contributes $0.2$ to the exponents. With $y$, $y_1$ and $I$ chosen for this filter, the exponents of the total rise by about $1.3$, $1.25$, $1.2$.

\begin{remark}[product majorants]\label{rem:V-limit}
Let $\Phi=\prod_\ell\Phi^{(\ell)}$, where $\Phi^{(\ell)}$ is a sum of squares of polynomials in $X_\ell,X'_\ell$ of degree at most $j_\ell$ in $X_\ell$, with $\Phi^{(\ell)}(x,x)\ge1$ on $[-2,2]$. As in Remark~\ref{rem:V-range}, $\mathbb E^{\rm ST}\Phi\ge1/\sigma_0(a)$ for $a=\prod\ell^{j_\ell}$. For odd $a\le Q$ in the first runs, $\sigma_0(a)$ is below $2^{62}$, $2^{86}$, $2^{106}$, and the filter of Section~\ref{sec:V-counted} is chosen to gain the factors $2^{83}$, $2^{101}$, $2^{115}$. The bound does not apply to majorants that are not products or that are below $1$ on a part of the diagonal.
\end{remark}
\section{The transformation law as a projector}\label{sec:V-law}

We prove Theorem~\ref{thm:V-moment-law} and Corollary~\ref{cor:V-law}, which gives Steps 1 and~3 of Algorithm~\ref{alg:V-factor}. In this section, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. Put $N=N_3$, $K_0=C_0p^2$ and $n_*=t_0w_3\le N^2/16$. Here $N_3$ is the modulus of \eqref{eq:V-moduli}, and $w_3=K_0N$. The \emph{horizontal strip} is the set of the $\tau=u+\ii v$ with $1\le K_0v\le2$. Modulo $\gamma_1$ its area is $3C_0/(2\uppi)$ times that of $\Gamma_0(p^2)\backslash\HH$, up to a factor $1+1/p$. We use the binary forms of Definition~\ref{def:V-forms} and $\op U_\gamma=\op F_{\mathrm c}^*\varrho(\gamma)\op F_{\mathrm c}^{}$. Separated sets are defined in Definition~\ref{def:V-separated}, and random pairs in Definition~\ref{def:V-states}(c).

\begin{definition}[set of degrees]\label{def:V-free}
Let $Y$ run over the powers of two in $[y_*,p)$, and let $\mathcal U_Y$ be a set of squarefree integers whose prime factors are at most $Y/2$, the least of them at most $y^*$. Let $\mathcal U=\bigcup_Y\mathcal U_Y\cP_Y$ be $n_*$-separated, with $n_*/m\ge k_*\ge C_0$ for $m\in\mathcal U$ and $\mu_0=\sum_m\sigma_1(m)/m^2\le1$. Let $\cN$ be the set of the multiples up to $n_*$ of elements of $\mathcal U$, and $\op P$ the projector onto the degrees in $\cN$. Let $h$ and $h_0$ be the indicator functions of $\cN$ and of the integers prime to $p$, and put $h'=h-\mu_0h_0$ and
\[\delta=(y^*/p)^{1/2}+k_*^{-1/2}+C_0^3\bigl(y_*^{-1/2}\log^2p+\mu_0(t_0/k_*)^{3/4}\bigr).\]
\end{definition}

\begin{definition}[projector onto equivariant functions]\label{def:V-grid}
Let $r_*$ be an integer in $[100K_0,p^{O(1)}]$, let $\mathcal B_0$ be the set of the pairs of integers $(k,x_3)$ with $r_*^2\le kx_3\le4r_*^2$, $x_3\le K_0^2k$ and $K_0^2(k+1)\le4x_3$, and put $\nu_1=\sum_{\mathcal B_0}x_3$. Let $\mathcal B$ be the set of the binary forms with $(\lfloor r^2/x_3\rfloor,x_3)\in\mathcal B_0$ and $0\le x_2<x_3$, and $\mathcal B'$ the subset of those with the stabilizer $\{\pm1\}$ in $\SL_2(\Z)$.
\begin{enumerate}
\item $v_s=\sum_{\mathcal B_0}(x_3/\nu_1)^{1/2}\ket{k,x_3}\,g_s(N\sqrt{x_3/k})$, with the strings at the modulus $N$.
\item $\op V_0\ket{k,x_3}\ket{n,M}=x_3^{-1/2}\sum_{0\le x_2<x_3}\e(nx_2/(x_3N))\ket\bx\ket M$ with $x_1=k+\lceil x_2^2/x_3\rceil$, for $(k,x_3)\in\mathcal B_0$, $0\le n<x_3N$ and $n\equiv\det M\pmod N$.
\item $\Pi_0=\op V_0^*\Pi_1\op V_0^{}$, where $\Pi_1$ projects onto the vectors $\sum_{\mathcal B'}\ket\bx\phi(\bx)$ for the functions $\phi$ on binary forms with $\phi(\gamma\cdot\bx)=\upsilon(\gamma,\tau(\bx))\op U_\gamma\phi(\bx)$ for $\gamma\in\Gamma_0(p^2)$.
\end{enumerate}
\end{definition}
The map $\op V_0$ is unitary onto the span of the $\ket\bx\ket M$, $\bx\in\mathcal B$. On $\mathcal B$ the point $\tau(\bx)$ lies in the horizontal strip, and $k=\lfloor r^2/x_3\rfloor\asymp r_*/K_0$. The set $\mathcal B$ consists of $\nu_1$ binary forms $\bx$ with $r\asymp r_*$. Here $g_s(w)$ is the Gaussian state of $L_s$, and $\op V_0$ is a Fourier transform of the degree.

\begin{theorem}[second moment, transformation law]\label{thm:V-moment-law}
In the notation of Definitions~\ref{def:V-free} and~\ref{def:V-grid}, $\norm{\Pi_0v_s-v_s}\ll K_0/r_*$, and for a random pair
\[\mathbb E\,\bigl\lvert\norm{\op Pv_s}^2-\mu_0\bigr\rvert\ll\delta,\qquad\mathbb E\,\norm{\Pi_0(\op P-\mu_0)v_s}^2\le2\uppi\mu_0/(3C_0)+O(K_0/r_*+\delta).\]
\end{theorem}
The proof is in Sections~\ref{sec:II-law} and~\ref{sec:V-law-moments}. It uses part~(a) of the next lemma.

\begin{lemma}[counting binary forms]\label{lem:V-orbits}\leavevmode
\begin{enumerate}
\item We have $\abs{\mathcal B\setminus\mathcal B'}\ll\nu_1/r_*^2$, and at most $\frac{2\uppi}{3C_0}\nu_1(1+O(K_0/r_*+1/p))$ orbits of $\Gamma_0(p^2)$ meet $\mathcal B$.
\item An orbit contains $O(C_0)$ points of $\mathcal B'$, and they are listed in polynomial time from one of them.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\bx=\gamma\cdot\bx_0\in\mathcal B$ with a reduced form $\bx_0$. The number $x_3\le2K_0r_*$ is the value of $\bx_0$ at the second row of $\gamma$, and this row determines $\bx$. The primitive vectors of $\Z^2$ in a sublattice of index $j$ and in an ellipse of area $O(K_0)$ around $0$ span disjoint triangles of area at least $j/2$, so their number is $O(1+K_0/j)$.

(a) For each $x_3$ the numbers $k$ fill an interval, which gives $\nu_1=\frac73K_0r_*^3(1+O(K_0/r_*))$. Only the $O(r_*)$ multiples $\bx_0$ of two binary forms have a larger stabilizer, and we take $j=1$. On $\mathcal B$ we have $r_*^2\le r^2\le4r_*^2+2K_0r_*$. There are $\frac{2\uppi}9t^3+O(t^2)$ reduced forms with $r\le t$, and the index of $\Gamma_0(p^2)$ is $p(p+1)$.

(b) The orbit is given by $\bx_0$ and the class of the row in $\PP^1(\Z/p^2)$. Take $j=p^2$ and a reduced basis of the sublattice.
\end{proof}

\begin{corollary}[amplitude amplification to a set of degrees]\label{cor:V-law}
Let $r_*=p^3$, $\mu_0\ge1/\log p$ and $\delta\le C_0^{-2}$, and let membership in $\mathcal U$ be decided in polynomial time with an oracle for factoring. For a random pair, a circuit of polynomial cost and its inverse map $v_s$ to $v_s[\cN]$ and back with root mean square error $O((\mu_0C_0)^{-1/2})$, and $\mathbb E\abs{\norm{\op Pv_s}^2-\mu_0}=o(\mu_0)$.
\end{corollary}
\begin{proof}
Write $\bx=\gamma\cdot\bx_0$ with a reduced form $\bx_0$, and apply $(\upsilon(\gamma,\tau(\bx_0))\op U_\gamma)^{-1}$. Then $\Pi_1$ becomes the product of $(1+\varrho(-1))/2$ and the projector onto the uniform superpositions of the lists of Lemma~\ref{lem:V-orbits}(b). So $\Pi_0$ is efficient by Fact~\ref{fact:circuits} and Lemma~\ref{lem:classical}. Apply Theorem~\ref{thm:V-extension} with \eqref{eq:V-two} and Theorem~\ref{thm:V-moment-law}.
\end{proof}

\subsection{Cosets}\label{sec:II-law}

We prove Theorem~\ref{thm:V-moment-law}, in the notation of Section~\ref{sec:VS-equi}. In outline, the projector $\Pi_1$ is a mean over matrices $\gamma$. The term $\gamma=\pm1$ counts orbits (Lemma~\ref{lem:V-orbits}). In the other terms Lemma~\ref{lem:V-cusp} replaces the modulus $N$ by the entry $c\le K_0$ (Lemmas~\ref{lem:V-cosets} and~\ref{lem:V-matrix}).

\begin{lemma}[equidistribution in cosets]\label{lem:V-cosets}
Let $c=p^2c_1$ with $1\le c_1\le C_0$, $w'=(cN)^2/(2w_3)$, $\im\tau_1\ge1/w_3$, $\abs{\tau_1}\le2C_0/(c_1w_3)$ and $b=h'(\deg)\,\e(\tau_1\deg)$. With $x$ running over $L_Z/\Lambda_Z$,
\[\frac{c^4}p\sum_{Z,x}\abs{\Aut Z}^{-1}\int e^{-4\uppi w'\deg\bv}\,\abs{\hat b_x(\bv)}^2\dd\bv\ \ll\ \delta^2w_3^2 .\]
\end{lemma}
A degree $n\in\cN$ has exactly one divisor $m\in\mathcal U$ (Lemma~\ref{lem:V-multiples}(a)). We bound the component along the cusp forms by summing over the least prime factor of $m$, the components for non-principal characters by summing over the largest one, and the component for the principal character $\chi_0$ by summing over the cofactor $n/m$. The first bound gives the first two terms of $\delta$, and the others give the terms with $C_0^3$.
\begin{proof}
Let $V_g^\ell(r)$ be the vector \eqref{eq:V-hecke} for $b(n)=g(n)\,\e(\tau_1\ell n)$ and the radius $r\sqrt\ell$, and put
\[\norm V_*^2=\frac{c^4}p\int e^{-4\uppi w'\deg\bv}\,\bigl\lVert V(\sqrt{\deg\bv})\bigr\rVert^2\dd\bv .\]
We bound $\norm{V^1_{h'}}_*$, in which the $n>n_*/2$ are negligible. Let $\Pi_\chi$ project onto the eigenspace for $\chi\sigma^*$ in Lemma~\ref{lem:V-ramanujan}. The prime factors of $m\in\mathcal U$ do not divide $c$, and $w'/c^2\ge8t_0$.

\step{Step 1: $V^1_{h_0}\nearly\Pi_{\chi_0}V^1_{h_0}$ for $\norm\cdot_*$.} Apply the Poisson summation formula on the cosets $x$ outside $L_Z^\circ$. The dual lattice of $\Lambda_Z$ is $c^{-1}L_Z$, and the Fourier transform of $\e(\tau_1\deg)$ is a function of $\deg\bv$ of absolute value at most $w_3^2e^{-\uppi w'\deg\bv}$. So $V^1_{h_0}(r)$ may be replaced by a multiple of the part of $\one$ outside $L_Z^\circ$.

\step{Step 2: cusp forms.} Grouping the terms by the least prime factor $\ell$ of $m$, we get $V^1_h=\sum_\ell\op C_\ell V_{g_\ell}^\ell$ with $0\le g_\ell\le1$. Expand the square, and integrate the term of each pair $\psi,\psi+\beta$, where $\beta\in\Lambda_Z=(c/p)\Hom(A^{(p)},Z)\Fr$. By Corollary~\ref{cor:sums} for the sum over $\psi$, and then by $\sum_n\sigma_1(n)e^{-an}\ll a^{-2}$ for the sum over $Z$ and $\beta\ne0$,
\[\norm{V_{g_\ell}^\ell}_*^2\le\frac{c^4}{4pw'^2}\sum_Z\ \sum_{\psi\in L_Z}e^{-4\uppi\ell\deg\psi/w_3}\sum_{\beta\in\Lambda_Z}e^{-\uppi\ell\deg\beta/w'}\ll\frac{w_3^2}{\ell^2}\Bigl(\frac1p+\frac1{\ell^2}\Bigr).\]
On the complement of the $\Pi_\chi$ the norm of $\op C_\ell$ is at most $2\sqrt\ell$, and $k_*<\ell\le y^*$.

\step{Step 3: reduction to character sums.} Let $i$ run over the divisors of the powers of $c_1$, and let $F(t)$ be the mean of $\e(\tau_1t+r\sqrt t\trd)$ over $S_A$. By \eqref{eq:V-bessel}, $\abs F+t\abs{F'}\ll(C_0/c_1)e^{-t/w_3}$. The $\op C_i$ commute with the $\Pi_\chi$, so for $g=h,h'$
\[\Pi_\chi V^1_g=\sum_iS_\chi(i)\,\op C_i\one_\chi/\norm{\one_\chi}^2,\qquad S_\chi(i)=\sum_ng(in)\chi(n)\sigma_1(n)F(in).\]
We have $\norm{\one_\chi}^2=\norm{\one_{\chi_0}}^2\gg c^4/(p\,\sigma_0(c_1))$ and $c_1^2/w'=2C_0^2/w_3$. Schur's test with $\one$ gives $\norm{\op C_i}\le c_1^2\sigma_1(i)$, because the fibers of $x\mapsto\varphi x$ have at most $c_1^4$ elements. So a set of characters contributes
\[O\Bigl(\frac{C_0^2\sigma_0(c_1)}{w_3}\sum_i\sigma_1(i)\,\sup_r\Bigl(\sum_\chi\abs{S_\chi(i)}^2\Bigr)^{1/2}\Bigr),\qquad\text{and}\qquad\frac{\sigma_0(c_1)^2}{c_1}\sum_i\frac{\sigma_1(i)}{i^{5/4}}=O(1).\]

\step{Step 4: $\chi\ne\chi_0$, $g=h$.} Write $n=n'\ell$ with the largest prime factor $\ell\in\cP_Y$, and omit the terms with $in'Y>n_*$. Then $\ell$ runs over $\cP_Y$, and $n'\ge m/\ell>n_*/p^2\ge c$ over a set that depends only on $i$ and $Y$. Let $\Sigma_\chi(t)$ be the sum of $\chi(\ell)$ over $Y/2<\ell\le t$, which is $O(\sqrt Y\log p)$ by Fact~\ref{fact:dirichlet}. With $G_{n'}(t)=\sigma_1(n')(t+1)F(in't)$,
\[S_\chi(i)=\sum_Y\Bigl(\Sigma_\chi(Y)\sum_{n'}\chi(n')G_{n'}(Y)-\int_{Y/2}^Y\Sigma_\chi(t)\sum_{n'}\chi(n')G'_{n'}(t)\,\dd t\Bigr).\]
We have $\sigma_1(n')\ll n'\log p$, and the sum of $n'e^{-an'}$ over the $n'>c$ in one class modulo $c$ is at most $4/(ca^2)$. By the orthogonality of characters and Minkowski's inequality, the square root is $O\bigl(\sum_YY^{3/2}(C_0/c_1)(w_3/iY)^2\log^2p\bigr)$.

\step{Step 5: $\chi=\chi_0$, $g=h'$.} Let $S(t)$ be the sum of $\sigma_1(k)$ over the $k\le t$ prime to $c_1$. It is a constant times $t^2$ plus $O(\sigma_0(c_1)t^{5/4})$, for all $t>0$. By Lemma~\ref{lem:V-multiples}(a) and the argument for its part~(b), with this $S$, for $t\le n_*/i$ we get
\[\sum_{n\le t}h'(in)\chi_0(n)\sigma_1(n)=\sum_{m\in\mathcal U}\sigma_1(m)S(t/m)-\mu_0\bigl(S(t)+O(t^2/p)\bigr)\ll\mu_0\sigma_0(c_1)\,t^{5/4}(n_*/k_*)^{3/4}.\]
Summation by parts bounds $S_{\chi_0}(i)$ by $C_0/c_1$ times the right side at $t=w_3/i$.
\end{proof}

For a function $g$ on the integers put $\phi_g(\tau)=(2pv/N)\sum_{\psi\in L_s}g(\deg\psi)\,\e(\tau\deg\psi/N)\ket{M(\psi)}$. For $g=1$ this is $(2pv/N)\,\theta_s(\tau)$, with $\theta_s$ as in Lemma~\ref{lem:V-law}.\keeplead

\begin{lemma}[off-diagonal terms]\label{lem:V-matrix}
Let $\gamma=\mat a*cd\in\Gamma_0(p^2)$ with $c>0$, let $\tau$ and $\gamma\tau$ lie in the horizontal strip, and let $\abs g\le1$. For a random pair, $\mathbb E\abs{\braket{\op U_\gamma\phi_g(\tau)}{\phi_{h'}(\gamma\tau)}}\ll\delta$.
\end{lemma}
\begin{proof}
We have $c\le K_0$ and $\abs{c\tau+d}^2\ge\frac12$, so Lemma~\ref{lem:V-cosets} applies to $\tau_1=(\gamma\tau-a/c)/N=-1/(Nc(c\tau+d))$. Take Lemma~\ref{lem:V-cusp}(b), row (ii), for $b$, $w_3$ and $w'\le w_3/2$, where $N^2\ge16t_0w_3$. Its vector $u$ is a multiple of $\phi_{h'}(\gamma\tau)$, and its weight is $e^{-2\uppi\deg\psi/w_3}$. By the Cauchy--Schwarz inequality, the squared scalar product is at most $(4p/w_3)^4\sum_{\psi\in L_s}e^{-2\uppi\deg\psi/w_3}\ll p^2/w_3^2$ times its left side. The right side does not decrease if $cL_s^\#$ is replaced by its sublattice $\Lambda_Z$, of covolume $c^4/p$. A coset $x$ outside $L_Z^\circ$ lies in $L_s$ for one of the $p+1$ classes of $s$. So the right side has the mean $O(\delta^2w_3^2/p^2)$.
\end{proof}

\subsection{The two moments}\label{sec:V-law-moments}
\begin{proof}[Proof of Theorem~\ref{thm:V-moment-law}]
Put $F_g=\nu_1^{-1/2}\sum_{\mathcal B}\ket\bx\,\phi_g(\tau(\bx))$. Matrices are distinct up to the degree $n_*$. In the horizontal strip larger degrees are negligible, $\norm{\phi_1}^2\nearly1$ and $\norm{\phi_{h_0}}^2\nearly1-1/p$ (Corollary~\ref{cor:sums}). The coefficient of $\ket\bx$ in $\op V_0v_s$ is $\nu_1^{-1/2}\phi_1(u+\ii v_0)$ up to a negligible term, where $v_0=\sqrt{k/x_3}=(1+O(1/k))v$. Hence
\[\op V_0v_s=F_1+O(K_0/r_*),\qquad\op V_0(\op P-\mu_0)v_s=F_{h'}+O(K_0/r_*+p^{-1/2}).\]
Lemmas~\ref{lem:V-cusp}(a) and~\ref{lem:V-orbits}(a) give the first bound, and $p^{-1/2}\le\delta$.

\step{The first moment.} Put $\Sigma(v)=\braket{\phi_1(\ii v)}{\phi_{h'}(\ii v)}$. Lemma~\ref{lem:V-matrix} for $\gamma=\mat10{p^2}1$, $\abs{p^2\tau+1}=1$ and $g=1$ gives $\mathbb E\abs{\Sigma(v)}\ll\delta$, and $\norm{\op Pv_s}^2-\mu_0$ is a mean of numbers $\Sigma(v)+O(1/p)$.

\step{The second moment.} For $\bx\in\mathcal B'$ let $\gamma$ run over the $\nu(\bx)$ pairs $\pm\gamma$ in $\Gamma_0(p^2)$ with $\gamma\cdot\bx\in\mathcal B'$. Then
\[\norm{\Pi_1F_{h'}}^2=\nu_1^{-1}\sum_\bx\nu(\bx)^{-1}\sum_\gamma\braket{\upsilon(\gamma,\tau(\bx))\op U_\gamma\phi_{h'}(\tau(\bx))}{\phi_{h'}(\gamma\tau(\bx))}.\]
The terms $\gamma\ne\pm1$ have $c\ne0$ and contribute $O(\delta)$ in the mean. From $h^2=h$ we get $\norm{\phi_{h'}(\tau)}^2\le\mu_0+\abs{\Sigma(v)}$ up to a negligible term, and the sum of the $\nu(\bx)^{-1}$ is the number of orbits that meet $\mathcal B'$.
\end{proof}

\begin{remark}[constants]\label{rem:V-constants}
Let $t_0\ge2$ and $2\le C_0\le p^{0.1}$ be any integers, $100\le\log y^*<\log p\le500$ and $\mu_0\le1/(4t_0)$. Take $4n_*$ in place of $n_*$ in Definition~\ref{def:V-free}, and omit the curves $Z$ with a nonzero element of $L_Z$ of degree up to $\log p$. In Step~4 of the proof of Lemma~\ref{lem:V-cosets} we have $\abs{\Sigma_\chi}\le10\sqrt Y\log p$. Indeed, the argument of Remark~\ref{rem:V-constant} below at the height $t$ shows that $L(s,\chi)$ has at most $0.578\log(c(\abs t+2))+1.8$ zeros $z$ with $\re z=\frac12$ and $\abs{\im z-t}\le\frac12$, and it has no zero with positive real part off this line \cite{GRHLean}. Apply the explicit formula to the sum of $\chi(\ell^j)\log\ell$ over the prime powers up to $x'$, take the mean over $x\le x'\le x+\sqrt x\log x$, and bound the terms in this interval by \cite{Schf}.

Bound the terms of large degree by $\norm{V_g^1}_*^2\le2\sum_ng(n)^2\sigma_1(n)e^{-4\uppi n/w_3}$, as in Step~2 of the same proof. In Lemma~\ref{lem:V-matrix} use that $(2pv/N)^2\sum_\psi h'^2e^{-(4\uppi v/N-2\uppi/w_3)\deg\psi}$ has a mean of about $4\mu_0$ at most. Then the proofs bound the mean of the terms $\gamma\ne\pm1$ by $40\sqrt{\mu_0}$ times
\[\frac{(y^*/p)^{1/2}}{35t_0\log y^*}+k_*^{-1/2}+C_0^3\bigl(800\,y_*^{-1/2}\log p+250\,\mu_0(4t_0/k_*)^{3/4}\bigr)+e^{-4\uppi t_0}.\]
\end{remark}
\section{The quotient for a split isogeny}\label{sec:V-six}

We prove Proposition~\ref{prop:V-six}, which gives Step~2 of Algorithm~\ref{alg:V-factor}, in the notation of Sections~\ref{sec:V-ring} and~\ref{sec:V-law} and with the parameters of Definition~\ref{def:W}(b). In this section, $p$ is a prime as in Theorem~\ref{thm:V}, and the algorithm runs at moduli. Euler's function is $\phi$. The next lemma is a quantitative form of Tur\'an's theorem \cite{Tur}: by the Riemann hypothesis for Dirichlet $L$-functions \cite{GRHLean}, almost all reduced residue classes modulo $h$ contain a prime below $h(\log h)^{2+\eps}$. Lemma~\ref{lem:V-forms} and Proposition~\ref{prop:V-W}, which the proofs below use, hold unconditionally (Section~\ref{sec:tools-primes}).

\begin{lemma}[primes in almost all classes]\label{lem:V-primes}
There is an absolute constant $C_1$ such that, for all integers $h\ge2$ and all $X\ge h$, at most $C_1\phi(h)^2(\log h)^2/X$ classes in $(\Z/h)^\times$ contain fewer than $X/(4h\log X)$ primes up to $X$.
\end{lemma}
\begin{proof}
Let $S(\chi)$ be the sum of $\chi(\ell)(1-\ell/X)\log\ell$ over the primes $\ell\le X$, minus $X/2$ if $\chi$ is principal. By the explicit formula \cite[Section~5.5]{IK}, $S(\chi)=-\sum_zX^z/(z(z+1))+O(\sqrt X)$, where $z$ runs over the zeros of $L(s,\chi)$ with real part $1/2$, which are its only zeros with positive real part \cite{GRHLean}, and the error term contains the higher prime powers and the primes that divide $h$. So $\abs{S(\chi)}\le C\sqrt X\log h$ \cite[Proposition~5.7]{IK}. By the orthogonality of characters, the sums of $(1-\ell/X)\log\ell$ over the classes differ from $X/(2\phi(h))$ by numbers whose squares have a sum of at most $C^2X(\log h)^2$. In a class with fewer primes than stated the difference is at least $X/(4\phi(h))$. Take $C_1=16C^2$.
\end{proof}

\begin{remark}[the constant]\label{rem:V-constant}
We have $\abs{z(z+1)}\ge\frac34+(\im z)^2$. The real part of the partial fraction expansion of $L'/L$ \cite[Theorem~5.6]{IK} at $s=(1+\sqrt3)/2$ gives $\sum_z(\frac34+(\im z)^2)^{-1}<0.578\log h+1.8$. So we may take $C=0.6$ and $C_1=6$ for $h\ge2^{300}$.
\end{remark}

\begin{lemma}[splitting in dimension $6$; compare {\cite[Remark~2.12]{PR}}]\label{lem:V-split}
Let $\psi:E\to E'$ have degree $n'n''$ with odd coprime $n',n''$, and let $R^2>4n'n''$ be such that $4R^2$ and $R^2$ are moduli. From the matrix of $\psi$ at the modulus $4R^2$, one quotient of $E^3\times E'^3$ of polarized degree $R^2$ gives a curve $E''$ in canonical form and the matrices modulo $2^{2f-1}$ of $\psi_1:E\to E''$ of degree $n'$ and $\psi_2$ with $\psi=\psi_2\psi_1$.
\end{lemma}
\begin{proof}
Take the odd $m\in(0,2n'')$ with $n'm\equiv R^2/2\pmod{n''}$. Then $m'=(R^2/2-n'm)/n''$ is positive and odd. Lemma~\ref{lem:V-forms}(a) gives primitive columns $a_1,a_2\in\Z^3$ of squared lengths $2m,2m'$. Let $\psi=\psi_2\psi_1$ be the factorization of Fact~\ref{fact:ppav}(d). The map $\iota=(a_1\psi_1^\dagger,a_2\psi_2):E''\to U=E^3\times E'^3$ has polarized degree $R^2$. At each prime $r\ne p$, one of $\psi_1,\psi_2$ is bijective on the points of $r$-power order, and so is its dual. So $\iota$ is injective on points, and $\iota(E''[4R^2])$ is computed from $\iota\psi_1=(n'a_1,a_2\psi)$ and $\iota\psi_2^\dagger=(a_1\psi^\dagger,n''a_2)$. Let $\varphi$ be the quotient by $H_0+(H_0^\perp\cap U[R])$, $H_0=\iota(E''[R^2])$. By Lemma~\ref{lem:split}(a), $\varphi\iota/R^2$ maps $E''$ onto a factor, and the component of $\varphi$ in it is $\iota^\dagger=(\psi_1a_1^\top,\psi_2^\dagger a_2^\top)$. Apply Theorem~\ref{thm:V-level2}(b), (c), (a).
\end{proof}

\begin{definition}[solved integers, the sets $\mathcal U$ and $\cN'$]\label{def:V-solved}
In Definition~\ref{def:V-free} take $k_*=p^{0.1}$, $y_*=p^{0.8}$ and $y^*=p^{0.95}$. Fix small integers $2^{i_0}\ge\log p$ and $B_0\ge T$, and multiples $R_0,\dots,R_5\le p\poly$ of $4$ with $R_0^2\ge2^{i_0+4}p^2$ and $R_j^2\ge B_0p^2$ for $j\ge1$, such that the $2^8R_j^2$ are moduli prime to $c_0D'$ with pairwise coprime odd parts. Fix independent uniform numbers $t_1,\dots,t_T\in[0,1)$ with $T$ bits.
\begin{enumerate}
\item Let $j\ge1$ and $2^{i-1}\le n<\min(2^i,p)$. Let $\ell_0<\dots<\ell_{a-1}$ be the positive integers $\ell\le R_j^2/(2^iD')$ with $D'n\ell\equiv R_j^2\pmod p$ and $\ell\equiv1\pmod{D'}$. Then $n$ is \emph{$j$-solved} if one of the $\ell_{\lfloor at_k\rfloor}$ is prime.
\item $\mathcal U_Y$ is the set of the products $m_0=n_2n_3n_4$ of $j$-solved primes $n_j$ with $2k_*\le2n_*/(m_0Y)\le n_2<n_3<n_4\le Y/2$ and $n_2\le y^*$. The set $\cN'\subseteq\cN$ consists of the $n_0n_1m_0n_5\le n_*$ with $n_0\mid2^{i_0}$, an odd $1$-solved $n_1$, $m_0\in\mathcal U_Y$ and a $5$-solved $n_5\in\cP_Y$.
\end{enumerate}
\end{definition}

\begin{proposition}[the quotient for a split isogeny]\label{prop:V-six}
The following hold, except with negligible probability over the $t_k$.
\begin{enumerate}
\item The set $\mathcal U=\bigcup_Y\mathcal U_Y\cP_Y$ is $n_*$-separated, $n_*/m\ge k_*\ge C_0$ for $m\in\mathcal U$, $1/\log p\le\mu_0\le1$ and $\delta\le C_0^{-2}$. Membership in $\mathcal U$ is decided in polynomial time with an oracle for factoring.
\item For $w\in[w_3/2,w_3]$, the terms of $\Theta_w$ with degree in $\cN\setminus\cN'$ have squared norm $O\bigl(2^{-i_0}+(\log p)^3/B_0\bigr)\mu_0$.
\item If $\deg\psi\in\cN'$ in Proposition~\ref{prop:V-W}\textup{(a)} at moduli, then $\desc(\Phi'_s)$ is computed by interpolations, at most $i_0+1$ isogenies of polarized degree $2$, seven isogenies of degree $D'$ of curves, four quotients in dimension $6$ with polarized degrees up to $p^4\poly$, and six quotients in dimension $8$ with the polarized degrees $R_j^2$ or $4R_j^2$.
\end{enumerate}
\end{proposition}
By (a) and Definition~\ref{def:V-solved}, the hypotheses of Definition~\ref{def:V-free} and Corollary~\ref{cor:V-law} hold.
\begin{proof}
Different $n<p$ give different classes modulo $D'p$. In a class that is not an exception in Lemma~\ref{lem:V-primes}, a proportion of at least $1/(8\log X)$ of the integers up to $X=R_j^2/(2^iD')\ge D'p$ is prime. So at most $\eps_12^i$ integers in $[2^{i-1},2^i)$ are not $j$-solved, where $\eps_1=C_1(D'-1)^2D'(\log D'p)^2/B_0$.

\step{\textup{(a)} The set $\mathcal U$.} For $m=m_0n_5\in\mathcal U$ we have $k_*\le n_*/m<n_2$, so $\mathcal U$ is $n_*$-separated and $n_2>\sqrt p$. By Mertens' theorem, $\mu_0\le1$, and the inverses of the products of three primes in $(p^{0.9},p^{0.92}]$ and a prime in $\cP_Y$, $p^{0.93}\le Y\le p^{0.95}$, have a sum $\gg1$. The inverses of the integers that are not $j$-solved have a sum $O(\eps_1\log p)=o(1)$. We have $\delta=O(p^{-0.025})$, and the conditions on the prime factors of $m$ are decided by primality tests.

\step{\textup{(b)} The degrees outside $\cN'$.} By \eqref{eq:state-theta} the degree $n$ has the probability $c_w^2\sigma_1(n)e^{-4\uppi n/w}$, where $c_w^2\ll w^{-2}$. We have $\sigma_1(dk)\le\sigma_1(d)\sigma_1(k)$, and $\sum_k\sigma_1(k)e^{-ak}=\sum_e(2\sinh(ae/2))^{-2}\le\uppi^2/(6a^2)$. So the multiples of $d$ have the total probability $O(\sigma_1(d)/d^2)$. We apply this to $d=2^{i_0+1}m$ and to the $d=m$ whose factor $n_5$ is not $5$-solved, which have a proportion $O(\eps_1\log p)$ in each $\cP_Y$ by \eqref{eq:direct-primes}. The sum of $\sigma_1(k)e^{-ak}$ over the $k<p$ that are not $1$-solved is $O(\eps_1\log\log p)\sum_i4^ie^{-a2^{i-1}}=O(\eps_1\log\log p/a^2)$. We apply this with $a=4\uppi n_0m/w$ and sum over $n_0$.

\step{\textup{(c)} The quotients.} Write $\psi=\psi_5\cdots\psi_0$ with $\deg\psi_j=n_j$, by isogenies of degree $2$ and Lemma~\ref{lem:V-split}, first for $n'=n_1n_2n_3$ and a modulus $4R^2$ that is not divisible by $2^{2f-i_0}$, at which the matrix of $\psi\psi_0^\dagger/n_0$ is known. The factors have degrees below $p^3$, so Theorem~\ref{thm:V-level2}(e) at the modulus $2^{2f-4}$ gives their matrices at all moduli. Definition~\ref{def:V-W}(b) takes one isogeny of degree $D'$ for $A$ and for the target of each $\psi_j$. For $j\ge1$ take $\beta_j\in\sqrt{-D'}\,\fo$ of norm $D'\ell$, with the first prime $\ell$ for $n_j$. Take $\beta_0$ as in the proof of Proposition~\ref{prop:V-W}(a), for $R_0$, $n_0$ and $h\prod_{j\ge1}(\beta_j)_+/R_j$ in place of $h$. Lemma~\ref{lem:V-forms}(c) applies to the integers $(R_j^2-n_j\abs{\beta_j}^2)/p$. They are prime to $D'$, and at least $B_0/2$ because $n_j\le2^i-1$ and $2^i<2p$ in the definition. Starting from $\Phi'_1$, apply Lemma~\ref{lem:V-quotient} for $j=0,\dots,5$, where $N_1$ is the odd part of $R_{j+1}\cdots R_5$ and the number $R_1$ of the lemma is the odd part of its $R$. The last isogeny is the one for $Z$ and $\dd\psi\prod_j(\beta_j)_+/R_j=s$.
\end{proof}
\Needspace{14\baselineskip}
\section*{List of symbols}\label{sec:notation}\addcontentsline{toc}{section}{\texorpdfstring{\protect\numberline{}}{}List of symbols}
Sans serif capitals denote operators on registers or on spaces of functions, and sans serif lowercase letters denote auxiliary functions, matrices and numbers. The last column gives the number of the definition, statement, equation or section. Some of these letters have another meaning in a single section, which is stated there (for example $t_0$, $C_0$, $K_0$, $\cN$, $\cP_j$, $\op K$, $\op S$, $\bx$, $\Gamma$, $\gamma_1$, $\gamma_2$, $\eta$, $\theta$, $\vartheta$). The letters $c$, $d$, $f$, $g$, $h$, $k$, $r$, $w$, $C_1$, $G$, $J$, $N_1$, $Q$, $R$, $\cH$, $\ru$, $\beta$, $\delta$, $\eps_1$, $\iota$, $\lambda$, $\mu$, $\nu$, $\nu_1$, $\xi$, $\sigma$, $\tau$, $\phi$, $\varphi$, $\chi$, $\omega$, $\Xi$ and $\Phi$ have different meanings in different sections, which are stated there.

\begingroup\small\setlength{\LTpre}{4pt}\setlength{\LTpost}{4pt}\renewcommand{\arraystretch}{1.05}
\begin{longtable}{@{}>{\RaggedRight}p{0.30\textwidth}>{\RaggedRight}p{0.505\textwidth}>{\RaggedRight}p{0.14\textwidth}@{}}\toprule
$\Lc c$, $\poly$, $\softO$&subexponential function, polynomial factors&\ref{def:problem}, \S\ref{sec:tools}\\
$\disc\beta$, $\trd$&discriminant $(\trd\beta)^2-4\deg\beta$ and trace of an endomorphism&\S\ref{sec:intro-one}\\
$q$, $T$, $\e(t)$, $\cP_Y$&$p^2$, $\lceil\log p\rceil^4$, $e^{2\uppi\ii t}$, the primes in $(Y/2,Y]$&\S\ref{sec:tools}\\
$\nearly$&equality up to a negligible error&\ref{def:negligible}\\
cost, space, efficient; $\sgn\op X$&size of a block encoding; polar factor&\ref{def:cost}; \ref{def:polar}\\
error, root mean square error&of a randomized circuit on one vector&\ref{def:V-error}\\
$\psi^\dagger$, $\ip\psi{\psi'}$, $\dd\psi$, $\Fr$, $\Ver$&dual or adjoint, polar form, tangent map, Frobenius map, Verschiebung&\ref{def:curve}, \ref{def:ppav}\\
$A$, $Z$; $K_r$, $\zeta_r$&curves in canonical form: input, target; field of the $r$-torsion, root of unity&\ref{lem:standard}; \ref{conv:choices}\\
$N$, $\lev(x)$, $M(\psi)$&levels, matrix on the $N$-torsion&\ref{def:level}\\
$c_0$, $f$, $p'$; modulus&$p=c_02^f-1$, $(p-1)/2$; an integer $2^jN_1^2$&\ref{def:level}\\
$D$&least positive integer $\equiv1,2\pmod4$ such that $-D$ is not a square modulo $p$&\ref{def:D}\\
curve, ppav, small&maximal curve, maximal principally polarized abelian variety, at most $\poly$&\ref{conv:S}\\
$\cS$, $\mu_\cS$; $v[\cN]$&product set, a lower bound for its density; normalized part with degrees in $\cN$&\ref{def:adapted}; \eqref{eq:components}\\
$Y_j(w,k)$; $\ru$&consecutive powers of two; $\sqrt{\log p/\log\log p}$&\ref{lem:exponents}; \eqref{eq:u}\\
$x(\psi)$, $\cG$, $\deg_\kappa$&residue class, discriminant group, its quadratic form&\ref{def:residue}\\
$L_Z$, $L_Z^\circ$, $\kappa_Z$&$\Hom(A,Z)$, the sublattice $\dd\psi=0$, the scalar of the form at $p$&\ref{prop:residues}, \S\ref{sec:isog-basis}\\
$\theta$, $\omega(\gamma)$, $\op F_\kappa$&theta series, Weil representation, Fourier transform of $\cG$&\ref{thm:theta}\\
$N_*$, $\cI$, $\ket{\psi,\kappa}_N$, $\ket{\psi,\kappa}$, $\ket\psi$, $\ket H$, $\psi_H$&vectors of isogenies and of subgroups&\ref{def:kets}\\
$\Res_N$, $\Mat_N$, $\Add$, $f(\deg)$&residue classes, matrices, sums of subgroups, functions of the degree&\ref{def:operators}\\
$\op C_n$, $\kket{Z,M}$&Hecke operators on curves, orbit vectors&\ref{def:pairs}\\
$w$, $\Theta_w$, $c_w$, $\Psi_Y$&squared width, Gaussian states, superpositions of isogenies of prime degree&\ref{def:theta}\\
$\Psi[\cD]$, $\Psi_1$; $L_s$, $g_s(w)$, $\theta_s$&state with a distribution of the degree, the vector $\ket H$ for $H=0$; the lattice $\dd\psi\in\F_ps$, its Gaussian state and theta series&\ref{def:V-states}, \ref{lem:V-law}\\
random curve, random pair; $\sigma_1$&distributions of $Z$ and of $(Z,\F_p^\times s)$; sum of the divisors&\ref{def:V-states}\\
$g_Z(w)$; $\op F'$&Gaussian state of the target $Z$; Fourier transform of residue classes&\ref{def:V-states}; \ref{lem:fourier}\\
$\eta$, $t_0$, $C_0$; $N_2$, $N_3$, $w_2$, $w_3$; $Y_j$, $N^{(j)}$&parameters; two levels, two squared widths; sizes and levels of Step~2&\ref{def:V-modulus}\\
at smooth levels, at moduli; $T$-rough&the two choices of the levels; without prime factors up to $T$&\ref{def:V-modulus}\\
$\OO$; $J$, $\iota$; $E_0$, $J_0$, $\cM^+$&$\End(A)$; orientation, admissible map; oriented homomorphisms $E_0\to U$&\ref{def:cm}, \ref{lem:cm-short}\\
$[y]$, $J(\nu,\alpha)$&matrix of a quaternion, skew matrix with scalar tangent map&\eqref{eq:finish-I}, \eqref{eq:finish-one}\\
$D'$, $\fo$, $\varpi$, $c$, $\mathfrak p$, $a_\pm$; $\tilde E$, $\tilde\psi$; $N_4$, $\kappa_0$, $\desc(\Phi'_s)$&quadratic order; surfaces with its action; parameters, unique encoding&\ref{def:V-W}; \ref{def:W}\\
$H_s$, $\Phi'_s$, $W_s$, $\Omega$; $R$; $\sigma$, $J_b$, $J(a,b,\alpha)$; $\chi_E$&a kernel, its isogeny and quotient; square root of a polarized degree; $\diag(1,-1)$, skew elements; a $D'$-isogeny&\ref{lem:V-Omega}; \ref{lem:V-step}; \S\S\ref{sec:V-orient}, \ref{sec:V-admissible}; \ref{lem:V-hamilton}\\
$\mathcal U$, $k_*$, $k^*$, $t_*$, $\eta_0$; $\sigma_0$, $\sigma^*$&separated set, bounds for cofactors, truncation and its error; divisor functions&\ref{def:V-separated}, \ref{prop:V-last}\\
$\tau$, $\HH$&point $u+\ii v$, upper half-plane&\S\ref{sec:hecke}\\
$\cW$, $\cW^0$, $f_0$, $\op B_n$, $\op B[\cN]$&Brandt module, cuspidal subspace, Eisenstein vector, Brandt operators&\ref{def:brandt}\\
$f_i$, $\lambda_i$&eigenbasis, normalized eigenvalues&\ref{prop:eigen}\\
$\gamma_1$, $\gamma_2$, $\delta_n$&generators of $\SL_2(\Z)$, $\diag(1,n)$&\S\ref{sec:hecke-forms}\\
$S_2(\varrho)$, $a_F$, $b_F$, $\cY_n$, $\op T_\ell$&vector-valued cusp forms, coefficients, Hecke operators on lattices in $\C$&\ref{def:forms}\\
$\varrho$, $\op F_{\mathrm c}$, $\cV$, $\cY$&right multiplication, Fourier transform of the second column&\ref{def:kernel-curves}\\
$\theta_f$, $S_\theta$; $\lambda_g$, $\cond(g)$&theta series of $f$; coefficients and conductor of a newform&\ref{prop:kernel-law}; \S\ref{sec:hecke-eichler}\\
$G$, $\Gamma$, $\cF$; $\cX$, $\cH$, $\cH^{\mathrm{hol}}$&$\GL_2(\R)^+$, $\SL_2(\Z)$, its fundamental domain; induced representation, equivariant functions on $G$&\S\ref{sec:S-forms-induced}\\
$\Gamma_\infty$&$\{\pm\gamma_1^j\}$&\S\ref{sec:S-forms-induced}\\
$\phi(N)$, $[\,\cdot\,]$&$\abs{(\Z/N)^\times}$, Iverson bracket&\ref{lem:V-two}, \eqref{eq:V-uniform}\\
$Q$, $\varsigma_i$, $\hat\theta_i$, $\tilde\lambda_i$, $u_i[\cD]$&$pN$, $\phi(N)/\dim\varrho_i$, theta series, eigenvalues, components of $\Psi[\cD]$&\ref{lem:V-two}, \eqref{eq:V-uniform}\\
$\cN_1$, $\theta_i^\flat$; $\op R_n$, $\op V$, $\op P_h$, $\mu_i$, $e_i$, $\mathsf w$; $\mathrm z_i$&degrees of size $Q$, discretized theta series; from degrees to functions; normalizing factor&\eqref{eq:V-uniform}, \ref{prop:V-totheta}; \ref{def:V-V}; \ref{lem:V-Vtheta}\\
$\op X_\ell$, $x_{i\ell}$, $\tilde x_\ell$; $\op G$, $z_0$, $d$, $b_i$&Hecke operators on lattices in $\C$, eigenvalues, approximations; filter&\ref{def:V-filter}\\
almost all $i$; $\varphi_i$&outside a proportion $O(\eta^2)$; state of the registers&\ref{def:V-almost}; \ref{lem:V-registers}\\
$\bx$, $r_*$; $\op S$, $\op X^\flat$; $\Pi_0$, $K_0$&binary forms and their size; discretized operators; projector from the transformation law, $C_0p^2$&\ref{def:V-forms}; \ref{def:V-round}; \ref{def:V-grid}\\
$\xi$, encoding, $\desc(\Phi)$&auxiliary point, strings for ppavs and points, unique encoding of an isogeny&\S\ref{sec:V-theta}\\
$\op A_j$, $c_j$, $J$; $v_s$, $\cN$, $\cN'$&search with early aborts, the numbers of its iterations and of its tests; superposition over squared widths, sets of degrees&\ref{lem:V-nest}; \ref{alg:V-factor}\\
$\cR$, $c_\cR$; $G_{\rm it}$, $\omega$&the ring $\F_q[X]/(X^\ell-1)$, whose products count as $c_\cR y$ Toffoli gates; the unit cost of a Grover iteration, a factor for the weight and the early aborts&\S\ref{sec:V-counts}\\
$\sigma(P)$&sigma function on a cyclic group of points of a curve&\ref{def:sigma}\\
$\mathbf T_r$, $\nu$; $\ru_y$, $\vartheta$, $\vartheta[x]$&Tate module, odd prime power; Heisenberg operator, theta coordinates, array&\S\ref{sec:V-statements}; \ref{def:V-vector}, \ref{def:V-array}\\
$\Lambda_Z$, $S_Z$, $\mathcal Z_c$, $\one_\chi$, $\hat b_x$&cosets, directions, functions on them, exponential sums&\ref{def:V-cosets}\\
exceptional, $\mathbb E_i$; $G_N$, $\Tr'$&mean over the $i$ that are not exceptional, for a power of two $N$ over $i\ge1$; $\GL_2(\Z/N)/\{\pm1\}$, normalized trace&\ref{def:V-exceptional}; \ref{lem:V-totrace}\\
$\mathbb E^{\rm ST}$, $\Phi[\op Y]$; $\op\Delta$, $\Xi_0$, $\Xi_1$&Sato--Tate model, polynomials in the $\op X_\ell$; Casimir operator, diagonal terms&\ref{def:V-model}; \S\ref{sec:V-commutator}\\
length, definite parity; majorant&properties of a polynomial $\Phi$; upper bound for the square of a filter&\ref{def:V-model}; \S\ref{sec:V-majorant}\\
$Q$-pair, $\beta_{n,m}$; $\varphi$&indices and factors; integral kernel of $\Phi[\op P_h]$&\ref{def:V-pairs}; \ref{lem:V-kernel}\\
$\norm\cdot_{\mathsf r}$; $\hgt$&weighted Sobolev norm; invariant height&\ref{def:V-weight}; \ref{def:height}\\
$\mathbb E^{\rm Pl}$&expectation in the Plancherel model&\ref{def:V-plancherel}\\
$\eps_{\cD}$, $\op K$, $\hat S_i$; $\Upsilon$; $\hat\mu_i$; $R_j$&sequential distributions; step functions; approximation of $\mu_i$; square roots of polarized degrees&\ref{def:V-seq}; \ref{def:V-step}; \ref{def:V-nested}; \ref{def:V-solved}\\
$\varrho_p$, $\cW^+$, $\Tr''$; $\op J$&Weil representation, functions with level structure at $p$, normalized trace; amplifier filter&\ref{def:V-tangent}; \ref{def:V-J}\\\bottomrule
\end{longtable}
\endgroup
\begingroup\small\RaggedRight

\endgroup
\end{document}